\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,nicefrac,microtype,enumitem,xcolor,booktabs,tikz,etoolbox}
\usepackage[margin=1.05in]{geometry}
\definecolor{paperlink}{RGB}{0,0,114}
\makeatletter
\def\@part[#1]#2{{\parindent\z@\raggedright\interlinepenalty\@M\normalfont
  \Large\bfseries\leavevmode\refstepcounter{part}\addcontentsline{toc}{part}{\thepart\hspace{1em}#1}\partname\nobreakspace\thepart\par\nobreak
  \huge\bfseries#2\markboth{}{}\par}\nobreak\vskip 3ex\@afterheading}
\makeatother
\usepackage[colorlinks,allcolors=paperlink]{hyperref}
\hypersetup{pdftitle={Superdiffusion and contour lines in planar random flows},pdfauthor={}}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb{R}}\newcommand{\Z}{\mathbb{Z}}\newcommand{\N}{\mathbb{N}}
\renewcommand{\P}{\mathbb{P}}\newcommand{\E}{\mathbb{E}}
\newcommand{\bP}{\mathbf{P}}\newcommand{\bE}{\mathbf{E}}
\newcommand{\eps}{\varepsilon}\newcommand{\cE}{\mathcal{E}}\newcommand{\cR}{\mathcal{R}}\newcommand{\cL}{\mathcal{L}}
\newcommand{\CC}{\mathsf{C}}
\DeclareMathOperator{\tr}{tr}\DeclareMathOperator{\osc}{osc}\DeclareMathOperator{\dist}{dist}\DeclareMathOperator{\diam}{diam}

\newcommand{\nf}[2]{\nicefrac{#1}{#2}}
\newcommand{\indc}{\mathbf{1}}
\def\Xint#1{\mathchoice{\XXint\displaystyle\textstyle{#1}}{\XXint\textstyle\scriptstyle{#1}}{\XXint\scriptstyle\scriptscriptstyle{#1}}{\XXint\scriptscriptstyle\scriptscriptstyle{#1}}\!\int}
\def\XXint#1#2#3{{\setbox0=\hbox{$#1{#2#3}{\int}$}\vcenter{\hbox{$#2#3$}}\kern-.5\wd0}}
\newcommand{\avint}{\Xint-}
\newcommand{\Q}{\mathbb{Q}}
\newtheorem{theorem}{Theorem}[section]\newtheorem{proposition}[theorem]{Proposition}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{theoremA}{Theorem}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}\theoremstyle{remark}
\title{\Large Superdiffusion and contour lines in planar random flows}
\author{}\date{}
\begin{document}
\maketitle
\begin{abstract}
We study a particle in the plane which diffuses and is carried by a random incompressible flow that does not depend on time. The stream function of the flow is an isotropic Gaussian field with stationary increments, a sum of independent smooth fields of all scales with the scaling exponent $\gamma\in(0,1)$. An example is the fractional Brownian surface. Dimensional analysis predicts that the particle travels the distance $t^{1/(2-\gamma)}$ in the time~$t$. We show that this exponent is correct if and only if $D\geq2\gamma$, where $D$ is the largest box dimension of a contour line of the stream function. More precisely, let $3^{-\alpha n}$ be the order of the probability that both signs of the stream function, pinned to zero at the origin, cross the annulus between the radii $1$ and~$3^n$. We prove that $\alpha$ exists and that $D=2-\gamma-\alpha$, and we show that for almost every flow, almost surely, $\log|X_t|/\log t\to1/z$ with $z=\max(2-\gamma,2\gamma+\alpha)$. This confirms the criterion of Isichenko and Kalda for the transition, and the exponent suggested by their scaling argument. The predicted exponent is correct for all $\gamma\leq\frac12$, where we also prove two-sided bounds without loss for the moments of the displacement. It is wrong for all $\gamma\geq\frac23$, where the particle is slower. The effective diffusivity on the scale one stays bounded away from zero as the molecular diffusivity~$\nu$ tends to zero if and only if $D>2\gamma$, and for $D<2\gamma$ it decays like $\nu^{2-D/\gamma+o(1)}$.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter\patchcmd{\l@part}{2.25em}{0.4em}{}{}\let\oldlsection\l@section\renewcommand{\l@section}[2]{{\def\addvspace##1{\vskip 0.15em}\oldlsection{#1}{#2}}}\makeatother
\tableofcontents
\part{The theorems and the strategy}
\section{Introduction}\label{s.introduction}

\subsection{A particle in a planar random flow}\label{s.model}

We study the motion of a particle in the plane which is carried by a random incompressible flow and also diffuses:
\begin{equation}\label{e.SDE}
dX_t=\mathbf f(X_t)\,dt+\sqrt{2\nu}\,dW_t\,,\qquad \mathbf f=(\partial_2\psi,-\partial_1\psi)\,.
\end{equation}
Here $W$ is a Brownian motion, $\nu>0$ is the molecular diffusivity, and $\psi$ is a random function on~$\R^2$, the \emph{stream function}. It does not depend on time and is chosen once and for all. If $\psi$ were smooth, then without the Brownian motion the particle would move along a contour line of~$\psi$. We are interested in stream functions without a characteristic length, for which the increment $\psi(x)-\psi(y)$ has the typical size $|x-y|^\gamma$ at all distances, for some $\gamma\in(0,1)$. The basic example is the fractional Brownian surface with Hurst exponent~$\gamma$.

How far does the particle travel in a time~$t$? The eddies of size~$l$ have velocities of order~$l^{\gamma-1}$, and one expects that they give the particle a diffusivity of order $l\cdot l^{\gamma-1}=l^\gamma$ on larger scales. If so, the particle needs the time $l^2/l^\gamma$ to travel the distance~$l$, and
\begin{equation}\label{e.prediction}
|X_t|\approx t^{\nf1{(2-\gamma)}}\,.
\end{equation}
Here $\approx$ means that the two sides have the same exponent; in heuristic computations we also ignore constants. This distance is much larger than~$t^{\nf12}$. The motion is called \emph{superdiffusive} if the variance of~$X_t$, in a given stream, grows faster than~$t$. The law~\eqref{e.prediction} was predicted by renormalization group arguments, in every dimension $d\geq2$~\cite{BCGLD,HonkonenKarjalainen}, and by a self-consistent theory~\cite{KB89}; see also the review~\cite{BouchaudGeorges}. The renormalization group arguments are perturbative in~$\gamma$, and their extension to all $\gamma>0$ is an extrapolation; see the discussion in~\cite{ABK26}. The law is proved in~\cite{ABK26} for small~$\gamma$.

In the plane there is a competing effect, because long contour lines act as barriers. Isichenko and Kalda~\cite{IK91,Isi92} argued, from the geometry of the contour lines, that the law~\eqref{e.prediction} fails in the plane for large~$\gamma$. If $D$ denotes the dimension of a contour line of~$\psi$, then in their theory the transition is at $2\gamma=D$. For $2\gamma>D$ their scaling argument gives a smaller displacement, of the order
\begin{equation}\label{e.IK}
t^{\nf1{(2+\gamma-D)}}\,.
\end{equation}
In this paper we prove that both the criterion and the exponent are correct. We define~$D$ by the probability of a crossing event, we show that it is the largest box dimension of a contour line, and we show that the exponent of the displacement is the smaller one of the two exponents in \eqref{e.prediction} and~\eqref{e.IK}. We do not know the value of~$D$. But we can bound it well enough to see that both cases occur: the law~\eqref{e.prediction} is correct if $\gamma\leq\nf12$ and wrong if $\gamma\geq\nf23$.

\paragraph{The stream function.} Fix a smooth, radial function~$\phi$ on~$\R^2$ with compact support and nonzero integral, and a finite positive measure $\mu\neq0$ on~$[\nf13,1]$. Let $W_l$, for $l\in3^\Z$, be independent white noises on $[\nf13,1]\times\R^2$ with intensity $\mu(du)\,dy$. For $0<\gamma<1$ let
\begin{equation}\label{e.psi}
\psi(x)=\sum_{l\in3^\Z}l^\gamma\int u^\gamma\Bigl[\phi\Bigl(\frac x{lu}-y\Bigr)-\phi(-y)\Bigr]\,W_l(du,dy)\,.
\end{equation}
Without the second term in the bracket, the summand with index~$l$ would be a smooth stationary field of size~$l^\gamma$ whose values at distances larger than~$Cl$ are independent. We subtract its value at the origin so that the sum over large~$l$ converges, and then $\psi(0)=0$. The function~$\psi$ is almost surely locally H\"older continuous with every exponent less than~$\gamma$. Its increments are stationary, their law is invariant under rotations and under $\psi\mapsto-\psi$, and $\psi(3\,\cdot)$ has the same law as~$3^\gamma\psi$. If $\mu(du)=\nf{du}u$, then $\E[(\psi(x)-\psi(y))^2]$ is a constant multiple of $|x-y|^{2\gamma}$, and $\psi$ is the fractional Brownian surface. If $\mu$ is a point mass at one, then $\psi$ is a sum of independent fields of single scales. We write $\P$ and~$\E$ for the probability and the expectation on the space on which the noises~$W_l$ are defined, enlarged by further independent variables if necessary.

\paragraph{The particle.} The velocity in~\eqref{e.SDE} is a distribution and not a function, and we define the process by its generator. Let $J(x_1,x_2)=(-x_2,x_1)$. Since $\nabla\cdot(\psi J\nabla u)=\mathbf f\cdot\nabla u$ if $\psi$ is smooth, the generator is
\begin{equation}\label{e.generator}
\cL_\nu=\nabla\cdot\bigl((\nu I+\psi J)\nabla\,\cdot\,\bigr)\,,
\end{equation}
an operator in divergence form whose coefficients are continuous, although not bounded on the plane. We show in Section~\ref{s.density} that, for almost every~$\psi$, it generates a unique diffusion that does not explode, and we denote by $\bP^{\psi,x}$ and $\bE^{\psi,x}$ the law of the process that starts from~$x$, and its expectation, for a fixed stream. Lebesgue measure is invariant.

\subsection{Crossings of an annulus}\label{s.intro.crossings}

A particle that follows a contour travels far only if the contour is long. We measure how rare long contours are by the following experiment. For $n\geq1$ let $p_n$ be the probability that there are two paths which cross the annulus $\{1\leq|x|\leq3^n\}$ from the inner to the outer circle, one in the set $\{\psi>0\}$ and one in the set~$\{\psi<0\}$. Since $\psi(0)=0$, the level zero is the level of the centre. If both paths exist, then there is a contour at the level zero between them, and it comes from the unit disk and leaves the large disk.

\begin{theoremA}[Crossings]\label{t.crossings}
For every $\gamma\in(0,1)$ there are $\alpha=\alpha(\gamma)$ with $0<\alpha<1-\gamma$ and $C<\infty$ such that
\begin{equation}\label{e.crossings}
C^{-1}\,3^{-\alpha n}\leq p_n\leq C\,3^{-\alpha n}\qquad(n\geq1)\,,
\end{equation}
and $\alpha$ is a continuous function of~$\gamma$. Let
\begin{equation}\label{e.DF}
D=2-\gamma-\alpha\in(1,2-\gamma)\qquad\text{and}\qquad F=2\gamma-D=3\gamma+\alpha-2\,.
\end{equation}
Then $F<0$ if $\gamma\leq\nf12$, and $F>0$ if $\gamma\geq\nf23$. The function~$F$ has a first zero~$\gamma_c$, which lies in~$(\nf12,\nf23)$, and $F<0$ on $(0,\gamma_c)$.
\end{theoremA}

We call a connected component of a level set $\{\psi=h\}$ a \emph{contour line}, or contour, at the height~$h$. The number~$D$ is a dimension of contours. To see this, fix a square of side $r\ll1$ and centre~$x$, and ask for the heights~$h$ at which a contour of diameter at least one passes through it. First, these heights are values of~$\psi$ in the square. They lie in an interval whose length is the oscillation of~$\psi$ there, typically of order~$r^\gamma$. Second, the contour itself leads from the square to a distance of order one. So both signs of $\psi-\psi(x)$ reach that distance, if we allow an error of order~$r^\gamma$ in the height. By~\eqref{e.crossings} and scaling, one expects that this has a probability of order~$r^\alpha$. So if $h$ is chosen at random in a unit interval, then we expect that the mean number of such squares in a bounded region is of the order
\begin{equation}\label{e.heuristic.count}
r^{-2}\cdot r^\gamma\cdot r^\alpha=r^{-D}\,.
\end{equation}
Proposition~\ref{p.counts} makes this precise, and Corollary~\ref{c.dimension} below states it in terms of the box dimension. The bound $\alpha<1-\gamma$ says that $D>1$. The bound $\alpha>0$ says that most of the $r^{-(2-\gamma)}$ squares at whose centre $\psi$ is close to~$h$ do not meet a long contour. We do not know the value of~$\alpha$. Kondev and Henley~\cite{KondevHenley,KondevHenleySalinas} found, by scaling arguments which are partly based on a conjecture, that the dimension of a single contour loop is $\nf{(3-\gamma)}2$. If this is the number~$D$, then $\alpha=\nf{(1-\gamma)}2$ and $\gamma_c=\nf35$. Mandre and Kalda~\cite{MandreKalda} simulated similar, non-Gaussian surfaces and found a slightly larger dimension, for instance $1.2820\pm0.0008$ instead of~$1.25$ at $\gamma=\nf12$. If we interpolate their values, we obtain $\gamma_c\approx0.61$.

\begin{corollary}[Dimension of contours]\label{c.dimension}
Almost surely, every contour of~$\psi$, at any height, is bounded and has upper box dimension at most~$D$, and there is a contour whose box dimension is equal to~$D$.
\end{corollary}

\subsection{The effective diffusivity}\label{s.intro.diffusivity}

How well does the flow mix on the scale one, if the molecular diffusivity~$\nu$ is small? Let $S$ be a square, and let $\avint_S$ denote the mean over~$S$. As in~\cite{AKBook,ABK26} we measure the effective diffusivity in~$S$ by the symmetric matrix~$\CC_\nu(S)$ which is defined by
\begin{equation}\label{e.CC}
e\cdot\CC_\nu(S)\,e=\sup\Bigl\{2e\cdot\avint_S\nabla u-\nu\avint_S|\nabla u|^2:\ u\in H^1(S)\,,\ \cL_\nu u=0\text{ in }S\Bigr\}\qquad(e\in\R^2)\,.
\end{equation}
The solutions~$u$ may have any boundary values. If we multiply~$u$ by a constant and optimize over it, we see that $e\cdot\CC_\nu(S)e$ is the largest value of
\begin{equation*}
\Bigl(e\cdot\avint_S\nabla u\Bigr)^2\Big/\ \nu\avint_S|\nabla u|^2
\end{equation*}
over all nonconstant solutions. It is large if there is a solution with a mean slope of order one that dissipates little. Without a flow, $\CC_\nu(S)=\nu^{-1}I$, and in general $\CC_\nu(S)\leq\nu^{-1}I$. So $\CC_\nu(S)$ is the inverse of an effective diffusivity, and it is called the \emph{coarse-grained inverse}. Let $Q$ be a square of side one, and
\begin{equation}\label{e.c}
c(\nu)=\tfrac12\,\E\bigl[\tr\CC_\nu(Q)\bigr]\qquad(\nu>0)\,.
\end{equation}
We call $\nf1{c(\nu)}$ the effective diffusivity on the scale one.

\begin{theoremA}[The effective diffusivity]\label{t.diffusivity}
There is $c_0>0$ such that $c(\nu)\geq c_0\,\nu^{-\nf F\gamma}$ for $0<\nu\leq1$, and
\begin{equation}\label{e.exponent}
\lim_{\nu\to0}\frac{\log c(\nu)}{\log(\nf1\nu)}=\frac{F_+}\gamma\,,\qquad F_+=\max(F,0)\,.
\end{equation}
Moreover, $\sup_{0<\nu\leq1}c(\nu)<\infty$ if and only if $F<0$.
\end{theoremA}

If $F<0$, then by the theorem and Lemma~\ref{l.bounded.below} the effective diffusivity on the scale one stays between two positive constants as the molecular diffusivity tends to zero. This is what the prediction~\eqref{e.prediction} assumes. If $F>0$, then the effective diffusivity tends to zero like the power $\nu^{\nf F\gamma}$ of the molecular one, up to factors $\nu^{o(1)}$. If $F=0$, then it tends to zero along some sequence $\nu\to0$, but more slowly than any power.

The exponent can be guessed from the count~\eqref{e.heuristic.count}. Formally, a function~$V$ that is constant on the contours of~$\psi$ is not changed by the flow, and it is dissipated only by the molecular diffusion. How small can its dissipation be, if $V$ decreases from one to zero across a ring? For each height~$h$ in a unit interval choose a contour that goes around the ring. The contours with heights between $h$ and $h+r^\gamma$ should fill about~$r^{-D}$ squares of side~$r$. Let $V$ change by~$r^\gamma$ over each of these bands, so that it changes by one over the $r^{-\gamma}$ bands. Its gradient is then of order $r^\gamma/r$ on $r^{-\gamma}\cdot r^{-D}$ squares of area~$r^2$, and
\begin{equation}\label{e.heuristic.cost}
\nu\int|\nabla V|^2\approx\nu\cdot r^{-\gamma-D}\cdot r^{2\gamma}=\nu\,r^{\gamma-D}\,.
\end{equation}
The length~$r$ cannot be arbitrarily large, since $V$ is constant on contours only up to the length~$r$. We need that the variation~$r^\gamma$ of the stream over this length is not larger than~$\nu$. With $r^\gamma=\nu$ the dissipation is $r^{2\gamma-D}=r^F=\nu^{\nf F\gamma}$. This is small if $F>0$, and then contours are effective barriers. If $F<0$, then it is large, and other solutions do better.

\subsection{The motion of the particle}\label{s.intro.particle}

If $R$ is a power of three, then by scaling the effective diffusivity on the scale~$R$ is $R^\gamma/c(\nu R^{-\gamma})$. So the particle should travel the distance~$R$ in the time $R^{2-\gamma}c(\nu R^{-\gamma})\approx R^{2-\gamma+F_+}$, and we prove that this exponent is correct. Let
\begin{equation}\label{e.z}
z=2-\gamma+F_+=\max\bigl(2-\gamma\,,\,2\gamma+\alpha\bigr)\,.
\end{equation}
Since $\alpha<1-\gamma$, we always have $z<2$. If $F\geq0$, then $z=2+\gamma-D$, as in~\eqref{e.IK}.

\begin{theoremA}[The motion of the particle]\label{t.particle}
Let $0<\gamma<1$ and $\nu>0$. For almost every~$\psi$ and every $x\in\R^2$,
\begin{equation}\label{e.path}
\lim_{t\to\infty}\frac{\log|X_t-x|}{\log t}=\frac1z\qquad\bP^{\psi,x}\text{-almost surely}\,.
\end{equation}
Moreover, let $X'$ be a second particle that starts from the origin and is independent of~$X$ given~$\psi$. For almost every~$\psi$ and every $p>0$, each of the four quantities
\begin{equation}\label{e.four}
\bE^{\psi,0}\bigl[|X_t|^p\bigr]^{\nf1p}\,,\quad\inf_{y\in\R^2}\bE^{\psi,0}\bigl[|X_t-y|^p\bigr]^{\nf1p}\,,\quad\bE^{\psi,0}\bigl[|X_t-X_t'|^p\bigr]^{\nf1p}\,,\quad\bE^{\psi,0}\Bigl[\sup_{s\leq t}|X_s|^p\Bigr]^{\nf1p}
\end{equation}
is equal to $t^{\nf1z+o(1)}$ as $t\to\infty$.
\end{theoremA}

The first statement concerns a single path at all large times. The second and the third quantity in~\eqref{e.four} show that the spreading is genuine: it is not the motion of a cloud of particles which stays together. If $F<0$, then the losses~$t^{o(1)}$ can be replaced by random factors whose moments are bounded uniformly in time.

\begin{theoremA}[The sharp law]\label{t.sharp}
Let $F<0$, which holds in particular if $\gamma\leq\nf12$. For every $p>0$ and $q<\infty$ there is $C<\infty$ with the following property. For all $\nu>0$ and $t\geq\nu^{\nf{(2-\gamma)}\gamma}$ there is a random variable $A\geq1$, which depends on $\psi$, $\nu$ and~$t$, with $\E[A^q]\leq C$ and
\begin{equation}\label{e.sharp}
A^{-1}\,t^{\nf1{(2-\gamma)}}\leq\inf_{y\in\R^2}\bE^{\psi,0}\bigl[|X_t-y|^p\bigr]^{\nf1p}\leq\bE^{\psi,0}\Bigl[\sup_{s\leq t}|X_s|^p\Bigr]^{\nf1p}\leq A\,t^{\nf1{(2-\gamma)}}\,.
\end{equation}
In particular, the annealed second moment satisfies $C^{-1}\,t^{\nf2{(2-\gamma)}}\leq\E\,\bE^{\psi,0}\bigl[|X_t|^2\bigr]\leq C\,t^{\nf2{(2-\gamma)}}$, and its exponent is~$\nf43$ if $\gamma=\nf12$.
\end{theoremA}

The flow is weaker than the molecular diffusion below the length~$\nu^{\nf1\gamma}$, and the condition on~$t$ is that $t$ is at least the time $\nu^{\nf2\gamma}/\nu$ in which the molecular diffusion travels this distance.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=9.6cm,y=11cm]
\begin{scope}[yshift=-5.5cm]
\fill[orange!25] plot[domain=0.5:0.6667,samples=30] (\x,{1/(2-\x)}) -- plot[domain=0.6667:1,samples=40] (\x,{1/(2*\x)}) -- plot[domain=1:0.5,samples=40] (\x,{1/(1+\x)}) -- cycle;
\draw[->] (0,0.46) -- (1.07,0.46) node[right] {$\gamma$};
\draw[->] (0,0.46) -- (0,0.86) node[above] {$1/z$};
\draw[very thick,blue!60!black] plot[domain=0:0.5,samples=40] (\x,{1/(2-\x)});
\draw[densely dashed] plot[domain=0.5:0.82,samples=30] (\x,{1/(2-\x)}) node[right] {$\frac1{2-\gamma}$};
\draw[thick,densely dotted,red!60!black] plot[domain=0.5:0.6,samples=10] (\x,{1/(2-\x)}) -- plot[domain=0.6:1,samples=40] (\x,{2/(1+3*\x)});
\fill (0.75,0.6275) circle (1.3pt); \fill (0.875,0.5590) circle (1.3pt);
\foreach \x/\l in {0.5/{\frac12},0.6667/{\frac23},1/{1}} \draw (\x,0.465) -- (\x,0.455) node[below] {$\l$};
\foreach \y/\l in {0.5/{\frac12},0.6667/{\frac23},0.75/{\frac34}} \draw (0.005,\y) -- (-0.005,\y) node[left] {$\l$};
\draw[densely dotted] (0.5,0.46) -- (0.5,0.6667) -- (0,0.6667);
\draw[densely dotted] (0.6667,0.46) -- (0.6667,0.75) -- (0,0.75);
\node[orange!45!black] at (0.85,0.645) {$\frac1{2\gamma}$};
\node[orange!45!black] at (0.585,0.575) {$\frac1{1+\gamma}$};
\end{scope}
\end{tikzpicture}
\caption{The exponent $\nf1z$ of the displacement as a function of~$\gamma$. For $\gamma\leq\nf12$ it is equal to $\nf1{(2-\gamma)}$ (solid line). For $\gamma>\nf12$ the graph lies in the shaded region: $\nf1z$ is the smaller one of $\nf1{(2-\gamma)}$ and $\nf1{(2\gamma+\alpha)}$, and $0<\alpha<1-\gamma$. It is less than $\nf1{(2-\gamma)}$ (dashed line) for all $\gamma\geq\nf23$. The dotted line shows what the conjectured value $\alpha=\nf{(1-\gamma)}2$ would give, and the two points are computed from the dimensions that were found in simulations of a non-Gaussian model~\cite{MandreKalda} at $\gamma=\nf34$ and~$\nf78$.}\label{f.exponent}
\end{figure}

If $F>0$, then $z=2\gamma+\alpha$, and the bounds on~$\alpha$ give
\begin{equation}\label{e.window}
\frac1{1+\gamma}<\frac1z<\min\Bigl(\frac1{2-\gamma}\,,\,\frac1{2\gamma}\Bigr)\,.
\end{equation}
In particular $\nf1z\to\nf12$ as $\gamma\to1$ (Figure~\ref{f.exponent}). So the exponent is not monotone in~$\gamma$: it increases up to~$\gamma_c$, where it is larger than~$\nf23$, and it is close to the exponent of Brownian motion again when $\gamma$ is close to one. The large eddies become stronger as $\gamma$ increases. But $D\to1$ as $\gamma\to1$, and barriers along contours of small dimension are cheap.

\subsection{Background}\label{s.background}

\paragraph{Superdiffusion.} The case $\gamma=0$ is critical. An example is the Gaussian free field, regularized at small scales. There the diffusivity grows like the square root of the logarithm of the scale. T\'oth and Valk\'o~\cite{TV12} proved, in the sense of Laplace transforms, that the annealed second moment, which is averaged also over the field, is between $t\log\log t$ and $t\log t$. The order $t(\log t)^{\nf12}$ was predicted in~\cite{KB89} and conjectured in~\cite{TV12}. It was proved by Cannizzaro, Haunschmid-Sibitz and Toninelli~\cite{CHT22}, in the same sense and up to powers of $\log\log t$, and by Chatzigeorgiou, Morfe, Otto and Wang~\cite{CMOW25} with matching bounds. The increments of the expected position of the particle, as a function of its starting point, are intermittent~\cite{MOW25}. For almost every realization, the order of the variance and an invariance principle were proved in~\cite{ABK24}.

For $\gamma>0$ exact exponents for averages over the flow were known for shear flows, by the work of Avellaneda and Majda~\cite{AM90}; see~\cite{KO02,Isi92}. For isotropic Gaussian fields Komorowski and Olla~\cite{KO02} proved upper and lower bounds for the time average of the annealed second moment. The exponent in the lower bound is larger than one, and the two exponents do not match. The law~\eqref{e.prediction} was proved for small~$\gamma$ in~\cite{ABK26}, by a renormalization group argument that is perturbative in~$\gamma$. Theorem~\ref{t.sharp} extends the exponent, in the plane, to a range of~$\gamma$ which is not perturbative and which contains $(0,\nf12]$. In~\cite{ABK26} the constant in the law is also computed, up to a relative error which is small with~$\gamma$, and we do not do this here.

Bagnara, Boutros, De Lellis and Mayboroda~\cite{BBDM26} proved the absence of anomalous dissipation for passive scalars in random velocity fields on the two-dimensional torus which do not depend on time and are almost surely continuous, under a mild condition of nondegeneracy. The velocity in~\eqref{e.SDE} is less regular, and here both cases occur: by Theorem~\ref{t.diffusivity} the effective diffusivity on the scale one stays positive as $\nu\to0$ if $F<0$, and it does not if $F\geq0$.

Colombo, Hess-Childs and Rowan~\cite{CHR26} study random velocity fields which are sums of independent fields of all scales and do not depend on time, in every dimension and without molecular diffusion. Their fields are H\"older continuous with every exponent less than~$\beta$, for some $\beta\in(0,1)$. This corresponds to $\gamma=1+\beta>1$. If $\beta>\nf12$, then the trajectories are almost surely unique as long as they avoid the zeros of the velocity, although the field is not Lipschitz: the large scales sweep the particle through the small scales, whose effect averages out. For every $\beta<\nf12$ there are examples in dimensions $d\geq4$ in which the trajectories are not unique. The authors view superdiffusion as the same problem for $\beta<0$, and they suggest a change of regime at $\beta=0$, where the large scales begin to dominate the velocity; see~\cite[Section~3.2.1]{CHR26}. In the plane the contour lines cause an earlier change: by Theorem~\ref{t.particle} the law~\eqref{e.prediction} is already false for $\gamma\geq\nf23$, that is, for $\beta\geq-\nf13$.

\paragraph{Almost every stream, and the average over the streams.} The expectations in Theorem~\ref{t.particle} are over the Brownian motion, for a fixed stream. The average over the streams can be larger. Isichenko~\cite[p.~1018]{Isi92} already remarked that the exponent in~\eqref{e.IK} is that of a typical starting point in a given flow, and that averages over the starting point or over the flows are dominated by rare long streamlines. Komorowski and Olla~\cite{KO02} consider fields with the same behaviour on large scales, which are smooth on small scales. They prove that the time average of the annealed second moment has at least the exponent $1+\nf{\gamma}{(3-2\gamma)}$ if $\gamma>\nf12$. On the other hand, $\nf2z<\nf1\gamma$ if $F>0$, by~\eqref{e.window}. The first exponent is larger than~$\nf1\gamma$ if $\gamma>\nf{(5-\sqrt{13})}2\approx0.697$. This does not contradict Theorem~\ref{t.particle}, for two reasons. The model is not the same, and the theorem holds for almost every stream. The probability that the starting point lies close to a contour of diameter~$R$ decays only like a power of~$R$, and on this event we expect the particle to travel much farther than $t^{\nf1z}$. Such rare streams can dominate the average, although for almost every stream this event does not occur at large scales. If $F<0$, then Theorem~\ref{t.sharp} shows that the two exponents agree.

\paragraph{Contour lines.} Isichenko and Kalda based their prediction on the dimension $D=\nf{(10-3\gamma)}7$ of contour lines, for which they gave a heuristic argument; see~\cite{IK91a,Isi92}. With this value the transition would be at $\gamma=\nf{10}{17}$. The conjecture of Kondev and Henley and the simulations that we mentioned above suggest other values of~$D$, but the criterion $2\gamma=D$ and the formula~\eqref{e.IK} for the exponent do not depend on this. We are not aware of earlier rigorous results on the dimension of the contour lines of isotropic fields with $\gamma>0$. For the fractional Brownian surface, the Hausdorff dimension of an entire level set, which contains many short contours, is $2-\gamma>D$; see \cite[Section~13.1]{LSSW16}, where it is also asked if the level sets of this surface converge as $\gamma\to0$ to those of the Gaussian free field~\cite{SS09}. Crossing probabilities have been studied for stationary fields whose correlations tend to zero; see~\cite{BG17,RV19,MRV23,Mui24}. Most of these arguments use that increasing events are positively correlated, which is replaced by a sprinkling argument in~\cite{MRV23}. Positive correlation is not available here. For the fractional Brownian surface with $\E[(\psi(x)-\psi(y))^2]=|x-y|^{2\gamma}$,
\begin{equation*}
\E[\psi(x)\psi(-x)]=|x|^{2\gamma}\bigl(1-2^{2\gamma-1}\bigr)\,,
\end{equation*}
which is negative for $\gamma>\nf12$, that is, in the range in which the transition takes place. We use neither positive association nor a priori bounds for the crossing probabilities of rectangles.

\paragraph{Coarse-graining.} The matrix~\eqref{e.CC} is one of the coarse-grained matrices of the theory of quantitative homogenization~\cite{AKBook}, which were used for flows of the present kind in~\cite{ABK24,ABK26}. In these works the effective diffusivity is computed by an iteration over the scales. We do not compute it in this way. We show that if $c(\nu)$ is unbounded, then with positive probability there is a nonconstant function which is carried by the contour lines, and we use the geometry of the contour lines to limit its regularity.

\subsection{Open problems}\label{s.open}

We do not know the value of~$\alpha$, nor if $F$ has only one zero. The continuity of~$\alpha$ gives only that $F<0$ below the first zero. If $F=0$, we do not know if the effective diffusivity tends to zero along the full sequence, nor at which rate. We do not know if there are bounds without loss in Theorem~\ref{t.diffusivity} if $F>0$. For $F>0$ we do not know the exponent of the annealed second moment. The lower bound of Komorowski and Olla for a related model suggests that it is larger than~$\nf2z$ when $\gamma$ is close to one. Finally, we do not know if a transition of this kind exists in dimensions $d\geq3$, where the argument with contour lines is not available.

\subsection{Use of AI}\label{s.ai}

The detailed proof was developed, and this paper was written, by AI agents. Every statement and every proof was checked by agents other than those which wrote it. Theorems~\ref{t.crossings}, \ref{t.diffusivity}, \ref{t.particle} and~\ref{t.sharp} and Corollary~\ref{c.dimension}, with everything they use, have been proved in Lean from the standard library Mathlib. The Lean code was also written by AI agents. It is available at
\begin{center}
\url{https://github.com/scottnarmstrong/planar-superdiffusion}\,.
\end{center}

\subsection{Organization and conventions}\label{s.organization}

Section~\ref{s.strategy} explains the proofs. In Section~\ref{s.propositions} we state seven propositions and deduce the theorems from them. Part~II contains their proofs. Sections~\ref{s.field} and~\ref{s.inverse} contain the preliminaries on the Gaussian field and on the coarse-grained inverse. Theorem~\ref{t.crossings} and the counts are proved in Sections~\ref{s.crossings} and~\ref{s.counting}. The lower bound for~$c(\nu)$ is proved in Section~\ref{s.barrier}, and the upper bound in Sections~\ref{s.scalar} and~\ref{s.insertion}. Section~\ref{s.equality} treats the case $F=0$. It is needed only to show that $c(\nu)$ is unbounded in this case. The results on the particle are proved in Sections~\ref{s.density} and~\ref{s.exit}.

We write $|x|$ for the Euclidean norm, $|A|$ for the operator norm of a matrix, $B_r(x)$ for the open disk and $B_r=B_r(0)$. The oscillation of a function on a set~$S$ is $\osc_Sf=\sup_Sf-\inf_Sf$. The letters $C$ and~$c$ denote positive constants which may change from line to line and which depend only on $\gamma$, $\phi$, $\mu$ and the parameters indicated; the function~$c(\nu)$ is always written with its argument, unless it is clear from the context. The orders of moments and the exponents in bounds for probabilities are always positive numbers. Questions of measurability are routine, and we do not comment on them.
\section{Strategy of the proofs}\label{s.strategy}

We explain the ideas behind the main steps. Their exact statements are the propositions of Section~\ref{s.propositions}. In this section we argue informally, and $\approx$ and~$\lesssim$ mean equality and inequality up to constants and arbitrarily small powers of the scale.

\subsection{Why the coarse-grained inverse controls the solutions on all scales}\label{s.strategy.scales}

The coarse-grained inverse is useful because one matrix for each square controls the mean gradients of all solutions there. By~\eqref{e.CC}, every solution~$u$ in a square~$S$ satisfies
\begin{equation*}
\Bigl|\avint_S\nabla u\Bigr|^2\leq|\CC_\nu(S)|\ \nu\avint_S|\nabla u|^2\,.
\end{equation*}
If $S$ has the side $l\in3^\Z$, then by scaling $\CC_\nu(S)$ has the law of $l^{-\gamma}\CC_{\nu l^{-\gamma}}(Q)$. The first step is to show that the random matrix $\CC_\nu(Q)$ is not much larger than its mean~$c(\nu)$, with constants that do not depend on~$\nu$ (Proposition~\ref{p.moments}). To see this, divide~$Q$ into many small squares. The matrix of~$Q$ is at most the average of the matrices of the small squares. The increments of the stream in distant squares are nearly independent, so it is unlikely that many of these matrices are large at the same time. A few of them can be large. But the mean of $|\CC_\nu(S)|$ for a square~$S$ of side~$l$ is at most of order $l^{-2\gamma}c(\nu)$, and the average divides by the number~$l^{-2}$ of these squares. Since $\gamma<1$, a few large terms do not matter.

Suppose now that $c(\nu)$ grows at least like the power~$\nu^{-b}$ along a sequence, where $0\leq b<1$. More precisely, suppose that $\nu^bc(\nu)$ is unbounded. We choose diffusivities $\nu_j\to0$ at which $\nu^bc(\nu)$ is at least one half of its supremum over $[\nu_j,1]$. Then for $l\leq1$
\begin{equation}\label{e.strategy.cells}
l^{-\gamma}\,c(\nu_jl^{-\gamma})\leq2\,l^{-\gamma(1-b)}\,c(\nu_j)\qquad\text{if }\nu_j\leq l^\gamma\,.
\end{equation}
Let $u_j$ be the solution that is optimal in~\eqref{e.CC} for $S=Q$, multiplied by a constant such that its mean slope is of order one. Its dissipation $\nu_j\int_Q|\nabla u_j|^2$ is of order $\nf1{c(\nu_j)}$ and tends to zero. By~\eqref{e.strategy.cells} its mean slope on squares of side~$l$ is at most of order $l^{-\nf12\gamma(1-b)}$, in the sense of the root mean square over the squares. All this holds with a positive probability that does not depend on~$j$. It is a bound in a Sobolev space of fractional order, and it does not depend on~$j$: if we subtract their means, the functions~$u_j$ are bounded in $H^s$ for every $s<s_b=1-\nf12\gamma(1-b)$. So with positive probability a subsequence, which depends on the stream, converges to a function~$U$ in the same spaces. It is not constant, since the mean slope is preserved. If $b=0$, then $s_b=1-\nf\gamma2$.

\subsection{A function that is constant on contours}\label{s.strategy.count}

The limit~$U$ has no dissipation, and it is formally a solution of $\mathbf f\cdot\nabla U=0$. We therefore expect that it is constant on the contours of~$\psi$. How regular can such a function be, if it is not constant? This question leads to the exponent~$F$.

Let $a$ be small, and divide the range of~$\psi$ into bands of width~$a^\gamma$. Only contours of a macroscopic size matter, say of diameter at least~$\delta$. Those with heights in one band visit about~$a^{-D}$ squares of side~$a$ (Figure~\ref{f.contours}). Suppose for simplicity that $U$ is a strictly monotone function of the height along a family of such contours which all separate two given points, and let $m_k$ be the amount by which $U$ varies in the $k$-th band. The sum of the numbers~$m_k$ is of order one, and there are about~$a^{-\gamma}$ bands. Let $Q$ be a square that can be reached from the first point by a path on which $\psi$ is above the $k$-th band, and from the second point by a path on which $\psi$ is below it. We expect that about~$a^{-D}$ squares are of this kind. If $L_Q$ is a closed curve that surrounds~$Q$ at a distance of order~$a$, but neither of the two points, then the two paths and~$L_Q$ connect the two points. So all contours of the $k$-th band cross~$L_Q$, and the oscillation of~$U$ on~$L_Q$ is at least~$m_k$. If this holds for several bands and the same square, then their contributions add up. So we expect that
\begin{equation}\label{e.strategy.count}
\sum_Q\,(\osc_{L_Q}U)^2\gtrsim\sum_ka^{-D}m_k^2\geq a^{-D}\,\frac{(\sum_km_k)^2}{\#\{\text{bands}\}}\approx a^{\gamma-D}\,.
\end{equation}
On the other hand, if $U\in H^s$ and $s>\nf12$, then by the one-dimensional Sobolev inequality the left side is at most of the order~$a^{2s-2}$ for a suitable choice of the curves~$L_Q$. Therefore $D-\gamma\leq2-2s$. If we apply this to the function~$U$ of Section~\ref{s.strategy.scales} and let $s\uparrow s_b$, then we obtain $D-\gamma\leq\gamma(1-b)$, that is, $\gamma b\leq2\gamma-D=F$. So $\nu^bc(\nu)$ is bounded if $\gamma b>F$, and this is the upper bound in Theorem~\ref{t.diffusivity}. If $F<0$, then we can take $b=0$, and $c$ is bounded.

\begin{figure}[t]
\centering

\caption{Contour lines of a simulated stream with $\gamma=\nf12$ in a square, all at the same height. The simulation is based on~\eqref{e.psi} with $\mu(du)=\nf{du}u$. The shaded squares are the mesh squares of side~$\nf1{27}$ that meet a contour of diameter at least~$\nf3{10}$ (dark). By Proposition~\ref{p.counts}, the number of mesh squares of side~$a$ that meet such contours is at most $a^{-D-o(1)}$ as $a\to0$, and for a height chosen at random it is of order~$a^{-D}$ with positive probability. The stream attains this height also in many other squares, but there the contours are short.}\label{f.contours}
\end{figure}

Two points in this argument need proof. The first is that $U$ is constant on contours. The second is the number~$a^{-D}$: this is what we expect for a height that is chosen independently of the stream, but the function~$U$ may prefer other heights. We discuss them in this order.

\subsection{From the equation to the contours}\label{s.strategy.scalar}

The statement that $U$ is constant on contours cannot be taken from the equation $\mathbf f\cdot\nabla U=0$ alone, because $\mathbf f$ is a distribution and $U$ has only $s<1$ derivatives. We use instead that the equation is planar. The flux of a solution~$u$ is divergence free, and so it is a rotated gradient: there is a function~$v$ with
\begin{equation}\label{e.strategy.conjugate}
\nabla v=\psi\,\nabla u-\nu\,J\nabla u\,.
\end{equation}
Consider a level curve $\{u=t\}$. Along the curve only the second term contributes, and by the coarea formula the total variation of~$v$ along the level curves, integrated over~$t$, is $\nu\int|\nabla u|^2$, which is small. Hence, for most~$t$, the function~$v$ is nearly constant on every level curve. If we move from the level~$t$ to the level~$t+dt$ at a place where $\psi$ is close to~$h$, then \eqref{e.strategy.conjugate} says that $v$ changes by about~$h\,dt$. Now consider the values~$t$ for which the level curve passes both through a small square where $\psi$ is close to~$h$ and through a small square where $\psi$ is close to~$h'\neq h$. Since $v$ is nearly constant on these curves, we get $h\,dt\approx h'\,dt$, and so the measure of this set of values is at most of the order of the errors divided by~$|h-h'|$. The errors can be added up, since neighbouring curves in one square are neighbours also in the other one. They are controlled by the dissipation, by the bound for~$u$ in~$H^s$ and by the H\"older continuity of~$\psi$. We let first the dissipation and then the squares tend to zero, and we conclude that for most~$t$ the level curves of~$u$ stay close to one height of~$\psi$.

This says that level curves of~$u$ are nearly contours of~$\psi$, but we need the converse, that $u$ is nearly constant on every contour. Let $K$ be a connected set on which $\psi$ is close to~$h$, and suppose that $u$ takes an interval of values on~$K$. If $K$ is away from the boundary, then a level curve of~$u$ through a point of~$K$ reaches a macroscopic distance, since by the maximum principle it cannot close up. By what we have shown it stays, except for a set of values whose measure tends to zero with the dissipation, in a thin band around the height~$h$. So all these level curves run through the squares of side~$r$ that are visited by \emph{long} connected pieces of the band. By Proposition~\ref{p.counts} there are at most about $r^{-D}$ such squares, and they cover an area of order $r^{2-D}=r^{\gamma+\alpha}$. A function in~$H^s$ varies little on a set of small area, when the variation is measured along lines: the remaining values on~$K$ form a set whose measure is at most of the order
\begin{equation*}
r^{s-1}\bigl(r^{\gamma+\alpha}\bigr)^{\nf12}=r^{s-1+\nf12(\gamma+\alpha)}\,.
\end{equation*}
This tends to zero if $s$ is close to~$s_b\geq1-\nf\gamma2$. Note the role of~$\alpha$. For a typical height~$h$ the set of all points at which $\psi$ is within~$r^\gamma$ of~$h$ has an area of order~$r^\gamma$, and for $b=0$ this would give the exponent $s-1+\nf\gamma2<0$, which is just not enough. Boundedness of~$c$ is a borderline question for a counting argument that uses only heights, and it is decided by the fact that long contours are rare.

\subsection{Rare heights}\label{s.strategy.insertion}

We return to the count~\eqref{e.strategy.count}. The function~$U$ is chosen after the stream, and nothing prevents it from varying only at a small set of heights. Suppose that a fraction~$a^\kappa$ of the bands had contours which visit only~$a^{-D'}$ squares, with $D'<D$. If $U$ varies only at these heights, and equally at all of them, then the sum $\sum_ka^{-D'}m_k^2$ is of order $a^{-D'}\cdot a^{\gamma-\kappa}$, and this is smaller than~$a^{\gamma-D}$ if $\kappa<D-D'$. So we need to know that thin contours are very rare. Moments of the count do not show this. They bound the number of squares from above, or from below with positive probability, but not with a probability close to one.

The proof uses a modification of the stream. Fix two points and a height~$h$, and call a square of side~$a$ \emph{accessible} if it is joined to the first point by a path in $\{\psi>h\}$ and to the second one by a path in~$\{\psi<h\}$, with a margin of order~$a^\gamma$. Suppose that every point of a macroscopic contour at the height~$h$ can be approached from the two points in this way, but without a margin, and that there are far fewer than~$a^{-D}$ accessible squares at the heights close to~$h$. Let $L=a^\delta$ with a small $\delta>0$. The contour passes through at least about~$L^{-1}$ squares of side~$L$. In one of these squares we replace the short scales of the noise in a small disk near the contour by an independent copy, and we add a smooth function which connects the new small-scale picture in the disk to the two sides of the contour. By Proposition~\ref{p.counts}\ref{i.lower} and scaling, with a probability that is bounded from below the disk now contains about $a^{-D}$ accessible squares, up to small powers of~$a$. We do this in $k$ of the squares of side~$L$. There are at least $cL^{-k}$ choices, and each has a cost that depends only on~$k$.

Now we look at the modified stream and ask which squares have been changed. Before the modification there were few accessible squares. If the change in one square does not create accessible squares far away, then the many new ones must lie near the $k$ modified squares. So the $k$ places can be found from the modified stream, up to a small power of~$L^{-1}$. We compare the number of choices with the number of possible preimages. The original configuration must have had a probability of at most~$L^{\nf k4}$, say. Since $k$ is arbitrary, this is smaller than any power of~$a$, and the estimate holds for a fine grid of heights at once. So almost surely, for all small~$a$, for every height~$h$ at which a macroscopic contour can be approached in this way there are at least about $a^{-D}$ accessible squares at some height within a distance of order~$a^\gamma$ of~$h$, except for the heights~$h$ in at most $a^{-\omega}$ intervals of a length of order~$a^\gamma$. Here $\omega>0$ is as small as we want. By~\eqref{e.carried} the variation of~$U$ in these intervals tends to zero with~$a$, if $\omega$ is small.

There are two difficulties, and they take most of Section~\ref{s.insertion}. A local change may alter the connections far away. This can happen only if, near the square, two regions of $\{\psi>h\}$ or of $\{\psi<h\}$ are about to merge when the height changes a little. We show that along every contour most squares do not have this property. And the contour chooses the place at which it passes through a square. For this reason we have to find, for \emph{every} point of a fine grid, a radius at which the stream near this point looks typical. The increments of the stream in annuli of different sizes are nearly independent, and so one of about $\log\nf1L$ radii is good, except with a probability that is a large power of~$L$.

\subsection{The barrier, and the borderline case}\label{s.strategy.barrier}

The lower bound $c(\nu)\gtrsim\nu^{-\nf F\gamma}$ is easier, because we can choose the function ourselves. We construct a function~$V$ that decreases from one to zero across a ring and is nearly constant on contours, by letting the water rise around a hollow of the stream (Figure~\ref{f.flood}). The expected cost of~$V$ follows from the first moment of the count, and no information on rare heights is needed.

If $F=0$, then the bound for the expected cost of the barrier is of order one for all small~$\nu$, and this does not show that $c$ is unbounded. We must show that the solution~$u$ with the boundary values of the barrier has a much smaller energy.

Suppose that $c$ is bounded. An exact identity compares $u$ with the barrier: it bounds the energy of~$u$ by the cost of~$V$ times the \emph{fraction} of the energy that $u$ has in the region where $V$ varies. This region lies near long contours. We show that the expected fraction tends to zero with~$\nu$.

Consider pairs of concentric circles, of any size between $\nu^{\nf1\gamma}$ and one, between which the stream increases or decreases by a large amount. A long contour cannot come close to the common centre of such a pair, if it is much longer than the circles. So a point near a long contour is not surrounded by such pairs. We measure the energy of~$u$ at those points around which there is no such pair among the first $n$ scales, and ask how much it decreases when the next scale is added. We can create a pair by adding a smooth function with the right sign to the stream, and this costs only a bounded factor in the probability. Since $c$ is bounded, the energy of~$u$ near the centre does not disappear when this is done: a fixed part of it remains, on average over the size of the added function. This holds in good squares, in which the stream is typical, if they do not carry very little energy in comparison with their neighbourhood. The good squares with very little energy contribute at most~$C\tau$ at each scale, where $\tau$ is as small as we want. So at each scale a fixed part of the energy that is present in the other good squares is lost from our sum. The total loss over all scales is at most one. Except for an event whose probability is exponentially small in~$n$, every point lies in good squares on at least half of the scales, and we conclude that the expected fraction of the energy near long contours is at most $C\tau+\nf{C_\tau}n$, up to an exponentially small term.

\subsection{From the effective diffusivity to the particle}\label{s.strategy.particle}

We rescale the length of interest to one, so that $\nu$ is small. By Theorem~\ref{t.diffusivity} and scaling, the coarse-grained inverse on squares of side~$l\geq\nu^{\nf1\gamma}$ is typically at most of the order $Hl^{-\sigma}$, where $\sigma=\gamma-F_+$ and $H\approx\nu^{-\nf{F_+}\gamma}$. A particle should need a time of order $T_l=Hl^{2-\sigma}=Hl^z$ to cross such a square. We have to show that it does not leave much earlier, that it does not concentrate, and that it does not come back.

\emph{The particle spreads.} Let $w$ be a function that solves the equation with a source~$f$ in a square~$S$ of side~$l$. The coarse-grained inverse gives a Poincar\'e inequality: the fluctuation of~$w$ on~$S$, in the mean square, is at most $T_l^{\nf12}$ times the square root of the dissipation, plus $T_l$ times the size of~$f$. If the density at some time is square integrable and the particle then runs for an additional random time with an exponential law of mean~$t$, then the new density solves an elliptic equation whose source is $\nf1t$ times the difference of the two densities. So the new density is nearly constant on squares with $T_l\ll t$. If $c$ is bounded, then we use this for a sequence of exponential times whose means increase geometrically up to~$t$. The first one is so short that the molecular diffusion alone makes the density square integrable. After the last one, the norm of the density in~$L^2$ is at most of the order that corresponds to a spreading over the distance~$l$ with $T_l=t$.

To pass to a fixed time we argue as follows. If at the time~$t$ the particle is in a small disk with a probability that is not small, then it stays in a slightly larger disk for a while, because it cannot leave too early. This contradicts the bound at random times.

If $F\geq0$, then we use another argument, which gives a bound in~$L^2$ directly for fixed times. It concerns the particle before it leaves a large square, and we estimate the probability of this exit separately. We compare averages of the density over time intervals of different lengths. Their fluctuations on a small square are controlled by the Poincar\'e inequality, and the change of their means by a barrier in this square.

\emph{The particle does not leave too early.} If $c$ is bounded, this follows from an energy estimate for the Laplace transform~$w$ of the exit time. The stream enters only where the cutoff function varies, and there the contributions of the scales~$l$ form a convergent series $\sum_ll^\gamma l^{-\nf\gamma2}$. If $F>0$, then the estimate contains the large factor~$H$, and the resulting bound for the displacement does not have the right exponent. But then the barriers are effective. We surround the starting point by a barrier~$V$ whose cost is of order~$\nf1H$ in total and at most of order $H^{-1}l^\beta$ on squares of side~$l$, with $\beta$ close to~$\gamma$. The first bound alone would not suffice, since the particle may spend its time in the expensive places. By the Poincar\'e inequality the square of the fluctuation of~$w$ on a square of side~$l$ is at most $Hl^{2-\sigma}$ times its dissipation, and the source contributes a similar term. If we multiply this by the cost per unit area, $H^{-1}l^{\beta-2}$, then the factors~$H$ cancel, and $l^{\beta-\sigma}$ remains, where $\sigma=\gamma-F$. This is summable over the small scales because $F>0$. So the barrier is effective because $c$ is unbounded.

\emph{The particle does not come back.} In the original units, the mean time that the particle spends in the disk of radius~$d$ after the time~$T$ is at most of the order $d^2T^{1-\nf2z}$, and $1-\nf2z<0$. After a visit it stays in a slightly larger disk for a time of order~$d^z$, with probability at least~$\nf12$. So if $d$ is smaller than $T^{\nf1z}$ by a small power of~$T$, a visit after the time~$T$ is unlikely.

\subsection{Scales that share noise}\label{s.strategy.noise}

All the arguments above use many scales or many squares, and none of them are independent, because the long shells of the stream~\eqref{e.psi} are seen everywhere. There are two ways to deal with this. If we need only that many events of moderate probability do not fail at the same time, then we use an inequality of H\"older type for Gaussian variables (Lemma~\ref{l.product}): if the correlations between the families are summable, then the expectation of a product is at most the product of the norms in~$L^q$, for a fixed~$q$. For concentric annuli the correlations are summable, because the long shells are smooth, and the increments of a smooth function in a small disk are small. For squares that are next to each other they may not be summable, and then $q$ grows with the number of the squares, but more slowly than this number.

This is not enough for the crossing probabilities of Theorem~\ref{t.crossings}, which are themselves small. We must compare the probability that two distant annuli with the same centre are crossed with the product of the two probabilities, up to a constant. The correlation between two annuli decays exponentially in the number of scales between them. On the other hand, given a crossing, the law of the stream near the end of the annulus may be very different from its original law, but by how much is again controlled by a ratio of crossing probabilities. The two effects compete. The argument is closed at those indices~$m$ at which $e^{Am}p_m$ is larger than for all smaller indices: there the ratios are bounded by definition, a crossing can be prolonged at a bounded cost per scale, after an initial cost that depends on~$A$, and if $A$ is larger than the cost per scale, then the next index of this kind is at a bounded distance.

To prolong a crossing we need that it can end at a point where $\psi$ is not small. This is based on a statement about all heights: with high probability, every long component of $\{\psi>h\}$ contains a point at which $\psi-h$ is not small (Proposition~\ref{p.depth}). So finitely many points detect all these components, and it remains to exclude that one of these points is connected to the circle only through a passage at a height very close to zero. Neither positive association nor a Russo--Seymour--Welsh theorem is used. Two paths of opposite sign can be continued across an annulus because, in the plane, two pairs of points on two concentric circles can always be joined by two disjoint curves.
\section{Principal propositions and proofs of the theorems}\label{s.propositions}

We state the seven propositions which are proved in the rest of the paper, and deduce the theorems of the introduction from them. Throughout, $\gamma\in(0,1)$, the kernel~$\phi$ and the measure~$\mu$ are fixed, and $C$ and~$c$ denote positive constants that depend only on them and on the parameters indicated. The exponents $\alpha$, $D=2-\gamma-\alpha$ and $F=2\gamma-D$ are those of Theorem~\ref{t.crossings}. Lengths denoted by~$r$ are triadic, that is, powers of~$3$. Squares and rectangles have sides parallel to the axes, and a \emph{triadic square} is one whose side is a power of~$3$.

\subsection{Statements}\label{s.statements}

\paragraph{Moments of the coarse-grained inverse.} By scaling, on a triadic square~$S$ of side~$l$ the matrix~$\CC_\nu(S)$ has the law of $l^{-\gamma}\CC_{\nu/l^\gamma}(Q)$. All moments are controlled by the mean.

\begin{proposition}[Moments]\label{p.moments}
For every $0<q<\infty$ there is $C_q$ such that $\E\bigl[|\CC_\nu(Q)|^q\bigr]^{\nf1q}\leq C_q\,c(\nu)$ for all $\nu>0$. Consequently, for every triadic square~$S$ of side $l\leq1$,
\begin{equation}\label{e.moments.l}
\E\bigl[|\CC_\nu(S)|^q\bigr]^{\nf1q}\leq C_q\,l^{-\gamma}\,c\bigl(\nu l^{-\gamma}\bigr)\,.
\end{equation}
\end{proposition}

There is no hypothesis on the size of~$c$. This matters, because the proposition is used to show that $c$ is bounded.

\paragraph{Counting squares.} For triadic $r\leq1$ we call the squares $r(k+[0,1]^2)$, $k\in\Z^2$, \emph{mesh squares of side~$r$}, and we write $z_Q$ for the centre of~$Q$. When we count squares, $Q$ stands for a mesh square and not for the unit square. For $0<\rho\leq1$ and $h\in\R$ let $I_Q(h)$ be the event that there are two paths that start in~$\overline B_{2r}(z_Q)$ and reach the circle $\partial B_\rho(z_Q)$, one in $\{\psi>h\}$ and one in $\{\psi<h\}$. Let
\begin{equation}\label{e.omega}
\omega_Q=1+r^{-\gamma}\osc_{\overline B_{2r}(z_Q)}\psi\,,\qquad\qquad N_r(S,h)=\sum_{Q\subset S}\indc_{I_Q(h)}
\end{equation}
for squares~$S$. If a contour of diameter at least~$2\rho$ at a height near~$h$ passes through~$Q$, then we expect $I_Q(h)$ to occur.

\begin{proposition}[Counts]\label{p.counts}
Let $\rho\in(0,1]$. The constants~$C_k$ may depend on~$\rho$.
\begin{enumerate}[label=(\roman*)]
\item\label{i.one} For every $k\geq0$, every triadic $r\leq\nf\rho9$ and every mesh square~$Q$ of side~$r$,
\begin{equation}\label{e.one}
\E\int_\R\omega_Q^k\,\indc_{I_Q(h)}\,dh\leq C_k\,r^{\gamma+\alpha}\,.
\end{equation}
\item\label{i.moments} For every integer $k\geq1$, every triadic $r\leq\nf\rho9$ and every square~$S$ of side~$l\in[r,1]$,
\begin{equation}\label{e.count.moments}
\E\int_\R N_r(S,h)^k\,dh\leq C_k\,r^{-kD}\,l^{2+(k-1)D}\,.
\end{equation}
\item\label{i.uniform} For all $\eps,\delta>0$ and $R<\infty$ there is a random variable~$A$ with moments of all orders such that, for all triadic $r\leq1$ and all $h\in\R$ simultaneously, at most $A\,r^{-D-\eps}$ mesh squares of side~$r$ in $[-R,R]^2$ meet a connected set of diameter at least~$\delta$ on which $|\psi-h|\leq r^\gamma$.
\item\label{i.lower} Let $\mathsf Z$ be a standard normal variable independent of~$\psi$. There is $c_1>0$ such that for all sufficiently small~$r$, with probability at least~$c_1$, there are at least $c_1r^{-D}$ mesh squares of side~$r$ which meet $[-\nf12,\nf12]^2$ and contain two points that are joined within $[-1,1]^2$ to $(1,0)$ and to $(-1,0)$, by a path in $\{\psi-\mathsf Z>c_1r^\gamma\}$ and by a path in $\{\psi-\mathsf Z<-c_1r^\gamma\}$, respectively.
\end{enumerate}
\end{proposition}

The bound~\eqref{e.one} is the count of the introduction: the height has to match, at the price~$r^\gamma$, and both signs have to escape from the square, at the price~$r^\alpha$. It contains no loss, and this gives the lower bound $c(\nu)\geq c_0\,\nu^{-\nf F\gamma}$ without a loss. The bounds \ref{i.uniform} and~\ref{i.lower} differ in one important respect. The upper bound holds at all heights simultaneously. The lower bound concerns a height that is chosen independently of the stream.

\paragraph{The barrier.} Let $Q_0=[-\nf12,\nf12]^2$ and $3Q_0=[-\nf32,\nf32]^2$. We construct a function that equals one on~$Q_0$ and zero outside~$3Q_0$ and is nearly transported by the flow. For $V\in H^1_{\mathrm{loc}}(\R^2)$ and a vector field $q\in L^2_{\mathrm{loc}}(\R^2;\R^2)$ let
\begin{equation}\label{e.cost}
\cE_\nu(V,q)=\nu|\nabla V|^2+\nu^{-1}|q-\psi J\nabla V|^2\,.
\end{equation}
If $\nabla\cdot q=0$, then the second term controls by how much $\nabla\cdot(\psi J\nabla V)$ fails to vanish. Let $\cR$ be the \emph{ring event}
\begin{equation}\label{e.ring}
\cR=\Bigl\{\min_{|x|=\nf54}\psi-\max_{|x|=\nf34}\psi\geq2\Bigr\}\,.
\end{equation}
It has positive probability (Lemma~\ref{l.support}).

\begin{proposition}[Barrier]\label{p.barrier}
\begin{enumerate}[label=(\roman*)]
\item\label{i.barrier.cost} Let $r\leq\nf1{27}$ be triadic. On~$\cR$ there are a smooth function~$V$ and a bounded vector field~$q$, both with compact support in the interior of~$3Q_0$, such that $0\leq V\leq1$, $V=1$ on~$Q_0$,
\begin{equation}\label{e.barrier.flux}
q\cdot\nabla V=0\,,\qquad\nabla\cdot\bigl(g(V)q\bigr)=0\quad\text{for every Lipschitz function }g\,,
\end{equation}
and
\begin{equation}\label{e.barrier.cost}
\E\Bigl[\indc_\cR\int_{\R^2}\cE_\nu(V,q)\Bigr]\leq C\,r^F\qquad\text{for }\ r^\gamma\leq\nu<(3r)^\gamma\,.
\end{equation}
If $\nabla V(x)\neq0$ or $q(x)\neq0$, then the disk~$B_r(x)$ meets a connected set of diameter at least~$\nf32$ in $\{\nf34\leq|y|\leq\nf54\}$ on which $\psi$ is constant.
\item\label{i.barrier.local} Let $\beta\in(0,\gamma)$ and $\xi>0$. There are $C<\infty$, $r_0>0$ and an event~$\cR'\subset\cR$ of probability at least $\nf12\P[\cR]$, which depends only on the increments of~$\psi$ in $\{\nf12\leq|x|\leq\nf32\}$, such that on~$\cR'$, for all triadic $r\leq r_0$ and all $\nu\in[r^\gamma,(3r)^\gamma)$, the pair $(V,q)$ that we construct for~\ref{i.barrier.cost} satisfies $|V(x)-V(y)|\leq C|x-y|^\beta$ for $x,y\in\R^2$, and
\begin{equation}\label{e.barrier.local}
\begin{aligned}
\int_S\cE_\nu(V,q)&\leq C\,r^{F-\xi}\,l^\beta\qquad\text{for every square $S$ of side $l\in[r,1]$}\,,\\
\sup_{\R^2}\cE_\nu(V,q)&\leq C\,r^{3\gamma-2-\xi}\,.
\end{aligned}
\end{equation}
\end{enumerate}
\end{proposition}

\paragraph{A scalar on the contours.} Let $B$ be a closed rectangle with sides of positive length. For $x,y\in B$ let
\begin{equation}\label{e.dpsi}
d_\psi(x,y)=\inf\Bigl\{\osc_E\psi:\ E\subset B\text{ compact and connected, }x,y\in E\Bigr\}\,.
\end{equation}
This is a pseudometric, and it vanishes if $x$ and~$y$ lie on the same connected component of a level set of~$\psi$ in~$B$. We say that a function $U:B\to\R$ is \emph{carried by the contours} of~$\psi$ in~$B$ if there are $\eta>0$ and $C<\infty$ with
\begin{equation}\label{e.carried}
|U(x)-U(y)|\leq C\,d_\psi(x,y)^\eta\qquad(x,y\in B)\,.
\end{equation}
Such a function is continuous, and it is constant on every connected component of a level set of~$\psi$ in~$B$.

\begin{proposition}[Scalar]\label{p.scalar}
Let $0\leq b<1$ and $s_b=1-\nf12\gamma(1-b)$. If $\sup_{0<\nu\leq1}\nu^b\,c(\nu)=\infty$, then with positive probability there are a closed rectangle~$B$ and a nonconstant function~$U$ which is carried by the contours of~$\psi$ in~$B$ and belongs to $H^s(B)$ for every $s<s_b$.
\end{proposition}

\begin{proposition}[Insertion]\label{p.insertion}
Let $\nf12<s<1$. If with positive probability there are a closed rectangle~$B$ and a nonconstant function $U\in H^s(B)$ which is carried by the contours of~$\psi$ in~$B$, then $D-\gamma\leq2-2s$.
\end{proposition}

In both propositions $B$ and~$U$ may depend on the realization of~$\psi$. Proposition~\ref{p.scalar} means that $B$ and~$U$ exist for all realizations in some event of positive probability. Proposition~\ref{p.scalar} says nothing about the heights at which $U$ varies, and Proposition~\ref{p.insertion} holds whatever they are.

\paragraph{The borderline case.}

\begin{proposition}[Equality]\label{p.equality}
If $F=0$, then $\sup_{0<\nu\leq1}c(\nu)=\infty$.
\end{proposition}

\paragraph{The particle.} Let $z=2-\gamma+F_+$. For the last proposition we use Theorem~\ref{t.diffusivity}, Proposition~\ref{p.moments} and Proposition~\ref{p.barrier}\ref{i.barrier.local}.

\begin{proposition}[Motion]\label{p.motion}
\begin{enumerate}[label=(\roman*)]
\item\label{i.sharp} If $\sup_{0<\nu\leq1}c(\nu)<\infty$, then the conclusion of Theorem~\ref{t.sharp} holds.
\item\label{i.exit} The particle does not move too fast: for all $\nu,\eps>0$, almost every stream, every $0<p<\infty$ and all sufficiently large~$t$,
\begin{equation}\label{e.exit}
\sup_{|y|\leq t^{\nf1z}}\bP^{\psi,y}\Bigl[\,\sup_{s\leq t}|X_s-y|\geq t^{\nf1z+\eps}\Bigr]\leq t^{-1}\,,\qquad
\bE^{\psi,0}\Bigl[\,\sup_{s\leq t}|X_s|^p\Bigr]^{\nf1p}\leq t^{\nf1z+\eps}\,.
\end{equation}
\item\label{i.spread} The particle does not concentrate: for all $\nu,\eps>0$ there is $\kappa>0$ such that, for almost every stream and all sufficiently large~$t$,
\begin{equation}\label{e.spread}
\sup_{y\in\R^2}\bP^{\psi,0}\bigl[|X_t-y|\leq t^{\nf1z-\eps}\bigr]\leq t^{-\kappa}\,.
\end{equation}
\item\label{i.return} The particle does not come back: for all $\nu,\eps>0$ there is $C<\infty$ such that, for $T\geq1$ and $1\leq\rho\leq T^{\nf1z}$,
\begin{equation}\label{e.occupation}
\E\int_T^{4T}\bP^{\psi,0}\bigl[|X_s|\leq\rho\bigr]\,ds\leq C\,\rho^2\,T^{1-\nf2z+\eps}\,.
\end{equation}
\end{enumerate}
\end{proposition}

\subsection{Proof of Theorem~\ref{t.crossings}}

The comparison $p_{m+n}\asymp p_mp_n$, the existence of~$\alpha>0$ and its continuity are proved in Section~\ref{s.crossings}. The bound $\alpha<1-\gamma$, which is the same as $D>1$, is proved in Section~\ref{s.counting}. We deduce the statements on~$F=3\gamma+\alpha-2$. If $\gamma\leq\nf12$, then $F<3\gamma+(1-\gamma)-2=2\gamma-1\leq0$. If $\gamma\geq\nf23$, then $F>3\gamma-2\geq0$. Since $\alpha$ is continuous, the zeros of~$F$ form a closed set, which is contained in $(\nf12,\nf23)$ and is not empty. So there is a first zero~$\gamma_c$, and $F<0$ on $(0,\gamma_c)$.\qed

\subsection{Proof of Theorem~\ref{t.diffusivity}}\label{s.proof.diffusivity}

\emph{The upper bound.} Let $0\leq b<1$ with $\gamma b>F$. We claim that
\begin{equation}\label{e.upper.b}
\sup_{0<\nu\leq1}\nu^b\,c(\nu)<\infty\,.
\end{equation}
Suppose not. Let $U$ be the function of Proposition~\ref{p.scalar}. Since $0<\gamma(1-b)<1$, we have $\nf12<s_b<1$, and Proposition~\ref{p.insertion} applies for every $s\in(\nf12,s_b)$. It gives $D-\gamma\leq2-2s$. We let $s\uparrow s_b$ and obtain
\begin{equation*}
D-\gamma\leq2-2s_b=\gamma(1-b)\,,\qquad\text{that is,}\qquad\gamma b\leq2\gamma-D=F\,,
\end{equation*}
which contradicts the choice of~$b$. This proves~\eqref{e.upper.b}.

If $F<0$, we may take $b=0$, and $c$ is bounded on~$(0,1]$. If $F\geq0$, we use that $F<2\gamma-1<\gamma$, because $\alpha<1-\gamma$. So~\eqref{e.upper.b} holds for every $b\in(\nf F\gamma,1)$, and
\begin{equation}\label{e.limsup}
\limsup_{\nu\to0}\frac{\log c(\nu)}{\log(\nf1\nu)}\leq\frac{F_+}\gamma
\end{equation}
in all cases.

\emph{The lower bound.} In Section~\ref{s.barrier} we deduce from Proposition~\ref{p.barrier} that
\begin{equation}\label{e.lower.c}
c(\nu)\geq c_0\,\nu^{-\nf F\gamma}\qquad(0<\nu\leq1)\,,
\end{equation}
and we show that $\inf_{0<\nu\leq1}c(\nu)>0$ if $c$ is bounded (Proposition~\ref{p.lower} and Lemma~\ref{l.bounded.below}). If $F\geq0$, then~\eqref{e.lower.c} is the lower bound which matches~\eqref{e.limsup}. If $F<0$, then $c$ is bounded, hence also bounded from below, and $\log c(\nu)/\log(\nf1\nu)\to0$.

\emph{Boundedness.} We have seen that $c$ is bounded if $F<0$. It is unbounded if $F>0$ by~\eqref{e.lower.c}, and if $F=0$ by Proposition~\ref{p.equality}.\qed

\subsection{Proof of Theorems~\ref{t.particle} and~\ref{t.sharp}}\label{s.proof.particle}

Theorem~\ref{t.sharp} follows from Theorem~\ref{t.diffusivity} and Proposition~\ref{p.motion}\ref{i.sharp}. We prove Theorem~\ref{t.particle}. Fix $\nu>0$, and write $\bP=\bP^{\psi,0}$. Note that $z<2$, since $z$ is either $2-\gamma$ or $2\gamma+\alpha<1+\gamma$.

\emph{Moments.} The quantities in~\eqref{e.four} are nondecreasing in~$p$. For the upper bound we may therefore assume that $p\geq1$. Let $\eps>0$. By~\eqref{e.exit}, for almost every stream and all large~$t$, they are at most $2t^{\nf1z+\eps}$; for the distance of $X_t$ and~$X_t'$ we use the triangle inequality. For the lower bound let $p>0$. By~\eqref{e.spread},
\begin{equation*}
\inf_{y\in\R^2}\bE^{\psi,0}\bigl[|X_t-y|^p\bigr]\geq t^{(\nf1z-\eps)p}\,(1-t^{-\kappa})\,.
\end{equation*}
We take the root of order~$p$. The other three quantities in~\eqref{e.four} are not smaller than the second one. For $|X_t|$ and $\sup_{s\leq t}|X_s|$ this is clear. For the two particles we condition on~$X'_t$, which is independent of~$X_t$ given the stream.

\emph{The path does not run ahead.} By~\eqref{e.exit}, $\sum_k\bP\bigl[\sup_{s\leq2^k}|X_s|\geq2^{k(\nf1z+\eps)}\bigr]<\infty$ for almost every stream. By the Borel--Cantelli lemma, and because the maximum is monotone in~$t$, almost surely
\begin{equation*}
\limsup_{t\to\infty}\frac{\log|X_t|}{\log t}\leq\frac1z+\eps\,.
\end{equation*}

\emph{The path does not come back.} Let $\eps\in(0,\nf1z)$, let $T=2^k$ and $d=T^{\nf1z-\eps}$, and let $\cL_T$ be the event that $|X_s|\leq d$ for some $s\in[T,2T]$. Let $\tau$ be the first such time. We apply~\eqref{e.exit} at the time~$d^z$, with a small $\eps'>0$ in place of~$\eps$. For almost every stream and all large~$T$, a particle that starts from any point~$y$ with $|y|\leq d$ stays within the distance $d^{1+z\eps'}$ of~$y$ up to the time~$d^z$, with probability at least~$\nf12$. We use this at the point~$X_\tau$, by the strong Markov property (Proposition~\ref{p.diffusion}). So, given~$\cL_T$, with probability at least~$\nf12$ we have $|X_s|\leq\rho=2d^{1+z\eps'}$ for all $s\in[\tau,\tau+d^z]$, which is contained in $[T,4T]$. Hence
\begin{equation}\label{e.return}
\tfrac12\,d^z\,\bP[\cL_T]\leq\int_T^{4T}\bP\bigl[|X_s|\leq\rho\bigr]\,ds\,.
\end{equation}
If $\eps'$ is small, then $1\leq\rho\leq T^{\nf1z}$ for large~$T$. By~\eqref{e.occupation}, Markov's inequality and the Borel--Cantelli lemma, for almost every stream the right side of~\eqref{e.return} is at most $\rho^2\,T^{1-\nf2z+2\eps'}$ for all large $T=2^k$. Therefore
\begin{equation*}
\bP[\cL_T]\leq8\,d^{2-z+2z\eps'}\,T^{1-\nf2z+2\eps'}\,,
\end{equation*}
and with $d=T^{\nf1z-\eps}$ the exponent of~$T$ is
\begin{equation*}
\Bigl(\frac1z-\eps\Bigr)(2-z+2z\eps')+1-\frac2z+2\eps'\leq4\eps'-(2-z)\eps\,.
\end{equation*}
This is negative if $\eps'<\nf14(2-z)\eps$. So the probabilities $\bP[\cL_{2^k}]$ are summable, and almost surely $|X_s|\geq2^{k(\nf1z-\eps)}\geq(\nf s2)^{\nf1z-\eps}$ for all $s\in[2^k,2^{k+1}]$ and all large~$k$. Since $\eps$ is arbitrary, this proves~\eqref{e.path} for the starting point $x=0$.

\emph{All starting points.} Let $\mathcal S_0$ be the set of streams for which \eqref{e.path} holds with $x=0$. We have shown that $\P[\psi\in\mathcal S_0]=1$. For $x\in\R^2$ let $\psi_x=\psi(x+\cdot)-\psi(x)$. This stream has the same law as~$\psi$, and under $\bP^{\psi,x}$ the process $X-x$ is the particle in the stream~$\psi_x$ that starts from the origin. By Fubini's theorem, for almost every~$\psi$ we have $\psi_x\in\mathcal S_0$ for Lebesgue almost every~$x$, and then \eqref{e.path} holds $\bP^{\psi,x}$-almost surely. Fix such a stream, and let $x\in\R^2$ be arbitrary. The law of~$X_1$ under~$\bP^{\psi,x}$ has a density. By the Markov property at time one, $\bP^{\psi,x}$-almost surely $\log|X_t-X_1|/\log t\to\nf1z$. In particular $|X_t-X_1|\to\infty$, and since $|X_t-x|$ differs from $|X_t-X_1|$ by at most $|X_1-x|$, \eqref{e.path} follows.\qed
\part{Proofs}
\section{The Gaussian field}\label{s.field}

This section contains what we use about the law of~$\psi$. There are three groups of statements. First, for a smooth function~$H$ with compact support, $H-H(0)$ can be added to the stream by a shift of the noise, and the price depends only on the norm of~$H$ in~$H^{1+\gamma}$ (Lemma~\ref{l.shift}). This gives lower bounds for probabilities. Second, the increments of~$\psi$ in two regions are nearly independent if the regions are far apart in comparison with the size of one of them (Lemma~\ref{l.decay}). The long shells are present in every region, but they are smooth: in a disk of radius~$r$ the shells longer than $l\gg r$ account only for a proportion of order at most $(\nf rl)^{1-\gamma}$ of the standard deviation of a linear observation. Third, a product inequality replaces independence if there are many such regions (Lemma~\ref{l.product}).

The kernel~$\phi$ and the measure~$\mu$ are fixed. All constants in this section are uniform for~$\gamma$ in compact subintervals of~$(0,1)$. In Lemmas~\ref{l.support} and~\ref{l.tails}, where there is another exponent $\beta<\gamma$, this holds if $\beta$ and $\gamma-\beta$ are bounded away from zero.

\subsection{Shells and noise}\label{s.shells}

Fix $A_0\geq1$ such that the support of~$\phi$ is contained in~$B_{A_0}$. For $l\in3^\Z$ let
\begin{equation}\label{e.shell}
\psi_l(x)=l^\gamma\int u^\gamma\,\phi\Bigl(\frac x{lu}-y\Bigr)\,W_l(du,dy)\,.
\end{equation}
We call $\psi_l$ the \emph{shell} of length~$l$. By~\eqref{e.psi}, $\psi=\sum_l(\psi_l-\psi_l(0))$. The value at the origin has to be subtracted only for the convergence of the sum over the long shells. We also use the field in which nothing else is subtracted,
\begin{equation}\label{e.tilde}
\widetilde\psi=\sum_{l\leq1}\psi_l+\sum_{l>1}\bigl(\psi_l-\psi_l(0)\bigr)\,,\qquad\text{so that}\qquad\psi=\widetilde\psi-\widetilde\psi(0)\,.
\end{equation}
The two fields have the same increments, but $\widetilde\psi(0)$ is not constant.

The noise~$W_l$ at the point $(u,y)$ contributes to~$\psi_l$ only near the point~$luy$ of the plane. We call $luy$ the \emph{physical point} of~$(u,y)$ in the shell~$l$, and the noise in a set $K\subset\R^2$ is the noise at those $(l,u,y)$ whose physical points lie in~$K$. Let
\begin{equation*}
\mathcal H=L^2\bigl(3^\Z\times[\nf13,1]\times\R^2\bigr)\,,\qquad\|h\|^2=\sum_{l\in3^\Z}\int h_l(u,y)^2\,\mu(du)\,dy\,,\qquad W(h)=\sum_{l\in3^\Z}\int h_l\,dW_l\,.
\end{equation*}
The variables~$W(h)$ are centred Gaussian variables with $\E[W(h)W(g)]=\langle h,g\rangle$, and we call $\{W(h):h\in\mathcal H\}$ the \emph{Gaussian space}. It is a closed subspace of~$L^2(\P)$. For an orthonormal basis~$(e_n)$ of~$\mathcal H$ the variables $W(e_n)$ are independent standard normal variables, and they determine the noises. The \emph{shift by}~$h\in\mathcal H$ is the translation $W\mapsto W+h$ which adds $\langle h,e_n\rangle$ to~$W(e_n)$ for every~$n$. It replaces $W(g)$ by $W(g)+\langle g,h\rangle$, for each $g\in\mathcal H$. The law of $W-h$ has a density with respect to the law of~$W$: by the Cameron--Martin formula
\begin{equation}\label{e.CM}
\P[W-h\in\mathcal B]=\E\Bigl[\indc_{\mathcal B}\,\exp\bigl(-W(h)-\tfrac12\|h\|^2\bigr)\Bigr]
\end{equation}
for every event~$\mathcal B$.

If $\mu(du)=\nf{du}u$, then with $\lambda=lu$ the variance of an increment is
\begin{equation*}
\E\bigl[(\psi(x)-\psi(y))^2\bigr]=\int_0^\infty\lambda^{2\gamma}\int_{\R^2}\Bigl|\phi\Bigl(\frac x\lambda-w\Bigr)-\phi\Bigl(\frac y\lambda-w\Bigr)\Bigr|^2\,dw\,\frac{d\lambda}\lambda\,,
\end{equation*}
which is a constant multiple of $|x-y|^{2\gamma}$, since it is invariant under translations and rotations and homogeneous of degree~$2\gamma$. A centred Gaussian field that vanishes at the origin is determined by the variances of its increments, and so $\psi$ is a constant multiple of the fractional Brownian surface.

\begin{lemma}[Single shells]\label{l.shells}
The fields~$\psi_l$ are independent and stationary, and $\psi_l$ has the law of $l^\gamma\psi_1(\cdot/l)$. The restriction of~$\psi_l$ to a set~$K$ depends only on the noise~$W_l$ at physical points within the distance~$A_0l$ of~$K$. For all $k\in\N$ and $R<\infty$ there is $C$ such that for every triadic $L\geq1$
\begin{equation}\label{e.long}
\E\Bigl[\Bigl\|\sum_{l>L}\bigl(\psi_l-\psi_l(0)\bigr)\Bigr\|_{C^k(\overline B_R)}^2\Bigr]\leq C\,L^{-2(1-\gamma)}\,.
\end{equation}
\end{lemma}

\begin{proof}
The noises~$W_l$ are independent and have the same law, which is invariant under translations of~$y$ by a vector that depends on~$u$. This gives the first sentence. If $\phi(\frac x{lu}-y)\neq0$, then $|x-luy|\leq A_0lu\leq A_0l$, and this is the second one.

The derivative of~$\psi_1$ of order~$a$ is obtained by replacing $u^\gamma\phi$ by $u^{\gamma-|a|}\partial^a\phi$ in~\eqref{e.shell}. Its variance is bounded, because $u\geq\nf13$. So $\psi_1$ is smooth, and by Sobolev's inequality and stationarity the second moment of $\|\psi_1\|_{C^{k+1}}$ on a disk of radius one is at most~$C_k$, for every~$k$. Let $l\geq1$. By scaling, $\psi_l-\psi_l(0)$ and its derivatives up to the order~$k$ are bounded on~$\overline B_R$ by a variable which has the law of $C\,l^{\gamma-1}\|\nabla\psi_1\|_{C^k(\overline B_R)}$: for the function itself we use the mean value theorem, and each derivative gains another factor~$l^{-1}$. By the triangle inequality in~$L^2(\P)$ the square root of the left side of~\eqref{e.long} is at most $C\sum_{l>L}l^{\gamma-1}\leq C\,L^{\gamma-1}$.
\end{proof}

\begin{lemma}[Tails and growth]\label{l.tails}
Let $\beta\in(0,\gamma)$. There are $c>0$ and $C<\infty$ such that $\E\exp\bigl(c\,\|\psi\|_{C^\beta(\overline B_1)}^2\bigr)\leq C$, and the same holds for~$\widetilde\psi$. For every $\eps>0$ there is a random variable~$A$ with moments of all orders such that $|\psi(x)|\leq A\,(1+|x|)^{\gamma+\eps}$ for all $x\in\R^2$.
\end{lemma}

\begin{proof}
\emph{A Gaussian field on a square.} Let $T=[-1,1]^2$, and let $[g]_\beta$ be the H\"older seminorm on~$T$ with exponent~$\beta$. Let $\beta<\beta'\leq1$ and $a>0$, and let $g$ be a continuous centred Gaussian field on~$T$ with $\E[(g(x)-g(y))^2]\leq a^2|x-y|^{2\beta'}$. Then
\begin{equation}\label{e.chaining}
\P\bigl[[g]_\beta\geq a\,t\bigr]\leq C\,e^{-ct^2}\qquad(t\geq0)\,.
\end{equation}
To see this, let $t\geq1$ and consider neighbours $x,y$ in $T\cap2^{-m}\Z^2$, for $m\geq0$. If $|g(x)-g(y)|\leq a\,t\,2^{-\beta m}$ for all~$m$ and all such pairs, then $[g]_\beta\leq C\,a\,t$ by the usual chaining argument. There are at most~$C\,4^m$ pairs with $|x-y|=2^{-m}$, and the bound fails for one of them with a probability of at most $2\exp(-\frac12t^2\,2^{2(\beta'-\beta)m})$. The sum over all~$m$ is at most $C\,e^{-ct^2}$. For $t<1$ the bound is trivial if $C$ is large.

\emph{Convergence.} For a triadic~$l$ we have, since $\phi$ is smooth with compact support and $u\geq\nf13$,
\begin{equation}\label{e.shell.increment}
\E\bigl[(\psi_l(x)-\psi_l(y))^2\bigr]\leq C\,l^{2\gamma}\min\bigl(1,l^{-2}|x-y|^2\bigr)\,.
\end{equation}
Let $\beta<\beta'<\gamma$. The right side is at most $C\,l^{2(\gamma-\beta')}|x-y|^{2\beta'}$. By~\eqref{e.chaining} the second moment of $[\psi_l]_\beta$ is at most $C\,l^{2(\gamma-\beta')}$, and $\E[\psi_l(0)^2]\leq C\,l^{2\gamma}$. So the sum of~$\psi_l$ over $l\leq1$ converges in~$C^\beta(T)$, almost surely and in~$L^2(\P)$. By stationarity the same is true on every disk. The sum over $l>1$ in~\eqref{e.tilde} converges by Lemma~\ref{l.shells}. In particular $\psi$ and~$\widetilde\psi$ are continuous.

\emph{Tails.} The sum of~\eqref{e.shell.increment} over all~$l$ gives
\begin{equation}\label{e.increment}
\E\bigl[(\psi(x)-\psi(y))^2\bigr]\leq C\,|x-y|^{2\gamma}\qquad(x,y\in\R^2)\,.
\end{equation}
By~\eqref{e.chaining} with $\beta'=\gamma$ and since $\psi(0)=0$, the first assertion holds for~$\psi$. The variable $\widetilde\psi(0)$ is Gaussian with a variance of at most $C\sum_{l\leq1}l^{2\gamma}\leq C$. Since $\widetilde\psi=\psi+\widetilde\psi(0)$, the assertion for~$\widetilde\psi$ follows from the Cauchy--Schwarz inequality, with a smaller~$c$.

\emph{Growth.} By Lemma~\ref{l.shells} the field $3^{-\gamma n}\psi(3^n\,\cdot)$ has the law of~$\psi$, for $n\in\Z$. So $M_n=3^{-\gamma n}\sup_{|x|\leq3^n}|\psi(x)|$ has the law of~$M_0$. Let $A=3^{\gamma+\eps}\sup_{n\geq0}3^{-\eps n}M_n$. For $k\geq1$ we have $\E[A^k]\leq C_k\sum_{n\geq0}3^{-\eps kn}\,\E[M_0^k]<\infty$. If $|x|\leq1$, then $|\psi(x)|\leq M_0\leq A$. If $3^{n-1}<|x|\leq3^n$ with $n\geq1$, then $|\psi(x)|\leq3^{\gamma n}M_n\leq3^{(\gamma+\eps)(n-1)}A\leq A\,|x|^{\gamma+\eps}$.
\end{proof}

\begin{lemma}[Regularity and support]\label{l.support}
\begin{enumerate}[label=(\roman*)]
\item For every $\beta\in(0,\gamma)$ and $R<\infty$ the H\"older seminorm of~$\psi$ with exponent~$\beta$ on~$\overline B_R$ is almost surely finite, and all its moments are finite. For every $0<k<\infty$ there is $C_k$ such that $\E[(\osc_S\psi)^k]\leq C_k\,l^{k\gamma}$ for every square~$S$ of side~$l>0$.
\item For every $f\in C_c^\infty(\R^2)$, $R<\infty$ and $\delta>0$ the probability that $|\psi(x)-f(x)+f(0)|<\delta$ for all $|x|\leq R$ is positive.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of the first part]
The field $3^{-\gamma n}\psi(3^n\,\cdot)$ has the law of~$\psi$, and so the first statement follows from Lemma~\ref{l.tails} with $3^n\geq R$. Let $S$ be a square of side~$l$ and centre~$x$, and let $\rho\in[l,3l)$ be triadic. Then $S\subset\overline B_\rho(x)$. The field $\psi(x+\cdot)-\psi(x)$ has the law of~$\psi$, because the shells are stationary. Hence $\osc_S\psi$ is bounded by a variable with the law of $\rho^\gamma\osc_{\overline B_1}\psi$, and we use Lemma~\ref{l.tails} again.
\end{proof}

The second part is proved at the end of the next subsection. With $f=0$ on~$B_{\nf34}$, $f=4$ on $B_2\setminus B_{\nf54}$ and $\delta=\nf12$ it shows that the ring event~\eqref{e.ring} has positive probability.

\subsection{Shifts of the noise}\label{s.shifts}

For $0\leq s<\infty$ let $\|H\|_{\dot H^s}^2=\int_{\R^2}|\xi|^{2s}|\widehat H(\xi)|^2\,d\xi$ and $\|H\|_{H^s}^2=\int_{\R^2}(1+|\xi|^2)^s|\widehat H(\xi)|^2\,d\xi$, where $\widehat H(\xi)=\int e^{-ix\cdot\xi}H(x)\,dx$.

\begin{lemma}[Shifts]\label{l.shift}
\begin{enumerate}[label=(\roman*)]
\item\label{i.shift.H} Let $H\in C_c^\infty(\R^2)$. There is $h\in\mathcal H$ with $\|h\|\leq C\|H\|_{\dot H^{1+\gamma}(\R^2)}$ such that the shift by~$h$ replaces $\psi$ by $\psi+H-H(0)$. There is also $h\in\mathcal H$ that vanishes on all shells $l>1$, with $\|h\|\leq C\|H\|_{H^{1+\gamma}(\R^2)}$, such that the shift by~$h$ replaces $\widetilde\psi$ by~$\widetilde\psi+H$.
\item\label{i.shift.sum} Let $H=\sum_ja_js_j^\gamma H_j\bigl(\frac{\cdot-x_j}{s_j}\bigr)$ be a finite sum with $s_j>0$, $H_j\in C_c^\infty(\R^2)$ and $\|H_j\|_{H^2(\R^2)}\leq1$. If no point lies in the supports of more than~$N$ of the summands, then $\|H\|_{\dot H^{1+\gamma}}^2\leq CN\sum_ja_j^2$.
\item\label{i.shift.split} Let $H_1,\ldots,H_k\in C_c^\infty(\R^2)$ with $\|H_i\|_{H^{1+\gamma}}\leq1$, and suppose that no point lies in the supports of more than~$N$ of them. Then $\widetilde\psi$ has the law of $\psi'+cN^{-\nf12}\sum_{i=1}^kt_iH_i$, where $t_1,\ldots,t_k$ are independent standard normal variables and $\psi'$ is a continuous Gaussian field that is independent of them. Here $c>0$ depends only on~$\gamma,\phi,\mu$. The same holds for~$\psi$ with $\|H_i\|_{\dot H^{1+\gamma}}\leq1$ and $H_i-H_i(0)$ in place of~$H_i$.
\item\label{i.shift.local} Let $H\in C_c^\infty(\R^2)$, $k\in\N$ and $\eps>0$. For every sufficiently small triadic~$l$ there is $h\in\mathcal H$ which vanishes on all shells except~$l$ and at all physical points outside~$\operatorname{supp}H$, such that the shift by~$h$ replaces $\widetilde\psi$ by $\widetilde\psi+H'$ with $\|H'-H\|_{C^k}\leq\eps$ and $\operatorname{supp}H'$ in the $A_0l$-neighbourhood of~$\operatorname{supp}H$.
\end{enumerate}
\end{lemma}

\begin{proof}
By~\eqref{e.shell}, the shift by~$h$ adds to the shell~$\psi_l$ the function
\begin{equation}\label{e.shift.shell}
l^\gamma\int u^\gamma\int_{\R^2}\phi\Bigl(\frac x{lu}-y\Bigr)h_l(u,y)\,dy\,\mu(du)\,.
\end{equation}

\emph{A Fourier multiplier.} We prove~\ref{i.shift.H}. Write $\lambda=lu$, and express~$h$ in physical points: $h_l(u,y)=k_l(u,\lambda y)$. Then $\int|h_l(u,y)|^2dy=\lambda^{-2}\int|k_l(u,x)|^2dx$, and the inner integral in~\eqref{e.shift.shell} is the convolution of $k_l(u,\cdot)$ with $\lambda^{-2}\phi(\cdot/\lambda)$, whose Fourier transform is $\widehat\phi(\lambda\xi)$. So the Fourier transform of~\eqref{e.shift.shell} is $\int\lambda^\gamma\,\widehat\phi(\lambda\xi)\,\widehat k_l(u,\xi)\,\mu(du)$. For $\xi\neq0$ let
\begin{equation}\label{e.multiplier}
w(\xi)=\sum_{l\in3^\Z}\int\lambda^{2+2\gamma}\,\widehat\phi(\lambda\xi)^2\,\mu(du)\,,\qquad\widehat k_l(u,\xi)=\frac{\lambda^{2+\gamma}\,\widehat\phi(\lambda\xi)}{w(\xi)}\,\widehat H(\xi)\,,\qquad\lambda=lu\,.
\end{equation}
The function~$\widehat\phi$ is real and even, because $\phi$ is radial. Therefore $k_l$ is real. We claim that
\begin{equation*}
c\,|\xi|^{-2-2\gamma}\leq w(\xi)<\infty\qquad(\xi\neq0)\,.
\end{equation*}
The sum converges for small~$l$ because of the factor~$\lambda^{2+2\gamma}$, and for large~$l$ because $\widehat\phi$ decays faster than any power. For the lower bound we use that $\widehat\phi(0)=\int\phi\neq0$. There is $\delta\in(0,1]$ such that $|\widehat\phi|\geq\frac12|\widehat\phi(0)|$ on~$B_\delta$. We keep only the term with $\nf\delta3<l|\xi|\leq\delta$. Since $\nf l3\leq\lambda\leq l$ and $\mu\neq0$, this term is at least~$c\,|\xi|^{-2-2\gamma}$.

With~\eqref{e.multiplier}, the Fourier transforms of the functions~\eqref{e.shift.shell} are nonnegative multiples of~$\widehat H$ whose sum over~$l$ is~$\widehat H$. Since $\widehat H$ is integrable, the sum over~$l$ of these functions converges uniformly, and it is equal to~$H$. So the shift replaces $\psi$ by $\psi+H-H(0)$. The norm is
\begin{equation*}
\|h\|^2=\frac1{(2\pi)^2}\sum_{l\in3^\Z}\int\int_{\R^2}\lambda^{-2}\,|\widehat k_l(u,\xi)|^2\,d\xi\,\mu(du)=\frac1{(2\pi)^2}\int_{\R^2}\frac{|\widehat H(\xi)|^2}{w(\xi)}\,d\xi\leq C\,\|H\|_{\dot H^{1+\gamma}}^2\,.
\end{equation*}
For the second assertion we restrict the sum in~\eqref{e.multiplier} to $l\leq1$ and set $h_l=0$ for $l>1$. Now the lower bound is $c\,(1+|\xi|)^{-2-2\gamma}$, by the term with $\nf\delta3<l\,(1+|\xi|)\leq\delta$, for which $l\leq1$. The shells $l\leq1$ are not centred in~$\widetilde\psi$, and so the shift adds~$H$.

\emph{Sums.} We prove~\ref{i.shift.sum}. By Plancherel's theorem, for $H\in C_c^\infty(\R^2)$,
\begin{equation}\label{e.Gagliardo}
\|H\|_{\dot H^{1+\gamma}}^2=C_\gamma\int_{\R^2}\int_{\R^2}\frac{|\nabla H(x)-\nabla H(y)|^2}{|x-y|^{2+2\gamma}}\,dx\,dy\,.
\end{equation}
Let $H$ be the sum in~\ref{i.shift.sum}. For given $x$ and~$y$, at most~$2N$ summands contribute to $\nabla H(x)-\nabla H(y)$. So the square of this difference is at most $2N$ times the sum of the squares of the contributions, and the square of the norm of~$H$ is at most $2N$ times the sum of the squares of the norms of the summands. The substitution $x\mapsto x_j+s_jx$ in~\eqref{e.Gagliardo} shows that $s_j^\gamma H_j(\frac{\cdot-x_j}{s_j})$ has the same norm in~$\dot H^{1+\gamma}$ as~$H_j$, and this norm is at most $\|H_j\|_{H^2}\leq1$.

\emph{Independent coordinates.} We prove~\ref{i.shift.split}. Let $H_t=\sum_it_iH_i$ for $t\in\R^k$. The argument for~\ref{i.shift.sum}, applied to~\eqref{e.Gagliardo} and to the norm of~$L^2(\R^2)$, gives $\|H_t\|_{H^{1+\gamma}}^2\leq CN|t|^2$. Let $h_t$ be the second shift in~\ref{i.shift.H} for the function~$H_t$. Then $\|h_t\|^2\leq C_1N|t|^2$ for some~$C_1$. Consider a finite linear combination $X=\sum_ma_m\widetilde\psi(x_m)$, and write $X=W(g)$. The shift by~$h_t$ adds to~$X$ the number
\begin{equation*}
\langle g,h_t\rangle=\sum_ma_mH_t(x_m)=\sum_{i=1}^kt_iL_i\,,\qquad L_i=\sum_ma_mH_i(x_m)\,.
\end{equation*}
We take $t_i=L_i$ and use the Cauchy--Schwarz inequality. The result is
\begin{equation*}
\sum_{i=1}^kL_i^2\leq C_1N\,\|g\|^2=C_1N\,\E[X^2]\,.
\end{equation*}
With $c=C_1^{-\nf12}$ this says that $\E[\widetilde\psi(x)\widetilde\psi(y)]-c^2N^{-1}\sum_iH_i(x)H_i(y)$ is a nonnegative definite function of $(x,y)$. Let $\psi'$ be a centred Gaussian field with this covariance, which is independent of $t_1,\ldots,t_k$. The variances of its increments are not larger than those of~$\widetilde\psi$. By~\eqref{e.increment} and Kolmogorov's criterion it has a continuous version. The field $\psi'+cN^{-\nf12}\sum_it_iH_i$ has the covariance of~$\widetilde\psi$. For~$\psi$ the proof is the same with the first shift in~\ref{i.shift.H}.

\emph{Localized shifts.} We prove~\ref{i.shift.local}. Let $\mu_0=\mu([\nf13,1])$. On the shell~$l\leq1$ let
\begin{equation*}
h_l(u,y)=\frac{(lu)^{-\gamma}\,H(luy)}{\mu_0\int\phi}\,,
\end{equation*}
and let $h=0$ on all other shells. Then $h\in\mathcal H$, and $h$ vanishes at physical points outside~$\operatorname{supp}H$. We insert this into~\eqref{e.shift.shell} and substitute $y=\frac x{lu}-v$. The shift adds to~$\widetilde\psi$ the function
\begin{equation*}
H'(x)=\frac1{\mu_0\int\phi}\int\int_{\R^2}\phi(v)\,H(x-luv)\,dv\,\mu(du)\,.
\end{equation*}
This is a mean of translates of~$H$ by vectors of length at most~$A_0l$, with a signed weight of total mass one and bounded variation. So the support of~$H'$ is as claimed, and $\|H'-H\|_{C^k}\leq C\,l\,\|H\|_{C^{k+1}}$.
\end{proof}

\begin{proof}[Proof of the second part of Lemma~\ref{l.support}]
Let $\psi^*$ be an independent copy of~$\psi$. The space $C(\overline B_R)$ is separable, and so it has a ball of radius~$\nf\delta2$ which contains the restriction of~$\psi$ with positive probability. With positive probability it contains the restrictions of~$\psi$ and~$\psi^*$, and then $2^{-\nf12}|\psi-\psi^*|<\delta$ on~$\overline B_R$. Since $2^{-\nf12}(\psi-\psi^*)$ has the law of~$\psi$, the event~$\mathcal B$ that $|\psi|<\delta$ on~$\overline B_R$ has positive probability. Let $h$ be the first shift in Lemma~\ref{l.shift}\ref{i.shift.H} for the function $H=f$. If $\mathcal B$ occurs for the noise~$W-h$, then $|\psi-f+f(0)|<\delta$ on~$\overline B_R$ for the noise~$W$. By~\eqref{e.CM} this has positive probability.
\end{proof}

We often shift the noise given an event~$\mathcal E$ of small probability. If the shift does not affect~$\mathcal E$, then the loss is relative to the probability of~$\mathcal E$.

\begin{lemma}[Probabilities after a shift]\label{l.relative}
Let $h\in\mathcal H$ and let $\mathcal B\subset\mathcal E$ be events of positive probability, where $\mathcal E$ is measurable with respect to the variables $W(g)$ with $g\in\mathcal H$ orthogonal to~$h$. If the shift by~$h$ maps $\mathcal B$ into an event~$\mathcal T$, then $\P[\mathcal T]\geq e^{-\|h\|^2}\,\P[\mathcal B]^2/\P[\mathcal E]$.
\end{lemma}

\begin{proof}
If $W-h\in\mathcal B$, then $W\in\mathcal T$. By the Cauchy--Schwarz inequality, \eqref{e.CM} and the independence of $\mathcal E$ and~$W(h)$,
\begin{align*}
\P[\mathcal B]^2&\leq\E\Bigl[\indc_{\mathcal B}\,e^{-W(h)-\frac12\|h\|^2}\Bigr]\,\E\Bigl[\indc_{\mathcal E}\,e^{W(h)+\frac12\|h\|^2}\Bigr]\\
&=\P[W-h\in\mathcal B]\ \P[\mathcal E]\,e^{\|h\|^2}\leq\P[\mathcal T]\,\P[\mathcal E]\,e^{\|h\|^2}\,.\qedhere
\end{align*}
\end{proof}

\subsection{Decay of correlations}\label{s.correlations}

For a closed set $K\subset\R^2$ and a point~$z$ let $\mathcal G_z(K)$ be the closed linear span in~$L^2(\P)$ of the variables $\psi(x)-\psi(z)$, $x\in K$. This is a closed subspace of the Gaussian space. A random variable or an event is \emph{measurable with respect to} a closed subspace of the Gaussian space if it depends only on the variables in this subspace. For~$\mathcal G_z(K)$ this means that it depends only on the function $\psi-\psi(z)$ on~$K$. We think of~$z$ as the centre of~$K$. It need not belong to~$K$.

For two closed subspaces $\mathcal G,\mathcal G'$ of the Gaussian space let $\mathrm{Cov}(\mathcal G,\mathcal G'):\mathcal G'\to\mathcal G$ be the restriction to~$\mathcal G'$ of the orthogonal projection onto~$\mathcal G$. In orthonormal bases $(X_i)$ of~$\mathcal G$ and $(X'_j)$ of~$\mathcal G'$ its matrix is $(\E[X_iX'_j])_{ij}$. We write $|\cdot|_{\mathrm{HS}}$ for the Hilbert--Schmidt norm and $\rho(\mathcal G,\mathcal G')$ for the operator norm of $\mathrm{Cov}(\mathcal G,\mathcal G')$. So $\rho(\mathcal G,\mathcal G')\leq|\mathrm{Cov}(\mathcal G,\mathcal G')|_{\mathrm{HS}}$ is the supremum of the correlations between a variable in~$\mathcal G$ and a variable in~$\mathcal G'$. Neither norm increases if we pass to subspaces.

\begin{lemma}[Decay of correlations]\label{l.decay}
Let $\xi_0=\frac12\min(\gamma,1-\gamma)$, and let $z,y\in\R^2$.
\begin{enumerate}[label=(\roman*)]
\item\label{i.decay.nested} If $r\leq\nf R{10}$ and $|z-y|\leq\nf R3$, then $\bigl|\mathrm{Cov}\bigl(\mathcal G_z(\overline B_r(z)),\mathcal G_y(\R^2\setminus B_R(y))\bigr)\bigr|_{\mathrm{HS}}\leq C\,(\nf rR)^{\xi_0}$.
\item\label{i.decay.disks} If $|z-y|=R$ and $r,s\leq\nf R{10}$, then $\bigl|\mathrm{Cov}\bigl(\mathcal G_z(\overline B_r(z)),\mathcal G_y(\overline B_s(y))\bigr)\bigr|_{\mathrm{HS}}\leq C\,(\nf{rs}{R^2})^{\xi_0}$.
\end{enumerate}
\end{lemma}

The idea is to separate the shells at a length~$L$ between $r$ and~$R$. The shells $l>L$ contribute little to the observations in the small disk. The shells $l\leq L$ in the two regions use disjoint parts of the noise, with one exception: in the second space of~\ref{i.decay.nested} the value~$\psi(y)$ is subtracted, and so the noise of these shells near the centre~$y$ may enter (Figure~\ref{f.decay}). It enters only through one Gaussian variable, the value at~$y$ of the sum of the shells $l\leq L$, and this variable is small in comparison with increments at the distance~$R$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.0]
\begin{scope}
\clip (-3.4,-2.4) rectangle (3.4,2.4);
\fill[blue!12] (-3.4,-2.4) rectangle (3.4,2.4);
\fill[white] (0,0) circle (1.72);
\draw[thick,blue!60!black] (0,0) circle (2.1);
\draw[densely dotted,blue!60!black] (0,0) circle (1.72);
\end{scope}
\fill[blue!12] (0,0) circle (0.38);
\draw[densely dotted,blue!60!black] (0,0) circle (0.38);
\fill[orange!30,opacity=0.75] (0.52,0.16) circle (0.60);
\draw[densely dotted,orange!70!black] (0.52,0.16) circle (0.60);
\draw[thick,orange!70!black] (0.52,0.16) circle (0.22);
\fill (0,0) circle (1pt) node[below=-0.5pt] {\small $y$};
\fill (0.52,0.16) circle (1pt);
\draw[<->,thin] (0,0) -- node[left=-1pt,pos=0.55] {\small $R$} (112:2.1);
\draw[->,thin] (3.75,1.3) node[right] {exterior region $\R^2\setminus B_R(y)$} -- (2.6,1.3);
\draw[->,thin] (3.75,0.45) node[right] {the disk $\overline B_r(z)$} -- (0.76,0.2);
\draw[->,thin] (3.75,-0.4) node[right] {noise of the shells $l\leq L$ in the disk} -- (1.06,-0.1);
\draw[->,thin] (3.75,-1.25) node[right] {noise of $\sum_{l\leq L}\psi_l(y)$} -- (0.12,-0.3);
\end{tikzpicture}
\caption{The noise of the shells $l\leq L$ in Lemma~\ref{l.decay}\ref{i.decay.nested}. The values of these shells in a region depend only on the noise in its $A_0L$-neighbourhood (dotted boundaries). For the exterior region and the disk these neighbourhoods are disjoint. But the observations in the exterior region are differences with the value at~$y$, and the noise near~$y$ may also be used in the disk.}\label{f.decay}
\end{figure}

\begin{proof}
For $L>0$ let $\Pi_{>L}$ be the orthogonal projection in the Gaussian space onto the variables that depend only on the noises~$W_l$ with $l>L$, and let $\Pi_{\leq L}=1-\Pi_{>L}$.

\emph{The long shells.} Let $c_0>0$. We claim that for all $r>0$ and $L\geq c_0r$ the restriction of~$\Pi_{>L}$ to $\mathcal G_z(\overline B_r(z))$ satisfies
\begin{equation}\label{e.long.HS}
\bigl|\Pi_{>L}|_{\mathcal G_z(\overline B_r(z))}\bigr|_{\mathrm{HS}}\leq C\,\Bigl(\frac rL\Bigr)^{1-\gamma}\,,
\end{equation}
where $C$ depends also on~$c_0$. By stationarity we may assume that $z=0$. We may enlarge~$r$ to a triadic number, and by scaling we may then assume that $r=1$, with $\nf{c_0}3$ in place of~$c_0$. Let $(X_i)$ be an orthonormal basis of $\mathcal G_0(\overline B_1)$ which consists of finite linear combinations $X_i=\sum_ma_{i,m}\psi(x_{i,m})$ of values at points of~$\overline B_1$. It exists by the Gram--Schmidt procedure for the values of~$\psi$ at a countable dense set. Fix $\chi\in C_c^\infty(B_2)$ with $\chi=1$ on~$\overline B_1$, and let
\begin{equation*}
H=\chi\sum_{l>L}\bigl(\psi_l-\psi_l(0)\bigr)\,,\qquad\text{so that}\qquad\Pi_{>L}X_i=\sum_ma_{i,m}H(x_{i,m})\quad\text{and}\quad H(0)=0\,.
\end{equation*}
This is a random element of $C_c^\infty(\R^2)$. For each realization of~$H$ let $h$ be the first shift in Lemma~\ref{l.shift}\ref{i.shift.H}. If $X_i=W(g_i)$, then $\sum_ma_{i,m}H(x_{i,m})=\langle g_i,h\rangle$, and the elements~$g_i$ of~$\mathcal H$ are orthonormal. By Bessel's inequality,
\begin{equation*}
\sum_i\bigl(\Pi_{>L}X_i\bigr)^2=\sum_i\langle g_i,h\rangle^2\leq\|h\|^2\leq C\,\|H\|_{H^2(\R^2)}^2\leq C\,\Bigl\|\sum_{l>L}\bigl(\psi_l-\psi_l(0)\bigr)\Bigr\|_{C^2(\overline B_2)}^2\,.
\end{equation*}
We take the expectation. The left side becomes the square of the left side of~\eqref{e.long.HS}. The right side is at most $C\,L^{-2(1-\gamma)}$ by~\eqref{e.long}, if $L\geq1$. If $L<1$, there is a bounded number of additional shells $l\in(L,1]$, whose norms have bounded second moments. This proves~\eqref{e.long.HS}.

\emph{The centre.} Let $X'=\sum_ma_m(\psi(x_m)-\psi(y))$ with points $x_m\notin B_R(y)$, and let $\theta(X')=\sum_ma_m$. We claim that
\begin{equation}\label{e.centre}
|\theta(X')|\leq C\,R^{-\gamma}\,\E[X'^2]^{\nf12}\,.
\end{equation}
Let $\eta\in C_c^\infty(B_1)$ with $\eta(0)=1$, and let $H(x)=\eta(\frac{x-y}R)$. By Lemma~\ref{l.shift}\ref{i.shift.sum}, applied to one summand, $\|H\|_{\dot H^{1+\gamma}}\leq C\,R^{-\gamma}$. The shift by the corresponding~$h$ changes $X'$ by $\sum_ma_m(H(x_m)-H(y))=-\theta(X')$. On the other hand, this change is at most $\E[X'^2]^{\nf12}\|h\|$. This proves~\eqref{e.centre}. In particular $\theta(X')$ depends only on the variable~$X'$, and $\theta$ extends to a linear functional on $\mathcal G_y(\R^2\setminus B_R(y))$ with the same bound.

\emph{Proof of~\ref{i.decay.nested}.} Let $\mathcal G$ and~$\mathcal G'$ be the two spaces, and let $L=\sqrt{rR}/(4A_0)$. Then $A_0L\leq\nf R4$, and $L\geq\nf r{(4A_0)}$. For $X\in\mathcal G$ and $X'\in\mathcal G'$ we have
\begin{equation*}
\E[XX']=\E\bigl[(\Pi_{>L}X)\,X'\bigr]+\E\bigl[X\,\Pi_{\leq L}X'\bigr]\,.
\end{equation*}
By~\eqref{e.long.HS}, the operator $\mathcal G'\to\mathcal G$ which belongs to the first term has a Hilbert--Schmidt norm of at most $C(\nf rL)^{1-\gamma}$. For the second term let $\psi_{\leq L}=\sum_{l\leq L}\psi_l$. If $X'$ is a finite sum as above, then
\begin{equation*}
\Pi_{\leq L}X'=\sum_ma_m\psi_{\leq L}(x_m)-\theta(X')\,\psi_{\leq L}(y)\,.
\end{equation*}
By Lemma~\ref{l.shells} the sum depends on the noise at physical points within the distance~$\nf R4$ of $\R^2\setminus B_R(y)$, while $\Pi_{\leq L}X$ depends on the noise within the distance~$\nf R4$ of~$\overline B_r(z)$. The distance between the exterior region and the disk is at least $R-\nf R3-\nf R{10}>\nf R2$, and so the sum is independent of~$\Pi_{\leq L}X$. We conclude that
\begin{equation*}
\E\bigl[X\,\Pi_{\leq L}X'\bigr]=-\theta(X')\,\E\bigl[X\,\psi_{\leq L}(y)\bigr]\,,
\end{equation*}
and by~\eqref{e.centre} this extends to all $X'\in\mathcal G'$. The right side belongs to an operator of rank at most one. Its norm is at most $C\,R^{-\gamma}\,\E[\psi_{\leq L}(y)^2]^{\nf12}\leq C(\nf LR)^\gamma$. Together,
\begin{equation*}
|\mathrm{Cov}(\mathcal G,\mathcal G')|_{\mathrm{HS}}\leq C\Bigl(\frac rL\Bigr)^{1-\gamma}+C\Bigl(\frac LR\Bigr)^\gamma\leq C\Bigl(\frac rR\Bigr)^{\frac{1-\gamma}2}+C\Bigl(\frac rR\Bigr)^{\frac\gamma2}\leq C\Bigl(\frac rR\Bigr)^{\xi_0}\,.
\end{equation*}

\emph{Proof of~\ref{i.decay.disks}.} Now let $L=\nf R{(4A_0)}$. The distance of the two disks is at least~$\nf45R$, and both contain their centres. So $\Pi_{\leq L}X$ and~$\Pi_{\leq L}X'$ depend on disjoint parts of the noise, and $\E[XX']=\E[(\Pi_{>L}X)(\Pi_{>L}X')]$. By~\eqref{e.long.HS} for both disks, the Hilbert--Schmidt norm is at most
\begin{equation*}
C\Bigl(\frac rL\Bigr)^{1-\gamma}\Bigl(\frac sL\Bigr)^{1-\gamma}\leq C\Bigl(\frac{rs}{R^2}\Bigr)^{1-\gamma}\leq C\Bigl(\frac{rs}{R^2}\Bigr)^{\xi_0}\,.\qedhere
\end{equation*}
\end{proof}

\subsection{Products and concentration}\label{s.products}

\begin{lemma}[Product inequality]\label{l.product}
Let $\mathcal G_1,\ldots,\mathcal G_n$ be closed subspaces of the Gaussian space, and let $q\geq1$ be such that $\sum_{j=1}^n\rho(\mathcal G_i,\mathcal G_j)\leq q$ for every~$i$, where $\rho(\mathcal G_i,\mathcal G_i)=1$. If $F_i\geq0$ is measurable with respect to~$\mathcal G_i$, then $\E\prod_iF_i\leq\prod_i\E[F_i^q]^{\nf1q}$. In particular the following holds.
\begin{enumerate}[label=(\roman*)]
\item\label{i.product.annuli} For every $a\in\N$ there is $q=q(a)$ such that this applies to any finite family $\mathcal G_z(\{3^j\leq|x-z|\leq3^{j+a}\})$ with distinct $j\in\Z$ and one point~$z$.
\item\label{i.product.squares} It applies with $q=C\,n^{1-\xi_0}$ to the increments of~$\psi$ in $n$ distinct mesh squares of the same side. If the centres of $n$ squares of side~$s$ have mutual distances at least~$ks$, $k\geq20$, it applies with $q=1+C\,n^{1-\xi_0}k^{-2\xi_0}$.
\end{enumerate}
\end{lemma}

If the spaces are independent, then $q=1$, and the inequality is an equality. In general we lose the exponent~$q$: if each of $n$ events has a probability of at most~$p$, then the probability that all of them occur is at most~$p^{\nf nq}$. In both cases \ref{i.product.annuli} and~\ref{i.product.squares} the number~$\nf nq$ tends to infinity with~$n$.

\begin{proof}
The inequality is a special case of a theorem of Chen, Dafnis and Paouris~\cite[Theorem~1]{CDP15}. We give the short proof, which interpolates with the Ornstein--Uhlenbeck semigroup.

\emph{Reduction to smooth functions.} By monotone convergence we may assume that each~$F_i$ is bounded. We may also assume that no~$\mathcal G_i$ is zero, since the variables~$F_i$ that belong to a zero space are constant. We choose an orthonormal basis of each~$\mathcal G_i$ and approximate~$F_i$ by its conditional expectation given the first $d_i=\min(d,\dim\mathcal G_i)$ variables of the basis. As $d\to\infty$ these functions stay bounded and converge almost surely. So we may assume that $F_i=f_i(X_i)$, where $f_i$ is a bounded function on~$\R^{d_i}$ and $X_i$ is the standard normal vector of the first~$d_i$ variables. By a further approximation, $f_i$ is smooth with bounded derivatives and is bounded from below by a positive constant. Let $T_{ij}=\E[X_iX_j^t]$. The operator norm of this matrix is at most $\rho_{ij}=\rho(\mathcal G_i,\mathcal G_j)$. Since $\rho_{ij}=\rho_{ji}$, we have for all vectors $a_i\in\R^{d_i}$
\begin{equation}\label{e.schur}
\sum_{i,j}a_i\cdot T_{ij}a_j\leq\sum_{i,j}\rho_{ij}\,\frac{|a_i|^2+|a_j|^2}2\leq q\sum_i|a_i|^2\,.
\end{equation}

\emph{Interpolation.} Let $P_tf(x)=\E[f(e^{-t}x+(1-e^{-2t})^{\nf12}Y)]$ with a standard normal vector~$Y$, and let
\begin{equation*}
v_i(t,\cdot)=\log P_t(f_i^q)\,,\qquad\Phi(t)=\E\bigl[e^{V_t}\bigr]\,,\qquad V_t=\frac1q\sum_iv_i(t,X_i)\,.
\end{equation*}
Then $\Phi(0)=\E\prod_iF_i$ and $\Phi(t)\to\prod_i\E[F_i^q]^{\nf1q}$ as $t\to\infty$. It suffices to show that $\Phi'\geq0$. Since $\partial_tP_tf=\Delta P_tf-x\cdot\nabla P_tf$, we have $\partial_tv_i=\Delta v_i-x\cdot\nabla v_i+|\nabla v_i|^2$. By Gaussian integration by parts, with all functions evaluated at the vectors~$X_i$,
\begin{equation*}
\E\bigl[X_i\cdot\nabla v_i\,e^{V_t}\bigr]=\E\bigl[\Delta v_i\,e^{V_t}\bigr]+\frac1q\sum_j\E\bigl[\nabla v_i\cdot T_{ij}\nabla v_j\,e^{V_t}\bigr]\,.
\end{equation*}
Therefore, by~\eqref{e.schur},
\begin{equation*}
\Phi'(t)=\frac1q\,\E\Bigl[\Bigl(\sum_i|\nabla v_i|^2-\frac1q\sum_{i,j}\nabla v_i\cdot T_{ij}\nabla v_j\Bigr)e^{V_t}\Bigr]\geq0\,.
\end{equation*}

\emph{Annuli.} We prove~\ref{i.product.annuli}. Let $j'\geq j+a+3$. The first of the two annuli with the indices $j$ and~$j'$ is contained in $\overline B_r(z)$ with $r=3^{j+a}$, the second one lies outside~$B_R(z)$ with $R=3^{j'}$, and $r\leq\nf R{10}$. By Lemma~\ref{l.decay}\ref{i.decay.nested} the correlation is at most $C\,3^{-\xi_0(j'-j-a)}$. For the other pairs we use the bound one. The sums over~$j'$ are bounded by a constant that depends on~$a$.

\emph{Squares.} We prove~\ref{i.product.squares}. Let $z_1,\ldots,z_n$ be the centres and $s$ the side of the squares. The increments in the $i$-th square belong to $\mathcal G_{z_i}(\overline B_s(z_i))$, and by Lemma~\ref{l.decay}\ref{i.decay.disks} the correlation between two squares is at most $C(s/|z_i-z_j|)^{2\xi_0}$ if $|z_i-z_j|\geq10s$. This bound also holds for smaller distances, with a larger~$C$, since a correlation is at most one. Fix~$i$, and order the other centres by their distance from~$z_i$. For mesh squares the $m$-th distance is at least~$c\,m^{\nf12}s$, and so
\begin{equation*}
\sum_{j=1}^n\rho(\mathcal G_i,\mathcal G_j)\leq1+C\sum_{m=1}^{n-1}m^{-\xi_0}\leq C\,n^{1-\xi_0}\,.
\end{equation*}
If the distances of the centres are at least~$ks$, then the disks with radius~$\nf{ks}2$ around them are disjoint, and the $m$-th distance is at least~$c\,m^{\nf12}ks$. In this case each term of the sum has the additional factor~$k^{-2\xi_0}$.
\end{proof}

\begin{lemma}[Concentration]\label{l.concentration}
Let $\sigma>0$, and let $F$ be a measurable function of the noises with $|F(W+h)-F(W)|\leq\sigma\|h\|$ for all $h\in\mathcal H$. Then $\E|F|<\infty$ and $\P[|F-\E F|\geq t]\leq2\,e^{-t^2/(2\sigma^2)}$ for $t\geq0$. If $h\in\mathcal H$ vanishes on all shells except~$l$, then the shift by~$h$ changes every increment of~$\psi$ in a disk of radius~$R$ by at most $C\,\|h\|\,R^\gamma\min\bigl((\nf lR)^\gamma,(\nf Rl)^{1-\gamma}\bigr)$.
\end{lemma}

\begin{proof}
\emph{Bounded functions.} First let $F$ be bounded. Let $F_n$ be the conditional expectation of~$F$ given $W(e_1),\ldots,W(e_n)$. We obtain it by integrating over the other variables~$W(e_m)$, and so $F_n$ is a function on~$\R^n$ with the Lipschitz constant~$\sigma$. The concentration inequality for Lipschitz functions of a standard normal vector~\cite[Theorem~5.6]{BLM13} gives the assertion for~$F_n$. Since $F_n\to F$ almost surely and $\E F_n=\E F$, we let $n\to\infty$ and obtain it for~$F$.

\emph{Integrability.} In general let $F^{(M)}=\max(-M,\min(F,M))$, which satisfies the same hypothesis. Choose $a<\infty$ with $\P[|F|\leq a]\geq\nf12$. By the first part $\P[|F^{(M)}-\E F^{(M)}|<2\sigma]>\nf12$, because $2e^{-2}<\nf12$. So the two events occur together with positive probability, and $|\E F^{(M)}|\leq a+2\sigma$ for all~$M$. By the first part again, the second moments of~$F^{(M)}$ are bounded uniformly in~$M$. Hence $\E|F|<\infty$ and $\E F^{(M)}\to\E F$, and we let $M\to\infty$ as before.

\emph{One shell.} The shift changes~$\psi_l$ by the function~\eqref{e.shift.shell}, and it does not change the other shells. By the Cauchy--Schwarz inequality this function is bounded by $C\,l^\gamma\|h\|$, and its gradient is bounded by $C\,l^{\gamma-1}\|h\|$. So an increment in a disk of radius~$R$ changes by at most $C\,\|h\|\min(l^\gamma,R\,l^{\gamma-1})$.
\end{proof}
\section{The coarse-grained inverse}\label{s.inverse}

In this section we prove Proposition~\ref{p.moments} and the deterministic estimates by which the matrices~$\CC_\nu(S)$ control solutions. The definition~\eqref{e.CC} is a supremum over solutions of the equation. We first write it as a supremum over all functions, where the equation is replaced by a penalty. From this formula one reads off how $\CC_\nu(S)$ depends on~$\nu$ and on the sign of~$\psi$. For Proposition~\ref{p.moments} we compare a square with its subsquares, as explained in Section~\ref{s.strategy.scales}. One comparison bounds the moments by one half of the moments at a larger molecular diffusivity, plus a constant. We iterate it until the diffusivity, in the units of the small squares, is larger than one.

The general theory of these matrices is developed in~\cite{AKBook,ABK26}. We need only a few properties, and we include the proofs.

\subsection{Two variational formulas}\label{s.variational}

In this subsection $S$ is a square, $\nu>0$, and $\psi$ is any continuous function on~$\overline S$. A function $u\in H^1(S)$ is a solution of $\cL_\nu u=0$ in~$S$ if
\begin{equation}\label{e.weak}
\int_S\bigl(\nu\nabla u+\psi J\nabla u\bigr)\cdot\nabla w=0\qquad\text{for all }w\in H^1_0(S)\,.
\end{equation}
Since $\psi$ is bounded on~$S$ and $J\nabla w\cdot\nabla w=0$, the Lax--Milgram lemma gives for every $V\in H^1(S)$ exactly one solution $u\in V+H^1_0(S)$. We write $(g)_S=\avint_Sg$ for the mean of a function~$g$ on~$S$, and $\mathcal D_j(S)$, $j\geq0$, for the partition of~$S$ into $3^{2j}$ squares whose side is $3^{-j}$ times that of~$S$. Recall the cost~$\cE_\nu(V,q)$ from~\eqref{e.cost}.

\begin{lemma}[Replacement]\label{l.replacement}
Let $S$ be a square, let $\psi\in C(\overline S)$, let $V\in H^1(S)$, let $q\in L^2(S;\R^2)$ with $\nabla\cdot q=0$ in~$S$, and let $u\in V+H^1_0(S)$ be the solution of $\cL_\nu u=0$. Then
\begin{equation*}
\nu\int_S|\nabla u|^2\leq\int_S\cE_\nu(V,q)\,.
\end{equation*}
\end{lemma}

\begin{proof}
Let $w=u-V\in H^1_0(S)$. We test the equation for~$u$ with~$w$. Since $J\nabla w\cdot\nabla w=0$, this gives
\begin{equation*}
\nu\int_S\nabla V\cdot\nabla w+\nu\int_S|\nabla w|^2+\int_S\psi J\nabla V\cdot\nabla w=0\,.
\end{equation*}
We use this identity to remove the term $\nabla V\cdot\nabla w$ from the energy of $u=V+w$, and we add $2\int_Sq\cdot\nabla w=0$. Then we complete the square:
\begin{align*}
\nu\int_S|\nabla u|^2&=\nu\int_S|\nabla V|^2-\nu\int_S|\nabla w|^2+2\int_S\bigl(q-\psi J\nabla V\bigr)\cdot\nabla w\\
&=\int_S\cE_\nu(V,q)-\nu^{-1}\int_S\bigl|q-\psi J\nabla V-\nu\nabla w\bigr|^2\,.\qedhere
\end{align*}
\end{proof}

\begin{lemma}[A formula without the equation]\label{l.unconstrained}
For every square~$S$, $\nu>0$ and $e\in\R^2$,
\begin{equation}\label{e.unconstrained}
e\cdot\CC_\nu(S)\,e=\sup\Bigl\{2e\cdot\avint_S\nabla V-\avint_S\cE_\nu(V,q):\ V\in H^1(S)\,,\ q\in L^2(S;\R^2)\,,\ \nabla\cdot q=0\text{ in }S\Bigr\}\,.
\end{equation}
Consequently $\CC_\nu(S)$ is the same for $\psi$ and for~$-\psi$, $\nu^{-1}\CC_\nu(S)$ is nonincreasing in~$\nu$, and $\CC_\nu(S)\leq3^{-2j}\sum_{S'\in\mathcal D_j(S)}\CC_\nu(S')$ for all $j\geq0$.
\end{lemma}

\begin{proof}
\emph{The left side is the larger one.} Let $(V,q)$ be admissible, and let $u$ be the solution with the boundary values of~$V$. Then $\avint_S\nabla u=\avint_S\nabla V$, and $\nu\avint_S|\nabla u|^2\leq\avint_S\cE_\nu(V,q)$ by Lemma~\ref{l.replacement}. So the value of the pair is at most that of~$u$ in~\eqref{e.CC}.

\emph{The right side is the larger one.} Let $u$ be a solution. We construct an admissible pair with the same mean gradient and the same cost. Let $u'$ be the solution for the stream~$-\psi$ with the boundary values of~$u$, and let
\begin{equation*}
V=\tfrac12(u+u')\,,\qquad w=\tfrac12(u-u')\in H^1_0(S)\,.
\end{equation*}
We add and subtract the equations~\eqref{e.weak} for $u$ and~$u'$. The result is
\begin{equation*}
\int_S\bigl(\nu\nabla V+\psi J\nabla w\bigr)\cdot\nabla\zeta=0\,,\qquad\int_S\bigl(\nu\nabla w+\psi J\nabla V\bigr)\cdot\nabla\zeta=0\qquad(\zeta\in H^1_0(S))\,.
\end{equation*}
By the second identity the field $q=\nu\nabla w+\psi J\nabla V$ is divergence free, and
\begin{equation*}
\cE_\nu(V,q)=\nu|\nabla V|^2+\nu|\nabla w|^2=\nu|\nabla u|^2-2\nu\,\nabla V\cdot\nabla w\,.
\end{equation*}
The first identity with $\zeta=w$ says that $\int_S\nabla V\cdot\nabla w=0$. So $\avint_S\cE_\nu(V,q)=\nu\avint_S|\nabla u|^2$, and $\avint_S\nabla V=\avint_S\nabla u$ because $w\in H^1_0(S)$. This proves~\eqref{e.unconstrained}.

\emph{Consequences.} If we replace $\psi$ by~$-\psi$ and $q$ by~$-q$, then $\cE_\nu(V,q)$ does not change. This proves the symmetry. If we replace $(V,q)$ by $(\nu V,\nu q)$, we see that $\nu^{-1}e\cdot\CC_\nu(S)e$ is the supremum of
\begin{equation*}
2e\cdot\avint_S\nabla V-\avint_S\bigl(\nu^2|\nabla V|^2+|q-\psi J\nabla V|^2\bigr)\,,
\end{equation*}
which is nonincreasing in~$\nu$. Finally, the restriction of a solution in~$S$ to $S'\in\mathcal D_j(S)$ is a solution in~$S'$. For a solution~$u$ in~$S$, the quantity in~\eqref{e.CC} is the mean over $S'\in\mathcal D_j(S)$ of the corresponding quantities on~$S'$, and each of these is at most $e\cdot\CC_\nu(S')e$.
\end{proof}

\begin{lemma}[Elementary properties]\label{l.CC}
Let $S$ be a square and $\nu>0$. The matrix $\CC_\nu(S)$ does not change if a constant is added to~$\psi$. We have $\CC_\nu(S)\leq\nu^{-1}I$, and with the operator norm $|\CC_\nu(S)|\leq\nu^{-1}$. Moreover, $\nu\,\CC_\nu(S)$ is nondecreasing in~$\nu$. For every solution $u\in H^1(S)$ of $\cL_\nu u=0$,
\begin{equation}\label{e.response}
\Bigl|\avint_S\nabla u\Bigr|^2\leq|\CC_\nu(S)|\ \nu\avint_S|\nabla u|^2\,.
\end{equation}
For the random stream~\eqref{e.psi}, if $S$ has side~$l\in3^\Z$, then $\CC_\nu(S)$ has the law of $l^{-\gamma}\,\CC_{\nu l^{-\gamma}}(Q)$, and $\E[\CC_\nu(Q)]=c(\nu)I$.
\end{lemma}

\begin{proof}
\emph{The matrix.} The gradients of solutions form a closed subspace of $L^2(S;\R^2)$. Let $\Pi$ be the orthogonal projection onto it. For a gradient~$p$ in this subspace, $2e\cdot\avint_Sp-\nu\avint_S|p|^2$ is largest for $p=\nu^{-1}\Pi e$, where $e$ stands for the constant field, and the largest value is $\nu^{-1}\avint_S|\Pi e|^2$. This is a quadratic form in~$e$. So the symmetric matrix~$\CC_\nu(S)$ is well defined, and $0\leq\CC_\nu(S)\leq\nu^{-1}I$. For $w\in C_c^\infty(S)$ the field $J\nabla w$ is divergence free, and so $\int_SJ\nabla u\cdot\nabla w=-\int_S\nabla u\cdot J\nabla w=0$ for all $u\in H^1(S)$. By approximation this holds for $w\in H^1_0(S)$. Therefore a constant that is added to~$\psi$ does not change the solutions.

\emph{Monotonicity and~\eqref{e.response}.} If we replace $(V,q)$ in~\eqref{e.unconstrained} by $(\nu^{-1}V,\nu^{-1}q)$, we see that $\nu\,e\cdot\CC_\nu(S)e$ is the supremum of
\begin{equation*}
2e\cdot\avint_S\nabla V-\avint_S\bigl(|\nabla V|^2+\nu^{-2}|q-\psi J\nabla V|^2\bigr)\,,
\end{equation*}
which is nondecreasing in~$\nu$. For~\eqref{e.response} let $u$ be a nonconstant solution and $|e|=1$. By~\eqref{e.CC} for the solutions~$tu$,
\begin{equation*}
|\CC_\nu(S)|\geq\sup_{t\in\R}\Bigl(2t\,e\cdot\avint_S\nabla u-t^2\,\nu\avint_S|\nabla u|^2\Bigr)=\Bigl(e\cdot\avint_S\nabla u\Bigr)^2\Big/\ \nu\avint_S|\nabla u|^2\,,
\end{equation*}
and we take the maximum over~$e$.

\emph{Scaling.} Let $S=x_0+lQ$ with $l\in3^\Z$. The stream $\psi^*(x)=l^{-\gamma}(\psi(x_0+lx)-\psi(x_0))$ has the law of~$\psi$. Let $u$ be a solution in~$S$, and let $v(x)=l^{\gamma-1}u(x_0+lx)$. Since we may subtract $\psi(x_0)$ from~$\psi$ and divide the equation by~$l^\gamma$, the function~$v$ is a solution in~$Q$ for the stream~$\psi^*$ and the molecular diffusivity $\nu^*=\nu l^{-\gamma}$, and every solution~$v$ is obtained in this way. We have $\nabla u=l^{-\gamma}\nabla v$ at corresponding points. Hence
\begin{equation*}
2e\cdot\avint_S\nabla u-\nu\avint_S|\nabla u|^2=l^{-\gamma}\Bigl(2e\cdot\avint_Q\nabla v-\nu^*\avint_Q|\nabla v|^2\Bigr)\,,
\end{equation*}
and the supremum over~$v$ is $l^{-\gamma}e\cdot\CC_{\nu^*}(Q)e$ for the stream~$\psi^*$. With $l=1$ this shows also that the law of~$\CC_\nu(Q)$ does not depend on the position of~$Q$.

\emph{The mean.} Let $Q$ be centred at the origin. The rotation~$J$ maps $Q$ to itself, and $\psi\circ J$ has the law of~$\psi$, because $\phi$ is radial. If $u$ is a solution for~$\psi$, then $v=u\circ J$ satisfies $\nabla v=J^t(\nabla u)\circ J$. Since $J^t$ commutes with~$J$, the function~$v$ is a solution for~$\psi\circ J$. So the matrix for~$\psi\circ J$ is $J^t\CC_\nu(Q)J$. Its mean is equal to that of~$\CC_\nu(Q)$, and therefore $\E[\CC_\nu(Q)]$ is a symmetric matrix that commutes with~$J$. Such a matrix is a multiple of the identity, and the factor is~$c(\nu)$ by~\eqref{e.c}.
\end{proof}

\subsection{Moments}\label{s.moments.proof}

By the last two lemmas,
\begin{equation}\label{e.c.monotone}
c(t\nu)\leq t\,c(\nu)\qquad\text{and}\qquad t\nu\,c(t\nu)\geq\nu\,c(\nu)\qquad(\nu>0,\ t\geq1)\,.
\end{equation}
Moreover $0<c(\nu)\leq\nf1\nu$. The lower bound holds because the solution with affine boundary values $e\cdot x$ has the mean gradient~$e$, so that $\CC_\nu(Q)\neq0$ by~\eqref{e.response}.

\begin{proof}[Proof of Proposition~\ref{p.moments}]
The second statement follows from the first one and the scaling in Lemma~\ref{l.CC}. We prove the first one. By Jensen's inequality it suffices to consider large exponents. We fix an exponent $q>\nf1{(1-\gamma)}$.

Let $Q=[0,1]^2$, let $X_\nu=|\CC_\nu(Q)|/c(\nu)$, and let $a(\nu)=\E[X_\nu^q]^{\nf1q}$ for $\nu>0$. We have to bound~$a(\nu)$ by a constant that does not depend on~$\nu$. We know that $\E[X_\nu]\leq2$, since the norm of~$\CC_\nu(Q)$ is at most its trace, and that $a(\nu)\leq(\nu\,c(\nu))^{-1}<\infty$.

\emph{Subdivision.} Let $N$ be a power of three, which will be chosen last. We divide~$Q$ into $N^2$ mesh squares~$S$ of side~$\nf1N$. By Lemma~\ref{l.unconstrained}, $|\CC_\nu(Q)|\leq N^{-2}\sum_S|\CC_\nu(S)|$. Let $\nu'=N^\gamma\nu$. By Lemma~\ref{l.CC} each variable $X_S=|\CC_\nu(S)|/(N^\gamma c(\nu'))$ has the law of~$X_{\nu'}$. Since $c(\nu')\leq N^\gamma c(\nu)$ by~\eqref{e.c.monotone},
\begin{equation}\label{e.subdivision}
X_\nu\leq N^{2\gamma-2}\sum_SX_S\,.
\end{equation}

\emph{Many large terms.} Let $S_1,\ldots,S_k$ be distinct squares of the subdivision. The variable~$X_{S_i}$ depends only on the increments of~$\psi$ in~$S_i$. By Lemma~\ref{l.product}\ref{i.product.squares}, the product inequality holds with the exponent $C_1k^{1-\xi_0}$. With Markov's inequality we obtain for $\tau\geq2$
\begin{equation*}
\P\bigl[X_{S_i}>\tau\text{ for all }i\leq k\bigr]\leq\prod_{i=1}^k\P[X_{S_i}>\tau]^{\nf1{(C_1k^{1-\xi_0})}}\leq\Bigl(\frac2\tau\Bigr)^{\nf{k^{\xi_0}}{C_1}}\,.
\end{equation*}
We fix~$k$ so large that $k^{\xi_0}\geq2qC_1$. This choice does not depend on~$N$. Let $N^2\geq k$, and let $X^{(k)}$ be the $k$-th largest of the variables~$X_S$. There are at most~$N^{2k}$ choices of $k$ squares, and so $\P[X^{(k)}>\tau]\leq N^{2k}(\nf2\tau)^{2q}$ for $\tau\geq2$. Hence
\begin{equation*}
\E\bigl[(X^{(k)})^q\bigr]\leq2^q+N^{2k}\int_2^\infty q\,\tau^{q-1}\Bigl(\frac2\tau\Bigr)^{2q}d\tau=2^q\bigl(1+N^{2k}\bigr)\,.
\end{equation*}

\emph{A few large terms.} The sum in~\eqref{e.subdivision} is at most $k\max_SX_S+N^2X^{(k)}$, and $\E[(\max_SX_S)^q]\leq N^2\,\E[X_{\nu'}^q]$. Therefore
\begin{equation*}
a(\nu)\leq k\,N^{2\gamma-2+\nf2q}\,a(N^\gamma\nu)+C_{N,q}\,.
\end{equation*}
The exponent of~$N$ is negative by the choice of~$q$. We now fix~$N$ so large that the first factor is at most~$\nf12$.

\emph{Iteration.} Let $i\geq0$ be the smallest integer with $N^{\gamma i}\nu\geq1$. We use the last inequality $i$ times, and then the bound $a(\nu'')\leq(\nu''c(\nu''))^{-1}\leq c(1)^{-1}$ for $\nu''\geq1$, which follows from~\eqref{e.c.monotone}. The result is
\begin{equation*}
a(\nu)\leq2\,C_{N,q}+c(1)^{-1}\,.
\end{equation*}
The numbers $k$, $N$ and the constants depend only on~$q$ and on the law of~$\psi$.
\end{proof}

\begin{lemma}[One constant for all squares]\label{l.one.constant}
Let $\eps>0$ and $0<q<\infty$. There is $C<\infty$ such that, for every $\nu>0$, the smallest number~$A$ with
\begin{equation*}
|\CC_\nu(S)|\leq A\,l^{-\gamma-\eps}\,c(\nu l^{-\gamma})\qquad\text{for all }S\in\mathcal D_j(Q)\,,\ l=3^{-j}\,,\ j\geq0\,,
\end{equation*}
satisfies $\E[A^q]\leq C$.
\end{lemma}

\begin{proof}
By Jensen's inequality we may assume that $q\eps>2$. The number~$A$ is the supremum of $l^{\gamma+\eps}\,|\CC_\nu(S)|/c(\nu l^{-\gamma})$ over all these squares. We bound the power~$A^q$ of the supremum by the sum of the powers and use~\eqref{e.moments.l}. There are $l^{-2}$ squares of side~$l$, and so $\E[A^q]\leq C_q^q\sum_{j\geq0}3^{2j}\,3^{-jq\eps}\leq C$.
\end{proof}

\subsection{From squares to solutions}\label{s.squares.to.solutions}

In this subsection the stream is again an arbitrary continuous function on the closed square. For $g\in L^2(S)$, with values in $\R$ or~$\R^2$, let $\Pi_jg$ be the function which is equal to the mean $(g)_{S'}$ on each $S'\in\mathcal D_j(S)$. If $u$ is a solution of $\cL_\nu u=0$ in~$S$, then \eqref{e.response} in the squares~$S'$ gives
\begin{equation}\label{e.means}
\avint_S|\Pi_j\nabla u|^2\leq\max_{S'\in\mathcal D_j(S)}|\CC_\nu(S')|\ \,\nu\avint_S|\nabla u|^2\,.
\end{equation}
So the coarse-grained inverse controls the means of~$\nabla u$ on all scales. The next lemma says that these means control~$u$. For $0<s<1$ we use the norm $\|g\|_{H^s(S)}^2=\|g\|_{L^2(S)}^2+\int_S\int_S|g(x)-g(y)|^2|x-y|^{-2-2s}\,dx\,dy$, and $H^0(S)=L^2(S)$.

\begin{lemma}[Multiscale Poincar\'e inequality]\label{l.multiscale}
\begin{enumerate}[label=(\roman*)]
\item\label{i.multiscale.Hs} Let $0\leq s<1$, and let $S$ be a square of side one. For every $u\in H^1(S)$,
\begin{equation}\label{e.multiscale.Hs}
\|u-(u)_S\|_{H^s(S)}\leq C_s\sum_{j\geq0}3^{-j(1-s)}\,\|\Pi_j\nabla u\|_{L^2(S)}\,.
\end{equation}
\item\label{i.multiscale.L2} There is an absolute constant~$C$ such that for every square~$S$ of side~$l$
\begin{equation}\label{e.multiscale.L2}
\Bigl(\avint_S|u-(u)_S|^2\Bigr)^{\nf12}\leq C\,l\sum_{j\geq0}3^{-j}\Bigl(\avint_S|\Pi_j\nabla u|^2\Bigr)^{\nf12}\quad\text{if }u\in H^1(S)\,,
\end{equation}
and the same bound holds for $(\avint_S|u|^2)^{\nf12}$ if $u\in H^1_0(S)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By scaling it suffices to consider $S=(0,1)^2$. We pair~$\nabla u$ with the gradient of a suitable function~$\Phi$ and expand this gradient in its means over~$\mathcal D_j(S)$. For $k\in\N_0^2$ let $c_k(x)=\cos(\pi k_1x_1)\cos(\pi k_2x_2)$, and write $u-(u)_S=\sum_{k\neq0}b_kc_k$. Since the even extension of~$u$ is a $2$-periodic function in~$H^1_{\mathrm{loc}}(\R^2)$, the series may be differentiated term by term. Let
\begin{equation*}
\Phi=\sum_{k\neq0}\pi^{-2}|k|^{2s-2}\,b_kc_k\,,\qquad g=\nabla\Phi\,,\qquad n_s^2=\sum_{k\neq0}|k|^{2s}\,b_k^2\,\|c_k\|_{L^2(S)}^2\,.
\end{equation*}
By the orthogonality of the functions $\sin(\pi k_1x_1)\cos(\pi k_2x_2)$, and of the functions with the two variables exchanged,
\begin{equation}\label{e.pairing}
\int_S\nabla u\cdot g=n_s^2\,.
\end{equation}

\emph{The regularity of~$g$.} The two components of~$g$ are trigonometric series, and the sum of the squares of their coefficients with the index~$k$ is $\pi^{-2}|k|^{4s-2}b_k^2$. If we multiply it by $|k|^{2(1-s)}$, we obtain $\pi^{-2}|k|^{2s}b_k^2$. So the $2$-periodic functions that are given by these series have a norm of at most $C_sn_s$ in the periodic space of order $1-s\in(0,1]$. If $s>0$, then
\begin{equation*}
\int_S\int_S\frac{|g(x)-g(y)|^2}{|x-y|^{2+2(1-s)}}\,dx\,dy\leq C_s\,n_s^2\,,
\end{equation*}
since the double integral over $S\times S$ is at most the corresponding one over a period. If $s=0$, then $\|\nabla g\|_{L^2(S)}\leq C\,n_0$. In both cases
\begin{equation}\label{e.g.means}
\|g-\Pi_jg\|_{L^2(S)}\leq C_s\,3^{-j(1-s)}\,n_s\quad(j\geq0)\,,\qquad\|g\|_{L^2(S)}\leq n_s\,.
\end{equation}
For $s=0$ the first bound is Poincar\'e's inequality on the squares of~$\mathcal D_j(S)$. For $s>0$ it follows from the double integral, because $\int_{S'}|g-(g)_{S'}|^2\leq|S'|^{-1}\int_{S'}\int_{S'}|g(x)-g(y)|^2\,dx\,dy$, and $|x-y|\leq2\cdot3^{-j}$ for $x,y\in S'\in\mathcal D_j(S)$.

\emph{The sum over the scales.} We have $g=\Pi_0g+\sum_{j\geq1}(\Pi_jg-\Pi_{j-1}g)$ in $L^2(S)$, and $\Pi_jg-\Pi_{j-1}g$ is constant on each square of~$\mathcal D_j(S)$. By~\eqref{e.pairing} and~\eqref{e.g.means},
\begin{equation*}
n_s^2=\int_S\Pi_0\nabla u\cdot\Pi_0g+\sum_{j\geq1}\int_S\Pi_j\nabla u\cdot(\Pi_jg-\Pi_{j-1}g)\leq C_s\,n_s\sum_{j\geq0}3^{-j(1-s)}\,\|\Pi_j\nabla u\|_{L^2(S)}\,.
\end{equation*}
We divide by~$n_s$. The left side of~\eqref{e.multiscale.Hs} is at most $C_sn_s$, as for~$g$ above. This proves~\ref{i.multiscale.Hs}, and with $s=0$ also~\eqref{e.multiscale.L2}.

If $u\in H^1_0(S)$, then we expand~$u$ in the functions $\sin(\pi k_1x_1)\sin(\pi k_2x_2)$ with $k_1,k_2\geq1$. The odd extension of~$u$ belongs to~$H^1_{\mathrm{loc}}(\R^2)$, and the series may be differentiated term by term. The rest of the proof for $s=0$ does not change.
\end{proof}

\begin{lemma}[From squares to Sobolev norms]\label{l.sobolev}
Let $Q$ be a square of side one, $0\leq\sigma<1$, $0<s<1-\sigma$ and $0\leq M<\infty$, and suppose that $|\CC_\nu(S)|\leq M^2l^{-2\sigma}$ for all $S\in\mathcal D_j(Q)$, $l=3^{-j}$, $j\geq0$. Then every solution $u\in H^1(Q)$ of $\cL_\nu u=0$ satisfies $\|u-(u)_Q\|_{H^s(Q)}\leq C\,M\,\bigl(\nu\int_Q|\nabla u|^2\bigr)^{\nf12}$, where $C$ depends only on $\sigma$ and~$s$.
\end{lemma}

\begin{proof}
By~\eqref{e.means} and the hypothesis, $\|\Pi_j\nabla u\|_{L^2(Q)}\leq M\,3^{j\sigma}\,(\nu\int_Q|\nabla u|^2)^{\nf12}$. We insert this into~\eqref{e.multiscale.Hs}. The sum of $3^{-j(1-s-\sigma)}$ over $j\geq0$ is finite.
\end{proof}

We turn to solutions of $-\cL_\nu u=f$ with a source $f\in L^2(S)$. This means that~\eqref{e.weak} holds with $\int_Sfw$ on the right side. The bound~\eqref{e.response} need not hold for such functions, and the source has to enter on the right side. For a square~$S$ let
\begin{equation}\label{e.BK}
\mathsf B_\nu(S)=\sum_{j\geq0}3^{-j}\max_{S'\in\mathcal D_j(S)}|\CC_\nu(S')|^{\nf12}\,,\qquad\mathsf K_\nu(S)=\sum_{j\geq0}3^{-j}\max_{S'\in\mathcal D_j(S)}\mathsf B_\nu(S')\,.
\end{equation}
The terms with $j=0$ show that $|\CC_\nu(S)|^{\nf12}\leq\mathsf B_\nu(S)\leq\mathsf K_\nu(S)$, and by Lemma~\ref{l.CC} all three numbers are at most $\nf94\,\nu^{-\nf12}$. By Lemma~\ref{l.unconstrained} they are the same for $\psi$ and~$-\psi$.

\begin{lemma}[Solutions with a source]\label{l.source}
There is an absolute constant~$C$ with the following property. Let $S$ be a square of side~$l$, $f\in L^2(S)$, and let $u\in H^1(S)$ satisfy $-\cL_\nu u=f$ in~$S$. Then
\begin{align}
\Bigl|\avint_S\nabla u\Bigr|&\leq C\,|\CC_\nu(S)|^{\nf12}\Bigl(\nu\avint_S|\nabla u|^2\Bigr)^{\nf12}+C\,|\CC_\nu(S)|^{\nf12}\,l\,\mathsf B_\nu(S)\Bigl(\avint_Sf^2\Bigr)^{\nf12}\,,\label{e.source.grad}\\
\Bigl(\avint_S|u-(u)_S|^2\Bigr)^{\nf12}&\leq C\,l\,\mathsf K_\nu(S)\Bigl(\nu\avint_S|\nabla u|^2\Bigr)^{\nf12}+C\,l^2\,\mathsf K_\nu(S)^2\Bigl(\avint_Sf^2\Bigr)^{\nf12}\,.\label{e.source.osc}
\end{align}
There is no condition on the boundary values of~$u$, and the same holds with $-\psi$ in place of~$\psi$.
\end{lemma}

\begin{proof}
We write the mean gradient of~$u$ as a pairing with a dual potential. The potential has a part~$w$ with zero boundary values, and only this part is paired with~$f$. It is small in~$L^2(S)$, since it is itself half of the difference of two solutions.

\emph{The dual potential.} Let $|e|=1$. There are $V\in H^1(S)$ and $w\in H^1_0(S)$ such that
\begin{equation}\label{e.dual}
\begin{aligned}
\avint_S\bigl(\nu\nabla V+\psi J\nabla w\bigr)\cdot\nabla\zeta&=e\cdot\avint_S\nabla\zeta\qquad&&(\zeta\in H^1(S))\,,\\
\avint_S\bigl(\nu\nabla w+\psi J\nabla V\bigr)\cdot\nabla\zeta&=0&&(\zeta\in H^1_0(S))\,.
\end{aligned}
\end{equation}
Indeed, the sum of the two left sides, with the test functions $\zeta_1$ and~$\zeta_2$, is a bounded bilinear form in $(V,w)$ and $(\zeta_1,\zeta_2)$ on $(H^1(S)/\R)\times H^1_0(S)$. It is coercive, because the terms with~$\psi$ cancel if $(\zeta_1,\zeta_2)=(V,w)$. So the Lax--Milgram lemma applies. With these test functions we obtain
\begin{equation*}
\kappa=\nu\avint_S\bigl(|\nabla V|^2+|\nabla w|^2\bigr)=e\cdot\avint_S\nabla V\,.
\end{equation*}
By the second equation, $q=\nu\nabla w+\psi J\nabla V$ is divergence free, and $\avint_S\cE_\nu(V,q)=\kappa$. The value of the pair $(V,q)$ in~\eqref{e.unconstrained} is $2\kappa-\kappa=\kappa$. Therefore $\kappa\leq|\CC_\nu(S)|$.

\emph{The size of~$w$.} For $\zeta\in H^1_0(S)$ the right side of the first equation in~\eqref{e.dual} vanishes. We add and subtract the two equations and see that $V+w$ is a solution for the stream~$\psi$ and $V-w$ is a solution for~$-\psi$. By the first equation with $\zeta=w$ we have $\int_S\nabla V\cdot\nabla w=0$, and so $\nu\avint_S|\nabla(V\pm w)|^2=\kappa$. We apply~\eqref{e.means} to both functions, with the same matrices by Lemma~\ref{l.unconstrained}. Since $\nabla w=\frac12\nabla(V+w)-\frac12\nabla(V-w)$,
\begin{equation*}
\Bigl(\avint_S|\Pi_j\nabla w|^2\Bigr)^{\nf12}\leq\max_{S'\in\mathcal D_j(S)}|\CC_\nu(S')|^{\nf12}\,\kappa^{\nf12}\qquad(j\geq0)\,.
\end{equation*}
By Lemma~\ref{l.multiscale}\ref{i.multiscale.L2} for functions in~$H^1_0(S)$,
\begin{equation}\label{e.dual.size}
\Bigl(\avint_Sw^2\Bigr)^{\nf12}\leq C\,l\,\mathsf B_\nu(S)\,\kappa^{\nf12}\leq C\,l\,\mathsf B_\nu(S)\,|\CC_\nu(S)|^{\nf12}\,.
\end{equation}

\emph{The mean gradient.} We test the first equation in~\eqref{e.dual} with~$u$ and the equation for~$u$ with~$w$. Since $J\nabla w\cdot\nabla u=-J\nabla u\cdot\nabla w$, this gives
\begin{equation*}
e\cdot\avint_S\nabla u=\nu\avint_S\nabla V\cdot\nabla u-\avint_S\psi J\nabla u\cdot\nabla w=\nu\avint_S\nabla(V+w)\cdot\nabla u-\avint_Sfw\,.
\end{equation*}
The first term on the right is at most $\kappa^{\nf12}(\nu\avint_S|\nabla u|^2)^{\nf12}$. With~\eqref{e.dual.size} for the second term we obtain~\eqref{e.source.grad}.

\emph{The function.} We apply~\eqref{e.source.grad} in each square $S'\in\mathcal D_j(S)$, whose side is~$3^{-j}l$, and use that $|\CC_\nu(S')|^{\nf12}\leq\mathsf B_\nu(S')$. By the triangle inequality in $L^2(S)$,
\begin{equation*}
\Bigl(\avint_S|\Pi_j\nabla u|^2\Bigr)^{\nf12}\leq C\max_{S'\in\mathcal D_j(S)}\mathsf B_\nu(S')\Bigl(\nu\avint_S|\nabla u|^2\Bigr)^{\nf12}+C\,3^{-j}l\max_{S'\in\mathcal D_j(S)}\mathsf B_\nu(S')^2\Bigl(\avint_Sf^2\Bigr)^{\nf12}\,.
\end{equation*}
We multiply by $l\,3^{-j}$, sum over~$j$ and use~\eqref{e.multiscale.L2}. Since $\sum_j3^{-2j}\max_{S'}\mathsf B_\nu(S')^2\leq\mathsf K_\nu(S)^2$, this proves~\eqref{e.source.osc}. For the stream~$-\psi$ the proof is the same, with the same numbers $\CC_\nu$, $\mathsf B_\nu$ and~$\mathsf K_\nu$.
\end{proof}
\section{Crossings}\label{s.crossings}

In this section we prove that the crossing probabilities~$p_n$ obey a power law, and that they change little if the heights of the two paths are changed a little. Together with the bound $\alpha<1-\gamma$ of Proposition~\ref{p.D} this gives Theorem~\ref{t.crossings}. The difficulty is that different annuli are not independent, and that all errors have to be small compared with~$p_n$, which is exponentially small in~$n$.

We fix a compact interval $I\subset(0,1)$ and assume that $\gamma\in I$. The constants $C$ and~$c$ in this section are uniform: they depend only on $I$, $\phi$, $\mu$ and the parameters indicated. We may therefore replace the exponent~$\xi_0$ of Lemma~\ref{l.decay} by its minimum over~$I$. Throughout, $\beta=\nf\gamma2$, and the norm of~$C^\beta$ is the sum of the supremum and of the H\"older seminorm~$[\,\cdot\,]_{C^\beta}$. The constants of Lemma~\ref{l.tails} are uniform also with this choice of~$\beta$. To see this, we cover~$I$ by finitely many intervals~$I'$ with $\max I'<2\min I'$ and use on~$I'$ the fixed exponent $\nf12\max I'\geq\beta$.

\subsection{The statement and the plan}\label{s.crossing.plan}

For $0<r<R$ let $K(r,R)=\{r\leq|x|\leq R\}$. A \emph{path} is a continuous map from a compact interval to the plane, and we use the same letter for its image. A path \emph{crosses} the annulus $\{r\leq|x-z|\leq R\}$ if it lies in this annulus and has one end point on each of the two boundary circles. For $b\in\R$ let $\mathcal A_z(r,R;b)$ be the event that two paths cross this annulus, one in $\{\psi-\psi(z)>b\}$ and one in $\{\psi-\psi(z)<-b\}$. If $b<0$, then these two sets overlap, and the paths may meet. Let
\begin{equation*}
p_n(b)=\P\bigl[\mathcal A_0(1,3^n;b)\bigr]\quad(n\geq1)\,,\qquad p_0(b)=1\,,\qquad p_n=p_n(0)\,.
\end{equation*}
The event $\mathcal A_z(r,R;b)$ is measurable with respect to $\mathcal G_z(\{r\leq|x-z|\leq R\})$. If a path crosses an annulus, then a part of it crosses every smaller concentric annulus. So $\mathcal A_z(r,R;b)$ decreases if the annulus or~$b$ increases, and in particular $p_{n+1}\leq p_n$. The increments of~$\psi$ are stationary, and $\psi(r\,\cdot)$ has the law of~$r^\gamma\psi$ for triadic~$r$. Hence
\begin{equation}\label{e.p.scaling}
\P\bigl[\mathcal A_z(r,3^nr;b)\bigr]=p_n(r^{-\gamma}b)\qquad(z\in\R^2\,,\ r\in3^\Z)\,.
\end{equation}

\begin{proposition}[Crossing probabilities]\label{p.quasi}
There are $\alpha>0$, $b_0>0$ and $C<\infty$ such that the following holds for all $m,n\geq1$.
\begin{enumerate}[label=(\roman*)]
\item\label{i.quasi} $C^{-1}p_mp_n\leq p_{m+n}\leq C\,p_mp_n$, and $C^{-1}3^{-\alpha n}\leq p_n\leq C\,3^{-\alpha n}$. The exponent $\alpha=\alpha(\gamma)$ is a continuous function of~$\gamma$.
\item\label{i.relaxed} $p_n(-b)-p_n(b)\leq C\,b\,p_n$ for $0\leq b\leq b_0$, and $p_n(-b)\leq C\,(1+b)^C\,p_n$ for all $b\geq0$.
\end{enumerate}
\end{proposition}

As always in this section, $b_0$ and~$C$ are uniform for $\gamma\in I$. The bounds in~\ref{i.relaxed} are relative to~$p_n$. Heights are measured there in units of the typical oscillation of the stream at the inner circle.

The proof follows the plan of Section~\ref{s.strategy.noise}. We begin with the statement that long excursions are deep (Proposition~\ref{p.depth}). Together with a bound for the densities of thresholds (Lemma~\ref{l.threshold}) it implies that the end of a crossing can be moved to one of finitely many points at which the stream is not small (Lemma~\ref{l.list}), and there a new curve can be attached to it.

Then we compare distant annuli with independent ones (Lemma~\ref{l.comparison}). A bound for the correlation gives the probability of two crossings only up to an additive error. To compare rare events we remove from each annulus one layer after the other, at the end which faces the other annulus. Conditioning on a crossing changes the law of what the $i$-th layer contributes by at most the factor $p_{m-i-1}/p_m$. If this ratio is at most $e^{A(1+i)}$, then the decay of correlations compensates it.

To extend a crossing, or to join two of them, we add to the stream a smooth function which is positive along one curve and negative along another one. This is a shift of the noise, and its cost is computed in Lemma~\ref{l.relative}. For an extension we need to know the field near the end of the crossing, conditionally on the crossing, and we obtain this from the comparison, which itself requires a bound for the ratio. The choice of the indices~$m$ in Section~\ref{s.strategy.noise} avoids this circularity (Proposition~\ref{p.ratio}).

\subsection{Long excursions are deep}\label{s.depth}

\begin{proposition}[Long excursions are deep]\label{p.depth}
Let $B$ be a closed rectangle, disk or circular annulus, and let $d>0$ and $N<\infty$. There is $C<\infty$ such that for every $\delta\in(0,1)$ the following holds with probability at least $1-C\delta^N$. For every $b\in\R$, every connected component of $\{x\in B:\psi(x)>b\}$ and of $\{x\in B:\psi(x)<b\}$ whose diameter is at least~$d$ contains a point with $|\psi-b|>\delta$.
\end{proposition}

The statement concerns all heights at once. For a fixed height, and if $B$ does not contain the origin, we could shift the stream by a constant on~$B$, but the height may be adapted to the stream. The idea is to shift the field independently on $2n$ parallel strips which the component crosses. Suppose that a component stays shallow for two different shifts, at two possibly different heights. If we follow it from the left, then we see in which direction the first of the shifts that differ has changed. If we follow it from the right, then we see the same for the last one. This leaves only about~$M^n$ of $M^{2n}$ possible combinations of shifts.

We first state the count for a deterministic function. Let $B$ be as in the proposition. Components of subsets of~$B$ that are open relative to~$B$ are connected by paths, since $B$ is locally path connected.

\begin{lemma}[Counting shallow shifts]\label{l.shallow}
Let $S_1,\ldots,S_{2n}$ be disjoint open vertical strips, ordered from left to right, and let $u,v\in B$ be a point to the left and a point to the right of all of them. Let $f_i:B\to[0,1]$ be continuous functions such that $f_i$ vanishes outside~$S_i$ and equals one on $\ell_i\cap B$, where $\ell_i\subset S_i$ is a vertical line. Let $\theta>0$ and $g\in C(B)$. We call $t\in\R^{2n}$ \emph{shallow} if there is a height $b\in\R$ such that $u$ and~$v$ lie in the same component~$G$ of $\{x\in B:g_t(x)>b\}$ and
\begin{equation}\label{e.shallow}
g_t\leq b+\theta\quad\text{on }G\cap(S_1\cup\cdots\cup S_{2n})\,,\qquad\text{where}\quad g_t=g+\sum_{i=1}^{2n}t_if_i\,.
\end{equation}
Let $\Lambda_1,\ldots,\Lambda_{2n}$ be sets of at most $M$ real numbers with mutual distances at least~$2\theta$. Then at most $2M^n$ points of $\Lambda_1\times\cdots\times\Lambda_{2n}$ are shallow.
\end{lemma}

\begin{proof}
For each shallow point of the product we choose one height~$b$ as in the definition. Let $t\neq t'$ be two of these points, let $b\leq b'$ be their heights, and let $G$ and~$G'$ be the components.

\emph{From the left.} Let $i$ be the first index with $t_i\neq t'_i$. We claim that $t_i<t'_i$. If not, then $t_i\geq t'_i+2\theta$. Follow a path in~$G'$ from~$u$ to~$v$ up to the first point~$x$ on~$\ell_i$ (Figure~\ref{f.strips}). This part of the path meets only the strips $S_1,\ldots,S_i$, and there $g_t-g_{t'}=(t_i-t'_i)f_i\geq0$. So $g_t\geq g_{t'}>b'\geq b$ on this part, and since it starts at $u\in G$, it is contained in~$G$. In particular $x\in G\cap S_i$. But $g_t(x)=g_{t'}(x)+t_i-t'_i>b+2\theta$, which contradicts~\eqref{e.shallow}.

\emph{From the right.} In the same way, following a path from~$v$ to~$u$, we see that $t_j<t'_j$ for the last index~$j$ with $t_j\neq t'_j$.

\emph{The count.} If the two heights were equal, then we could exchange $t$ and~$t'$, and we would obtain a contradiction. So the chosen heights are different, and we list the shallow points in the order of increasing heights. Consider the vectors $(t_1,\ldots,t_n)$ and $(t_{2n},t_{2n-1},\ldots,t_{n+1})$, each in the lexicographic order. By the first two steps both are nondecreasing along the list, and from one point of the list to the next one at least one of them changes. Each of them takes at most $M^n$ values and therefore changes at most $M^n-1$ times. So the list has at most $2M^n-1$ points.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \i in {0,2,4} \fill[gray!22] (2.4+1.2*\i,-1.75) rectangle (3.6+1.2*\i,1.75);
\foreach \i in {1,3,5} \fill[gray!10] (2.4+1.2*\i,-1.75) rectangle (3.6+1.2*\i,1.75);
\fill[blue!14] plot[smooth cycle,tension=0.6] coordinates {(0.2,0.1)(0.9,0.75)(2.1,0.55)(3.1,1.15)(4.2,1.35)(5.3,0.95)(6.1,0.2)(7.1,0.15)(8.0,0.85)(9.2,1.1)(10.3,0.6)(11.5,0.75)(11.9,0.1)(11.2,-0.35)(10.1,-0.2)(9.1,0.25)(8.2,-0.05)(7.6,-0.95)(6.3,-1.25)(5.2,-0.75)(4.9,0.1)(4.0,0.5)(3.2,0.2)(2.5,-0.75)(1.3,-0.6)};
\draw[blue!45!black] plot[smooth cycle,tension=0.6] coordinates {(0.2,0.1)(0.9,0.75)(2.1,0.55)(3.1,1.15)(4.2,1.35)(5.3,0.95)(6.1,0.2)(7.1,0.15)(8.0,0.85)(9.2,1.1)(10.3,0.6)(11.5,0.75)(11.9,0.1)(11.2,-0.35)(10.1,-0.2)(9.1,0.25)(8.2,-0.05)(7.6,-0.95)(6.3,-1.25)(5.2,-0.75)(4.9,0.1)(4.0,0.5)(3.2,0.2)(2.5,-0.75)(1.3,-0.6)};
\draw[densely dashed] (5.4,-1.75) -- (5.4,1.75) node[above] {$\ell_i$};
\draw[very thick,blue!55!black] plot[smooth,tension=0.7] coordinates {(0.8,0.1)(1.8,0.05)(2.7,0.35)(3.5,0.85)(4.5,0.85)(5.4,0.12)};
\draw[thick,blue!55!black,densely dotted] plot[smooth,tension=0.7] coordinates {(5.4,0.12)(6.0,-0.45)(7.0,-0.4)(7.8,0.2)(8.8,0.68)(9.9,0.25)(11.3,0.2)};
\fill (0.8,0.1) circle (1.6pt) node[below] {$u$}; \fill (11.3,0.2) circle (1.6pt) node[below] {$v$};
\fill (5.4,0.12) circle (1.6pt) node[right] {$x$};
\node[blue!45!black] at (1.55,-0.95) {$G'$};
\node at (3.0,-2.05) {$S_1$}; \node at (4.2,-2.05) {$\cdots$}; \node at (5.4,-2.05) {$S_i$}; \node at (7.2,-2.05) {$\cdots$}; \node at (9.0,-2.05) {$S_{2n}$};
\end{tikzpicture}
\caption{The proof of Lemma~\ref{l.shallow}. The component~$G'$ belongs to the shift~$t'$, and the two shifts agree on the strips to the left of~$S_i$. If $t_i>t_i'$, then the solid part of the path lies also in the component~$G$ that belongs to~$t$, and at the point~$x$ this component is too deep.}\label{f.strips}
\end{figure}

\begin{proof}[Proof of Proposition~\ref{p.depth}]
\emph{Plan.} We show that a long shallow component contains two points between which the assumptions of Lemma~\ref{l.shallow} hold, at one of countably many depths~$\theta$ and with $u,v$ from a finite list. The normal coordinates in the directions~$f_i$ then have to belong to a small set.

We may assume that $N\geq1$. Since $-\psi$ has the law of~$\psi$, it suffices to consider the components of $\{\psi>b\}$. Since the statement concerns all heights, it does not change if we add a constant to the stream, and we prove it for~$\widetilde\psi$ instead of~$\psi$. We may also assume that $\delta\leq\delta_0$, where $\delta_0\in(0,\nf12)$ is a small constant that depends on $B$, $d$ and~$N$. For larger~$\delta$ the statement is trivial if $C\geq\delta_0^{-N}$. Let $\eps=\nf1{16}$ and
\begin{equation*}
\theta_k=\delta^{2^k}\qquad(k=0,1,2,\ldots)\,,\qquad\text{so that }\ \theta_{k+1}=\theta_k^2\,.
\end{equation*}
Suppose that $G$ is a component of $\{x\in B:\widetilde\psi(x)>b\}$ with $\diam G\geq d$ and with $\widetilde\psi\leq b+\delta$ on~$G$. The projection of~$G$ to one of the two coordinate axes contains a closed interval~$J$ of length~$\nf d2$. We assume that this is the first axis; the other case is the same.

\emph{Two points.} We claim that for some $k\geq0$, with $\theta=\theta_k$, there are points $u,v\in G$ such that
\begin{equation}\label{e.two.points}
v_1-u_1\geq4\theta^\eps\,,\quad\min\bigl(\widetilde\psi(u),\widetilde\psi(v)\bigr)>b+\theta^2\,,\quad\widetilde\psi(x)\leq b+\theta\ \text{ for all }x\in G\text{ with }u_1\leq x_1\leq v_1\,.
\end{equation}
Suppose that this is false. We construct sets $J=R_0\supset R_1\supset\cdots$ such that $R_k$ is a union of at most $2^k$ closed intervals and $\widetilde\psi\leq b+\theta_k$ at all points of~$G$ whose first coordinate belongs to~$R_k$. For $k=0$ this holds by assumption. Let $R_k$ be given, and consider one of its intervals. Since \eqref{e.two.points} is false, the first coordinates in this interval of the points $x\in G$ with $\widetilde\psi(x)>b+\theta_k^2$ have mutual distances less than~$4\theta_k^\eps$. We remove from the interval an open interval of length $5\theta_k^\eps$ that contains all of them. This leaves at most two closed intervals, on which the bound with $\theta_{k+1}=\theta_k^2$ holds. The total length which is removed in all steps is at most
\begin{equation*}
5\sum_{k\geq0}2^k\,\delta^{\eps2^k}<\frac d2\,,
\end{equation*}
if $\delta_0$ is small. So there is a number $s\in J$ that belongs to all sets~$R_k$. It is the first coordinate of a point $x\in G$, and $\widetilde\psi(x)\leq b+\theta_k$ for all~$k$. Hence $\widetilde\psi(x)\leq b$, which is false for points of~$G$.

\emph{A finite list.} Let $q$ be an integer with $q\beta\geq4$. For each~$k$ we fix a finite set $\mathcal N_k\subset B$ with at most $C\theta_k^{-2q}$ points such that every point of~$B$ is within the distance~$\theta_k^q$ of~$\mathcal N_k$. Suppose that $[\psi]_{C^\beta(B)}\leq\delta^{-1}$. We replace the points in~\eqref{e.two.points} by points $u,v\in\mathcal N_k$ at a distance of at most~$\theta^q$ from them. Two points of~$B$ at distance~$s$ can be joined in~$B$ by a path of diameter at most~$Cs$. On such a path from the old point to the new one,
\begin{equation*}
\widetilde\psi>b+\theta^2-\delta^{-1}(C\theta^q)^\beta\geq b+\theta^2-C\,\delta^{-1}\theta^4\geq b\,,
\end{equation*}
because $\theta\leq\delta\leq\delta_0$. So the new points $u$ and~$v$ also belong to~$G$, and $v_1-u_1\geq3\theta^\eps$. In the middle between them we place $2n$ adjacent open vertical strips $S_1,\ldots,S_{2n}$ of width $w=\nf{\theta^\eps}{(2n)}$. Their distance from the lines $\{x_1=u_1\}$ and $\{x_1=v_1\}$ is at least~$\theta^\eps$, and so they lie between the old points. By~\eqref{e.two.points}, the upper bound $\widetilde\psi\leq b+\theta$ holds on $G\cap(S_1\cup\cdots\cup S_{2n})$.

\emph{Independent shifts.} Now $k$ and $u,v\in\mathcal N_k$ with $v_1-u_1\geq3\theta^\eps$ are fixed. Let $f_i$ be the product of $\chi((x_1-s_i)/w)$ and of a smooth cutoff function with compact support that equals one on~$B$, where $s_i$ is the first coordinate of the centre line~$\ell_i$ of~$S_i$, and $\chi\in C_c^\infty((-\nf12,\nf12))$ satisfies $0\leq\chi\leq1=\chi(0)$. The norms of~$f_i$ in $H^1(\R^2)$ and in $H^2(\R^2)$ are at most $Cw^{-\nf12}$ and $Cw^{-\nf32}$. By interpolation, $\|f_i\|_{H^{1+\gamma}}\leq C\,w^{-\nf12-\gamma}$. The supports are disjoint. By Lemma~\ref{l.shift}\ref{i.shift.split}, $\widetilde\psi$ has the law of
\begin{equation*}
\psi'+\sum_{i=1}^{2n}t_if_i\,,\qquad t_i\sim N(0,\lambda^2)\,,\qquad\lambda=c\,w^{\nf12+\gamma}\geq c_n\,\theta^{\eps(\nf12+\gamma)}\,,
\end{equation*}
where $t_1,\ldots,t_{2n}$ and the continuous field~$\psi'$ are independent. We estimate the probability that $t$ is shallow with $g=\psi'$ on~$B$. We condition on~$\psi'$. The probability that $|t_i|>\lambda\theta^{-\eps}$ for some~$i$ is at most $C_n\exp(-\nf12\theta^{-2\eps})\leq C_n\theta^{\nf n2}$. In the cube $\{|t_i|\leq\lambda\theta^{-\eps}\}$ we integrate over translates of a lattice. By Lemma~\ref{l.shallow}, for every $a\in[0,2\theta)^{2n}$ the cube contains at most $2M^n$ shallow points of the set $a+2\theta\Z^{2n}$, where $M\leq\lambda\theta^{-1-\eps}+1\leq2\lambda\theta^{-1-\eps}$ if $\delta_0$ is small. The density of~$t$ is at most~$\lambda^{-2n}$. So the probability that $t$ is shallow and belongs to the cube is at most
\begin{equation*}
\lambda^{-2n}\,(2\theta)^{2n}\,2M^n\leq C_n\bigl(\theta^{1-\eps}\lambda^{-1}\bigr)^n\leq C_n\,\theta^{n(1-\eps(\nf32+\gamma))}\leq C_n\,\theta^{\nf n2}\,.
\end{equation*}

\emph{Conclusion.} We have shown that a component as above exists only if $[\psi]_{C^\beta(B)}>\delta^{-1}$, or if for some~$k$ and one of the two axes there are $u,v\in\mathcal N_k$ for which the shifts are shallow. By Lemma~\ref{l.tails} and scaling the first probability is at most $C\delta^N$. The second one is at most
\begin{equation*}
C\sum_{k\geq0}\theta_k^{-4q}\,\theta_k^{\nf n2}\leq C\sum_{k\geq0}\delta^{N2^k}\leq C\,\delta^N\,,
\end{equation*}
if we choose $n$ so large that $\nf n2\geq4q+N$. The constants are uniform for $\gamma\in I$, because $q$, $n$ and the constants of Lemmas~\ref{l.tails} and~\ref{l.shift} are.
\end{proof}

\subsection{Access to finitely many points}\label{s.points}

Because of Proposition~\ref{p.depth} the end of a crossing can be moved to one of finitely many points, and there the stream is not close to zero. We test connections by thresholds. Let $K$ be a closed annulus with centre at the origin, let $E$ and~$E'$ be nonempty closed subsets of~$K$, and for $g\in C(K)$ let
\begin{equation*}
T(g;E,E')=\sup\Bigl\{\min_\Gamma g\,:\ \Gamma\text{ is a path in~$K$ from~$E$ to~$E'$}\Bigr\}\,.
\end{equation*}
Then $T(g;E,E')>a$ if and only if there is a path in $K\cap\{g>a\}$ from~$E$ to~$E'$. Moreover, $T(g+a;E,E')=T(g;E,E')+a$, and $T(g;E,E')$ changes by at most~$\sup_K|g-g'|$ if we replace~$g$ by~$g'$.

\begin{lemma}\label{l.threshold}
The random variables $T(\psi;E,E')$ and $T(-\psi;E,E')$ have densities which are bounded by a constant that depends only on~$K$.
\end{lemma}

\begin{proof}
Let $\chi\in C_c^\infty(\R^2\setminus\{0\})$ with $\chi=1$ on~$K$. By Lemma~\ref{l.shift}\ref{i.shift.split} with one function, $\psi$ has the law of $\psi'+c\,t\,\chi$, where $t$ is a standard normal variable, $\psi'$ is independent of~$t$, and $c>0$ depends only on~$\chi$. So $T(\pm\psi;E,E')$ has the law of $T(\pm\psi';E,E')\pm c\,t$, and this sum has a density of at most~$c^{-1}$.
\end{proof}

\begin{lemma}[Access to finitely many points]\label{l.list}
For every $\eta>0$ there are $\kappa\in(0,1)$ and a finite set $Z\subset\partial B_1$ such that the following holds with probability at least $1-\eta$. Let $\sigma\in\{1,-1\}$ and $|a|\leq\kappa$, and let $\Gamma$ be a path in $\{\sigma\psi>a\}$ that crosses $K(\nf13,1)$. Then the connected component of $K(\nf13,1)\cap\{\sigma\psi>a\}$ that contains~$\Gamma$ also contains a point of~$Z$ at which $\sigma\psi>2\kappa$. The same is true with a finite set $Z\subset\partial B_{\nf13}$.
\end{lemma}

\begin{proof}
We write $K=K(\nf13,1)$. A path that crosses~$K$ has diameter at least~$\nf23$. By Proposition~\ref{p.depth} and Lemma~\ref{l.tails} there are $\delta>0$ and $M<\infty$ such that, with probability at least $1-\nf\eta2$, we have $[\psi]_{C^\beta(K)}\leq M$ and all components in~$K$ of the sets $\{\sigma\psi>a\}$, $a\in\R$, whose diameter is at least~$\nf23$ contain a point with $\sigma\psi>a+\delta$. We assume this.

\emph{A finite net.} We choose $s>0$ with $Ms^\beta<\delta$ and a finite set $\mathcal N\subset K$ such that every $x\in K$ can be joined in~$K$ to a point of~$\mathcal N$ by a path of diameter at most~$s$. Let $G$ be a component as above, and let $x\in G$ with $\sigma\psi(x)>a+\delta$. Then $\sigma\psi>a$ on the path from~$x$ to the point of~$\mathcal N$. So $G$ contains a point of~$\mathcal N$.

\emph{A positive margin.} By Lemma~\ref{l.threshold} there is $\kappa>0$ such that, with probability at least $1-\nf\eta2$,
\begin{equation*}
\bigl|T\bigl(\sigma\psi;\{y\},\partial B_\rho\bigr)\bigr|>3\kappa\qquad\text{for all }y\in\mathcal N\,,\ \rho\in\{\nf13,1\}\,,\ \sigma\in\{1,-1\}\,.
\end{equation*}
Let $|a|\leq\kappa$, and let $G$ be the component of $K\cap\{\sigma\psi>a\}$ that contains~$\Gamma$. It contains a point $y\in\mathcal N$ and an end point of~$\Gamma$ on~$\partial B_1$, and it is connected by paths. Hence $T(\sigma\psi;\{y\},\partial B_1)>a\geq-\kappa$, and therefore this threshold is larger than~$3\kappa$. So there is a path in~$K$ from~$y$ to~$\partial B_1$ on which $\sigma\psi>3\kappa>a$. This path belongs to~$G$. Let $Z\subset\partial B_1$ be a finite set such that every point of~$\partial B_1$ can be joined to~$Z$ by an arc of~$\partial B_1$ on which a function with $[\,\cdot\,]_{C^\beta(K)}\leq M$ varies by less than~$\kappa$. We extend the path along this arc, and obtain a point of $G\cap Z$ with $\sigma\psi>2\kappa$. For the inner circle the proof is the same.
\end{proof}

By the event of Lemma~\ref{l.list} we mean the intersection of the two events in its proof, each with probability at least $1-\nf\eta2$. It depends only on~$\psi$ in $K(\nf13,1)$. We shall use it as follows. Let $|a|\leq\kappa$ and $r\leq\nf13$, and let $\Gamma$ be a path in $\{\sigma\psi>a\}$ that crosses the longer annulus $K(r,1)$. A part of~$\Gamma$ crosses $K(\nf13,1)$. Therefore there is another path in $\{\sigma\psi>a\}$ that crosses $K(r,1)$ and ends at a point of~$Z$ with $\sigma\psi>2\kappa$. In the same way the end on the inner circle of a longer annulus can be moved.

\subsection{Rare events in distant annuli}\label{s.rare}

We now compare the joint law of the stream in several distant annuli with the product of its marginal laws, on events of very small probability.

\begin{lemma}[Comparison with a product law]\label{l.comparison}
Let $k\in\N$ and $C_0<\infty$. For $a=1,\ldots,k$ let $\mathcal G_a=\mathcal G_a^0\supset\mathcal G_a^1\supset\cdots$ be closed subspaces of the Gaussian space with $\mathcal G_a^i=\{0\}$ for large~$i$, and let $\mathcal V_a^i=\mathcal G_a^i\ominus\mathcal G_a^{i+1}$. Suppose that for some $g\geq0$
\begin{equation}\label{e.layers}
\bigl|\mathrm{Cov}(\mathcal V_a^i,\mathcal V_{a'}^j)\bigr|_{\mathrm{HS}}\leq C_0\,3^{-\xi_0(g+i+j)}\qquad(a\neq a',\ i,j\geq0)\,.
\end{equation}
Let $\mathcal E_a$ be an event of positive probability that is measurable with respect to~$\mathcal G_a$, and suppose that, given~$\mathcal E_a$, the law of the variables in~$\mathcal V_a^i$ has a density of at most $e^{A(1+i)}$ with respect to their original law, for all $a$, $i$ and some $A\geq1$. Let $\pi$ be the law under which $\mathcal G_1,\ldots,\mathcal G_k$ are independent and each has its original law. There are $c>0$ and $C<\infty$, which depend only on $k$, $C_0$ and~$\xi_0$, such that if $A\,3^{-\xi_0 g}\leq c$, then for every event~$\mathcal T$ that is measurable with respect to $\mathcal G_1,\ldots,\mathcal G_k$
\begin{equation}\label{e.comparison}
C^{-1}\,\pi[\mathcal T\,|\,\mathcal E]^2\ \leq\ \frac{\P[\mathcal E\cap\mathcal T]}{\prod_a\P[\mathcal E_a]}\ \leq\ C\,\pi[\mathcal T\,|\,\mathcal E]^{\nf12}\,,\qquad\mathcal E=\bigcap_a\mathcal E_a\,.
\end{equation}
\end{lemma}

The logarithm of the density of~$\P$ with respect to~$\pi$ is a quadratic form, whose blocks are as small as the correlations in~\eqref{e.layers}. In the block of the layers $i$ and~$j$ the conditioning costs at most the factor $e^{A(2+i+j)}$, and this has to be taken to the small power $3^{-\xi_0(g+i+j)}$. The product of these factors over all blocks is bounded.

\begin{proof}
\emph{The density.} In each~$\mathcal V_a^i$ we choose a finite orthonormal family, and we write~$Y_s$ for the vector of these variables, where $s=(a,i)$ and $|s|=i$. Let $Y$ be the vector of all of them. Under~$\pi$ it is a standard normal vector. Under~$\P$ its covariance matrix is $I+T$, where $T$ is symmetric with blocks~$T_{ss'}$. The blocks with $a=a'$ vanish, and by~\eqref{e.layers} the others satisfy $|T_{ss'}|_{\mathrm{HS}}\leq C_0\tau_{ss'}$ with
\begin{equation*}
\tau_{ss'}=3^{-\xi_0(g+|s|+|s'|)}\,,\qquad\text{and so}\qquad|T|_{\mathrm{HS}}\leq C\,3^{-\xi_0 g}\leq\tfrac12\,,
\end{equation*}
if $c$ is small, because $A\geq1$. The law of~$Y$ under~$\P$ has with respect to its law under~$\pi$ the density
\begin{equation*}
L=\det(I+T)^{-\nf12}\,\exp\Bigl(\tfrac12\,Y\cdot TY-\tfrac12\,TY\cdot(I+T)^{-1}TY\Bigr)\,,
\end{equation*}
since $I-(I+T)^{-1}=T-T(I+T)^{-1}T$. The trace of~$T$ is zero. Hence $|\log\det(I+T)|\leq|T|_{\mathrm{HS}}^2$, and
\begin{equation*}
2\,|\log L|\leq1+|Y\cdot TY|+2\,|TY|^2\,.
\end{equation*}

\emph{Division into blocks.} We write $T_{ss'}=C_0\tau_{ss'}M_{ss'}$ with $|M_{ss'}|_{\mathrm{HS}}\leq1$. By the Cauchy--Schwarz inequality with the weights~$3^{-\xi_0|s'|}$, whose sum over~$s'$ is bounded,
\begin{equation*}
|TY|^2=\sum_s\Bigl|\sum_{s'}T_{ss'}Y_{s'}\Bigr|^2\leq C\sum_{s,s'}3^{\xi_0|s'|}\,|T_{ss'}Y_{s'}|^2\leq C\sum_{s,s'}\tau_{ss'}\,|M_{ss'}Y_{s'}|^2\,,
\end{equation*}
since $3^{\xi_0|s'|}\tau_{ss'}\leq1$. All sums are over pairs $s=(a,i)$ and $s'=(a',i')$ with $a\neq a'$. Therefore
\begin{equation}\label{e.log.density}
2\,|\log L|\leq1+C_1\sum_{s,s'}\tau_{ss'}\,\Phi_{ss'}\,,\qquad\Phi_{ss'}=|Y_s\cdot M_{ss'}Y_{s'}|+|M_{ss'}Y_{s'}|^2\,.
\end{equation}

\emph{One block.} Let $U$ and~$U'$ be independent standard normal vectors, and let $|M|_{\mathrm{HS}}\leq1$. If $\sigma_1,\sigma_2,\ldots$ are the singular values of~$M$, then for $0\leq t\leq\nf14$
\begin{equation*}
\E\,e^{t|MU'|^2}=\prod_i(1-2t\sigma_i^2)^{-\nf12}\leq e^{2t}\,,\qquad\E\,e^{t|U\cdot MU'|}\leq2\,\E\,e^{t^2|MU'|^2/2}\leq C\,.
\end{equation*}
So $\E\exp\bigl((|U\cdot MU'|+|MU'|^2)/8\bigr)\leq C$. Under $\pi[\,\cdot\,|\,\mathcal E]$ the families that belong to different~$a$ are still independent. Therefore the pair $(Y_s,Y_{s'})$ with $a\neq a'$ has under this law a density of at most $e^{A(2+|s|+|s'|)}$ with respect to the standard normal law, and
\begin{equation*}
\E_\pi\bigl[e^{\Phi_{ss'}/8}\,\big|\,\mathcal E\bigr]\leq C\,e^{A(2+|s|+|s'|)}\,.
\end{equation*}

\emph{The product.} Let $\lambda_{ss'}=8C_1\tau_{ss'}$. Then $\sum\lambda_{ss'}\leq C\,3^{-\xi_0 g}\leq1$ if $c$ is small. By H\"older's inequality for the product of the functions $\exp(\lambda_{ss'}\,\Phi_{ss'}/8)$,
\begin{equation*}
\E_\pi\Bigl[\exp\Bigl(C_1\sum_{s,s'}\tau_{ss'}\Phi_{ss'}\Bigr)\,\Big|\,\mathcal E\Bigr]\leq\prod_{s,s'}\Bigl(C\,e^{A(2+|s|+|s'|)}\Bigr)^{\lambda_{ss'}}\leq\exp\bigl(C\,3^{-\xi_0 g}(1+A)\bigr)\leq C\,.
\end{equation*}
Together with~\eqref{e.log.density} we obtain, with a constant that depends only on $k$, $C_0$ and~$\xi_0$,
\begin{equation}\label{e.L.moments}
\E_\pi\bigl[L^2+L^{-2}\,\big|\,\mathcal E\bigr]\leq C\,.
\end{equation}

\emph{All variables.} We let the finite orthonormal families increase to orthonormal bases of the spaces~$\mathcal V_a^i$. The densities~$L$ form a martingale under~$\pi$, and by~\eqref{e.L.moments} with trivial events~$\mathcal E_a$ and $A=1$ it is bounded in~$L^2(\pi)$. Its limit is the density of~$\P$ with respect to~$\pi$ for all the variables. We denote it again by~$L$. It satisfies~\eqref{e.L.moments} by Fatou's lemma.

\emph{Conclusion.} We have $\pi[\mathcal E]=\prod_a\P[\mathcal E_a]$, so the quotient in~\eqref{e.comparison} is $\E_\pi[L\,\indc_{\mathcal T}|\mathcal E]$. By the Cauchy--Schwarz inequality and~\eqref{e.L.moments} it is at most $C\,\pi[\mathcal T|\mathcal E]^{\nf12}$, and
\begin{equation*}
\pi[\mathcal T\,|\,\mathcal E]^2=\E_\pi\bigl[L^{\nf12}\,\indc_{\mathcal T}\,L^{-\nf12}\,\big|\,\mathcal E\bigr]^2\leq\E_\pi\bigl[L\,\indc_{\mathcal T}\,\big|\,\mathcal E\bigr]\;\E_\pi\bigl[L^{-1}\,\big|\,\mathcal E\bigr]\leq C\;\E_\pi\bigl[L\,\indc_{\mathcal T}\,\big|\,\mathcal E\bigr]\,.\qedhere
\end{equation*}
\end{proof}

\emph{How the assumptions are verified.} We use the lemma for sets $K_1,\ldots,K_k$ with $k\leq3$, each of which is an annulus or the complement of a disk, with centre at the origin and with triadic radii. Suppose that $K\subset\overline B_r$ and $K'\subset\R^2\setminus B_R$ are two of them, with $R\geq3^gr$. From~$K$ we remove layers at the outer end, and from~$K'$ at the inner end. This means that we consider the spaces $\mathcal G_0(K\cap\overline B_{3^{-i}r})$ and $\mathcal G_0(K'\setminus B_{3^jR})$. By Lemma~\ref{l.decay}\ref{i.decay.nested} the covariance of these spaces has a Hilbert--Schmidt norm of at most $C\,3^{-\xi_0(g+i+j)}$ if $g\geq3$. The norm does not increase if we pass to subspaces, and so \eqref{e.layers} holds for this pair. If a space is not divided, then we take $\mathcal G^i=\{0\}$ for $i\geq1$, and we also take $\mathcal G^i=\{0\}$ when nothing or only a circle is left of the annulus.

For the density let $\mathcal E'\supset\mathcal E_a$ be an event that is measurable with respect to~$\mathcal G_a^{i+1}$. The variables in~$\mathcal V_a^i$ are independent of~$\mathcal E'$. So for every event~$\mathcal S$ that depends only on them,
\begin{equation}\label{e.density.ratio}
\P[\mathcal S\,|\,\mathcal E_a]\leq\frac{\P[\mathcal S\cap\mathcal E']}{\P[\mathcal E_a]}=\P[\mathcal S]\,\frac{\P[\mathcal E']}{\P[\mathcal E_a]}\,.
\end{equation}
If $\mathcal E_a$ is a crossing event, then we take for~$\mathcal E'$ the crossing of the annulus that is left after $i+1$ layers have been removed, and the whole space if $\mathcal G_a^{i+1}=\{0\}$. By~\eqref{e.density.ratio} the density in the layer~$i$ is at most the ratio of the two crossing probabilities.

\subsection{Shifts along curves}\label{s.curves}

The next lemma is deterministic. It constructs the function that extends or joins crossings. The four end points are given, and their angular order on the two circles is arbitrary. Nevertheless there are disjoint curves which join them in pairs, since there are only two points on each circle: a curve may turn around the annulus, and we only have to lift the angles in the right way.

\begin{lemma}[Shifts along two curves]\label{l.curves}
Let $\rho\in(0,\nf14]$ and $k\geq2$, and let $a_1,\ldots,a_k\geq1$. Let $x_+,x_-\in\partial B_1$ and $y_+,y_-\in\partial B_{3^k}$ with $|x_+-x_-|\geq\rho$ and $|y_+-y_-|\geq3^k\rho$. There are a function $H\in C_c^\infty(\R^2)$ that vanishes on~$\overline B_1$ and outside~$B_{3^k}$, and for each sign $\sigma=\pm1$ a curve $\Gamma_\sigma\subset K(1,3^k)$ from~$x_\sigma$ to~$y_\sigma$ that meets every circle $\partial B_r$, $1\leq r\leq3^k$, exactly once, with the following properties. We have $\sigma H\geq0$ on~$\Gamma_\sigma$, and
\begin{equation}\label{e.H.large}
\sigma H\geq2\,a_j\,3^{\gamma j}\qquad\text{on }\ \bigl(\Gamma_\sigma\cap K(3^{j-1},3^j)\bigr)\setminus\bigl(B_\rho(x_\sigma)\cup B_{3^k\rho}(y_\sigma)\bigr)\,,\quad1\leq j\leq k\,.
\end{equation}
Moreover, with a constant~$C$ that does not depend on~$\rho$, and a constant~$C_\rho$ that depends on~$\rho$,
\begin{equation}\label{e.H.norm}
\|H\|_{\dot H^{1+\gamma}(\R^2)}^2\leq C_\rho\,(a_1^2+a_k^2)+C\sum_{1<j<k}a_j^2\,.
\end{equation}
\end{lemma}

\begin{proof}
\emph{The curves.} We write $e(\vartheta)=(\cos\vartheta,\sin\vartheta)$. Let $x_\sigma=e(\vartheta_\sigma^0)$ and $y_\sigma=3^ke(\vartheta_\sigma^1)$. We can choose the angles in $[0,4\pi)$ such that the differences $\vartheta_-^0-\vartheta_+^0$ and $\vartheta_-^1-\vartheta_+^1$ lie in $(0,2\pi)$. They then lie in $[\rho,2\pi-\rho]$, because the length of an arc is not less than that of the chord. Let $\vartheta_\sigma:[1,3^k]\to[0,4\pi)$ be the smooth function which is equal to $\vartheta_\sigma^0$ for $r\leq\nf54$, to $\vartheta_\sigma^1$ for $r\geq2\cdot3^{k-1}$, and for $2\leq r\leq\nf54\cdot3^{k-1}$ to the angle $0$ if $\sigma=1$ and $\pi$ if $\sigma=-1$. For the remaining~$r$ it interpolates between these values. It is of the form $(1-s)\vartheta+s\vartheta'$, where $s$ is a fixed smooth function of~$r$, or of $3^{1-k}r$, that increases from zero to one, and does not depend on~$\sigma$. The difference $\vartheta_-(r)-\vartheta_+(r)$ is a convex combination of numbers in $[\rho,2\pi-\rho]$, and so it stays in this interval. The curves $\Gamma_\sigma=\{r\,e(\vartheta_\sigma(r)):1\leq r\leq3^k\}$ are disjoint (Figure~\ref{f.gluing}).

\emph{The function.} We construct for each~$j$ and each sign a smooth function $H_{\sigma,j}$ with values in $[0,1]$ and put
\begin{equation*}
H=\sum_{j=1}^k2\,a_j\,3^{\gamma j}\,\bigl(H_{1,j}-H_{-1,j}\bigr)\,.
\end{equation*}
Each $H_{\sigma,j}(x)$ is the product of a cutoff function in~$|x|$ and of a function of the angle between~$x$ and the point $|x|\,e(\vartheta_\sigma(|x|))$ of~$\Gamma_\sigma$. This second function is one in a neighbourhood of zero. It is supported in angles less than~$1$ if $1<j<k$, and in angles less than $\nf\rho3$ if $j\in\{1,k\}$. The radial function is supported in $(\nf14\cdot3^j,\,\nf65\cdot3^j)$ and equal to one on $[3^{j-1},3^j]$, with the following two exceptions. For $j=1$ it vanishes for $|x|\leq1+\nf\rho4$ and is equal to one on $[1+\nf\rho2,3]$. For $j=k$ it vanishes for $|x|\geq3^k(1-\nf\rho4)$ and is equal to one on $[3^{k-1},3^k(1-\nf\rho2)]$. In particular $H$ is smooth and vanishes on~$\overline B_1$ and outside~$B_{3^k}$.

\emph{The signs.} The functions with $1<j<k$ are supported in $\{\nf94<|x|<\nf65\cdot3^{k-1}\}$, where the curves have the angles $0$ and~$\pi$. So the supports of these functions for one sign do not meet the curve of the other sign. The same is true for $j\in\{1,k\}$, because on each circle the two curves are separated by an angle of at least~$\rho$. So on~$\Gamma_\sigma$ only the functions $H_{\sigma,j}$ contribute to~$H$. Hence $\sigma H\geq0$ on~$\Gamma_\sigma$, and $\sigma H\geq2a_j3^{\gamma j}$ on $\Gamma_\sigma\cap K(3^{j-1},3^j)$, except possibly at points with $|x|<1+\nf\rho2$ or $|x|>3^k(1-\nf\rho2)$. On the first set $\vartheta_\sigma(|x|)=\vartheta_\sigma^0$ and $|x-x_\sigma|<\rho$. On the second set $|x-y_\sigma|<3^k\rho$ for the same reason.

\emph{The norm.} The rescaled functions $H_{\sigma,j}(3^j\,\cdot)$ have norms in~$H^2(\R^2)$ which are at most~$C$ for $1<j<k$ and at most~$C_\rho$ for $j\in\{1,k\}$. At most four of the functions~$H_{\sigma,j}$ are different from zero at a given point. So \eqref{e.H.norm} follows from Lemma~\ref{l.shift}\ref{i.shift.sum}.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.92]
\fill[gray!16] (0,0) circle (1.25);
\fill[white] (0,0) circle (0.42);
\foreach \r in {0.42,1.25,2.35,3.2,4.3} \draw[densely dotted] (0,0) circle (\r);
\begin{scope}[transparency group,opacity=0.35]
\draw[blue!55,line width=6pt] plot[domain=1.33:1.5,samples=5] ({150}:\x) -- plot[domain=1.5:2.0,samples=40] ({150*(1-((\x-1.5)/0.5)^2*(3-2*(\x-1.5)/0.5))}:\x) -- (0:2.5);
\draw[blue!55,line width=17pt] (0:2.15) -- (0:3.4);
\draw[blue!55,line width=8pt] (0:3.05) -- plot[domain=3.45:3.95,samples=40] ({-60*((\x-3.45)/0.5)^2*(3-2*(\x-3.45)/0.5)}:\x) -- (-60:4.2);
\end{scope}
\begin{scope}[transparency group,opacity=0.35]
\draw[red!55,line width=6pt] plot[domain=1.33:1.5,samples=5] ({230}:\x) -- plot[domain=1.5:2.0,samples=40] ({230-50*((\x-1.5)/0.5)^2*(3-2*(\x-1.5)/0.5)}:\x) -- (180:2.5);
\draw[red!55,line width=17pt] (180:2.15) -- (180:3.4);
\draw[red!55,line width=8pt] (180:3.05) -- plot[domain=3.45:3.95,samples=40] ({180-75*((\x-3.45)/0.5)^2*(3-2*(\x-3.45)/0.5)}:\x) -- (105:4.2);
\end{scope}
\draw[very thick,blue!60!black] (150:1.25) -- plot[domain=1.5:2.0,samples=40] ({150*(1-((\x-1.5)/0.5)^2*(3-2*(\x-1.5)/0.5))}:\x) -- plot[domain=3.45:3.95,samples=40] ({-60*((\x-3.45)/0.5)^2*(3-2*(\x-3.45)/0.5)}:\x) -- (-60:4.3);
\draw[very thick,red!60!black] (230:1.25) -- plot[domain=1.5:2.0,samples=40] ({230-50*((\x-1.5)/0.5)^2*(3-2*(\x-1.5)/0.5)}:\x) -- plot[domain=3.45:3.95,samples=40] ({180-75*((\x-3.45)/0.5)^2*(3-2*(\x-3.45)/0.5)}:\x) -- (105:4.3);
\draw[thick,blue!60!black,densely dashed] plot[smooth,tension=0.8] coordinates {(75:0.42)(95:0.62)(80:0.82)(110:0.98)(135:1.02)(150:1.25)};
\draw[thick,red!60!black,densely dashed] plot[smooth,tension=0.8] coordinates {(300:0.42)(280:0.62)(250:0.72)(262:0.95)(240:1.05)(230:1.25)};
\fill (150:1.25) circle (1.7pt); \fill (230:1.25) circle (1.7pt); \fill (-60:4.3) circle (1.7pt); \fill (105:4.3) circle (1.7pt);
\node at (163:1.5) {$x_+$}; \node at (244:1.52) {$x_-$}; \node at (-60:4.65) {$y_+$}; \node at (105:4.62) {$y_-$};
\node[blue!60!black] at (14:2.72) {$\Gamma_+$}; \node[red!60!black] at (166:2.72) {$\Gamma_-$};
\end{tikzpicture}
\caption{The curves of Lemma~\ref{l.curves}, not to scale. The dashed paths cross the shaded annulus. In the first and in the last annulus the curves turn, and between them they follow two opposite rays. The function~$H$ is positive in the blue region and negative in the red one, and it vanishes near the four end points.}\label{f.gluing}
\end{figure}

\emph{How the lemma is used.} Since $H(0)=0$, Lemma~\ref{l.shift}\ref{i.shift.H} gives $h\in\mathcal H$ with $\|h\|\leq C\|H\|_{\dot H^{1+\gamma}}$ such that the shift by~$h$ replaces~$\psi$ by $\psi+H$. This shift does not change~$\psi$ where $H$ vanishes. Since the shift changes a Gaussian variable by its covariance with~$W(h)$,
\begin{equation}\label{e.H.orthogonal}
W(h)\ \text{ is orthogonal to }\ \mathcal G_0(\{H=0\})\,.
\end{equation}
Suppose that $|\psi|\leq a_j\,3^{\gamma j}$ on $K(3^{j-1},3^j)$ for all~$j$, and that $\sigma\psi>0$ in the parts of $B_\rho(x_\sigma)$ and $B_{3^k\rho}(y_\sigma)$ which lie in $K(1,3^k)$. Then $\sigma(\psi+H)>0$ on~$\Gamma_\sigma$. We may rescale: the function $r^\gamma H(\cdot/r)$ has the same norm in~$\dot H^{1+\gamma}(\R^2)$ as~$H$, and for triadic~$r$ the field $r^\gamma\psi(\cdot/r)$ has the law of~$\psi$.

\subsection{The ratio of crossing probabilities}\label{s.ratio}

\begin{proposition}\label{p.ratio}
There is $A<\infty$ such that $p_{m-j}\leq e^{A(1+j)}\,p_m$ for all $m\geq1$ and $0\leq j\leq m$.
\end{proposition}

We need two lemmas. The first one controls the size of the stream on many annuli at once. For $j\in\Z$ let
\begin{equation*}
X_j=\bigl\|3^{-\gamma j}\psi(3^j\,\cdot)\bigr\|_{C^\beta(K(\nf13,1))}\,.
\end{equation*}
These variables have the same law, $X_j$ is measurable with respect to $\mathcal G_0(K(3^{j-1},3^j))$, and
\begin{equation}\label{e.X}
|\psi(x)|\leq3^{\gamma j}X_j\,,\qquad|\psi(x)-\psi(y)|\leq3^{\gamma j}X_j\,\bigl(3^{-j}|x-y|\bigr)^\beta\qquad\text{for }x,y\in K(3^{j-1},3^j)\,.
\end{equation}
Almost surely $X_j>0$, and the integers $\lceil X_j\rceil$ are positive.

\begin{lemma}\label{l.norms}
There are $c>0$ and $C<\infty$ such that $\P\bigl[\sum_{j\in J}\lceil X_j\rceil^2>C\,|J|+v\bigr]\leq e^{-cv}$ for every finite set $J\subset\Z$ and all $v\geq0$. For every $V\geq0$ there are at most $e^V$ families $(a_j)_{j\in J}$ of positive integers with $\sum_{j\in J}a_j^2\leq V$.
\end{lemma}

\begin{proof}
Let $q=q(1)$ be the exponent of Lemma~\ref{l.product}\ref{i.product.annuli} for annuli $K(3^{j-1},3^j)$. By Lemma~\ref{l.tails} and since $\lceil X_j\rceil^2\leq2X_j^2+2$, there is $c>0$ with $\E\exp(cq\lceil X_j\rceil^2)\leq C'$. Hence $\E\exp\bigl(c\sum_{j\in J}\lceil X_j\rceil^2\bigr)\leq(C')^{|J|}$, and the first statement follows from Markov's inequality, with $C=c^{-1}\log C'$. The number of families is at most
\begin{equation*}
\sum_{(a_j)}\exp\Bigl(V-\sum_{j\in J}a_j^2\Bigr)=e^V\Bigl(\sum_{a\geq1}e^{-a^2}\Bigr)^{|J|}\leq e^V\,.\qedhere
\end{equation*}
\end{proof}

In the second lemma and in the proof of Proposition~\ref{p.ratio} we use the event $\mathcal A_0(3^{-m},1;0)$, whose probability is~$p_m$ by~\eqref{e.p.scaling}. The lemma says that near the outer end of a crossing the field is not very different from what it is without conditioning.

\begin{lemma}[The field near the end of a crossing]\label{l.end}
Let $A\geq1$ and $m\geq1$ be such that
\begin{equation}\label{e.ratio.m}
p_{m-j}\leq e^{A(1+j)}\,p_m\qquad(0\leq j\leq m)\,.
\end{equation}
There is $C_A<\infty$, which depends on~$A$ but not on~$m$, such that for every event~$\mathcal B$ which is measurable with respect to $\mathcal G_0(\{|x|\geq\nf13\})$
\begin{equation}\label{e.end}
\P\bigl[\mathcal B\,\big|\,\mathcal A_0(3^{-m},1;0)\bigr]\leq C_A\,\P[\mathcal B]^{\nf12}\,.
\end{equation}
\end{lemma}

\begin{proof}
Let $s\geq4$ be an integer. First let $m>s$. We compare the crossing of the shorter annulus $K_1=K(3^{-m},3^{-s})$, which has probability~$p_{m-s}$, with the field in $K_2=\{|x|\geq\nf13\}$. We use Lemma~\ref{l.comparison} with $k=2$. From~$K_1$ we remove layers at the outer end, and $\mathcal G_0(K_2)$ is not divided and carries no condition. By~\eqref{e.density.ratio} the density in the layer~$i$, for $0\leq i<m-s$, is at most
\begin{equation*}
\frac{p_{m-s-i-1}}{p_{m-s}}\leq\frac{p_{m-s-i-1}}{p_m}\leq e^{A(s+i+2)}\leq e^{A(s+2)(1+i)}\,.
\end{equation*}
The separation is $g=s-1$. We choose $s$, depending on~$A$, such that $A(s+2)\,3^{-\xi_0(s-1)}\leq c$ with the constant~$c$ of the lemma. Under the product law, $\mathcal B$ is independent of the crossing. By~\eqref{e.comparison} and~\eqref{e.ratio.m},
\begin{equation*}
\P\bigl[\mathcal B\cap\mathcal A_0(3^{-m},1;0)\bigr]\leq\P\bigl[\mathcal B\cap\mathcal A_0(3^{-m},3^{-s};0)\bigr]\leq C\,p_{m-s}\,\P[\mathcal B]^{\nf12}\leq C\,e^{A(1+s)}\,p_m\,\P[\mathcal B]^{\nf12}\,.
\end{equation*}
If $m\leq s$, then~\eqref{e.ratio.m} with $j=m$ gives $p_m\geq e^{-A(1+s)}$, and \eqref{e.end} holds because the left side is at most $\P[\mathcal B]/p_m$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.ratio}]
We follow the plan of Section~\ref{s.strategy.noise}. The first two steps give lower bounds by shifts along curves, and the last step combines them.

\emph{A first lower bound.} We show that $p_m\geq e^{-C_1m}$ for $m\geq1$. By Lemma~\ref{l.norms} there is a constant~$C$ such that $\sum_{j=1}^m\lceil X_j\rceil^2\leq Cm$ with probability at least~$\nf12$, and there are at most~$e^{Cm}$ possible values of the family $(\lceil X_j\rceil)_{1\leq j\leq m}$ on this event. So there are integers $a_1,\ldots,a_m\geq1$ with $\sum_ja_j^2\leq Cm$ such that the event
\begin{equation*}
\mathcal B=\bigl\{\lceil X_j\rceil=a_j\text{ for }1\leq j\leq m\bigr\}\qquad\text{satisfies}\qquad\P[\mathcal B]\geq\tfrac12\,e^{-Cm}\,.
\end{equation*}
We apply Lemma~\ref{l.curves} with $k=m+2$, $\rho=\nf14$, with the numbers $1,a_1,\ldots,a_m,1$, and with end points on two opposite rays, and we rescale by the factor~$\nf13$. This gives $H'(x)=3^{-\gamma}H(3x)$ with $\|H'\|_{\dot H^{1+\gamma}}^2\leq Cm$ and two curves $\nf13\Gamma_\sigma$, whose parts in $K(1,3^m)$ cross this annulus. By~\eqref{e.H.large}, $\sigma H'\geq2\,a_j\,3^{\gamma j}$ on their parts in $K(3^{j-1},3^j)$, for $1\leq j\leq m$. The disks that are excluded in~\eqref{e.H.large} do not meet the curves in this region. So on~$\mathcal B$ we have $\sigma(\psi+H')>0$ on the parts of these curves in $K(1,3^m)$. Thus the shift that adds~$H'$ maps~$\mathcal B$ into $\mathcal A_0(1,3^m;0)$. By Lemma~\ref{l.relative}, where $\mathcal E$ is the whole space, $p_m\geq e^{-Cm}\,\P[\mathcal B]^2\geq e^{-C_1m}$.

\emph{The extension of a crossing.} Let $A\geq1$, and let $m\geq1$ be an index such that
\begin{equation}\label{e.maximal.index}
p_{m-j}\leq e^{Aj}\,p_m\qquad(0\leq j\leq m)\,.
\end{equation}
We claim that there are $C_2$, which does not depend on~$A$, and $C_A$, which depends on~$A$, with
\begin{equation}\label{e.extension}
p_{m+k}\geq e^{-C_A-C_2k}\,p_m\qquad(k\geq1)\,.
\end{equation}
The assumption of Lemma~\ref{l.end} is satisfied. We apply~\eqref{e.end} to the complements of three events which depend only on the field in $\{|x|\geq\nf13\}$. The first one is the event of Lemma~\ref{l.list} for the outer circle, with a small number~$\eta$. This determines $\kappa$ and~$Z$. The second one is $X_1\leq M$. The third one is
\begin{equation}\label{e.long.list}
\sum_{j=2}^k\lceil X_j\rceil^2\leq V+C_3k\,,
\end{equation}
where $C_3$ is the constant of Lemma~\ref{l.norms}. We choose $\eta$, $M$ and~$V$, depending only on~$A$, such that each of the three events fails with probability at most $\nf16$ conditionally on $\mathcal A_0(3^{-m},1;0)$. So the four events occur together with probability at least~$\nf12\,p_m$. On their intersection there are points $x_+,x_-\in Z$ such that
\begin{equation}\label{e.end.points}
\text{for $\sigma=\pm1$ a path in $\{\sigma\psi>0\}$ crosses $K(3^{-m},1)$ and ends at~$x_\sigma$, and }\sigma\psi(x_\sigma)>2\kappa\,.
\end{equation}
By Lemma~\ref{l.norms} the number of possible choices of the two points and of the integers in~\eqref{e.long.list} is at most $C_Ae^{V+C_3k}$. So there are $x_+,x_-\in Z$ and integers $a_2,\ldots,a_k\geq1$ with $\sum a_j^2\leq V+C_3k$ such that the event
\begin{equation*}
\mathcal B=\bigl\{\text{\eqref{e.end.points} holds, }X_1\leq M,\ \lceil X_j\rceil=a_j\text{ for }2\leq j\leq k\bigr\}\quad\text{satisfies}\quad\P[\mathcal B]\geq e^{-C_A-C_3k}\,p_m\,.
\end{equation*}
We choose $\rho\in(0,\nf14]$ with $3M\rho^\beta\leq\kappa$. By~\eqref{e.X} for $j=1$, on~$\mathcal B$ we have $\sigma\psi>\kappa$ in $B_\rho(x_\sigma)\cap K(1,3)$, and
\begin{equation*}
4\kappa<\psi(x_+)-\psi(x_-)\leq3M\,|x_+-x_-|^\beta\,,\qquad\text{so that}\qquad|x_+-x_-|>\rho\,.
\end{equation*}
We apply Lemma~\ref{l.curves} with $k+1$ in place of~$k$, with the numbers $\lceil M\rceil,a_2,\ldots,a_k,1$, with the points $x_\pm$, and with two opposite points $y_\pm\in\partial B_{3^{k+1}}$. By~\eqref{e.H.norm},
\begin{equation*}
\|H\|_{\dot H^{1+\gamma}}^2\leq C_\rho\bigl(\lceil M\rceil^2+1\bigr)+C\sum_{j=2}^ka_j^2\leq C_A+C\,k\,.
\end{equation*}
The last annulus $K(3^k,3^{k+1})$ is not needed, and the disks around~$y_\pm$ do not meet~$K(1,3^k)$. So on~$\mathcal B$ we have $\sigma(\psi+H)>0$ on $\Gamma_\sigma\cap K(1,3^k)$. Since $H$ vanishes on~$\overline B_1$, the paths in~\eqref{e.end.points} are not affected. Together with a part of~$\Gamma_\sigma$ they cross $K(3^{-m},3^k)$. So the shift that adds~$H$ maps $\mathcal B\subset\mathcal A_0(3^{-m},1;0)$ into $\mathcal A_0(3^{-m},3^k;0)$, which has probability~$p_{m+k}$. The event $\mathcal A_0(3^{-m},1;0)$ depends only on $\mathcal G_0(\overline B_1)$. By~\eqref{e.H.orthogonal} and Lemma~\ref{l.relative},
\begin{equation*}
p_{m+k}\geq e^{-C\|H\|^2_{\dot H^{1+\gamma}}}\,\frac{\P[\mathcal B]^2}{p_m}\geq e^{-C_A-Ck}\,p_m\,.
\end{equation*}
The constants in front of~$k$ come from Lemma~\ref{l.norms} and from the sum over $1<j<k+1$ in~\eqref{e.H.norm}, and they do not depend on~$A$. This proves~\eqref{e.extension}.

\emph{All indices.} Now we fix $A=1+\max(C_1,C_2)$. We call $m\geq1$ \emph{maximal} if $e^{Aj}p_j\leq e^{Am}p_m$ for all $0\leq j\leq m$. This is~\eqref{e.maximal.index}. The index~$1$ is maximal, since $e^Ap_1\geq e^{A-C_1}\geq1=p_0$. Let $m$ be maximal, and let $k>C_A$ be a fixed integer. By~\eqref{e.extension},
\begin{equation*}
e^{A(m+k)}\,p_{m+k}\geq e^{(A-C_2)k-C_A}\,e^{Am}\,p_m>e^{Am}\,p_m\,.
\end{equation*}
So the largest one of the numbers $e^{Aj}p_j$, $0\leq j\leq m+k$, is attained at some $j\in(m,m+k]$, and this~$j$ is maximal. Hence for every $m\geq1$ there is a maximal index $m'$ with $m\leq m'\leq m+k$. For $0\leq j\leq m$ we obtain
\begin{equation*}
p_{m-j}\leq e^{A(m'-m+j)}\,p_{m'}\leq e^{Ak+Aj}\,p_m\,,
\end{equation*}
because $p_{m'}\leq p_m$. This is the assertion with $Ak$ in place of~$A$.
\end{proof}

\subsection{The power law}\label{s.product}

From now on $A\geq1$ is the constant of Proposition~\ref{p.ratio}, so that~\eqref{e.ratio.m} holds for every~$m$, and we do not indicate the dependence of constants on~$A$. We fix an integer $g\geq4$ such that
\begin{equation}\label{e.choice.g}
(2A+1)\,3^{-\xi_0(g-1)}\leq c\,,
\end{equation}
where $c$ is the constant of Lemma~\ref{l.comparison} for $k\leq3$ and for the constant $C_0$ that comes from Lemma~\ref{l.decay}. We use the lemma for crossing events $\mathcal A_0(r,3^nr;0)$ with triadic~$r$. If we remove layers at the outer end or at the inner end, then by~\eqref{e.density.ratio}, \eqref{e.p.scaling} and~\eqref{e.ratio.m} the density in the layer~$i$ is at most $p_{n-i-1}/p_n\leq e^{A(2+i)}\leq e^{(2A+1)(1+i)}$ for $0\leq i<n$. So the assumptions are satisfied for annuli which are separated by at least $g-1$ factors of~$3$.

\begin{proof}[Proof of Proposition~\ref{p.quasi}\ref{i.quasi}]
The upper bound follows directly from Lemma~\ref{l.comparison}. For the lower bound we consider two crossed annuli which are separated by a fixed number of factors of~$3$. We show that their crossings have good ends with a conditional probability of at least~$\nf12$, and then we join them by a shift.

\emph{The upper bound.} If $n>g$, we discard a part of the annulus. By Lemma~\ref{l.comparison} with $k=2$ and Proposition~\ref{p.ratio},
\begin{equation*}
p_{m+n}\leq\P\bigl[\mathcal A_0(1,3^m;0)\cap\mathcal A_0(3^{m+g},3^{m+n};0)\bigr]\leq C\,p_m\,p_{n-g}\leq C\,p_m\,p_n\,.
\end{equation*}
If $n\leq g$, then $p_{m+n}\leq p_m\leq p_g^{-1}\,p_mp_n$, and $p_g^{-1}\leq e^{A(1+g)}$.

\emph{The lower bound: two crossings with good ends.} Let $R=3^m$ and $R'=3^{m+g}$, and let $\mathcal E$ be the event that both $K(1,R)$ and $K(R',3^nR')$ are crossed by both signs, that is, $\mathcal E=\mathcal A_0(1,R;0)\cap\mathcal A_0(R',3^nR';0)$. By Lemma~\ref{l.comparison},
\begin{equation}\label{e.both}
c\,p_m\,p_n\leq\P[\mathcal E]\leq C\,p_m\,p_n\,.
\end{equation}
For small $\eta>0$ let $\mathcal W$ be the event that the following three conditions hold. The event of Lemma~\ref{l.list} for the outer circle occurs for the field $R^{-\gamma}\psi(R\,\cdot)$. The event of Lemma~\ref{l.list} for the inner circle occurs for $(3R')^{-\gamma}\psi(3R'\,\cdot)$. Finally, $X_j\leq M$ for $m<j\leq m+g$. We choose $M$ so large, depending on~$\eta$, that $\P[\mathcal W^c]\leq3\eta$. The event~$\mathcal W$ depends only on the field in $K(\nf R3,3R')$. We claim that
\begin{equation}\label{e.bad.ends}
\P\bigl[\mathcal E\cap\mathcal W^c\bigr]\leq C\,\eta^{\nf12}\,p_m\,p_n
\end{equation}
with a constant that does not depend on~$\eta$. To see this, we replace the crossed annuli by the shorter ones $K(1,3^{-g}R)$ and $K(3^gR',3^nR')$, where an annulus is omitted if $m\leq g$ or $n\leq g$, respectively. We use Lemma~\ref{l.comparison} for these annuli and for $K(\nf R3,3R')$, which is not divided and carries no condition. The separation is at least $g-1$. Under the product law $\mathcal W^c$ is independent of the crossings. So the left side of~\eqref{e.bad.ends} is at most $C\,p_{(m-g)_+}\,p_{(n-g)_+}\,(3\eta)^{\nf12}$, and \eqref{e.bad.ends} follows from Proposition~\ref{p.ratio}. Now we fix~$\eta$ such that $\P[\mathcal E\cap\mathcal W^c]\leq\nf12\,\P[\mathcal E]$. This determines $M$ and also $\kappa$ and the finite sets of Lemma~\ref{l.list}.

\emph{The lower bound: joining.} On $\mathcal E\cap\mathcal W$ there are, for $\sigma=\pm1$, a path in $\{\sigma\psi>0\}$ that crosses $K(1,R)$ and ends at a point $x_\sigma\in\partial B_R$ with $\sigma\psi(x_\sigma)>2\kappa R^\gamma$, and a path in $\{\sigma\psi>0\}$ that crosses $K(R',3^nR')$ and starts at a point $y_\sigma\in\partial B_{R'}$ with $\sigma\psi(y_\sigma)>2\kappa R'^\gamma$. After rescaling the four points belong to finite lists that do not depend on $m$ and~$n$. We fix them such that the event $\mathcal B\subset\mathcal E\cap\mathcal W$ on which these paths exist with the given points has probability at least $c\,\P[\mathcal E]$. We choose $\rho\in(0,\nf14]$ with $3M\rho^\beta\leq\kappa$. As in the proof of Proposition~\ref{p.ratio}, the bounds $X_j\leq M$ for $j=m+1$ and $j=m+g$ show that on~$\mathcal B$ we have $\sigma\psi>0$ in the parts of $B_{\rho R}(x_\sigma)$ and $B_{\rho R'}(y_\sigma)$ that lie in $K(R,R')$, and that $|x_+-x_-|>\rho R$ and $|y_+-y_-|>\rho R'$. We apply Lemma~\ref{l.curves}, rescaled by the factor~$R$, with $k=g$ and $a_1=\cdots=a_g=\lceil M\rceil$. It gives a function~$H$ that vanishes outside $K(R,R')$, with a norm of at most~$C$, and two curves on which $\sigma(\psi+H)>0$. The given paths are not affected by~$H$, and together with the curves they cross $K(1,3^nR')$. So the shift that adds~$H$ maps~$\mathcal B$ into $\mathcal A_0(1,3^{m+g+n};0)$. The event~$\mathcal E$ depends only on the field outside the interior of $K(R,R')$. By~\eqref{e.H.orthogonal}, Lemma~\ref{l.relative} and~\eqref{e.both},
\begin{equation*}
p_{m+n}\geq p_{m+g+n}\geq e^{-C}\,\frac{\P[\mathcal B]^2}{\P[\mathcal E]}\geq c\,\P[\mathcal E]\geq c\,p_m\,p_n\,.
\end{equation*}

\emph{The exponent.} Let $\ell_n=-\log_3p_n$. We have shown that $|\ell_{m+n}-\ell_m-\ell_n|\leq C$ for all $m,n\geq1$. So $\ell_n+C$ is subadditive and $\ell_n-C$ is superadditive. By Fekete's lemma the limit $\alpha=\lim_n\nf{\ell_n}n$ exists, and
\begin{equation}\label{e.alpha.rate}
|\ell_n-\alpha n|\leq C\qquad(n\geq1)\,.
\end{equation}
This is the second bound in~\ref{i.quasi}.

\emph{The exponent is positive.} By Lemma~\ref{l.product}\ref{i.product.annuli} there is $q<\infty$ such that
\begin{equation*}
p_n\leq\P\Bigl[\,\bigcap_{j=1}^n\mathcal A_0(3^{j-1},3^j;0)\Bigr]\leq\prod_{j=1}^n\P\bigl[\mathcal A_0(3^{j-1},3^j;0)\bigr]^{\nf1q}=p_1^{\nf nq}\,.
\end{equation*}
By Lemma~\ref{l.support} the event that $\psi>0$ on $K(1,3)$ has positive probability. So $p_1<1$ and $\alpha\geq-q^{-1}\log_3p_1>0$.

\emph{Continuity.} The constant in~\eqref{e.alpha.rate} is uniform for $\gamma\in I$. So $\nf{\ell_n}n$ converges to~$\alpha$ uniformly on~$I$, and it suffices to show that $p_n$ is a continuous function of~$\gamma$ for each~$n$. Let $\gamma\to\gamma_0$ in~$I$, and let $K=K(1,3^n)$. The covariance of $\psi(x)$ and~$\psi(y)$ is the sum over~$l$ of
\begin{equation*}
l^{2\gamma}\int\int u^{2\gamma}\Bigl[\phi\Bigl(\frac x{lu}-y'\Bigr)-\phi(-y')\Bigr]\Bigl[\phi\Bigl(\frac y{lu}-y'\Bigr)-\phi(-y')\Bigr]\,dy'\,\mu(du)\,.
\end{equation*}
Each term is continuous in~$\gamma$, and for $x,y\in K$ it is at most $C_n\min(l^{2\gamma},l^{2\gamma-2})$. So the covariances converge. By Lemma~\ref{l.tails} the norms of~$\psi$ in $C^{\beta'}(K)$, with a fixed $\beta'<\gamma_0$, are bounded in probability for~$\gamma$ near~$\gamma_0$. Therefore the laws of~$\psi$ on~$C(K)$ are tight, and they converge weakly to the law for~$\gamma_0$ by Prokhorov's theorem~\cite[Theorem~5.1]{Billingsley}. Now $\mathcal A_0(1,3^n;0)$ is the event that the two thresholds $T(\pm\psi;\partial B_1,\partial B_{3^n})$ are positive. They are continuous functions on~$C(K)$, and by Lemma~\ref{l.threshold} they are almost surely different from zero under the limit law. So $p_n(\gamma)\to p_n(\gamma_0)$. Since $I$ is arbitrary, $\alpha$ is continuous on~$(0,1)$.
\end{proof}

\subsection{Changes of height}\label{s.crossing.heights}

If the heights of the two paths are changed by~$b$, then a crossing may appear or disappear. We change the heights in one annulus $K(3^j,3^{j+1})$ after the other. In units of the oscillation of the stream in this annulus the change is $b\,3^{-\gamma j}$, and one Gaussian coordinate has to lie in an interval of this length if the crossing is lost in this step. The other annuli are still crossed. This costs the factor~$p_n$, and the sum over~$j$ is a geometric series.

\begin{proof}[Proof of Proposition~\ref{p.quasi}\ref{i.relaxed}]
We prove that there are $b_0\in(0,1]$ and $C_4$ such that for all $n\geq1$ and $0\leq b\leq b_0$
\begin{equation}\label{e.heights}
p_n(-b)-p_n(b)\leq C_4\,b\,p_n\qquad\text{and}\qquad\tfrac12\,p_n\leq p_n(b)\leq p_n(-b)\leq2\,p_n\,.
\end{equation}
The second statement follows from the first one if $C_4b_0\leq\nf12$, because $p_n(b)\leq p_n\leq p_n(-b)$. We use induction on~$n$. We fix $n\geq1$ and $b\in[0,1]$ such that
\begin{equation}\label{e.induction.b}
p_l(-b')\leq2\,p_l\qquad\text{for }1\leq l<n\text{ and }0\leq b'\leq b\,,
\end{equation}
and we prove the first statement in~\eqref{e.heights} for these $n$ and~$b$, with a constant~$C_4$ that depends neither on~$n$ nor on~$b$. Then $b_0=\min(1,\nf1{(2C_4)})$ is a possible choice. For $n=1$ there is nothing to assume in~\eqref{e.induction.b}.

\emph{The steps.} Let $\chi\in C_c^\infty(\R^2)$ be supported in $K(\nf12,4)$ with $0\leq\chi\leq1$ and $\chi=1$ on $K(1,3)$. For $0\leq j\leq n$ let
\begin{equation*}
\chi_j=\chi(3^{-j}\,\cdot)\,,\qquad f_j=b-2b\sum_{i<j}\chi_i\,,
\end{equation*}
and for $\sigma=\pm1$ let $\mathcal S_j^\sigma$ be the event that there is a path which crosses $K(1,3^n)$ in $\{\sigma\psi+f_j>0\}$. We have $f_0=b$, and $f_n\leq-b$ on $K(1,3^n)$. If the event $\mathcal A_0(1,3^n;-b)$ occurs, then $\mathcal S_0^1$ and $\mathcal S_0^{-1}$ occur. If both $\mathcal S_n^1$ and $\mathcal S_n^{-1}$ occur, then $\mathcal A_0(1,3^n;b)$ occurs. Therefore
\begin{equation}\label{e.loss}
p_n(-b)-p_n(b)\leq\sum_{\sigma=\pm1}\sum_{j=0}^{n-1}\P\bigl[\mathcal A_0(1,3^n;-b)\cap\mathcal S_j^\sigma\setminus\mathcal S_{j+1}^\sigma\bigr]\,.
\end{equation}

\emph{The loss in one step.} We fix $j$ and~$\sigma$. By Lemma~\ref{l.shift}\ref{i.shift.split} with one function, and by scaling, $\psi$ has the law of $\psi'+c\,3^{\gamma j}\,t\,\chi_j$, where $t$ is a standard normal variable that is independent of~$\psi'$, and $c>0$ does not depend on~$j$. We may assume that $\psi$ is equal to this sum. Given~$\psi'$, the threshold
\begin{equation*}
\Theta(\tau)=T\bigl(\sigma\psi'+f_j+\tau\chi_j;\ \partial B_1,\partial B_{3^n}\bigr)
\end{equation*}
is a continuous nondecreasing function of $\tau\in\R$. With $\tau=\sigma c\,3^{\gamma j}\,t$, the event $\mathcal S_j^\sigma$ occurs if and only if $\Theta(\tau)>0$, and $\mathcal S_{j+1}^\sigma$ occurs if and only if $\Theta(\tau-2b)>0$. So on $\mathcal S_j^\sigma\setminus\mathcal S_{j+1}^\sigma$ the variable $\tau$ belongs to an interval of length~$2b$ which is determined by~$\psi'$. Given~$\psi'$, this has a probability of at most $C\,b\,3^{-\gamma j}$.

Let $\mathcal B_j$ be the event that $\mathcal A_0(1,3^{j-g};-b)$ and $\mathcal A_0(3^{j+1+g},3^n;-b)$ occur, where the first condition is omitted if $j\leq g$ and the second one if $j+1+g\geq n$. It contains $\mathcal A_0(1,3^n;-b)$. The function~$\chi_j$ vanishes on these two annuli and at the origin, and so $\mathcal B_j$ depends only on~$\psi'$. We conclude that
\begin{equation}\label{e.one.step}
\P\bigl[\mathcal A_0(1,3^n;-b)\cap\mathcal S_j^\sigma\setminus\mathcal S_{j+1}^\sigma\bigr]\leq C\,b\,3^{-\gamma j}\,\P[\mathcal B_j]\,.
\end{equation}

\emph{The remaining annuli.} We show that $\P[\mathcal B_j]\leq C\,p_n$. Let $l=(j-g)_+$ and $l'=(n-j-1-g)_+$. Both are less than~$n$, and $l+l'\geq n-2g-1$. First suppose that both are positive. By~\eqref{e.p.scaling} and~\eqref{e.induction.b} the two events in~$\mathcal B_j$ have the probabilities $p_l(-b)\in[p_l,2p_l]$ and $p_{l'}(-b')\in[p_{l'},2p_{l'}]$, where $b'=3^{-\gamma(j+1+g)}b\leq b$. The same bounds hold for the annuli that are left if layers are removed at the outer end of the first annulus or at the inner end of the second one, because then the height in units of the inner circle is again at most~$b$. So the density in the layer~$i$ is at most $2\,e^{A(2+i)}\leq e^{(2A+1)(1+i)}$. By~\eqref{e.choice.g} we can use Lemma~\ref{l.comparison}, and with part~\ref{i.quasi} and Proposition~\ref{p.ratio}
\begin{equation*}
\P[\mathcal B_j]\leq C\,p_l(-b)\,p_{l'}(-b')\leq C\,p_l\,p_{l'}\leq C\,p_{l+l'}\leq C\,p_n\,.
\end{equation*}
If only one of the two numbers is positive, then it is at least $n-2g-1$, and $\P[\mathcal B_j]\leq2\,p_{l+l'}\leq C\,p_n$. If both are zero, then $n\leq2g+1$ and $p_n\geq c$.

The sum of~\eqref{e.one.step} over $j$ and~$\sigma$ is at most $C\,b\,p_n$. With~\eqref{e.loss} this proves~\eqref{e.heights}.

\emph{Large~$b$.} Let $b>b_0$, and let $k\geq1$ be the smallest integer with $3^{-\gamma k}b\leq b_0$. If $k<n$, then by~\eqref{e.p.scaling}, \eqref{e.heights} and Proposition~\ref{p.ratio}
\begin{equation*}
p_n(-b)\leq\P\bigl[\mathcal A_0(3^k,3^n;-b)\bigr]=p_{n-k}(-3^{-\gamma k}b)\leq2\,p_{n-k}\leq2\,e^{A(1+k)}\,p_n\,.
\end{equation*}
If $k\geq n$, then $p_n(-b)\leq1\leq e^{A(1+k)}p_n$. Since $3^{\gamma k}\leq3b/b_0$, the factor $e^{A(1+k)}$ is at most $C\,(1+b)^C$, with a constant that is uniform for $\gamma\in I$.
\end{proof}

We note two consequences of~\eqref{e.heights}. First, $\nf12\,p_n\leq p_n(b)\leq2\,p_n$ for all $|b|\leq b_0$. Second, for $0\leq b\leq b_0$,
\begin{equation}\label{e.margin}
\P\bigl[\mathcal A_0(1,3^n;0)\setminus\mathcal A_0(1,3^n;b)\bigr]=p_n-p_n(b)\leq C\,b\,p_n\,.
\end{equation}
So, up to a small conditional probability, both paths of a crossing can be chosen such that they keep the fixed distance~$b$ from the height zero along their whole length. For the distance $b\,|x|^\gamma$ the change would have the same relative size in every annulus, and the sum over~$j$ in our bound would be of order~$n$.

\subsection{Two statements for the count}\label{s.crossing.use}

In Section~\ref{s.counting} we use crossings around several centres, and crossings which end at given points. The next two lemmas prepare this. The first one says that Lemma~\ref{l.comparison} applies to crossings with a small overlap or with a small margin, whichever ends of the annulus are shortened.

\begin{lemma}[Crossings and layers]\label{l.layers}
There is $A<\infty$ such that the following holds for all $n\geq1$ and $|b|\leq b_0$. Let $\mathcal G^i=\mathcal G_0(\{3^i\leq|x|\leq3^{n}\})$, or $\mathcal G_0(\{1\leq|x|\leq3^{n-i}\})$, or $\mathcal G_0(\{3^i\leq|x|\leq3^{n-i}\})$, and $\mathcal G^i=\{0\}$ if the annulus is degenerate. Then the event $\mathcal A_0(1,3^n;b)$ satisfies the hypothesis of Lemma~\ref{l.comparison} on the density in the layers $\mathcal G^i\ominus\mathcal G^{i+1}$ with this~$A$.
\end{lemma}

\begin{proof}
Let $A_1$ be the constant of Proposition~\ref{p.ratio}, and let $i\geq0$ with $\mathcal G^i\neq\{0\}$. Let $n'$ be $n-i-1$ in the first two cases and $n-2i-2$ in the third case. If $n'\geq1$, then $\mathcal A_0(1,3^n;b)$ implies the crossing, with the same~$b$, of the annulus that belongs to~$\mathcal G^{i+1}$. By~\eqref{e.p.scaling} this event has the probability $p_{n'}(b')$ with $|b'|\leq|b|\leq b_0$, which is at most~$2p_{n'}$. If $n'\leq0$, then the annulus is a circle or empty, $\mathcal G^{i+1}=\{0\}$, and we use the whole space, with $p_0=1$. In all cases \eqref{e.density.ratio} and~\eqref{e.heights} show that the density is at most
\begin{equation*}
\frac{2\,p_{\max(n',0)}}{p_n(b)}\leq\frac{4\,p_{\max(n',0)}}{p_n}\leq4\,e^{A_1(1+2(i+1))}\leq e^{(3A_1+2)(1+i)}\,.
\end{equation*}
Here we used that $n-\max(n',0)\leq2(i+1)$.
\end{proof}

\begin{lemma}[Access to the outer circle]\label{l.access}
For every $\eta>0$ there are $\kappa>0$ and a finite set $Z\subset\partial B_1$ such that for all $n\geq1$ the following holds with probability at least $1-\eta$, given the event $\mathcal A_0(3^{-n},1;0)$. There are two paths which cross $\{3^{-n}\leq|x|\leq1\}$, one in $\{\psi-\psi(0)>\kappa\,3^{-\gamma n}\}$ and one in $\{\psi-\psi(0)<-\kappa\,3^{-\gamma n}\}$, whose end points on $\partial B_1$ belong to~$Z$ and satisfy $|\psi-\psi(0)|>\kappa$. Moreover $\|\psi\|_{C^{\nf\gamma2}(\overline B_4\setminus B_{\nf13})}\leq\kappa^{-1}$.
\end{lemma}

\begin{proof}
By Proposition~\ref{p.ratio} the assumption~\eqref{e.ratio.m} of Lemma~\ref{l.end} holds for every index. So there is a constant~$C$ such that every event~$\mathcal B$ which depends only on the field in $\{|x|\geq\nf13\}$ satisfies
\begin{equation}\label{e.end.all}
\P\bigl[\mathcal B\,\big|\,\mathcal A_0(3^{-n},1;0)\bigr]\leq C\,\P[\mathcal B]^{\nf12}\qquad(n\geq1)\,.
\end{equation}
Choose $\eta'>0$ with $C\,(\eta')^{\nf12}\leq\nf\eta3$. Let $\kappa_1$ and~$Z$ be the number and the finite subset of~$\partial B_1$ that Lemma~\ref{l.list} gives for~$\eta'$. By Lemma~\ref{l.tails} there is $M<\infty$ such that $\|\psi\|_{C^\beta(\overline B_4\setminus B_{\nf13})}\leq M$, except with a probability of at most~$\eta'$. By~\eqref{e.end.all}, each of these two statements fails with probability at most~$\nf\eta3$ given the crossing. By~\eqref{e.margin} and scaling there is $\kappa_2\in(0,b_0]$ such that, for all $\kappa\leq\kappa_2$ and all~$n$, given $\mathcal A_0(3^{-n},1;0)$ the event $\mathcal A_0(3^{-n},1;\kappa\,3^{-\gamma n})$ fails with probability at most~$\nf\eta3$. Let $\kappa=\min(\kappa_1,\kappa_2,M^{-1})$. If none of the three statements fails, then there are paths which cross $K(3^{-n},1)$ in $\{\psi>\kappa\,3^{-\gamma n}\}$ and in $\{-\psi>\kappa\,3^{-\gamma n}\}$. Since $\kappa\,3^{-\gamma n}\leq\kappa_1$, Lemma~\ref{l.list} applies with $a=\kappa\,3^{-\gamma n}$. As explained after that lemma, we can replace the two paths by paths in the same sets that end at points of~$Z$ with $|\psi|>2\kappa_1>\kappa$. Since $\psi(0)=0$, this is the assertion.
\end{proof}
\section{Counting contours}\label{s.counting}

In this section we prove Proposition~\ref{p.counts}, the bound $\alpha<1-\gamma$ and Corollary~\ref{c.dimension}.

\begin{proposition}\label{p.D}
We have $\alpha<1-\gamma$, that is, $D>1$. Moreover, almost surely, no level set of~$\psi$ contains a nonconstant Lipschitz path.
\end{proposition}

We make the count~\eqref{e.heuristic.count} precise. Let $Q$ be a square of side~$r$ that is counted at the height~$h$, and suppose that the oscillation of~$\psi$ near~$Q$ has the usual order~$r^\gamma$. Then $\psi(z_Q)$ is close to~$h$, and both signs of $\psi-\psi(z_Q)$ cross an annulus from a radius of order~$r$ to a radius of order one, both up to errors of order~$r^\gamma$ in the height. By the results of Section~\ref{s.crossings} the crossings have a probability of order~$r^\alpha$. Larger oscillations are rare, and this gives the bound for one square.

Two squares at distance~$d$ share the crossing from~$d$ to one, and the crossings near the two squares, up to the distance~$d$, are almost independent. The heights at the centres have to agree as well, and for this we vary the stream near one group of squares without changing any of the crossings.

The other statements follow from these bounds. If $D\leq1$, then a long contour would contain a curve of finite length. Such a curve has tangents, so the stream would take almost the same value at several points of a segment at many successive scales, and this does not happen. The bound at all heights follows from moments of high order. For the lower bound we lead the crossing paths to two given points and compare the first two moments of the count.

\subsection{One square}\label{s.count.one}

Let $\rho\in(0,1]$ be fixed, and let $r\leq\nf\rho9$ be triadic. In this section all constants may depend on~$\rho$. Recall the event $\mathcal A_z(s,t;b)$ of Section~\ref{s.crossing.plan} that two paths cross the annulus $\{s\leq|x-z|\leq t\}$, one in $\{\psi-\psi(z)>b\}$ and one in $\{\psi-\psi(z)<-b\}$. By~\eqref{e.p.scaling} and Proposition~\ref{p.quasi}, for all $z\in\R^2$ and all triadic $s<t$,
\begin{equation}\label{e.cross.power}
\P\bigl[\mathcal A_z(s,t;-bs^\gamma)\bigr]\leq C\,\Bigl(\frac st\Bigr)^\alpha\qquad(0\leq b\leq b_0)\,.
\end{equation}

It is convenient to count more squares than in Proposition~\ref{p.counts}. For a mesh square~$Q$ of side~$r$ let $I^*_Q(h)$ be the event that there are two paths that start in $\overline B_{2r}(z_Q)$ and reach $\partial B_\rho(z_Q)$, one in $\{\psi>h-3r^\gamma\}$ and one in $\{\psi<h+3r^\gamma\}$, and let $N_r^*(S,h)$ be the number of mesh squares $Q\subset S$ of side~$r$ for which $I_Q^*(h)$ occurs. Then $I_Q(h)\subset I_Q^*(h)$ and $N_r(S,h)\leq N_r^*(S,h)$. The advantage of the larger event is that a single path on which $\psi$ is close to~$h$ serves for both signs.

\begin{lemma}[Long contours are counted]\label{l.long.contour}
Let $E\subset\R^2$ be a connected set with $\diam E\geq4\rho$ on which $|\psi-h|\leq r^\gamma$, and let $Q$ be a mesh square of side~$r$ that meets~$E$. Then $I_Q^*(h')$ occurs for all~$h'$ with $|h'-h|\leq r^\gamma$.
\end{lemma}

\begin{proof}
Let $x\in Q\cap E$. Since $\diam E\geq4\rho$, there is a point $y\in E$ with $|x-y|>\nf{4\rho}3$, and then $|y-z_Q|>\nf{4\rho}3-r>\rho$. The connected set~$E$ lies in one connected component of the open set $\{|\psi-h|<2r^\gamma\}$, and a connected open set is connected by paths. So there is a path from~$x$ to~$y$ on which $|\psi-h|<2r^\gamma$. It starts in $\overline B_{2r}(z_Q)$ and reaches $\partial B_\rho(z_Q)$, and on this path $h'-3r^\gamma<\psi<h'+3r^\gamma$.
\end{proof}

We use two consequences of the event~$I_Q^*(h)$. Recall that $\omega_Q-1$ is the oscillation of~$\psi$ on $\overline B_{2r}(z_Q)$ divided by~$r^\gamma$. The first path starts at a point of this disk with $\psi>h-3r^\gamma$, and so $\psi(z_Q)>h-(\omega_Q+2)r^\gamma$. The second path gives an upper bound in the same way. Hence
\begin{equation}\label{e.pin}
|\psi(z_Q)-h|\leq3\,\omega_Q\,r^\gamma\,,\qquad\text{and }\ \mathcal A_{z_Q}\bigl(s,t;-6\,\omega_Qr^\gamma\bigr)\ \text{ occurs for }2r\leq s<t\leq\rho\,.
\end{equation}
For the second statement we use that $\psi-\psi(z_Q)>h-3r^\gamma-\psi(z_Q)\geq-6\,\omega_Qr^\gamma$ on the first path, and the corresponding bound on the second one. The heights that satisfy the first condition form an interval of length $6\,\omega_Qr^\gamma$. Since we integrate over all heights, we do not need a bound for the density of~$\psi(z_Q)$, which is not uniform in~$z_Q$ because $\psi(0)=0$.

The random number~$\omega_Q$ is rarely large. By scaling and Lemma~\ref{l.tails},
\begin{equation}\label{e.omega.tail}
\P[\omega_Q\geq b]\leq C\,e^{-cb^2}\qquad(b\geq1)\,.
\end{equation}

\begin{lemma}\label{l.one.square}
For every $k\geq0$ there is $C_k$ such that $\E\int_\R\omega_Q^k\,\indc_{I^*_Q(h)}\,dh\leq C_k\,r^{\gamma+\alpha}$ for every mesh square~$Q$ of side~$r$. In particular Proposition~\ref{p.counts}\ref{i.one} holds.
\end{lemma}

\begin{proof}
Let $b\in\{1,2,4,\ldots\}$. We consider the event that $b\leq\omega_Q<2b$. Let $K$ be a triadic number that is chosen below and depends only on~$\gamma$, $\phi$ and~$\mu$. Let $s$ be the smallest triadic number with $s\geq K\,b^{\nf1\gamma}r$, and let $t$ be the largest triadic number with $t\leq\rho$. We claim that
\begin{equation}\label{e.one.b}
\P\bigl[I_Q^*(h)\text{ occurs for some }h\,,\ b\leq\omega_Q<2b\bigr]\leq C\,b^{\nf\alpha\gamma}\,e^{-cb^2}\,r^\alpha\,.
\end{equation}

\emph{The annulus is not empty.} Let $s<t$. By~\eqref{e.pin} the event in~\eqref{e.one.b} is contained in $\mathcal A\cap\{\omega_Q\geq b\}$, where $\mathcal A=\mathcal A_{z_Q}(s,t;-12\,br^\gamma)$. In units of the inner radius the overlap of the heights is $12\,br^\gamma s^{-\gamma}\leq12\,K^{-\gamma}$, and we choose $K$ so large that this is at most~$b_0$. The two events $\mathcal A$ and $\{\omega_Q\geq b\}$ depend on the stream in different regions, but they are not independent. We compare them with independent events by Lemma~\ref{l.comparison}, for the spaces
\begin{equation*}
\mathcal G_1^i=\mathcal G_{z_Q}\bigl(\{3^is\leq|x-z_Q|\leq t\}\bigr)\,,\qquad\mathcal G_2^0=\mathcal G_{z_Q}\bigl(\overline B_{2r}(z_Q)\bigr)\,,\qquad\mathcal G_2^1=\{0\}\,,
\end{equation*}
where $\mathcal G_1^i=\{0\}$ if $3^is\geq t$. The event~$\mathcal E_1$ is~$\mathcal A$, and we impose no condition in the second space. Since $2r\leq2K^{-1}s$, for $K\geq20$ Lemma~\ref{l.decay}\ref{i.decay.nested} gives the hypothesis~\eqref{e.layers} with $3^g=K$ and a constant~$C_0$ that does not depend on~$K$. The hypothesis on the densities holds by Lemma~\ref{l.layers}, with a constant~$A$ that does not depend on~$K$. So the comparison is possible if $K$ is large. With the event $\{\omega_Q\geq b\}$ as~$\mathcal T$ it gives, by~\eqref{e.cross.power} and~\eqref{e.omega.tail},
\begin{equation*}
\P\bigl[\mathcal A\cap\{\omega_Q\geq b\}\bigr]\leq C\,\P[\mathcal A]\,\P[\omega_Q\geq b]^{\nf12}\leq C\,\Bigl(\frac st\Bigr)^\alpha e^{-cb^2}\,.
\end{equation*}
This proves~\eqref{e.one.b}, because $s\leq3Kb^{\nf1\gamma}r$ and $t\geq\nf\rho3$.

\emph{The annulus is empty.} If $s\geq t$, then $1\leq C\,b^{\nf1\gamma}r$, and~\eqref{e.one.b} follows from~\eqref{e.omega.tail}.

\emph{The sum.} By~\eqref{e.pin} the set of the heights for which $I_Q^*(h)$ occurs has measure at most $6\,\omega_Qr^\gamma$. We multiply this by~$\omega_Q^k$, use~\eqref{e.one.b}, and sum over~$b$:
\begin{equation*}
\E\int_\R\omega_Q^k\,\indc_{I_Q^*(h)}\,dh\leq\sum_b6\,(2b)^{k+1}\,r^\gamma\cdot C\,b^{\nf\alpha\gamma}\,e^{-cb^2}\,r^\alpha\leq C_k\,r^{\gamma+\alpha}\,.\qedhere
\end{equation*}
\end{proof}

\subsection{The dimension is larger than one}\label{s.count.D}

\begin{proof}[Proof of Proposition~\ref{p.D}]
We prove the second statement first, since we use it for the first one. Near almost every one of its points, a Lipschitz path is close to a segment at all small scales. If the path is contained in a level set, then $\psi$ takes the same value at several points near this segment. At one scale this is an unlikely event, and at many successive scales its probability is smaller than the inverse of the number of possible positions.

\emph{One scale.} Fix $\beta\in(0,\gamma)$, an integer~$k$ with $(k-1)\beta>1$, and the numbers $a_i=1+\nf i{(k+1)}$ for $1\leq i\leq k$. For $0<\delta<\nf1{(k+1)}$, $y\in\R^2$ and triadic~$s$ let $\mathcal C_\delta(y,s)$ be the event that there are a unit vector~$e$ and points $x_1,\ldots,x_k$ with
\begin{equation*}
|x_i-(y+a_ise)|\leq\delta s\quad(1\leq i\leq k)\,,\qquad\psi(x_1)=\cdots=\psi(x_k)\,.
\end{equation*}
It depends only on the increments of~$\psi$ in $\{s\leq|x-y|\leq3s\}$, and by scaling its probability is a number~$\theta(\delta)$ that depends neither on~$y$ nor on~$s$. We claim that $\theta(\delta)\to0$ as $\delta\to0$. The events decrease as $\delta$ decreases, and by compactness and the continuity of~$\psi$ their intersection for $y=0$ and $s=1$ is the event that $\psi(a_1e)=\cdots=\psi(a_ke)$ for some unit vector~$e$. Suppose that this holds, and that the H\"older seminorm of~$\psi$ with exponent~$\beta$ on~$\overline B_2$ is at most~$M$. For small $\eps>0$ we choose at most~$\nf C\eps$ unit vectors such that each unit vector is within the distance~$\eps$ of one of them. If $e'$ is close to~$e$ in this sense, then
\begin{equation*}
|\psi(a_ie')-\psi(a_1e')|\leq2M\,(2\eps)^\beta\qquad(2\leq i\leq k)\,.
\end{equation*}
The $k-1$ differences on the left form a Gaussian vector whose law does not depend on~$e'$, because the law of the increments is invariant under rotations. By Lemma~\ref{l.support}(ii) every ball in~$\R^{k-1}$ has positive probability under this law, and so it has a bounded density. Therefore the probability of the last event for some~$e'$ in our finite set is at most $C\,\eps^{-1}(M\eps^\beta)^{k-1}$. This tends to zero as $\eps\to0$. Since $M$ is arbitrary, and the seminorm is finite by Lemma~\ref{l.support}(i), the claim follows.

\emph{Many scales.} By the product inequality, Lemma~\ref{l.product}\ref{i.product.annuli}, there is $c>0$ that does not depend on~$\delta$ such that for all $y\in\R^2$ and all large~$n$
\begin{equation*}
\P\Bigl[\mathcal C_\delta(y,3^{-j})\text{ occurs for all integers }j\in[\nf n3,\nf{2n}3]\Bigr]\leq\theta(\delta)^{cn}\,.
\end{equation*}
We fix~$\delta$ with $\theta(\delta)^c\leq\nf1{27}$. For $R<\infty$ there are at most $CR^2\,9^n$ points of the grid $3^{-n}\Z^2$ in $[-R,R]^2$. By the Borel--Cantelli lemma, almost surely for all large~$n$ there is no such grid point~$y$ for which all these events occur.

\emph{Lipschitz paths.} Suppose that a level set of~$\psi$ contains a nonconstant Lipschitz path $g:[0,1]\to\R^2$. It is differentiable almost everywhere and is the integral of its derivative. So there is $u_0\in(0,1)$ at which the derivative~$v$ exists and is not zero. Let $x=g(u_0)$ and $e=\nf v{|v|}$. Let $y$ be a point of the grid~$3^{-n}\Z^2$ with $|x-y|\leq3^{-n}$, let $s=3^{-j}$ with $\nf n3\leq j\leq\nf{2n}3$, and let $x_i=g(u_0+\nf{a_is}{|v|})$. Then $\psi(x_1)=\cdots=\psi(x_k)$. By the definition of the derivative,
\begin{equation*}
|x_i-(y+a_ise)|\leq3^{-n}+o(s)=o(s)\qquad\text{as }n\to\infty\,,
\end{equation*}
uniformly in~$j$, because $3^{-n}\leq3^{-\nf n3}s$ and $s\leq3^{-\nf n3}$. So for all large~$n$ the events $\mathcal C_\delta(y,3^{-j})$ occur for all~$j$ in this range. We have seen that almost surely this does not happen in $[-R,R]^2$ for any integer~$R$.

\emph{A long contour at many heights.} We turn to the bound $D>1$. Let $\mathcal O$ be the event that $\psi<\nf12$ on $\overline B_{\nf14}$ and $\psi>\nf32$ on $\{\nf12\leq|x|\leq2\}$. It has positive probability by Lemma~\ref{l.support}(ii). On~$\mathcal O$ let $\nf12<h<\nf32$. The compact set $\{\psi=h\}\cap[-1,1]^2$ separates the points~$0$ and~$(1,0)$ in the square $[-1,1]^2$. As in the proof of Corollary~\ref{c.dimension} below, one connected component~$\Gamma_h$ of this set separates them as well, by \cite{Sto49} and \cite[Theorem~2.10]{Dyb26}. It meets the segment from~$0$ to~$(1,0)$. It also meets the path that runs from~$0$ to~$(-\nf34,0)$ on the axis, and then along the circle $\{|x|=\nf34\}$ and the axis to~$(1,0)$. On~$\Gamma_h$ we have $\nf14<|x|<\nf12$, and therefore $\Gamma_h$ contains points on the horizontal axis on both sides of the origin, and $\diam\Gamma_h\geq\nf12$.

\emph{The case $D\leq1$.} Let $\rho=\nf18$ and $S=[-1,1]^2$. By Lemma~\ref{l.long.contour} every mesh square of side~$r$ that meets~$\Gamma_h$ is counted in $N^*_r(S,h)$. Suppose that $D\leq1$. By Lemma~\ref{l.one.square} with $k=0$,
\begin{equation*}
\E\Bigl[\indc_{\mathcal O}\int_{\nf12}^{\nf32}r\,N_r^*(S,h)\,dh\Bigr]\leq r\cdot4r^{-2}\cdot C\,r^{\gamma+\alpha}=C\,r^{1-D}\leq C\,.
\end{equation*}
By Fatou's lemma, $\liminf_{r\to0}r\,N_r^*(S,h)<\infty$ for almost every~$\psi$ in~$\mathcal O$ and almost every $h\in(\nf12,\nf32)$. We fix such a stream, which also satisfies the statement on Lipschitz paths, and such a height~$h$. Then there are $M<\infty$ and a sequence $r\to0$ along which at most $\nf Mr$ mesh squares of side~$r$ meet~$\Gamma_h$.

\emph{A curve of finite length.} Fix two points $x\neq y$ of~$\Gamma_h$, and let $r$ be in this sequence. Consider the graph whose vertices are the mesh squares that meet~$\Gamma_h$, with an edge between two squares that intersect. It is connected, since otherwise $\Gamma_h$ would be the union of two disjoint nonempty closed sets. So there is a chain of at most~$\nf Mr$ squares from a square that contains~$x$ to a square that contains~$y$. We join $x$, the centres of these squares, and~$y$ by a polygonal path. The centres of two intersecting squares have a distance of at most~$\sqrt2\,r$. So the path has length at most $\sqrt2\,(M+1)$, and it stays within the distance~$2r$ of~$\Gamma_h$. We parametrize it with constant speed on~$[0,1]$. By the Arzel\`a--Ascoli theorem a subsequence converges uniformly to a Lipschitz path from~$x$ to~$y$. The limit lies in the closed set~$\Gamma_h$. It is a nonconstant Lipschitz path in a level set, which is impossible. Hence $D>1$.
\end{proof}

\subsection{Several squares at one height}\label{s.count.many}

We prove the second part of Proposition~\ref{p.counts}. The exponent is explained by two squares. Let their centres $z_1$ and~$z_2$ have the distance~$d$ with $r\ll d\ll1$. If both squares are counted at the same height, and the oscillations of~$\psi$ near them have the usual order, then both signs cross from a radius of order~$r$ to a radius of order~$d$ around each of them, and they cross from a radius of order~$d$ to one around the pair. The three annuli are disjoint, and the probability of the three crossings is of the order $(\nf rd)^{2\alpha}\,d^\alpha$. In addition $\psi(z_1)$ and~$\psi(z_2)$ must both be within~$r^\gamma$ of the height. Their difference has the typical size~$d^\gamma$, so this costs another factor~$(\nf rd)^\gamma$, and there remains an interval of heights of length~$r^\gamma$. Since $\gamma+\alpha=2-D$, we expect the bound
\begin{equation}\label{e.two.heuristic}
r^\gamma\Bigl(\frac rd\Bigr)^\gamma\cdot\Bigl(\frac rd\Bigr)^{2\alpha}d^\alpha=r^{2(2-D)}\,d^{D-2}\,.
\end{equation}
The sum of~$d^{D-2}$ over the positions of~$z_2$ in a square of side~$l$ is at most $C\,r^{-2}l^D$, because $D>0$. With the $(\nf lr)^2$ positions of~$z_1$ we obtain $r^{-2D}l^{2+D}$, as in~\eqref{e.count.moments} for $k=2$.

For more squares we need an estimate for every configuration of the centres. For $m\geq1$ let $\mathbb T_m$ be the set of the trees with the vertices $1,\ldots,m$.

\begin{lemma}\label{l.many.squares}
For every $m\geq1$ there are $K,C<\infty$, which also depend on~$\rho$, with the following property. Let $Q_1,\ldots,Q_m$ be mesh squares of side~$r$ whose centres $z_1,\ldots,z_m$ satisfy $Kr\leq|z_i-z_j|\leq2$ for $i\neq j$. Then
\begin{equation}\label{e.many}
\E\int_\R\prod_{i=1}^m\indc_{I_{Q_i}^*(h)}\,dh\leq C\,r^{m(2-D)}\sum_{\tau\in\mathbb T_m}\ \prod_{(i,j)\in\tau}|z_i-z_j|^{D-2}\,.
\end{equation}
\end{lemma}

For $m=2$ the right side is~\eqref{e.two.heuristic}, and for $m=1$ it is $C\,r^{2-D}$, which is Lemma~\ref{l.one.square}. In general we group the points by their distances (Figure~\ref{f.groups}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.02]
\clip (-1.75,-1.55) rectangle (6.75,1.75);
\fill[blue!7,even odd rule] (0,0) circle (6.45) (0,0) circle (5.35);
\draw[blue!50!black,densely dotted] (0,0) circle (6.45) (0,0) circle (5.35);
\fill[blue!16] (0,0) circle (1.4); \fill[white] (0,0) circle (1.0);
\draw[blue!50!black,densely dotted] (0,0) circle (1.4) (0,0) circle (1.0);
\fill[blue!30] (0,0) circle (0.24); \fill[white] (0,0) circle (0.09);
\fill[blue!30] (0.62,0) circle (0.24); \fill[white] (0.62,0) circle (0.09);
\fill[blue!16] (3.6,0.2) circle (1.4); \fill[white] (3.6,0.2) circle (0.09);
\draw[blue!50!black,densely dotted] (0,0) circle (0.24) (0.62,0) circle (0.24) (3.6,0.2) circle (1.4);
\foreach \x/\y in {0/0,0.62/0,3.6/0.2} \draw[thick] (\x-0.05,\y-0.05) rectangle (\x+0.05,\y+0.05);
\draw[densely dashed] (0.67,0.003) -- (3.55,0.197);
\draw[thin] (0.05,0) -- (0.57,0);
\node at (0,-0.42) {\small $z_1$}; \node at (0.62,-0.42) {\small $z_2$}; \node at (3.6,-0.2) {\small $z_3$};
\node at (0.31,0.42) {\small $d$}; \node at (1.8,0.32) {\small $d'$};
\end{tikzpicture}
\caption{Three counted squares with $|z_1-z_2|=d$ and distance $d'\gg d$ from~$z_3$ to the pair. There are the groups $\{1\}$, $\{2\}$, $\{3\}$, $\{1,2\}$ and $\{1,2,3\}$, and both signs cross the five shaded annuli. The one on the right is a part of an annulus around~$z_1$ from a radius of order~$d'$ to a radius of order one. The probability of the crossings is of the order $\bigl(\frac rd\bigr)^{2\alpha}\bigl(\frac r{d'}\bigr)^\alpha\bigl(\frac d{d'}\bigr)^\alpha(d')^\alpha=r^{3\alpha}\,(d\,d')^{-\alpha}$.}\label{f.groups}
\end{figure}

\begin{proof}[Proof of Lemma~\ref{l.many.squares}]
Let $m\geq2$. We first define the groups and the annuli, then we estimate the probability of all crossings by Lemma~\ref{l.comparison}, and then we use that the heights at the centres have to agree. We choose the triadic number~$K$ in the course of the proof. It depends only on~$m$, $\rho$, $\gamma$, $\phi$ and~$\mu$, and so do the constants~$C$ and~$c$.

\emph{Groups.} We begin with $m$ groups, each of which consists of one index. In each step we choose two of the present groups whose distance is minimal, and replace them by their union. The distance of two groups is the smallest distance between a centre of the first and a centre of the second group. After $m-1$ steps only the group $\{1,\ldots,m\}$ is left. Altogether $2m-1$ groups occur, and two of them are either disjoint or one contains the other. For a group~$U$ with at least two elements let $d_U$ be the distance of the two groups of which $U$ is the union, and let $d_U=r$ if $U$ has one element. If $U$ is not the last group, let $\widehat U$ be the group that arises when $U$ is united with another group. For the last group we set $d_{\widehat U}=1$. For every group~$U$ except the last one,
\begin{equation}\label{e.groups}
d_U\leq d_{\widehat U}\,,\qquad|z_i-z_j|\geq d_{\widehat U}\ \text{ for }i\in U\,,\ j\notin U\,,
\end{equation}
and for every group
\begin{equation}\label{e.group.diam}
|z_i-z_j|\leq(m-1)\,d_U\ \text{ for }i,j\in U\,.
\end{equation}
Indeed, the minimal distance of the present groups does not decrease in the process, and all distances are at least~$r$. This gives the first inequality. It also gives~\eqref{e.group.diam}, since the centres in~$U$ are connected by at most $m-1$ segments of length at most~$d_U$. When $\widehat U$ is formed, the index~$j$ belongs to a group other than~$U$, and the distance of any two groups is at least~$d_{\widehat U}$. This is the second inequality.

Let $z_U$ be the centre~$z_i$ with the smallest index $i\in U$. If $U$ has at least two elements, we denote the two groups of which it is the union by $U_1$ and~$U_2$, in such a way that $z_U=z_{U_1}$. We choose one pair of centres $z_i$ and~$z_j$ with $i\in U_1$, $j\in U_2$ and $|z_i-z_j|=d_U$, and call $(i,j)$ the edge of~$U$. The $m-1$ edges form a tree.

\emph{Annuli.} Let $b\in\{1,2,4,\ldots\}$, and suppose that $b\leq\max_i\omega_{Q_i}<2b$ and that all events $I^*_{Q_i}(h)$ occur for some height~$h$. For a group~$U$ let $s_U$ be the smallest triadic number with $s_U\geq K\,b^{\nf1\gamma}d_U$, and let $t_U$ be the largest triadic number with $t_U\leq K^{-1}d_{\widehat U}$. For the last group we take $t_U\leq\rho$ instead. If $s_U<t_U$, let
\begin{equation*}
\mathcal A_U=\mathcal A_{z_U}\bigl(s_U,t_U;-12\,br^\gamma\bigr)\,,
\end{equation*}
and otherwise let $\mathcal A_U$ be the certain event, and say that $U$ has no annulus. We assume that $K\geq\nf2\rho$. Since all distances are at most~$2$, we have $2r\leq s_U$ and $t_U\leq\rho$, and by~\eqref{e.pin} all events~$\mathcal A_U$ occur. By~\eqref{e.pin} we also have
\begin{equation}\label{e.heights.agree}
|\psi(z_i)-h|\leq6\,br^\gamma\quad(1\leq i\leq m)\,,\qquad|\psi(z_{U_2})-\psi(z_{U_1})|\leq12\,br^\gamma\quad\text{if }|U|\geq2\,.
\end{equation}

\emph{The probability of the crossings.} Fix an index~$a$, and let $\mathcal F$ be the event that $\omega_{Q_a}\geq b$ and that $\mathcal A_U$ occurs for all groups~$U$. We claim that
\begin{equation}\label{e.all.cross}
\P[\mathcal F]\leq C\,b^C\,e^{-cb^2}\,r^{m\alpha}\prod_{|U|\geq2}d_U^{-\alpha}\,.
\end{equation}
We use Lemma~\ref{l.comparison} with one space for each group that has an annulus, and one more space for the disk around~$z_a$. They are
\begin{equation*}
\mathcal G_U^i=\mathcal G_{z_U}\bigl(\{3^is_U\leq|x-z_U|\leq3^{-i}t_U\}\bigr)\,,\qquad\mathcal G_*^0=\mathcal G_{z_a}\bigl(\overline B_{2r}(z_a)\bigr)\,,\qquad\mathcal G_*^1=\{0\}\,,
\end{equation*}
where $\mathcal G_U^i=\{0\}$ if $3^is_U\geq3^{-i}t_U$. The events are~$\mathcal A_U$, and no condition in the last space. We verify~\eqref{e.layers} with $3^g=K$. It suffices to bound the covariances of the spaces~$\mathcal G^i$, which contain the layers. Let $U\neq U'$ have annuli.

If $U$ and~$U'$ are disjoint, then their centres have a distance $d\geq\max(d_{\widehat U},d_{\widehat U'})$ by~\eqref{e.groups}. The spaces $\mathcal G_U^i$ and~$\mathcal G_{U'}^j$ belong to disks around these centres with the radii $3^{-i}t_U\leq3^{-i}K^{-1}d$ and $3^{-j}t_{U'}\leq3^{-j}K^{-1}d$. If $K\geq10$, then Lemma~\ref{l.decay}\ref{i.decay.disks} bounds the covariance by $C\,(K^{-2}3^{-i-j})^{\xi_0}$.

If $U'\subsetneq U$, then $\widehat U'\subset U$ and $d_{\widehat U'}\leq d_U$. So $\mathcal G_{U'}^i$ belongs to a disk around~$z_{U'}$ of radius $3^{-i}t_{U'}\leq3^{-i}K^{-1}d_U$, and $\mathcal G_U^j$ belongs to the exterior of a disk around~$z_U$ of radius $3^js_U\geq3^jKd_U$. The distance of the two centres is at most $(m-1)\,d_U$ by~\eqref{e.group.diam}. If $K\geq\max(3m,10)$, then Lemma~\ref{l.decay}\ref{i.decay.nested} bounds the covariance by the same quantity.

It remains to compare $\mathcal G_*^0$ with~$\mathcal G_U^j$. If $a\in U$, then $|z_a-z_U|\leq(m-1)\,d_U$, and the annulus lies outside the disk of radius $3^js_U\geq3^jKd_U$ around~$z_U$, where $d_U\geq r$. If $K\geq\max(3m,20)$, then Lemma~\ref{l.decay}\ref{i.decay.nested} gives the bound $C\,(K^{-1}3^{-j})^{\xi_0}$. If $a\notin U$, then $|z_a-z_U|\geq d_{\widehat U}\geq Kr$ and $3^{-j}t_U\leq3^{-j}K^{-1}d_{\widehat U}$, and Lemma~\ref{l.decay}\ref{i.decay.disks} gives the same bound.

This proves~\eqref{e.layers} with a constant~$C_0$ that does not depend on~$K$. The overlap of the heights in~$\mathcal A_U$ is at most $12\,K^{-\gamma}\leq b_0$ in units of the inner radius, if $K$ is large, and so the hypothesis on the densities holds by Lemma~\ref{l.layers} with a constant~$A$ that does not depend on~$K$. We now fix~$K$ so large that the comparison is possible for every number of at most $2m$ spaces. With the event $\{\omega_{Q_a}\geq b\}$ as~$\mathcal T$ we obtain
\begin{equation*}
\P[\mathcal F]\leq C\,\P[\omega_{Q_a}\geq b]^{\nf12}\prod_U\P[\mathcal A_U]\leq C\,e^{-cb^2}\prod_U\Bigl(C\,b^{\nf1\gamma}\,\frac{d_U}{d_{\widehat U}}\Bigr)^\alpha\,.
\end{equation*}
The second inequality follows from~\eqref{e.omega.tail} and~\eqref{e.cross.power}, because $\nf{s_U}{t_U}\leq C\,b^{\nf1\gamma}\,\nf{d_U}{d_{\widehat U}}$. If $U$ has no annulus, then $s_U\geq t_U$, and the corresponding factor on the right is at least one. In the last product each group with at least two elements appears once in a numerator and twice in a denominator, since it is~$\widehat{U_1}$ and~$\widehat{U_2}$. The $m$ groups with one element contribute $d_U=r$ in the numerators. This proves~\eqref{e.all.cross}.

\emph{The probability that the heights agree.} We claim that
\begin{equation}\label{e.agree}
\P\Bigl[\mathcal F\cap\bigcap_{|U|\geq2}\bigl\{|\psi(z_{U_2})-\psi(z_{U_1})|\leq12\,br^\gamma\bigr\}\Bigr]\leq\P[\mathcal F]\prod_{|U|\geq2}C\,b\,\Bigl(\frac r{d_U}\Bigr)^\gamma\,.
\end{equation}
For each group~$U$ with at least two elements we vary the stream near the centres of~$U_2$. Let $\eta\in C_c^\infty(B_{\nf13})$ with $0\leq\eta\leq1$ and $\eta=1$ on~$\overline B_{\nf1{10}}$, and let
\begin{equation*}
\chi_U(x)=1-\prod_{i\in U_2}\Bigl(1-\eta\Bigl(\frac{x-z_i}{d_U}\Bigr)\Bigr)\,.
\end{equation*}
So $\chi_U=1$ at all points within the distance~$\nf{d_U}{10}$ of a centre in~$U_2$, and $\chi_U=0$ at all points whose distance from these centres is at least~$\nf{d_U}3$. The norm of $d_U^\gamma\chi_U$ in $\dot H^{1+\gamma}(\R^2)$ does not change if lengths are measured in units of~$d_U$, and in these units $\chi_U$ is a sum of at most $2^m$ products of translates of~$\eta$. So this norm is at most~$C$. By Lemma~\ref{l.shift}\ref{i.shift.split} there is a constant $c'>0$ such that
\begin{equation}\label{e.split.many}
\psi\ \text{ has the law of }\ \psi'+c'\sum_{|U|\geq2}g_U\,d_U^\gamma\,\bigl(\chi_U-\chi_U(0)\bigr)\,,
\end{equation}
where the variables~$g_U$ are standard normal, independent of each other and of the field~$\psi'$.

We show that the functions $\chi_U$ do not change the event~$\mathcal F$, and that each of them changes only one of the differences in~\eqref{e.agree}. By~\eqref{e.groups} for the group~$U_2$, a centre that does not belong to~$U_2$ has at least the distance~$d_U$ from the centres in~$U_2$. So $\chi_U$ is one at the centres in~$U_2$ and zero at the others. Every group $U'\neq U$ is contained in~$U_2$, or disjoint from~$U_2$, or it contains~$U$. In the last case $z_{U'}$ is not a centre of~$U_2$, since otherwise it would have the smallest index in~$U$, while $z_U=z_{U_1}$.

The event~$\mathcal F$ depends only on the increments $\psi(x)-\psi(z_a)$ with $|x-z_a|\leq2r$, and on the increments $\psi(x)-\psi(z_{U'})$ with $x$ in the annulus of~$U'$, for all groups~$U'$ that have an annulus. On the disk $\overline B_{2r}(z_a)$ the function~$\chi_U$ is constant, because $2r\leq2K^{-1}d_U$. If $U'\subset U_2$, then $d_{\widehat U'}\leq d_U$, and $\chi_U=1$ on the disk of radius $t_{U'}\leq K^{-1}d_U$ around~$z_{U'}$. If $U'$ and~$U_2$ are disjoint, then by~\eqref{e.groups} the distance of~$z_{U'}$ from the centres in~$U_2$ is at least $\max(d_{\widehat U'},d_U)$, and $\chi_U=0$ on the disk of radius $t_{U'}\leq K^{-1}d_{\widehat U'}$ around~$z_{U'}$. If $U\subset U'$, then $\chi_U(z_{U'})=0$. On the annulus of~$U'$ we have $\chi_U=0$ as well, because its points have a distance of at least $Kd_{U'}\geq3m\,d_{U'}$ from~$z_{U'}$, while the support of~$\chi_U$ lies within the distance $(m-1)\,d_{U'}+\nf{d_U}3$ of this point.

Now we consider the differences. We have $\chi_U(z_{U_2})=1$ and $\chi_U(z_{U_1})=0$. Let $U'\neq U$ be another group with at least two elements. If $U'\subset U_2$, then $\chi_U=1$ at both points $z_{U_1'}$ and~$z_{U_2'}$. If $U'$ and~$U_2$ are disjoint, then $\chi_U=0$ at both points. If $U'$ contains~$U$, then each of the two groups $U_1'$ and~$U_2'$ is disjoint from~$U$ or contains~$U$, and again $\chi_U=0$ at both points.

Consequently, if we replace $\psi$ by the field in~\eqref{e.split.many}, then $\mathcal F$ depends only on~$\psi'$, and the difference $\psi(z_{U_2})-\psi(z_{U_1})$ is the sum of the corresponding difference of~$\psi'$ and of $c'd_U^\gamma g_U$. Given~$\psi'$, the event in~\eqref{e.agree} restricts each variable~$g_U$ to an interval of length~$C\,b\,(\nf r{d_U})^\gamma$. These variables are independent and have bounded densities. This proves~\eqref{e.agree}.

\emph{Conclusion.} By~\eqref{e.heights.agree}, for a given stream the heights for which all events $I_{Q_i}^*(h)$ occur are contained in an interval of length $12\,br^\gamma$. We multiply this length by the probability in~\eqref{e.agree}, insert~\eqref{e.all.cross}, and sum over~$b$ and over the index~$a$ of the largest number~$\omega_{Q_a}$. The sum over~$b$ converges. There are $m-1$ groups with at least two elements, and so
\begin{equation*}
\E\int_\R\prod_{i=1}^m\indc_{I_{Q_i}^*(h)}\,dh\leq C\,r^\gamma\cdot r^{m\alpha}\prod_{|U|\geq2}d_U^{-\alpha}\Bigl(\frac r{d_U}\Bigr)^\gamma=C\,r^{m(\gamma+\alpha)}\prod_{|U|\geq2}d_U^{-(\gamma+\alpha)}\,.
\end{equation*}
Here $\gamma+\alpha=2-D$, and the numbers~$d_U$ are the lengths of the edges of a tree. So the right side is one of the terms in~\eqref{e.many}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.counts}\ref{i.moments}]
We prove the bound for~$N_r^*$, which is not smaller than~$N_r$. Let $K$ be the largest of the constants of Lemma~\ref{l.many.squares} for $m\leq k$. We divide the mesh squares $r(n+[0,1]^2)$, $n\in\Z^2$, into $K^2$ classes according to the residues of $n$ modulo~$K$. The centres of two different squares in one class have a distance of at least~$Kr$. By H\"older's inequality, $N_r^*(S,h)^k$ is at most $K^{2(k-1)}$ times the sum of the powers of the numbers of counted squares in the different classes. So it suffices to consider one class. The $k$th power of the number of its counted squares is the number of $k$-tuples of such squares. A $k$-tuple contains $m\leq k$ different squares, and so
\begin{equation*}
\E\int_\R N_r^*(S,h)^k\,dh\leq C\,\max_{\text{classes}}\ \sum_{m=1}^k\ \sum_{(Q_1,\ldots,Q_m)}\E\int_\R\prod_{i=1}^m\indc_{I_{Q_i}^*(h)}\,dh\,,
\end{equation*}
where the inner sum is over all $m$-tuples of different squares $Q_i\subset S$ of the class. We insert~\eqref{e.many} and sum for a fixed tree over the positions of the centres. We begin with a vertex that has only one edge, then remove it from the tree, and continue. Since $0<D<2$, each such sum is at most
\begin{equation*}
\sum_{z_i:\ r\leq|z_i-z_j|\leq\sqrt2\,l}|z_i-z_j|^{D-2}\leq C\,r^{-2}\int_{|x|\leq3l}|x|^{D-2}\,dx\leq C\,r^{-2}\,l^D\,.
\end{equation*}
For the last vertex there are at most $(\nf lr)^2$ positions. Therefore the sum over the $m$-tuples is at most
\begin{equation*}
C\,r^{m(2-D)}\,\bigl(r^{-2}\,l^D\bigr)^{m-1}\,r^{-2}\,l^2=C\,r^{-mD}\,l^{2+(m-1)D}\leq C\,r^{-kD}\,l^{2+(k-1)D}\,,
\end{equation*}
where we used that $r\leq l$ and $m\leq k$.
\end{proof}

\subsection{All heights}\label{s.count.uniform}

\begin{proof}[Proof of Proposition~\ref{p.counts}\ref{i.uniform}]
We may decrease~$\delta$ and increase~$R$, and we assume that $\delta\leq4$ and that $R$ is an integer. We apply the results above with $\rho=\nf\delta4$. The point is that a square that meets a long set at the height~$h$ is counted, by Lemma~\ref{l.long.contour}, for all heights in the interval $[h-r^\gamma,h+r^\gamma]$.

First let $r\leq\nf\rho9$. Let $M_r$ be the largest integer~$n$ such that the set of heights~$h'$ with $N_r^*([-R,R]^2,h')\geq n$ has Lebesgue measure at least~$2r^\gamma$. This is a random variable. By Lemma~\ref{l.long.contour}, for every~$h\in\R$ at most~$M_r$ mesh squares of side~$r$ in $[-R,R]^2$ meet a connected set of diameter at least~$\delta$ on which $|\psi-h|\leq r^\gamma$. We divide $[-R,R]^2$ into $4R^2$ squares of side one, and use the bound~\eqref{e.count.moments} with $l=1$, which we have proved also for~$N_r^*$. For every integer $k\geq1$ this gives
\begin{equation*}
2r^\gamma\,\E[M_r^k]\leq\E\int_\R N_r^*\bigl([-R,R]^2,h'\bigr)^k\,dh'\leq C\,r^{-kD}\,,\qquad\text{that is,}\qquad\E[M_r^k]^{\nf1k}\leq C\,r^{-D-\nf\gamma k}\,.
\end{equation*}
For $\nf\rho9<r\leq1$ there are at most~$C$ mesh squares in $[-R,R]^2$. We define
\begin{equation*}
A=C+\sum_{r\leq\nf\rho9}r^{D+\eps}M_r\,.
\end{equation*}
The numbers of squares in~\ref{i.uniform} are at most $A\,r^{-D-\eps}$ for all~$r$ and~$h$. Let $q<\infty$. We choose an integer $k\geq q$ with $k>\nf\gamma\eps$. By the triangle inequality in $L^k(\P)$,
\begin{equation*}
\E[A^k]^{\nf1k}\leq C+C\sum_{r\leq\nf\rho9}r^{\eps-\nf\gamma k}<\infty\,.\qedhere
\end{equation*}
\end{proof}

\subsection{The lower bound}\label{s.count.lower}

\begin{proof}[Proof of Proposition~\ref{p.counts}\ref{i.lower}]
We first show that a square near the origin has the required property with probability at least~$c\,r^\alpha$, at every height in an interval of length~$c\,r^\gamma$ around~$\psi(z_Q)$. We start with a crossing of $\{\nf r3\leq|x-z_Q|\leq\nf13\}$ and change the stream outside this annulus, so that the two paths continue to $(1,0)$ and~$(-1,0)$. Then we compare the first two moments of the number of these squares. Let $r\leq\nf1{27}$, and let $Q$ be a mesh square of side~$r$ with $|z_Q|\leq\nf19$. Such a square meets $[-\nf12,\nf12]^2$.

\emph{Crossings with a margin.} Let $\mathcal E_Q=\mathcal A_{z_Q}(\nf r3,\nf13;0)$. By Proposition~\ref{p.quasi} its probability is at least~$c\,r^\alpha$. The stream $x\mapsto3^\gamma(\psi(z_Q+\nf x3)-\psi(z_Q))$ has the law of~$\psi$. We apply Lemma~\ref{l.access} to it, with $\eta=\nf12$ and $3^{-n}=r$, and obtain $\kappa\in(0,1)$ and a finite set $Z\subset\partial B_1$, which do not depend on~$r$ and~$Q$. We write $f=\psi-\psi(z_Q)$. Given~$\mathcal E_Q$, with probability at least~$\nf12$ the following holds. There are two crossings of the annulus, one in $\{f>\tfrac13\kappa r^\gamma\}$ and one in $\{f<-\tfrac13\kappa r^\gamma\}$. Their end points on the outer circle are $z_Q+\tfrac13\zeta_+$ and $z_Q+\tfrac13\zeta_-$ with $\zeta_\pm\in Z$, and $f>\tfrac13\kappa$ at the first and $f<-\tfrac13\kappa$ at the second one. Moreover, for $x,y$ in $\{\nf19\leq|x-z_Q|\leq\nf43\}$,
\begin{equation}\label{e.f.outside}
|f(x)|\leq\kappa^{-1}\,,\qquad|f(x)-f(y)|\leq\kappa^{-1}\,|x-y|^{\nf\gamma2}\,.
\end{equation}
In particular $\zeta_+\neq\zeta_-$. Since $Z$ is finite, we can choose for each~$Q$ a pair $(\zeta_+,\zeta_-)$ of points of~$Z$ such that all this holds for this pair with probability at least~$c\,\P[\mathcal E_Q]$. Let $\mathcal B_Q\subset\mathcal E_Q$ be this event. Note that the two paths start at points of~$Q$, because $\overline B_{\nf r3}(z_Q)\subset Q$.

\emph{Curves to the two points.} Let first $z_Q=0$. There are disjoint simple smooth curves $\Gamma_+$ and~$\Gamma_-$ in the annulus $\{\nf13\leq|x|\leq1\}$ from $\tfrac13\zeta_\pm$ to $(\pm1,0)$ which meet the inner circle only at their first point. For instance, choose angles $\theta_\pm$ of~$\zeta_\pm$ with $\theta_+<\theta_-<\theta_++2\pi$, and let $\Gamma_+$ and~$\Gamma_-$ consist of the points with the polar coordinates
\begin{equation*}
\bigl(\tfrac13(1+2u)\,,\ (1-u)\,\theta_+\bigr)\qquad\text{and}\qquad\bigl(\tfrac13(1+2u)\,,\ (1-u)\,\theta_-+u\pi\bigr)\qquad(0\leq u\leq1)\,.
\end{equation*}
At equal radii the difference of the two angles lies strictly between~$0$ and~$2\pi$. Let $\sigma\in(0,\nf16)$ be so small that $\sigma^{\nf\gamma2}\leq\nf{\kappa^2}6$. The compact set $\Gamma_+\setminus B_\sigma(\tfrac13\zeta_+)$ meets neither~$\Gamma_-$ nor~$\overline B_{\nf13}$, and the same is true with the signs exchanged. So there are functions $\chi_\pm\in C_c^\infty(\R^2)$ with values in~$[0,1]$ such that $\chi_\pm=1$ on $\Gamma_\pm\setminus B_\sigma(\tfrac13\zeta_\pm)$ and $\chi_\pm=0$ on $\overline B_{\nf13}\cup\Gamma_\mp$. We set
\begin{equation*}
G=(\kappa^{-1}+1)\,(\chi_+-\chi_-)\,.
\end{equation*}

For $|z_Q|\leq\nf19$ let $\Phi(x)=x+\chi(x)\,z_Q$, where $\chi\in C_c^\infty(B_{\nf34})$, $0\leq\chi\leq1$, $\chi=1$ on~$B_{\nf12}$ and $|\nabla\chi|\leq5$. The Lipschitz constant of~$\chi z_Q$ is less than one, and so $\Phi$ is a diffeomorphism of the plane. It is the translation by~$z_Q$ on~$B_{\nf12}$, and it is the identity outside~$B_{\nf34}$. So it maps $\overline B_{\nf13}$ onto $\overline B_{\nf13}(z_Q)$ and $\overline B_1$ onto itself. The curves $\Phi(\Gamma_\pm)$ lie in $\overline B_1\subset[-1,1]^2$, and they lead from $z_Q+\tfrac13\zeta_\pm$ to~$(\pm1,0)$. Let $G_Q=G\circ\Phi^{-1}$.

\emph{The change of the stream.} Suppose that $\mathcal B_Q$ occurs. We claim that $f+G_Q\geq\nf\kappa6$ on~$\Phi(\Gamma_+)$. Since $\overline B_1\subset\overline B_{\nf43}(z_Q)$, the bounds~\eqref{e.f.outside} hold on this curve. On the image of $\Gamma_+\cap B_\sigma(\tfrac13\zeta_+)$ we have $G_Q\geq0$. Since $\nf13+\sigma<\nf12$, the map~$\Phi$ is the translation by~$z_Q$ there, and so the points of this image have a distance of less than~$\sigma$ from $z_Q+\tfrac13\zeta_+$. By~\eqref{e.f.outside}, $f>\nf\kappa3-\kappa^{-1}\sigma^{\nf\gamma2}\geq\nf\kappa6$ on it. The rest of the curve is the image of $\Gamma_+\setminus B_\sigma(\tfrac13\zeta_+)$, where $\chi_+=1$ and $\chi_-=0$, and there $f+G_Q\geq-\kappa^{-1}+\kappa^{-1}+1=1$. In the same way $f+G_Q\leq-\nf\kappa6$ on~$\Phi(\Gamma_-)$. The function~$G_Q$ vanishes on $\overline B_{\nf13}(z_Q)$, and so the crossings of the annulus are not changed.

We set $c_2=\nf\kappa{12}$, and we let $\mathcal T_Q$ be the event that $Q$ contains two points that are joined within $[-1,1]^2$ to $(1,0)$ and to $(-1,0)$, by a path in $\{\psi-\psi(z_Q)>2c_2r^\gamma\}$ and by a path in $\{\psi-\psi(z_Q)<-2c_2r^\gamma\}$, respectively. We have shown that $\mathcal T_Q$ occurs for the stream $\psi+G_Q$ if $\mathcal B_Q$ occurs for~$\psi$, since $r<1$. Because $|z_Q|\leq\nf19$, we have $G_Q(0)=0$. By Lemma~\ref{l.shift}\ref{i.shift.H} there is $w\in\mathcal H$ such that the shift by~$w$ replaces $\psi$ by~$\psi+G_Q$, and $\|w\|\leq C$ uniformly in~$Q$ and~$r$, because there are only finitely many functions~$G$ and the derivatives of~$\Phi^{-1}$ are bounded uniformly in~$z_Q$. The event~$\mathcal E_Q$ depends only on the increments $\psi(x)-\psi(z_Q)$ with $|x-z_Q|\leq\nf13$. The shift by~$w$ does not change these variables, and this means that they are orthogonal to~$W(w)$. By Lemma~\ref{l.relative},
\begin{equation}\label{e.TQ}
\P[\mathcal T_Q]\geq e^{-\|w\|^2}\,\frac{\P[\mathcal B_Q]^2}{\P[\mathcal E_Q]}\geq c\,\P[\mathcal E_Q]\geq c\,r^\alpha\,.
\end{equation}

\emph{The first two moments.} For $h\in\R$ let $M_r(h)$ be the number of mesh squares~$Q$ of side~$r$ with $|z_Q|\leq\nf19$ that contain two points that are joined within $[-1,1]^2$ to $(1,0)$ and to~$(-1,0)$, by a path in $\{\psi-h>c_2r^\gamma\}$ and by a path in $\{\psi-h<-c_2r^\gamma\}$, respectively. If $\mathcal T_Q$ occurs, then $Q$ is counted in~$M_r(h)$ for all heights with $|h-\psi(z_Q)|\leq c_2r^\gamma$. There are at least $c\,r^{-2}$ squares~$Q$, and so~\eqref{e.TQ} gives
\begin{equation}\label{e.M.first}
\E\int_\R M_r(h)\,dh\geq c\,r^{-2}\cdot2c_2\,r^\gamma\cdot r^\alpha=c\,r^{-D}\,.
\end{equation}
The points $(\pm1,0)$ have a distance of more than~$\nf12$ from~$z_Q$. Therefore $M_r(h)\leq N_r([-1,1]^2,h)$ with $\rho=\nf12$, and by~\ref{i.moments} with $k=2$, for the four squares of side $l=1$ in $[-1,1]^2$,
\begin{equation}\label{e.M.second}
\E\int_\R M_r(h)^2\,dh\leq C\,r^{-2D}\,.
\end{equation}

\emph{An independent height.} If $M_r(h)>0$, then $\psi(-1,0)<h<\psi(1,0)$, and so $|h|\leq\Psi$ with $\Psi=\max(|\psi(1,0)|,|\psi(-1,0)|)$. For $L<\infty$ the Cauchy--Schwarz inequality and~\eqref{e.M.second} give
\begin{equation*}
\E\int_{|h|>L}M_r(h)\,dh\leq\Bigl(\E\int_\R M_r(h)^2\,dh\Bigr)^{\nf12}\,\E\bigl[2\Psi\,\indc_{\{\Psi>L\}}\bigr]^{\nf12}\leq C\,r^{-D}\,\E\bigl[\Psi\,\indc_{\{\Psi>L\}}\bigr]^{\nf12}\,.
\end{equation*}
We fix $L$, independently of~$r$, such that this is at most half of the right side of~\eqref{e.M.first}. On $[-L,L]$ the density of~$\mathsf Z$ is bounded from below, and everywhere it is at most one. Hence $\E[M_r(\mathsf Z)]\geq c\,r^{-D}$ and $\E[M_r(\mathsf Z)^2]\leq C\,r^{-2D}$. By the Paley--Zygmund inequality
\begin{equation*}
\P\Bigl[M_r(\mathsf Z)\geq\tfrac12\,\E[M_r(\mathsf Z)]\Bigr]\geq\frac{\E[M_r(\mathsf Z)]^2}{4\,\E[M_r(\mathsf Z)^2]}\geq c\,.
\end{equation*}
This proves~\ref{i.lower}, if $c_1\leq c_2$ is small.
\end{proof}

\subsection{The dimension of contours}\label{s.count.dimension}

\begin{proof}[Proof of Corollary~\ref{c.dimension}]
\emph{Contours are bounded.} By Lemma~\ref{l.support} the event that $\psi>1$ on the circle $\{|x|=1\}$ has positive probability. The replacement of $\psi$ by $3^{-\gamma}\psi(3\,\cdot)$ amounts, by~\eqref{e.psi}, to the shift $W_l\mapsto W_{3l}$ of independent and identically distributed noises, which is ergodic. So almost surely there are infinitely many~$n$ with $\psi>3^{\gamma n}$ on $\{|x|=3^n\}$. A contour at a height~$h$ cannot meet such a circle if $3^{\gamma n}>h$, and therefore it is bounded. By Proposition~\ref{p.counts}\ref{i.uniform}, applied with rational $\eps,\delta>0$ and integers~$R$, its upper box dimension is at most~$D$.

\emph{One contour that is seen at infinitely many scales.} Let $\mathsf Z$ be as in Proposition~\ref{p.counts}\ref{i.lower}, and let $\rho=\nf14$. Every square of side~$r$ that is counted in~\ref{i.lower} is also counted in $N_r(S,\mathsf Z)$, for the mesh square~$S$ of side $l\geq r$ that contains it. By~\ref{i.moments} with $k=2$, the sum over the mesh squares of side~$l$ in $[-2,2]^2$ satisfies
\begin{equation*}
\E\sum_SN_r(S,\mathsf Z)^2\leq C\,l^{-2}\cdot r^{-2D}\,l^{2+D}=C\,r^{-2D}\,l^D\,.
\end{equation*}
Let $K<\infty$. By Markov's inequality, for each small~$r$, the bounds
\begin{equation}\label{e.coarse}
\sum_SN_r(S,\mathsf Z)^2\leq K\,(1+j)^2\,r^{-2D}\,l^D\qquad\text{for all }\ l=3^{-j}\in[r,1]
\end{equation}
fail with a probability of at most $\nf CK$. We choose $K$ so that this is less than $\nf{c_1}2$. Then \eqref{e.coarse} and the event in~\ref{i.lower} occur together with probability at least~$\nf{c_1}2$, for each small~$r$. Hence with probability at least~$\nf{c_1}2$ they occur together for infinitely many~$r$. We call this event~$\mathcal V$.

On~$\mathcal V$ let $G_+$ and~$G_-$ be the connected components of $\{\psi>\mathsf Z\}\cap[-1,1]^2$ and $\{\psi<\mathsf Z\}\cap[-1,1]^2$ that contain $(1,0)$ and~$(-1,0)$. The compact set $\{\psi=\mathsf Z\}\cap[-1,1]^2$ separates these two points in $[-1,1]^2$. Since a closed square is unicoherent, one connected component~$\Gamma$ of this set does so as well; see~\cite{Sto49} and \cite[Theorem~2.10]{Dyb26}. A square counted in~\ref{i.lower} contains a point of~$G_+$ and a point of~$G_-$. The segment between them lies in the square and in~$[-1,1]^2$, and it meets~$\Gamma$, because otherwise $\Gamma$ would not separate. So the same set~$\Gamma$ meets at least $c_1r^{-D}$ mesh squares of side~$r$, for infinitely many~$r$.

\emph{Its box dimension.} Fix $l=3^{-j}$, and let $n_l$ be the number of mesh squares of side~$l$ that meet~$\Gamma$. For one of the infinitely many $r\leq l$, the Cauchy--Schwarz inequality and~\eqref{e.coarse} give
\begin{equation*}
c_1\,r^{-D}\leq\sum_{S\cap\Gamma\neq\emptyset}N_r(S,\mathsf Z)\leq n_l^{\nf12}\,\bigl(K\,(1+j)^2\,r^{-2D}\,l^D\bigr)^{\nf12}\,,
\qquad\text{and so}\qquad n_l\geq\frac{c_1^2}{K\,(1+j)^2}\,l^{-D}\,.
\end{equation*}
This holds for all~$l$. So the contour that contains~$\Gamma$ has lower box dimension at least~$D$, and its box dimension is equal to~$D$.

\emph{Probability one.} By Fubini's theorem there is a fixed~$h$ such that $\mathcal V$ has positive probability given $\mathsf Z=h$. This is an event for~$\psi$, and by ergodicity it occurs almost surely for $3^{-\gamma n}\psi(3^n\,\cdot)$ with some $n\in\Z$. Since dilations preserve the box dimension, $\psi$ then has a contour of box dimension~$D$.
\end{proof}
\section{The barrier and the lower bound}\label{s.barrier}

In this section we prove Proposition~\ref{p.barrier} and the two lower bounds for~$c$ that were used in Section~\ref{s.proof.diffusivity}. The first one has the correct power of~$\nu$ when $F\geq0$, and the second one is what remains when $F<0$.

\begin{proposition}[Lower bound]\label{p.lower}
There is $c_0>0$ such that $c(\nu)\geq c_0\,\nu^{-\nf F\gamma}$ for all $0<\nu\leq1$.
\end{proposition}

\begin{lemma}\label{l.bounded.below}
If $\sup_{0<\nu\leq1}c(\nu)<\infty$, then $\inf_{0<\nu\leq1}c(\nu)>0$.
\end{lemma}

The barrier realizes the computation~\eqref{e.heuristic.cost}. If the stream is low near the centre of a ring and high around it, then there are contours that go around the ring, at every height in between, and we take a function that is constant on them, equal to one inside and to zero outside. It is only as regular as the stream, and we smooth it at the length~$r$ at which the oscillation~$r^\gamma$ of the stream is comparable with~$\nu$. The cost is then controlled by the number of mesh squares of side~$r$ that the contours visit.

A barrier around a ring has mean gradient zero on a square that contains the ring. We therefore look at it on a square of side one whose centre lies on the ring. There it decreases from one to zero.

\subsection{Flooding a ring from outside}\label{s.flooding}

The pieces of contours that we need are the shores of a flood. In this subsection the stream is a deterministic continuous function. Let $E=\{\nf34\leq|x|\leq\nf54\}$, and suppose that
\begin{equation}\label{e.low.high}
\psi\in C(E)\,,\qquad\psi\leq-1\ \text{ on }\{|x|=\nf34\}\,,\qquad\psi\geq1\ \text{ on }\{|x|=\nf54\}\,.
\end{equation}
Let $\mathbb S=\R^2\cup\{\infty\}$ be the sphere. For $h\in(-1,1)$ let $K_h$ be the connected component that contains~$\infty$ of the compact set
\begin{equation*}
\{|x|\geq\nf54\}\cup\{\infty\}\cup\{x\in E:\psi(x)\geq h\}\,.
\end{equation*}
We may think of~$-\psi$ as the height of the land and of $\{|x|>\nf54\}$ as the sea. When the water stands at the height~$-h$, it covers those points of~$E$ with $-\psi\leq-h$ that are connected to the sea, and $K_h$ is the region under water. By~\eqref{e.low.high} it does not meet the disk $\{|x|\leq\nf34\}$. Let $U_h$ be the connected component of $\mathbb S\setminus K_h$ that contains this disk, and let $\Gamma_h=\partial U_h$ (Figure~\ref{f.flood}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=2.35]
\fill[blue!9] (-1.75,-1.62) rectangle (2.0,1.62);
\draw[densely dotted] (0,0) circle (1.25);
\fill[white] plot[smooth cycle,tension=0.75] coordinates {(1.08,0.05)(0.93,0.45)(0.78,0.86)(0.28,1.06)(-0.22,0.93)(-0.66,0.98)(-1.02,0.52)(-0.92,0.02)(-1.12,-0.44)(-0.70,-0.86)(-0.18,-0.94)(0.32,-1.12)(0.72,-0.78)(0.88,-0.36)};
\draw[very thick,blue!60!black] plot[smooth cycle,tension=0.75] coordinates {(1.08,0.05)(0.93,0.45)(0.78,0.86)(0.28,1.06)(-0.22,0.93)(-0.66,0.98)(-1.02,0.52)(-0.92,0.02)(-1.12,-0.44)(-0.70,-0.86)(-0.18,-0.94)(0.32,-1.12)(0.72,-0.78)(0.88,-0.36)};
\draw[thick,blue!35!black] plot[smooth cycle,tension=0.75] coordinates {(0.93,0.04)(0.84,0.40)(0.62,0.76)(0.22,0.86)(-0.24,0.83)(-0.62,0.74)(-0.86,0.38)(-0.83,-0.02)(-0.90,-0.40)(-0.58,-0.72)(-0.16,-0.83)(0.28,-0.90)(0.63,-0.66)(0.81,-0.30)};
\fill[orange!25] (0,0) circle (0.75);
\draw[densely dotted] (0,0) circle (0.75);
\draw[thick] (-0.5,-0.5) rectangle (0.5,0.5);
\draw[thick,dashed] (0.5,-0.5) rectangle (1.5,0.5);
\node at (0,0) {$Q_0$}; \node at (1.33,-0.33) {$S$};
\node at (0,0.62) {\small $V=1$}; \node at (-1.38,1.35) {\small $V=0$};
\node[blue!60!black] at (-0.98,-0.98) {$\Gamma_{h'}$};
\draw[->,thin] (1.55,1.15) node[right] {$\Gamma_h$} -- (0.80,0.47);
\node at (1.62,-1.3) {\small $K_{h'}$};
\end{tikzpicture}
\caption{The regions of Section~\ref{s.flooding}. The dotted circles have the radii $\nf34$ and~$\nf54$. For $h<h'$ the set~$\Gamma_{h'}$ surrounds~$\Gamma_h$, and the shaded region outside~$\Gamma_{h'}$ contains the flooded set~$K_{h'}$. The function~$V$ varies only within the distance~$r$ of the sets~$\Gamma_h$. On the square~$S$ (dashed) it decreases from one, on the left side, to zero, on the right side.}\label{f.flood}
\end{figure}

\begin{lemma}\label{l.flood}
Assume~\eqref{e.low.high}, and let $-1<h<h'<1$. Then $U_h\subset U_{h'}\subset\{|x|<\nf54\}$, the set $\Gamma_h$ is compact and connected, $\psi=h$ on~$\Gamma_h\subset E$, and $\diam\Gamma_h\geq\nf32$.
\end{lemma}

\begin{proof}
We have $K_{h'}\subset K_h$, and therefore $U_h\subset U_{h'}$. The second inclusion holds because $K_{h'}$ contains $\{|x|\geq\nf54\}$. The boundary of a component of the complement of a compact connected subset of the sphere is connected; see~\cite{Newman} or \cite[Corollary~2.14]{Dyb26}. So $\Gamma_h$ is connected.

The set~$U_h$ is a component of the open set $\mathbb S\setminus K_h$, and so $\Gamma_h\subset K_h$. Let $x\in\Gamma_h$. Then $|x|\leq\nf54$ by the first part, and since $x\in K_h$ we have $x\in E$ and $\psi(x)\geq h$. Suppose that $\psi(x)>h$. Then $|x|>\nf34$, and by continuity a small disk around~$x$ is contained in $\{|y|\geq\nf54\}\cup\{y\in E:\psi(y)\geq h\}$. The disk is connected and contains the point~$x$ of~$K_h$, hence it is contained in~$K_h$. This contradicts $x\in\partial U_h$. So $\psi(x)=h$.

Finally, $U_h$ is bounded and contains the disk $\{|x|\leq\nf34\}$. Each of two opposite rays from the origin meets~$\Gamma_h$, at a distance of at least~$\nf34$ from the origin.
\end{proof}

We define $P:\R^2\to[-\nf12,\nf12]$ by
\begin{equation}\label{e.P}
P(x)=\sup\bigl\{h\in(-\nf12,\nf12):x\notin U_h\bigr\}\,,\qquad\text{and }P(x)=-\nf12\text{ if there is no such }h\,.
\end{equation}

\begin{lemma}\label{l.P}
Assume~\eqref{e.low.high}.
\begin{enumerate}[label=(\roman*)]
\item\label{i.P.values} $P=-\nf12$ on $\{|x|\leq\nf34\}$, $P=\nf12$ on $\{|x|\geq\nf54\}$, and $P=\psi=h$ on~$\Gamma_h$ for $|h|<\nf12$.
\item\label{i.P.cross} Let $G\subset\R^2$ be connected and $\inf_GP<h<\sup_GP$. Then $G$ meets~$\Gamma_h$.
\item\label{i.P.osc} For every disk $G\subset\R^2$ on which $P$ is not constant, $\osc_GP\leq\osc_{G\cap E}\psi$. In particular $P$ is continuous.
\end{enumerate}
\end{lemma}

\begin{proof}
Since the sets~$U_h$ increase with~$h$, the set in~\eqref{e.P} is an interval with left end~$-\nf12$, if it is not empty. This gives two implications for $|h|<\nf12$:
\begin{equation}\label{e.P.two}
P(x)<h\ \Longrightarrow\ x\in U_h\,,\qquad\qquad P(x)>h\ \Longrightarrow\ x\notin U_h\,.
\end{equation}

\ref{i.P.values} The first two statements follow from $\{|x|\leq\nf34\}\subset U_h\subset\{|x|<\nf54\}$. Let $x\in\Gamma_h$. Since $U_h$ is open, $x\notin U_h$, and so $P(x)\geq h$. Let $h<k<\nf12$. By Lemma~\ref{l.flood}, $\psi(x)=h<k$, and $|x|<\nf54$ because $\psi\geq1$ on the outer circle. So $x$ does not belong to the closed set~$K_k$, and a small disk around~$x$ does not meet~$K_k$. This disk contains a point of $U_h\subset U_k$, and so it is contained in the component~$U_k$. In particular $x\in U_k$, and since this holds for all $k\in(h,\nf12)$, we have $P(x)\leq h$.

\ref{i.P.cross} We have $|h|<\nf12$. There are $x,y\in G$ with $P(x)<h<P(y)$. By~\eqref{e.P.two}, $x\in U_h$ and $y\notin U_h$. A connected set that contains a point of~$U_h$ and a point outside~$U_h$ meets the boundary of~$U_h$.

\ref{i.P.osc} By \ref{i.P.cross} and~\ref{i.P.values}, every $h$ strictly between $\inf_GP$ and $\sup_GP$ is a value of~$\psi$ on $G\cap E$. The continuity of~$P$ follows from that of~$\psi$.
\end{proof}

The point of~\ref{i.P.values} is that $P$ agrees with the stream wherever it varies. The next lemma relates the variation of~$P$ to the events~$I_Q(h)$ of Section~\ref{s.statements}, with $\rho=\nf34$.

\begin{lemma}\label{l.arms}
Let $\psi\in C(\R^2)$ satisfy~\eqref{e.low.high}, let $r\leq\nf1{27}$, and let $Q$ be a mesh square of side~$r$. If $\inf_{B_{2r}(z_Q)}P<h<\sup_{B_{2r}(z_Q)}P$, then $I_Q(h)$ occurs. Consequently
\begin{equation*}
\osc_{B_{2r}(z_Q)}P\leq\int_{-\nf12}^{\nf12}\indc_{I_Q(h)}\,dh\,.
\end{equation*}
\end{lemma}

\begin{proof}
Choose $h_-$ and~$h_+$ with $\inf P<h_-<h<h_+<\sup P$, where the infimum and the supremum are over $B_{2r}(z_Q)$. By Lemma~\ref{l.P}\ref{i.P.cross} the disk $B_{2r}(z_Q)$ meets~$\Gamma_{h_+}$. This is a connected set on which $\psi=h_+>h$, and so it is contained in one connected component of the open set~$\{\psi>h\}$. Since $\diam\Gamma_{h_+}\geq\nf32$, it contains a point at a distance of at least~$\nf34$ from~$z_Q$. A connected open set is connected by paths. So there is a path in $\{\psi>h\}$ from $B_{2r}(z_Q)$ to the circle $\partial B_{\nf34}(z_Q)$. In the same way $\Gamma_{h_-}$ gives a path in $\{\psi<h\}$.
\end{proof}

\subsection{The trial and its cost}\label{s.trial}

We return to the random stream and prove Proposition~\ref{p.barrier}\ref{i.barrier.cost}. On the ring event~$\cR$ let
\begin{equation*}
m=\frac12\Bigl(\max_{|x|=\nf34}\psi+\min_{|x|=\nf54}\psi\Bigr)\,.
\end{equation*}
Then $\psi-m$ satisfies~\eqref{e.low.high}. Let $P$ be the function~\eqref{e.P} that belongs to~$\psi-m$. Let $\eta\in C_c^\infty(B_1)$ be nonnegative and radial with integral one, let $\eta_r=r^{-2}\eta(\cdot/r)$, and define
\begin{equation*}
P_r=P*\eta_r\,,\qquad V=\tfrac12-P_r\,,\qquad q=(P_r+m)\,J\nabla V\,.
\end{equation*}

\begin{proof}[Proof of Proposition~\ref{p.barrier}\ref{i.barrier.cost}]
\emph{The values of~$V$.} The function~$V$ is smooth and takes values in~$[0,1]$. If $x\in Q_0$, then $|x|\leq\nf1{\sqrt2}$ and $|x|+r<\nf34$. So $P=-\nf12$ on~$B_r(x)$, and $V(x)=1$. If $|x|\geq\nf54+r$, then $V(x)=0$. Since $\nf54+r<\nf32$, the function~$V$ vanishes outside a compact subset of the interior of~$3Q_0$.

\emph{The flux.} Since $J\nabla V$ is orthogonal to~$\nabla V$, we have $q\cdot\nabla V=0$. Let $g$ be a Lipschitz function. Because $P_r=\nf12-V$, the field
\begin{equation*}
g(V)\,q=g(V)\,(\tfrac12-V+m)\,J\nabla V=J\nabla\bigl(G(V)\bigr)\,,\qquad G(t)=\int_0^tg(s)\,(\tfrac12-s+m)\,ds\,,
\end{equation*}
is a rotated gradient. Its divergence is zero. This proves~\eqref{e.barrier.flux}.

\emph{The place of the cost.} If $\nabla V(x)=0$, then $q(x)=0$. Let $\nabla V(x)\neq0$. Then $P$ is not constant on~$B_r(x)$, and we choose~$h$ strictly between the infimum and the supremum of~$P$ on this disk. By Lemma~\ref{l.P}\ref{i.P.cross}, $B_r(x)$ meets the set~$\Gamma_h$ that belongs to~$\psi-m$. By Lemma~\ref{l.flood} this is a connected subset of $\{\nf34\leq|y|\leq\nf54\}$ of diameter at least~$\nf32$, on which $\psi=m+h$.

\emph{The cost at a point.} By the definition of~$q$,
\begin{equation}\label{e.cost.P}
\cE_\nu(V,q)=\Bigl(\nu+\nu^{-1}\bigl|P_r-(\psi-m)\bigr|^2\Bigr)|\nabla P_r|^2\,.
\end{equation}
Let $Q$ be a mesh square of side~$r$, and $x\in Q$. Then $B_r(x)\subset B_{2r}(z_Q)$. We claim that
\begin{equation}\label{e.pointwise}
\begin{aligned}
|\nabla P_r(x)|&\leq C\,r^{-1}\osc_{B_{2r}(z_Q)}P\,,\\
\bigl|P_r(x)-(\psi(x)-m)\bigr|&\leq2\osc_{B_{2r}(z_Q)}\psi\qquad\text{if }\nabla P_r(x)\neq0\,.
\end{aligned}
\end{equation}
The first bound holds because $\int\nabla\eta_r=0$ and $\int|\nabla\eta_r|\leq Cr^{-1}$. If $\nabla P_r(x)\neq0$, then $P$ is not constant on~$B_r(x)$. By Lemma~\ref{l.P} there is a point $y\in B_r(x)$ with $P(y)=\psi(y)-m$, and
\begin{equation*}
\bigl|P_r(x)-(\psi(x)-m)\bigr|\leq|P_r(x)-P(y)|+|\psi(y)-\psi(x)|\leq\osc_{B_r(x)}P+\osc_{B_r(x)}\psi\leq2\,\osc_{B_r(x)}\psi\,.
\end{equation*}

\emph{The cost of a square.} Recall that $\osc_{B_{2r}(z_Q)}\psi\leq r^\gamma\omega_Q$, and that $r^\gamma\leq\nu<(3r)^\gamma$. We insert~\eqref{e.pointwise} into~\eqref{e.cost.P} and integrate over~$Q$, whose area is~$r^2$:
\begin{equation}\label{e.cost.Q}
\int_Q\cE_\nu(V,q)\leq C\,r^\gamma\omega_Q^2\,\Bigl(\osc_{B_{2r}(z_Q)}P\Bigr)^2\leq C\,r^{2\gamma}\omega_Q^3\int_\R\indc_{I_Q(h+m)}\,dh\,.
\end{equation}
In the second step we bounded one of the two factors $\osc P$ by $r^\gamma\omega_Q$, with Lemma~\ref{l.P}\ref{i.P.osc}, and the other one with Lemma~\ref{l.arms}. The height~$m$ is random, but the integral over all heights does not depend on it.

\emph{The sum.} The left side of~\eqref{e.cost.Q} is zero unless $Q$ is contained in the fixed square~$[-2,2]^2$, and there are $16\,r^{-2}$ such squares. By Proposition~\ref{p.counts}\ref{i.one} with $k=3$ and $\rho=\nf34$,
\begin{equation*}
\E\Bigl[\indc_\cR\int_{\R^2}\cE_\nu(V,q)\Bigr]\leq C\,r^{2\gamma}\cdot r^{-2}\cdot r^{\gamma+\alpha}=C\,r^{3\gamma+\alpha-2}=C\,r^F\,.
\end{equation*}
\end{proof}

If we smooth at another small length~$s$, then the same computation bounds the two terms of the expected cost by $C\nu\,s^{\gamma-D}$ and $C\nu^{-1}s^{3\gamma-D}$. The two bounds are of the same order when $s^\gamma$ is of the order of~$\nu$, which is our choice.

\subsection{The cost on small squares}\label{s.local.cost}

For the motion of the particle we need a bound for the cost on every small square, as explained in Section~\ref{s.strategy.particle}. It has the additional factor~$l^\beta$, because on a square of side~$l$ only those contours contribute whose heights are attained by~$\psi$ within the distance~$2r$ of the square.

\begin{proof}[Proof of Proposition~\ref{p.barrier}\ref{i.barrier.local}]
Let $\beta\in(0,\gamma)$ and $\xi>0$. Since $l\leq1$ and $0\leq V\leq1$, the statement becomes stronger if we increase~$\beta$, and we may assume that $6(\gamma-\beta)<\xi$. Let $E'=\{\nf12\leq|x|\leq\nf32\}$. For $M<\infty$ let $\cR_M$ be the event that $\cR$ occurs and $|\psi(x)-\psi(y)|\leq M|x-y|^\beta$ for all $x,y\in E'$. By the regularity of the stream (Lemma~\ref{l.support}) we can fix~$M$ so that $\P[\cR_M]\geq\nf34\P[\cR]$. In the following $C$ may depend on $M$, $\beta$ and~$\xi$, and $r$ is so small that every disk $B_{2r}(z_Q)$ on which $P$ is not constant is contained in~$E'$. Let
\begin{equation*}
\cE=3^\gamma r^\gamma|\nabla V|^2+r^{-\gamma}|q-\psi J\nabla V|^2\,,
\end{equation*}
so that $\cE_\nu(V,q)\leq\cE$ for all $\nu\in[r^\gamma,(3r)^\gamma)$ at once. The bounds of Section~\ref{s.trial} hold for~$\cE$, with the same proof.

\emph{The regularity of~$V$.} Let $x$ and~$y$ be points with $P(x)\neq P(y)$, and let $G$ be the disk of radius $|x-y|$ around their midpoint. By Lemma~\ref{l.P}\ref{i.P.osc}, on~$\cR_M$,
\begin{equation*}
|P(x)-P(y)|\leq\osc_{G\cap E}\psi\leq2M\,|x-y|^\beta\,.
\end{equation*}
The convolution with~$\eta_r$ preserves this bound, and so $|V(x)-V(y)|\leq2M|x-y|^\beta$.

\emph{The supremum.} If $P$ is not constant on $B_{2r}(z_Q)$, then on $\cR_M$ the oscillation of~$\psi$ on this disk, and hence that of~$P$, is at most~$Cr^\beta$. By~\eqref{e.cost.P} and~\eqref{e.pointwise},
\begin{equation*}
\cE\leq C\bigl(r^\gamma+r^{2\beta-\gamma}\bigr)\,r^{2\beta-2}\leq C\,r^{4\beta-\gamma-2}\leq C\,r^{3\gamma-2-\xi}\,.
\end{equation*}

\emph{One square.} In the same way we have, with one of the factors $\osc P$ kept,
\begin{equation*}
\int_Q\cE\leq C\,r^{3\beta-\gamma}\osc_{B_{2r}(z_Q)}P
\end{equation*}
for every mesh square~$Q$ of side~$r$. Let $S$ be a mesh square of side~$l\in[r,1]$, and let $J_S$ be the set of all heights~$h$ which lie strictly between the infimum and the supremum of $P+m$ on $B_{2r}(z_Q)$ for some mesh square $Q\subset S$ of side~$r$. By Lemma~\ref{l.P} every such height is a value of~$\psi$ at a point of~$E'$ within the distance~$2r$ of~$S$. Hence $J_S$ is contained in an interval of length~$C\,l^\beta$. By Lemma~\ref{l.arms}, $\osc_{B_{2r}(z_Q)}P$ is at most the measure of the set of all $h\in J_S$ for which $I_Q(h)$ occurs. We sum over the squares $Q\subset S$ and use the Cauchy--Schwarz inequality:
\begin{equation*}
\int_S\cE\leq C\,r^{3\beta-\gamma}\int_{J_S}N_r(S,h)\,dh\leq C\,r^{3\beta-\gamma}\,l^{\nf\beta2}\Bigl(\int_\R N_r(S,h)^2\,dh\Bigr)^{\nf12}\,.
\end{equation*}
By Proposition~\ref{p.counts}\ref{i.moments} with $k=2$,
\begin{equation}\label{e.second.moment}
\E\Bigl[\indc_{\cR_M}\Bigl(\int_S\cE\Bigr)^2\Bigr]\leq C\,r^{6\beta-2\gamma-2D}\,l^{2+D+\beta}\,.
\end{equation}

\emph{All squares.} By Chebyshev's inequality and~\eqref{e.second.moment}, the probability that $\cR_M$ occurs and $\int_S\cE>r^{F-\xi}l^\beta$ is at most
\begin{equation*}
C\,r^{6\beta-2\gamma-2D-2F+2\xi}\,l^{2+D-\beta}=C\,r^{2\xi-6(\gamma-\beta)}\,l^{2+D-\beta}\,,
\end{equation*}
where we used that $F=2\gamma-D$. Only squares~$S$ that meet $[-2,2]^2$ matter, and there are at most $Cl^{-2}$ of them of side~$l$. Since $D>1>\beta$, the sum over these squares and over all triadic $l\in[r,1]$ is at most $C\,r^{2\xi-6(\gamma-\beta)}\leq C\,r^\xi$. The sum of $C\,r^\xi$ over all triadic $r\leq r_0$ is less than $\nf14\P[\cR]$ if $r_0$ is small. Let $\cR'$ be the event that $\cR_M$ occurs and that $\int_S\cE\leq r^{F-\xi}l^\beta$ for all these squares and all triadic $r\leq r_0$. Then $\P[\cR']\geq\nf12\P[\cR]$. An arbitrary square of side $l\in[r,1]$ is covered by four mesh squares whose side is the smallest triadic number not less than~$l$. This proves~\eqref{e.barrier.local}.

\emph{The dependence on the stream.} By~\eqref{e.cost.P}, $\cE$ depends only on $P$ and on $\psi-m$ in the region where $\nabla P_r\neq0$, that is, on the increments of~$\psi$ in~$E'$. The same is true for the events $\cR$, $\cR_M$ and~$\cR'$.
\end{proof}

\subsection{A square that sees the barrier}\label{s.translated}

We prove Proposition~\ref{p.lower}. Let $S=(\nf12,\nf32)\times(-\nf12,\nf12)$ be the unit square to the right of~$Q_0$. Its left side is a side of~$Q_0$, and its right side is contained in a side of~$3Q_0$. The pair $(V,q)$ is not a solution of the equation, but by Lemma~\ref{l.replacement} the solution with the same boundary values costs no more.

\begin{proof}[Proof of Proposition~\ref{p.lower}]
First let $\nu<3^{-2\gamma}$, and let $r\leq\nf1{27}$ be the triadic number with $r^\gamma\leq\nu<(3r)^\gamma$. On the ring event let $V$ and~$q$ be as in Proposition~\ref{p.barrier}, let $u$ be the solution of Lemma~\ref{l.replacement}, and let $\Sigma=\nu\int_S|\nabla u|^2$. Since $u$ and~$V$ have the same boundary values, and $V=1$ on the left side of~$S$ and $V=0$ on the right side,
\begin{equation*}
\int_S\partial_1u=\int_S\partial_1V=-1\,.
\end{equation*}
In particular $\Sigma>0$. We use the functions~$-tu$, $t>0$, in the definition~\eqref{e.CC} of~$\CC_\nu(S)$, with $e=e_1$. The square~$S$ has area one, and so
\begin{equation*}
e_1\cdot\CC_\nu(S)e_1\geq\sup_{t>0}\bigl(2t-t^2\Sigma\bigr)=\Sigma^{-1}\,.
\end{equation*}
By Lemma~\ref{l.CC} the mean of the left side is~$c(\nu)$. By the Cauchy--Schwarz inequality, Lemma~\ref{l.replacement} and~\eqref{e.barrier.cost},
\begin{equation*}
c(\nu)\geq\E\bigl[\indc_\cR\,\Sigma^{-1}\bigr]\geq\frac{\P[\cR]^2}{\E[\indc_\cR\,\Sigma]}\geq\frac{\P[\cR]^2}{C\,r^F}\,.
\end{equation*}
This is at least $c\,\nu^{-\nf F\gamma}$, because $\nu$ and $r^\gamma$ differ by at most the factor~$3^\gamma$. For $3^{-2\gamma}\leq\nu\leq1$ we use that $\nu\mapsto\nu\,c(\nu)$ is nondecreasing (Lemma~\ref{l.CC}). With $\nu_0=\nf12\,3^{-2\gamma}$ it gives $c(\nu)\geq\nu_0\,c(\nu_0)>0$.
\end{proof}

\subsection{The effective diffusivity is bounded}\label{s.bounded.below}

If $F<0$, then the bound of Proposition~\ref{p.lower} tends to zero with~$\nu$. The function~$c$ does not. This is a statement about the solution~$u$ with affine boundary values. If $c$ is bounded, then the coarse-grained inverse controls the mean gradient of~$u$ on every small square, and the energy that the stream can feed into~$u$ is a convergent sum over the scales.

\begin{proof}[Proof of Lemma~\ref{l.bounded.below}]
Suppose that $c\leq M$ on~$(0,1]$, with $M\geq1$. Let $0<\nu\leq1$, let $u$ be the solution of $\nabla\cdot((\nu I+\psi J)\nabla u)=0$ in the unit square~$Q$ with $u=x_1$ on~$\partial Q$, and let $\Sigma=\nu\int_Q|\nabla u|^2$. We test the equation with $u-x_1$. Since $J\nabla u\cdot\nabla u=0$, $\int_Q\nabla u=e_1$ and $J\nabla u\cdot e_1=-\partial_2u$, we obtain
\begin{equation}\label{e.affine.energy}
\Sigma=\nu-\int_Q\psi\,\partial_2u=\nu-\int_Q\bigl(\psi-(\psi)_Q\bigr)\,\partial_2u\,,
\end{equation}
where $(\psi)_Q$ is the mean of~$\psi$ on~$Q$.

We divide~$Q$ into $l^{-2}$ squares of side~$l$, for $l=\nf13,\nf19,\ldots$ For such a square~$S$ let $\widehat S$ be the square of side~$3l$ of the preceding division that contains it. Since $\psi$ is continuous, its means over the squares of side~$l$ converge to it uniformly as $l\to0$. So the last integral in~\eqref{e.affine.energy} is equal to
\begin{equation*}
\sum_l\ \sum_{S:\text{ side }l}\bigl((\psi)_S-(\psi)_{\widehat S}\bigr)\int_S\partial_2u\,.
\end{equation*}
On each square we have $|\avint_S\nabla u|^2\leq|\CC_\nu(S)|\,\nu\avint_S|\nabla u|^2$ by~\eqref{e.response}. With the Cauchy--Schwarz inequality for the sum over~$S$ we conclude that
\begin{equation*}
\Sigma\leq\nu+\Sigma^{\nf12}Z\,,\qquad Z=\sum_l\Bigl(\sum_{S:\text{ side }l}|S|\,\bigl(\osc_{\widehat S}\psi\bigr)^2\,|\CC_\nu(S)|\Bigr)^{\nf12}\,,
\end{equation*}
and therefore $\Sigma\leq2\nu+Z^2$.

We estimate the second moment of~$Z$. The fourth moment of $\osc_{\widehat S}\psi$ is at most~$C\,l^{4\gamma}$ (Lemma~\ref{l.support}). By Proposition~\ref{p.moments}, $\E[|\CC_\nu(S)|^2]^{\nf12}\leq C\,l^{-\gamma}c(\nu l^{-\gamma})$. If $\nu\leq l^\gamma$, then this is at most~$CMl^{-\gamma}$. If $\nu>l^\gamma$, then $|\CC_\nu(S)|\leq\nu^{-1}\leq l^{-\gamma}$ by Lemma~\ref{l.CC}. By the triangle inequality in~$L^2(\P)$ and the Cauchy--Schwarz inequality,
\begin{equation*}
\E[Z^2]^{\nf12}\leq\sum_l\Bigl(\sum_{S:\text{ side }l}|S|\ \E\bigl[(\osc_{\widehat S}\psi)^4\bigr]^{\nf12}\,\E\bigl[|\CC_\nu(S)|^2\bigr]^{\nf12}\Bigr)^{\nf12}\leq C\,M^{\nf12}\sum_l\bigl(l^{2\gamma}\,l^{-\gamma}\bigr)^{\nf12}\leq C\,M^{\nf12}\,.
\end{equation*}
So $\E[\Sigma]\leq C\,M$, uniformly in~$\nu$. As in the proof of Proposition~\ref{p.lower}, the multiples of~$u$ give $e_1\cdot\CC_\nu(Q)e_1\geq\Sigma^{-1}$, and Jensen's inequality gives $c(\nu)\geq\E[\Sigma^{-1}]\geq\E[\Sigma]^{-1}\geq(CM)^{-1}$.
\end{proof}
\section{A function on the contours}\label{s.scalar}

In this section we prove Proposition~\ref{p.scalar}. The function~$U$ will be a limit of the solutions of Section~\ref{s.strategy.scales}, which have a small dissipation and are bounded in~$H^s$ for every $s<s_b$ (Lemma~\ref{l.selection}). But a sequence that is bounded in~$H^s$ with $s<1$ need not have a continuous limit, and a contour is a set of measure zero. So the main point is to show that these solutions vary little on every connected set on which $\psi$ varies little. This is Proposition~\ref{p.narrow}, a deterministic estimate for a single solution. Its proof follows the argument of Section~\ref{s.strategy.scalar}.

Throughout this section $Q=[0,1]^2$, and $Q(a)=[a,1-a]^2$ for $0<a<\nf12$. Solutions of $\cL_\nu u=0$ in~$Q$ are elements of~$H^1(Q)$, and they satisfy the equation in the interior of~$Q$. For $0<s<1$ we write
\begin{equation*}
[w]_{H^s(Q)}^2=\int_Q\int_Q\frac{|w(x)-w(y)|^2}{|x-y|^{2+2s}}\,dx\,dy\,,\qquad
[w]_{H^s(I)}^2=\int_I\int_I\frac{|w(x)-w(y)|^2}{|x-y|^{1+2s}}\,dx\,dy
\end{equation*}
for an interval~$I$, which may lie on a line in the plane. If $I_1,I_2,\ldots$ are subintervals of~$I$ with disjoint interiors, then $\sum_i[w]_{H^s(I_i)}^2\leq[w]_{H^s(I)}^2$.

\subsection{Solutions with a small dissipation}\label{s.small.dissipation}

\begin{lemma}\label{l.selection}
Let $0\leq b<1$, let $s_b=1-\nf12\gamma(1-b)$, and suppose that $\sup_{0<\nu\leq1}\nu^b\,c(\nu)=\infty$. There are numbers $\nu_j\to0$, $\delta_j\to0$ and $N_s<\infty$ for $0<s<s_b$, and an event of positive probability on which the following holds for infinitely many~$j$. There is a solution~$u_j$ of $\cL_{\nu_j}u_j=0$ in~$Q$ with mean zero and
\begin{equation}\label{e.selected}
\int_Q\partial_1u_j\geq\frac12\,,\qquad\nu_j\int_Q|\nabla u_j|^2\leq\delta_j\,,\qquad\|u_j\|_{H^s(Q)}\leq N_s\quad\text{for all }0<s<s_b\,.
\end{equation}
\end{lemma}

\begin{proof}
\emph{The molecular diffusivities.} By Lemma~\ref{l.CC} we have $c(\nu)\leq\nf1\nu$ for all $\nu>0$. So $m_j=\sup_{\nu\geq\nf1j}\nu^bc(\nu)$ is finite, and $m_j\to\infty$ by hypothesis. We choose $\nu_j\geq\nf1j$ with $\nu_j^bc(\nu_j)\geq\nf12m_j$, and we set $c_j=c(\nu_j)$. Since $\nu_j^bc_j\leq\nu_j^{b-1}$ and $b<1$, we have $\nu_j\to0$. Hence also $c_j\to\infty$. Every $\nu\geq\nu_j$ satisfies $\nu^bc(\nu)\leq m_j\leq2\nu_j^bc_j$. For $0<l\leq1$ we take $\nu=\nu_jl^{-\gamma}$ and obtain
\begin{equation}\label{e.near.maximal}
c(\nu_jl^{-\gamma})\leq2\,l^{\gamma b}\,c_j\,.
\end{equation}

\emph{The event.} Let $X_j=c_j^{-1}\,e_1\cdot\CC_{\nu_j}(Q)\,e_1$. By Lemma~\ref{l.CC}, $\E[X_j]=1$, and by Proposition~\ref{p.moments} there is $K\geq1$ such that $\E[X_j^2]\leq K$ for all~$j$. The inequalities of Paley--Zygmund and Markov give
\begin{equation*}
\P\bigl[X_j\geq\tfrac12\bigr]\geq\frac1{4K}\,,\qquad\P\bigl[X_j>8K\bigr]\leq\frac1{8K}\,.
\end{equation*}
So $\nf12\leq X_j\leq8K$ with probability at least $p_0=\nf1{(8K)}$. For every $k\geq1$ we apply Lemma~\ref{l.one.constant} with $\eps=\nf1k$ and $q=1$, together with~\eqref{e.near.maximal}. There is $T_k<\infty$ such that, for every~$j$, the bounds
\begin{equation}\label{e.all.squares}
|\CC_{\nu_j}(S)|\leq T_k\,c_j\,l^{-\gamma(1-b)-\nf1k}\qquad\text{for all }S\in\mathcal D_i(Q)\,,\ l=3^{-i}\,,\ i\geq0\,,
\end{equation}
hold with probability at least $1-2^{-k-1}p_0$. Let $\mathcal A_j$ be the event that $\nf12\leq X_j\leq8K$ and that \eqref{e.all.squares} holds for all $k\geq1$. Then $\P[\mathcal A_j]\geq\nf12p_0$ for every~$j$. The event that $\mathcal A_j$ occurs for infinitely many~$j$ has probability at least $\limsup_j\P[\mathcal A_j]\geq\nf12p_0$. This is the event of the lemma.

\emph{The solutions.} Fix a realization and an index~$j$ such that $\mathcal A_j$ occurs. The gradients of the solutions of $\cL_{\nu_j}u=0$ form a closed subspace of $L^2(Q;\R^2)$. So the supremum in~\eqref{e.CC} with $S=Q$ and $e=e_1$ is attained by a solution~$w$, and the first variation in the direction of~$w$ itself gives
\begin{equation*}
\int_Q\partial_1w=\nu_j\int_Q|\nabla w|^2=e_1\cdot\CC_{\nu_j}(Q)\,e_1=c_jX_j\,.
\end{equation*}
Let $u_j=c_j^{-1}(w-\int_Qw)$. Then $\int_Q\partial_1u_j=X_j\geq\nf12$ and $\nu_j\int_Q|\nabla u_j|^2=c_j^{-1}X_j\leq8Kc_j^{-1}$. This tends to zero.

Let $0<s<s_b$. We choose~$k$ so large that $\sigma=\nf12(\gamma(1-b)+\nf1k)<1-s$. By~\eqref{e.all.squares}, the hypothesis of Lemma~\ref{l.sobolev} holds with this~$\sigma$ and with the constant $(T_kc_j)^{\nf12}$. The lemma gives
\begin{equation*}
\|u_j\|_{H^s(Q)}\leq C\,(T_kc_j)^{\nf12}\Bigl(\nu_j\int_Q|\nabla u_j|^2\Bigr)^{\nf12}\leq C\,(8KT_k)^{\nf12}\,,
\end{equation*}
where $C$ and~$k$ depend on~$s$, but not on~$j$ or the realization.
\end{proof}

\subsection{The variation on a narrow band}\label{s.narrow}

The following proposition is deterministic. Mesh squares are defined in Section~\ref{s.statements}.

\begin{proposition}\label{p.narrow}
Let $0<a\leq\nf18$, $\nf12<s<1$, $0<\beta<1$ with $s+\beta>1$, $\lambda>2-2s$ and $A<\infty$. Let $\psi$ be a function on~$Q$ with the following two properties.
\begin{enumerate}[label=(\roman*)]
\item\label{i.narrow.holder} $|\psi(x)-\psi(y)|\leq A\,|x-y|^\beta$ for $x,y\in Q$.
\item\label{i.narrow.count} For all triadic $r\leq1$ and all $h\in\R$, at most $A\,r^{\lambda-2}$ mesh squares of side~$r$ meet a connected set $E\subset Q(a)$ of diameter at least~$a$ on which $|\psi-h|\leq r^\gamma$.
\end{enumerate}
Let $\eta=\min\bigl(1,\nf{(2s-2+\lambda)}{(2\gamma)}\bigr)>0$. There are $C,M<\infty$, which depend only on $a,s,\beta,\lambda,\gamma$ and~$A$, such that
\begin{equation}\label{e.narrow}
\osc_Ku\leq C\,d^\eta\,[u]_{H^s(Q)}+C\,d^{-M}\Bigl(\nu\int_Q|\nabla u|^2\Bigr)^{\nf12}
\end{equation}
for all $0<\nu\leq1$, all solutions~$u$ of $\cL_\nu u=0$ in~$Q$, all $0<d\leq\nf13$ and all compact connected sets $K\subset Q(2a)$ with $\osc_K\psi\leq d$.
\end{proposition}

Here and below $u$ denotes the continuous representative in the interior of~$Q$; it exists by \cite[Theorem~8.24]{GT}. For a sequence of solutions with bounded norms in~$H^s$ and dissipation tending to zero, only the first term on the right of~\eqref{e.narrow} remains in the limit. It tends to zero with the width~$d$ of the band.

The number~$\lambda$ measures the area of the long connected pieces of a band: by~\ref{i.narrow.count} they are covered by squares of side~$r$ whose total area is at most~$Ar^\lambda$. For the stream~\eqref{e.psi} we can take every $\lambda<2-D=\gamma+\alpha$, by Proposition~\ref{p.counts}\ref{i.uniform}. If $b=0$, then Lemma~\ref{l.selection} gives bounds in~$H^s$ only for $s<1-\nf\gamma2$, and the condition $\lambda>2-2s$ requires that $\lambda>\gamma$. This is possible because $\alpha>0$.

\subsection{Two lemmas}\label{s.scalar.lemmas}

The first lemma allows us to work on lines. A function in $H^s(Q)$ belongs to $H^s$ on almost every line. If $s>\nf12$, then it is continuous on such a line, and it can be integrated against a H\"older continuous function if the sum of the two exponents is larger than one.

\begin{lemma}\label{l.lines}
Let $\nf12<s<1$. The constant~$C$ depends only on~$s$ and, in~\ref{i.lines.young}, on~$\beta$.
\begin{enumerate}[label=(\roman*)]
\item\label{i.lines.slices} For $w\in H^s(Q)$ we have $\int_0^1[w(\cdot,y)]_{H^s(0,1)}^2\,dy\leq C\,[w]_{H^s(Q)}^2$, and the same holds for the vertical lines.
\item\label{i.lines.osc} If $w$ is continuous on a compact interval~$I$ of length~$l$, then $\osc_Iw\leq C\,l^{s-\nf12}\,[w]_{H^s(I)}$.
\item\label{i.lines.young} Let $0<\beta<1$ with $s+\beta>1$. If $w\in C^1(I)$ and $|g(\xi)-g(\zeta)|\leq G\,|\xi-\zeta|^\beta$ for $\xi,\zeta\in I$, then for all $x,y\in I$
\begin{equation*}
\Bigl|\int_x^y\bigl(g(\xi)-g(x)\bigr)\,w'(\xi)\,d\xi\Bigr|\leq C\,G\,l^{s+\beta-\nf12}\,[w]_{H^s(I)}\,.
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{i.lines.slices} Let $x$ and~$x'$ be two points of~$Q$ on the same horizontal line, at the distance~$\tau$. One of the two rectangles of height~$\nf\tau2$ which have the segment from~$x$ to~$x'$ as a side is contained in~$Q$. We call it~$R$. Its points have at most the distance~$2\tau$ from~$x$ and from~$x'$, and
\begin{equation*}
|w(x)-w(x')|^2\leq2\avint_R|w(x)-w(\xi)|^2\,d\xi+2\avint_R|w(\xi)-w(x')|^2\,d\xi\,.
\end{equation*}
We divide by~$\tau^{1+2s}$ and integrate over $x$ and~$x'$. The area of~$R$ is $\nf{\tau^2}2$. For given $x$ and~$\xi$ the integral over~$x'$ is at most
\begin{equation*}
C\int_{\nf12|x-\xi|}^\infty\tau^{-3-2s}\,d\tau=C\,|x-\xi|^{-2-2s}\,,
\end{equation*}
and in the same way with $x'$ in place of~$x$. This gives the bound $C[w]_{H^s(Q)}^2$.

\ref{i.lines.osc} Let $x\in I$, and let $I=I_0\supset I_1\supset\ldots$ be compact intervals that contain~$x$, with $|I_k|=2^{-k}l$. Let $w_k$ be the mean of~$w$ over~$I_k$. By the Cauchy--Schwarz inequality,
\begin{equation*}
|w_{k+1}-w_k|^2\leq\avint_{I_{k+1}}\avint_{I_k}|w(\xi)-w(\zeta)|^2\,d\xi\,d\zeta\leq2\,|I_k|^{2s-1}\,[w]_{H^s(I)}^2\,.
\end{equation*}
Since $s>\nf12$, we can sum over~$k$ and obtain $|w(x)-w_0|\leq C\,l^{s-\nf12}[w]_{H^s(I)}$.

\ref{i.lines.young} We may assume that $I=[x,y]$, and by reflection that $x<y$. For $n\geq0$ divide~$I$ into $2^n$ intervals $[\xi_i,\xi_{i+1}]$ of the length $2^{-n}l$, and let $Y_n=\sum_ig(\xi_i)(w(\xi_{i+1})-w(\xi_i))$. In the passage from~$Y_n$ to~$Y_{n+1}$ only the value of~$g$ on the right half~$I_i'$ of each interval changes, by at most $G(2^{-n}l)^\beta$. By~\ref{i.lines.osc} and the Cauchy--Schwarz inequality for the sum of $2^n$ terms,
\begin{equation*}
|Y_{n+1}-Y_n|\leq G\,(2^{-n}l)^\beta\sum_i\osc_{I_i'}w\leq C\,G\,(2^{-n}l)^{s+\beta-\nf12}\,2^{\nf n2}\,[w]_{H^s(I)}\,.
\end{equation*}
The right side is $2^{-n(s+\beta-1)}$ times the bound that we want to prove, and it is summable. Since $w\in C^1(I)$ and $g$ is continuous, $Y_n$ converges to $\int_x^yg\,w'$, and $Y_0=g(x)(w(y)-w(x))$.
\end{proof}

The second lemma says that disjoint paths between two squares arrive in the same cyclic order in which they start, up to the orientation (Figure~\ref{f.cyclic}). Let $\Gamma$ be the boundary of a square. We call two points of a finite subset of~$\Gamma$ \emph{neighbours} if one of the two arcs of~$\Gamma$ between them contains no other point of this subset.

\begin{lemma}\label{l.cyclic}
Let $S,S'$ be disjoint closed squares, and let $\gamma_1,\ldots,\gamma_n$ be disjoint simple paths. Suppose that $\gamma_i$ joins $x_i\in\partial S$ to $y_i\in\partial S'$ and has no other point in $S\cup S'$. If $x_i$ and $x_k$ are neighbours in $\{x_1,\ldots,x_n\}$, then $y_i$ and $y_k$ are neighbours in $\{y_1,\ldots,y_n\}$.
\end{lemma}

\begin{proof}
We extend each path~$\gamma_m$ by the segments from the centre~$p$ of~$S$ to~$x_m$ and from~$y_m$ to the centre~$p'$ of~$S'$. The extended paths~$\hat\gamma_m$ are simple, and any two of them meet only at $p$ and~$p'$. So $G=\hat\gamma_i\cup\hat\gamma_k$ is a Jordan curve. The set $S\setminus G$ consists of two connected sectors, which contain the two open arcs of $\partial S\setminus\{x_i,x_k\}$. By the Jordan curve theorem \cite{Newman}, $\R^2\setminus G$ has two components, and $p$ lies in the boundary of both. Near~$p$ there are no points outside~$G$ except those of the two sectors. Hence the two sectors lie in different components of $\R^2\setminus G$. The same is true for~$S'$.

Let $m\neq i,k$. Without its two end points, $\hat\gamma_m$ is a connected set which does not meet~$G$. It is contained in one component of $\R^2\setminus G$. If $x_i$ and~$x_k$ are neighbours, then all the other points~$x_m$ lie in the same arc of $\partial S\setminus\{x_i,x_k\}$. So all the other paths lie in the same component of $\R^2\setminus G$, and all the other points~$y_m$ lie in the same arc of $\partial S'\setminus\{y_i,y_k\}$.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.25]
\fill[orange!18] (0,0) rectangle (1.6,1.6); \draw[thick] (0,0) rectangle (1.6,1.6);
\fill[blue!9] (6.4,0) rectangle (8,1.6); \draw[thick] (6.4,0) rectangle (8,1.6);
\foreach \y in {0,0.4,0.8,1.2,1.6} {\draw (1.55,\y)--(1.65,\y); \draw (6.35,\y)--(6.45,\y); \draw (-0.05,\y)--(0.05,\y); \draw (7.95,\y)--(8.05,\y);}
\foreach \x in {0,0.4,0.8,1.2,1.6} {\draw (\x,1.55)--(\x,1.65); \draw (\x,-0.05)--(\x,0.05); \draw (6.4+\x,1.55)--(6.4+\x,1.65); \draw (6.4+\x,-0.05)--(6.4+\x,0.05);}
\draw[blue!60!black] plot[smooth,tension=0.7] coordinates {(0.62,1.6)(0.75,1.95)(1.6,2.2)(2.7,1.95)(3.6,2.2)(4.8,2.45)(6.2,2.25)(7.0,1.95)(7.05,1.6)};
\draw[blue!60!black] plot[smooth,tension=0.7] coordinates {(1.6,1.12)(2.2,1.3)(2.9,1.35)(3.4,1.75)(4.1,1.62)(4.7,1.95)(5.5,1.75)(5.8,1.25)(6.4,1.14)};
\draw[blue!60!black] plot[smooth,tension=0.7] coordinates {(1.6,1.0)(2.3,1.12)(3.0,1.12)(3.5,1.5)(4.1,1.36)(4.75,1.68)(5.3,1.5)(5.65,1.08)(6.4,1.02)};
\draw[blue!60!black] plot[smooth,tension=0.7] coordinates {(1.6,0.87)(2.4,0.92)(3.1,0.88)(3.6,1.22)(4.15,1.1)(4.8,1.4)(5.15,1.24)(5.5,0.92)(6.4,0.88)};
\draw[blue!60!black] plot[smooth,tension=0.7] coordinates {(0.98,0)(1.15,-0.32)(1.9,-0.2)(2.7,0.2)(3.5,0.0)(4.4,0.42)(5.2,0.05)(6.0,-0.35)(6.75,-0.3)(6.9,0)};
\draw[line width=2.4pt] (1.6,0.87)--(1.6,1.12); \draw[line width=2.4pt] (6.4,0.88)--(6.4,1.14);
\foreach \p in {(0.62,1.6),(1.6,1.12),(1.6,1.0),(1.6,0.87),(0.98,0),(7.05,1.6),(6.4,1.14),(6.4,1.02),(6.4,0.88),(6.9,0)} \fill \p circle (1.1pt);
\node[below] at (0.62,1.55) {\small $x_1$}; \node[above] at (0.98,0.03) {\small $x_5$};
\node[below] at (7.05,1.55) {\small $y_1$}; \node[above] at (6.9,0.03) {\small $y_5$};
\node[left] at (1.57,1.0) {\small $I$}; \node[right] at (6.45,1.0) {\small $I'$};
\node at (0.42,0.6) {$S$}; \node at (7.62,0.6) {$S'$};
\node[blue!60!black] at (3.6,2.45) {\small $\gamma_1$}; \node[blue!60!black] at (3.5,-0.25) {\small $\gamma_5$};
\end{tikzpicture}
\caption{Level curves of~$u$ that pass through two squares $S$ and~$S'$ on which $\psi$ takes different values. Since they are disjoint, their end points have the same cyclic order on $\partial S$ and~$\partial S'$, up to the orientation. The three curves in the middle start in one of the short intervals into which $\partial S$ is divided, and they end in one of the short intervals on~$\partial S'$. We compare the changes of $u$ and~$v$ on the intervals $I$ and~$I'$ which their end points span. For different groups of curves these intervals do not overlap, so the errors can be added.}\label{f.cyclic}
\end{figure}

\subsection{Proof of Proposition~\ref{p.narrow}}\label{s.narrow.proof}

We first replace $\psi$ by a smooth function. For a smooth solution we then discard three sets of levels: the critical values, the levels along which the function~$v$ of~\eqref{e.conjugate} varies too much, and the levels with a curve along which $\psi$ varies by more than~$d$. The remaining levels that are attained on~$K$ are carried by long curves in a narrow band, and we bound their measure by the variation of~$u$ on short intervals near these curves.

Fix $\nu$, $u$, $d$ and~$K$ as in the proposition, and let
\begin{equation*}
N=[u]_{H^s(Q)}\,,\qquad\Sigma=\nu\int_Q|\nabla u|^2\,.
\end{equation*}
In this proof $C$ depends only on $a,s,\beta,\lambda,\gamma$ and~$A$. We write $|T|$ for the outer Lebesgue measure of a set $T\subset\R$. We may assume that $u$ is not constant, so that $N,\Sigma>0$.

\begin{proof}[Proof of Proposition~\ref{p.narrow}]
\emph{Smooth functions.} We extend~$\psi$ to the plane by its composition with the nearest point projection onto~$Q$. This preserves the bound in~\ref{i.narrow.holder}. By convolution we obtain smooth functions~$\psi_k$ which satisfy the same bound and converge to~$\psi$ uniformly on~$Q$. Let $u_k\in u+H^1_0(Q)$ be the solution of $\nabla\cdot((\nu I+\psi_kJ)\nabla u_k)=0$ in~$Q$. We subtract the two equations and test with $u_k-u$. Since $J\xi\cdot\xi=0$ for all $\xi\in\R^2$, we obtain
\begin{equation*}
\nu\int_Q|\nabla(u_k-u)|^2=-\int_Q(\psi_k-\psi)\,J\nabla u\cdot\nabla(u_k-u)\,.
\end{equation*}
So $\|\nabla(u_k-u)\|_{L^2(Q)}\leq\nu^{-1}\sup_Q|\psi_k-\psi|\,\|\nabla u\|_{L^2(Q)}\to0$, and $u_k\to u$ in~$H^1(Q)$. Since $H^1(Q)$ embeds into~$H^s(Q)$, the right side of~\eqref{e.narrow} for~$u_k$ converges to that for~$u$. The functions~$u_k$ solve elliptic equations in divergence form with the same ellipticity constant~$\nu$ and with uniformly bounded coefficients. By \cite[Theorem~8.24]{GT} they are equicontinuous on~$Q(2a)$, and therefore $u_k\to u$ uniformly on~$K$. So it suffices to prove~\eqref{e.narrow} for~$u_k$ with large~$k$.

From now on we write $u$ and~$\overline\psi$ for $u_k$ and~$\psi_k$, where $k$ is so large that $|\overline\psi-\psi|\leq\nf d8$ on~$Q$, and we define $N$ and~$\Sigma$ with this~$u$. The function~$u$ solves the equation with~$\overline\psi$, and it is smooth in the interior of~$Q$ by elliptic regularity. The hypothesis~\ref{i.narrow.count} and the condition $\osc_K\psi\leq d$ still refer to~$\psi$.

\emph{The second function.} By the equation the field $\overline\psi\nabla u-\nu J\nabla u$ is curl free in the interior of~$Q$. So there is a smooth function~$v$ there with
\begin{equation}\label{e.conjugate}
\nabla v=\overline\psi\,\nabla u-\nu\,J\nabla u\,,\qquad\text{and in particular}\qquad J\nabla u\cdot\nabla v=-\nu\,|\nabla u|^2\,.
\end{equation}
Let $I\subset Q$ be a compact horizontal or vertical interval in the interior of~$Q$, of length~$l$. We integrate the first identity along~$I$ and use Lemma~\ref{l.lines}\ref{i.lines.young} with $w=u$ and $g=\overline\psi$. For $x,y\in I$ this gives
\begin{equation}\label{e.two.increments}
\bigl|v(y)-v(x)-\overline\psi(x)\,(u(y)-u(x))\bigr|\leq C\,l^{s+\beta-\nf12}\,[u]_{H^s(I)}+\nu\int_I|\nabla u|=:R(I)\,.
\end{equation}

\emph{Level curves.} By Sard's theorem \cite[\S2]{Milnor}, almost every $t\in\R$ is a regular value of~$u$ in the interior of~$Q$. For such~$t$ the set $\{u=t\}$ is a closed subset of the interior of~$Q$ and a one-dimensional submanifold. Each component of it is a closed curve or a line \cite[Appendix]{Milnor}. By the second identity in~\eqref{e.conjugate}, $v$ is strictly monotone along each component, in the direction of~$J\nabla u$. So there are no closed curves. A component that is a line is a closed subset of the interior of~$Q$, and it leaves every compact subset in both directions. In particular, let $t$ be a regular value that is attained at a point $x\in K$. We follow the component of~$x$ in one direction until it reaches~$\partial Q(a)$ for the first time, and denote this simple path by~$\Gamma_t$. It is contained in $\{u=t\}\cap Q(a)$. Since $x\in Q(2a)$, its diameter is at least~$a$.

By the coarea formula \cite[Section~3.4]{EvansGariepy},
\begin{equation*}
\int_\R\Bigl(\int_{\{u=t\}\cap Q(a)}\nu\,|\nabla u|\,d\mathcal H^1\Bigr)dt=\nu\int_{Q(a)}|\nabla u|^2\leq\Sigma\,.
\end{equation*}
So the inner integral is at most~$\Sigma^{\nf12}$ except for a set of levels of measure at most~$\Sigma^{\nf12}$. We call a level~$t$ \emph{admissible} if it is a regular value and is not in this exceptional set. By~\eqref{e.conjugate} the tangential derivative of~$v$ on $\{u=t\}$ is $\pm\nu|\nabla u|$. Hence, for every admissible level~$t$,
\begin{equation}\label{e.v.constant}
|v(x)-v(y)|\leq\Sigma^{\nf12}\qquad\text{if $x$ and $y$ are joined by a simple path in }\{u=t\}\cap Q(a)\,.
\end{equation}

\emph{A grid.} Let $T$ be the set of all admissible levels~$t$ for which there is a simple path in $\{u=t\}\cap Q(a)$ on which the oscillation of~$\overline\psi$ is larger than~$d$. We claim that
\begin{equation}\label{e.two.heights}
|T|\leq C\,d\,N+C\,d^{-M}\,\Sigma^{\nf12}
\end{equation}
for some $M=M(s,\beta)$. Let $\rho=c_0d^{\nf1\beta}$, where $c_0\leq\nf a4$ depends only on $a$, $\beta$ and~$A$, and is so small that $\overline\psi$ varies by at most~$\nf d8$ on every square of side~$\rho$ in~$Q$. We cover $Q(a)$ by closed squares of side~$\rho$ of a grid. Those which meet~$Q(a)$ lie in the interior of~$Q$, and there are at most~$\rho^{-2}$ of them. By Lemma~\ref{l.lines}\ref{i.lines.slices} and Fubini's theorem, the average over the position of the grid of the sum of $[u]_{H^s}^2$ over the grid lines in~$Q$ is at most $C\rho^{-1}N^2$, and the average of the sum of $\nu\int|\nabla u|^2$ over these lines is at most $2\rho^{-1}\Sigma$. So we can choose the grid such that
\begin{equation}\label{e.good.grid}
[u]_{H^s(I)}^2\leq C\,\rho^{-1}\,N^2\qquad\text{and}\qquad\nu\int_I|\nabla u|^2\leq C\,\rho^{-1}\,\Sigma
\end{equation}
for every side~$I$ of every square of the grid that meets~$Q(a)$.

Let $t\in T$, and let $x$ and~$x'$ be points on a path as in the definition of~$T$, with $\overline\psi(x)-\overline\psi(x')>d$. Let $S\ni x$ and $S'\ni x'$ be squares of the grid. By the choice of~$\rho$,
\begin{equation}\label{e.different}
\overline\psi(y)-\overline\psi(y')\geq\nf d2\qquad\text{for all }y\in S\,,\ y'\in S'\,.
\end{equation}
In particular $S\cap S'=\emptyset$. For each pair $(S,S')$ of squares with~\eqref{e.different} let $T(S,S')$ be the set of those $t\in T$ for which there is a path as in the definition of~$T$ that meets $S$ and~$S'$. Then $T$ is the union of at most~$\rho^{-4}$ such sets.

\emph{Groups of levels.} Fix a pair $(S,S')$. Let $\theta\in(0,\rho]$ be a second length, which we choose below. We divide the sides of $S$ and~$S'$ into intervals of length at most~$\theta$. This can be done with at most~$\nf{16}\theta$ division points, among which we count the corners. We remove from $T(S,S')$ the finitely many values of~$u$ at the division points.

Let $t_1,\ldots,t_n$ be distinct elements of~$T(S,S')$. For each of them there is a path that leads from a point of~$S$ to a point of~$S'$. We cut it at its first point in~$S'$ and at the last point in~$S$ before that, and obtain a simple path $\gamma_i\subset\{u=t_i\}\cap Q(a)$ which joins $x_i\in\partial S$ to $y_i\in\partial S'$ and has no other point in $S\cup S'$. These paths are disjoint, because $u$ takes different values on them.

First let $n\geq3$. We number them so that $x_1,\ldots,x_n$ is the cyclic order on~$\partial S$. Let $i+1$ mean~$1$ if $i=n$. By Lemma~\ref{l.cyclic}, $y_i$ and~$y_{i+1}$ are neighbours on~$\partial S'$ for every~$i$. Let $I_i$ be the arc of~$\partial S$ between $x_i$ and~$x_{i+1}$ that contains no other of the points $x_1,\ldots,x_n$, and let $I_i'$ be the corresponding arc of~$\partial S'$ between $y_i$ and~$y_{i+1}$. The arcs $I_1,\ldots,I_n$ have disjoint interiors, and so do $I_1',\ldots,I_n'$.

We cut the cyclic list $1,\ldots,n$ between $i$ and~$i+1$ whenever $I_i$ or~$I_i'$ contains a division point. Every division point lies in exactly one of these arcs, because it is not an end point. So there are at least one and at most~$\nf{16}\theta$ cuts, and the list falls into at most~$\nf{16}\theta$ groups of consecutive numbers. For a given group, there is no division point between the points~$x_i$, and so they lie in one of the short intervals on~$\partial S$. Let $I$ be the interval that they span. In the same way the points~$y_i$ span an interval~$I'$ of length at most~$\theta$ on a side of~$S'$. For different groups the intervals~$I$ have disjoint interiors, and so do the intervals~$I'$. If $n\leq2$, then we let every group consist of one level.

\emph{The levels in one group.} Let $t_i$ and~$t_m$ belong to the same group. We apply~\eqref{e.two.increments} on~$I$ to the points $x_i,x_m$, and on~$I'$ to the points $y_i,y_m$. In both cases $u$ changes by $t_m-t_i$. By~\eqref{e.v.constant} the two changes of~$v$ differ by at most~$2\Sigma^{\nf12}$. We subtract and use~\eqref{e.different}:
\begin{equation}\label{e.group}
\tfrac d2\,|t_m-t_i|\leq\bigl|\overline\psi(x_i)-\overline\psi(y_i)\bigr|\,|t_m-t_i|\leq R(I)+R(I')+2\,\Sigma^{\nf12}\,.
\end{equation}

\emph{The sum over the groups.} We use the Cauchy--Schwarz inequality for the sum of at most~$\nf{16}\theta$ terms, \eqref{e.good.grid}, and $\nu\leq1$:
\begin{align*}
\sum_{\text{groups}}\theta^{s+\beta-\nf12}\,[u]_{H^s(I)}&\leq C\,\theta^{s+\beta-1}\Bigl(\sum_{\text{groups}}[u]_{H^s(I)}^2\Bigr)^{\nf12}\leq C\,\theta^{s+\beta-1}\,\rho^{-\nf12}\,N\,,\\
\sum_{\text{groups}}\nu\int_I|\nabla u|&\leq\nu\int_{\partial S}|\nabla u|\leq(4\rho)^{\nf12}\Bigl(\nu\int_{\partial S}|\nabla u|^2\Bigr)^{\nf12}\leq C\,\Sigma^{\nf12}\,.
\end{align*}
The same holds for the intervals~$I'$. So by~\eqref{e.group} the diameters of the sets of levels in the groups have the sum
\begin{equation}\label{e.sum.groups}
\sum_{\text{groups}}\ \max_{i,m}|t_m-t_i|\leq\frac Cd\Bigl(\theta^{s+\beta-1}\,\rho^{-\nf12}\,N+\theta^{-1}\,\Sigma^{\nf12}\Bigr)\,.
\end{equation}
The right side does not depend on~$n$. The set $T(S,S')$ is bounded, since $u$ is bounded on~$Q(a)$. Let $\eps>0$. We choose $t_1,\ldots,t_n$ such that every point of $T(S,S')$ has at most the distance~$\eps$ from one of them. Then $T(S,S')$ is covered by one interval for each group, and the sum of the lengths of these intervals is at most the right side of~\eqref{e.sum.groups} plus~$\nf{32\eps}\theta$. We let $\eps\to0$ with fixed~$\theta$. Hence $|T(S,S')|$ is at most the right side of~\eqref{e.sum.groups}.

We sum over the pairs $(S,S')$, of which there are at most~$\rho^{-4}$, and we choose $\theta=\rho^p$ with $p=\nf{(2\beta+5)}{(s+\beta-1)}>1$. Then
\begin{equation*}
|T|\leq\frac Cd\Bigl(\rho^{2\beta+\nf12}\,N+\rho^{-4-p}\,\Sigma^{\nf12}\Bigr)\,.
\end{equation*}
Since $\rho=c_0d^{\nf1\beta}$ and $\rho\leq1$, this proves~\eqref{e.two.heights} with $M=1+\nf{(4+p)}\beta$.

\emph{The remaining levels.} Since $K$ is connected, $u(K)$ is an interval of length~$\osc_Ku$. Let $T'$ be the set of all admissible levels $t\in u(K)$ that do not belong to~$T$. We choose $h=\psi(x_0)$ with some $x_0\in K$. Let $t\in T'$. The path~$\Gamma_t$ contains a point of~$K$, and the oscillation of~$\overline\psi$ on~$\Gamma_t$ is at most~$d$. We have $|\psi-h|\leq d$ on~$K$ and $|\overline\psi-\psi|\leq\nf d8$, and therefore $|\psi-h|\leq3d$ on~$\Gamma_t$.

Let $r$ be the triadic number with $3d\leq r^\gamma<3^{1+\gamma}d$. Since $d\leq\nf13$, it is at most one. Let $E_h$ be the union of all compact connected sets $E\subset Q(a)$ of diameter at least~$a$ on which $|\psi-h|\leq r^\gamma$. Then $\Gamma_t\subset E_h$ for all $t\in T'$. The set~$E_h$ is compact, because Hausdorff limits of such sets~$E$ have the same properties. Let $G$ be the set of points of $Q(a)$ at a distance of at most~$r$ from~$E_h$. Each of them lies in a mesh square of side~$r$ that meets~$E_h$, or in one of its eight neighbours. By~\ref{i.narrow.count},
\begin{equation}\label{e.area.G}
|G|\leq9\,r^2\cdot A\,r^{\lambda-2}=9A\,r^\lambda\,.
\end{equation}

We divide the interval $[a,1-a]$ into intervals of the same length, between $\nf r2$ and~$r$. For $y\in[a,1-a]$ let $\mathcal I(y)$ be the set of those of the corresponding intervals~$I$ on the horizontal line $\{x_2=y\}$ that meet~$E_h$. They are contained in~$G$. So the number $|\mathcal I(y)|$ of these intervals is at most $\nf2r$ times the length of $G\cap\{x_2=y\}$, and
\begin{equation}\label{e.number.I}
\int_a^{1-a}|\mathcal I(y)|\,dy\leq2\,r^{-1}\,|G|\,.
\end{equation}
Let $t\in T'$. The projection of~$\Gamma_t$ to one of the two coordinate axes is an interval of length at least~$\nf a2$. Suppose that this is the $x_2$-axis. For every~$y$ in the projection the line $\{x_2=y\}$ meets~$\Gamma_t$, and so $t\in u(I)$ for some $I\in\mathcal I(y)$. Hence
\begin{equation*}
\frac a2\leq\int_a^{1-a}\sum_{I\in\mathcal I(y)}\indc_{\{t\in u(I)\}}\,dy\,.
\end{equation*}
In the other case this holds with vertical lines in place of horizontal ones. We integrate over~$t$ and use Lemma~\ref{l.lines}\ref{i.lines.osc}, the Cauchy--Schwarz inequality, \eqref{e.number.I} and Lemma~\ref{l.lines}\ref{i.lines.slices}. The contribution of the horizontal lines to~$|T'|$ is at most
\begin{align*}
\frac2a\int_a^{1-a}\sum_{I\in\mathcal I(y)}\osc_Iu\ dy
&\leq C\,r^{s-\nf12}\int_a^{1-a}\sum_{I\in\mathcal I(y)}[u]_{H^s(I)}\,dy\\
&\leq C\,r^{s-\nf12}\bigl(r^{-1}|G|\bigr)^{\nf12}\Bigl(\int_0^1[u(\cdot,y)]_{H^s(0,1)}^2\,dy\Bigr)^{\nf12}
\leq C\,r^{s-1}\,|G|^{\nf12}\,N\,.
\end{align*}
The vertical lines are treated in the same way. By~\eqref{e.area.G} and $r\leq Cd^{\nf1\gamma}$,
\begin{equation}\label{e.remaining}
|T'|\leq C\,r^{s-1+\nf\lambda2}\,N\leq C\,d^{\nf{(2s-2+\lambda)}{(2\gamma)}}\,N\,.
\end{equation}

\emph{Conclusion.} Up to a set of measure zero and a set of measure at most~$\Sigma^{\nf12}$, every level in~$u(K)$ belongs to $T$ or~$T'$. By~\eqref{e.two.heights} and~\eqref{e.remaining},
\begin{equation*}
\osc_Ku=|u(K)|\leq\Sigma^{\nf12}+|T|+|T'|\leq C\,\bigl(d+d^{\nf{(2s-2+\lambda)}{(2\gamma)}}\bigr)N+C\,d^{-M}\,\Sigma^{\nf12}\,.
\end{equation*}
This is~\eqref{e.narrow}.
\end{proof}

We used the assumption $s+\beta>1$ to choose~$\theta$. The number of groups grows like~$\theta^{-1}$. Since the end points of different groups do not interlace on either square, the variations of~$u$ in the groups can be summed by the Cauchy--Schwarz inequality, and this part of the error is small for small~$\theta$. The other part of the error grows like~$\theta^{-1}$, but it contains the dissipation, and in the application the dissipation tends to zero when $\theta$ is fixed.

\subsection{The limit}\label{s.scalar.limit}

\begin{proof}[Proof of Proposition~\ref{p.scalar}]
\emph{The parameters.} Recall that $\alpha>0$ and $D=2-\gamma-\alpha$. We fix $\eps\in(0,\alpha)$, and let $\lambda=2-D-\eps=\gamma+\alpha-\eps>\gamma$. We have $s_b>\nf12$, because $\gamma(1-b)<1$, and $s_b\geq1-\nf\gamma2$, which is larger than $1-\nf\lambda2$ and than $1-\gamma$. So we can choose $s$ and~$\beta$ with
\begin{equation*}
\max\bigl(\tfrac12\,,\,1-\tfrac\lambda2\,,\,1-\gamma\bigr)<s<s_b\qquad\text{and}\qquad1-s<\beta<\gamma\,.
\end{equation*}
Then $\lambda>2-2s$ and $s+\beta>1$, as required in Proposition~\ref{p.narrow}. Let $\eta$ be the exponent of that proposition.

\emph{The realization.} From now on we fix a realization of~$\psi$ in the event of Lemma~\ref{l.selection} that also has the following two properties, which hold almost surely. The function~$\psi$ is H\"older continuous on~$Q$ with the exponent~$\beta$ (Lemma~\ref{l.support}). For every $a\in\{2^{-3},2^{-4},\ldots\}$, the random variable of Proposition~\ref{p.counts}\ref{i.uniform} with this~$\eps$, with $\delta=a$ and with $R=2$ is finite. All mesh squares of side $r\leq1$ which meet~$Q$ are contained in $[-2,2]^2$. So the hypotheses \ref{i.narrow.holder} and~\ref{i.narrow.count} of Proposition~\ref{p.narrow} hold for each of these~$a$, with a constant~$A$ that depends on~$a$ and on the realization. Let $j$ run through the infinite set of indices for which the solutions~$u_j$ of Lemma~\ref{l.selection} exist, and suppose that $\nu_j\leq1$.

\emph{The square~$B$.} The bounds~\eqref{e.selected} imply that $u_j$ is not almost constant on $Q(2a)$ if $a$ is small. To see this, note that for almost every~$y$ the function $u_j(\cdot,y)$ belongs to~$H^1(0,1)$ and is continuous on~$[0,1]$. By Lemma~\ref{l.lines}\ref{i.lines.osc} it varies on each of the intervals $[0,2a]$ and $[1-2a,1]$ by at most $C\,a^{s-\nf12}\,[u_j(\cdot,y)]_{H^s(0,1)}$, and on $[0,1]$ by at most $C\,[u_j(\cdot,y)]_{H^s(0,1)}$. We use the first bound for $y\in[2a,1-2a]$, and the second one for the other~$y$, which form a set of measure~$4a$. With Lemma~\ref{l.lines}\ref{i.lines.slices} and the Cauchy--Schwarz inequality we obtain
\begin{equation*}
\frac12\leq\int_Q\partial_1u_j=\int_0^1\bigl(u_j(1,y)-u_j(0,y)\bigr)\,dy\leq\int_{2a}^{1-2a}\bigl(u_j(1-2a,y)-u_j(2a,y)\bigr)\,dy+C\,\bigl(a^{s-\nf12}+a^{\nf12}\bigr)\,N_s\,.
\end{equation*}
So we can fix $a\in\{2^{-3},2^{-4},\ldots\}$ such that for all~$j$
\begin{equation}\label{e.not.constant}
\int_{2a}^{1-2a}\bigl(u_j(1-2a,y)-u_j(2a,y)\bigr)\,dy\geq\frac14\,.
\end{equation}
We take $B=Q(2a)$.

\emph{Uniform convergence.} We apply Proposition~\ref{p.narrow} with this~$a$. In the following $C$ depends on the realization, but not on~$j$. For all $0<d\leq\nf13$ and all compact connected sets $K\subset B$ with $\osc_K\psi\leq d$ we have
\begin{equation}\label{e.uniform.osc}
\osc_Ku_j\leq C\,d^\eta+C\,d^{-M}\,\delta_j^{\nf12}\,.
\end{equation}
Since $\psi$ is continuous, for every $d\in(0,\nf13]$ there is $\kappa>0$ such that $\osc_K\psi\leq d$ for all segments $K\subset B$ of length at most~$\kappa$. So $|u_j(x)-u_j(y)|\leq2Cd^\eta$ if $|x-y|\leq\kappa$ and $j$ is large, depending on~$d$. Each of the finitely many other functions~$u_j$ is uniformly continuous on~$B$. Hence the sequence~$(u_j)$ is equicontinuous on~$B$. It is also bounded in~$L^2(B)$, and therefore it is uniformly bounded on~$B$. By the theorem of Arzel\`a and Ascoli a subsequence converges uniformly on~$B$ to a continuous function~$U$.

\emph{The properties of~$U$.} We pass to the limit in~\eqref{e.not.constant}, and conclude that $U$ is not constant. Let $0<s'<s_b$. By Fatou's lemma and~\eqref{e.selected}, $\|U\|_{H^{s'}(B)}\leq\liminf_j\|u_j\|_{H^{s'}(Q)}\leq N_{s'}$. So $U\in H^{s'}(B)$ for all $s'<s_b$ with the same function~$U$.

It remains to prove~\eqref{e.carried}. Let $x,y\in B$, let $E\subset B$ be a compact connected set that contains $x$ and~$y$, and let $d_0=\osc_E\psi$. For every $d\in(0,\nf13]$ with $d\geq d_0$ we let $j\to\infty$ in~\eqref{e.uniform.osc} and obtain $|U(x)-U(y)|\leq C\,d^\eta$. If $d_0\leq\nf13$, then we let $d\downarrow d_0$, and so $|U(x)-U(y)|\leq C\,d_0^\eta$, also for $d_0=0$. If $d_0>\nf13$, then the same bound holds with a larger constant, since $U$ is bounded. The constant does not depend on $x$, $y$ and~$E$. We take the infimum over~$E$ and obtain $|U(x)-U(y)|\leq C\,d_\psi(x,y)^\eta$. So $U$ is carried by the contours of~$\psi$ in~$B$.
\end{proof}
\section{The insertion theorem}\label{s.insertion}

In this section we prove Proposition~\ref{p.insertion}. It says that a function which is carried by the contours cannot be too regular, and the limit comes from the number of small squares that the contours visit.

\subsection{The idea}\label{s.insertion.idea}

Let $U$ be as in Proposition~\ref{p.insertion}. The count~\eqref{e.strategy.count} gives the bound $D-\gamma\leq2-2s$ if the contours on which $U$ varies visit about~$a^{-D}$ mesh squares of side~$a$, for all small~$a$. The difficulty is that $U$ is chosen after the stream, and it may vary only at heights at which the contours visit unusually few squares. We show that there are no such heights, except in a small number of short intervals, and by~\eqref{e.carried} the function~$U$ varies little there.

\emph{Insertion.} The proof uses the modification of the stream in Section~\ref{s.strategy.insertion}. Suppose that a contour of diameter one visits far fewer than~$a^{-D}$ squares, and let $L$ be a small power of~$a$. The contour meets at least~$cL^{-1}$ mesh squares~$S$ of side~$L$, and we choose $k$ of these. In each one we replace the noise in a small disk near the contour, and with a probability that is bounded from below this inserts a piece of a contour that visits almost~$a^{-D}$ squares. An old stream of this kind leads to at least $cL^{-k}$ choices of the squares~$S$. The new stream shows which squares were chosen, up to a bounded number of possibilities, and in each of them there are at most~$L^{-\nf7{10}}$ possible disks. We conclude that such old streams have a probability of at most~$C_kL^{\nf{3k}{10}}$. Since $k$ is arbitrary, this is smaller than any power of~$a$, and we can sum over the $Ca^{-\gamma}$ heights of a fine grid.

The new stream shows the chosen squares only if the changes do not create new connections far away. In Section~\ref{s.stable} we show that in most of the squares~$S$ they do not. The insertion is not expensive if the stream looks typical in the disk, and in Section~\ref{s.typical} we find a radius for which this is true, near every point of a fine lattice.

\emph{The statement about the stream.} We say that $x$ is \emph{joined} to~$p$ in a set~$E$ if there is a path in~$E$ from $x$ to~$p$. Let $c_1$ be the constant of Proposition~\ref{p.counts}\ref{i.lower}, and for triadic~$a$ let $w=c_1a^\gamma$. Let $p_+$ and~$p_-$ be two points of a closed rectangle~$B$. We say that a mesh square of side~$a$ is \emph{accessible} at the height~$b$ if it contains a point that is joined to~$p_+$ in $B\cap\{\psi>b+w\}$ and a point that is joined to~$p_-$ in $B\cap\{\psi<b-w\}$.

\begin{proposition}[Rare heights]\label{p.rare}
Let $B$ be a closed rectangle, let $p_+,p_-\in B$, let $V\subset B$ be a compact set that has a positive distance $2c_*$ from $\partial B\cup\{p_+,p_-\}$, and let $V^+$ be the set of all points whose distance from~$V$ is at most~$c_*$. Let $d_0,\omega\in(0,1)$ and $M<\infty$. Almost surely, the following holds for all sufficiently small triadic~$a$ and all heights $h\in[-M,M]$, except for the heights in a union of at most $a^{-\omega}$ intervals of length~$8w$. Suppose that there is a compact connected set $\Gamma\subset V$ with $\diam\Gamma\geq d_0$ and $\psi=h$ on~$\Gamma$, such that every neighbourhood of every point of~$\Gamma$ contains a point that is joined to~$p_+$ in $B\cap\{\psi>h\}$ and a point that is joined to~$p_-$ in $B\cap\{\psi<h\}$. Then there is $b$ with $|b-h|\leq\nf w2$ such that at least $a^{-D+\omega}$ mesh squares of side~$a$ in~$V^+$ are accessible at the height~$b$.
\end{proposition}

This statement does not mention~$U$. It is proved in Sections \ref{s.stable} to~\ref{s.sites}. In Section~\ref{s.carrying} we show that a function~$U$ as in Proposition~\ref{p.insertion} always provides contours to which it can be applied, and in Section~\ref{s.insertion.end} we carry out the count.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.12]
\begin{scope}
\foreach \i/\j in {3/5,4/5,4/6,5/4,5/5,6/3,6/4,7/2,7/3,8/2,8/3,9/3,9/4,10/4,10/5,11/5,12/5,13/5,13/6} \draw[gray!70,fill=gray!10] (0.35*\i,0.35*\j) rectangle ++(0.35,0.35);
\foreach \i/\j in {4/5,8/2,12/5} \draw[thick,fill=orange!35] (0.35*\i,0.35*\j) rectangle ++(0.35,0.35);
\draw[thick] (0,0) rectangle (5.95,3.6);
\draw[densely dotted] (1.05,0.4) rectangle (4.9,3.2);
\draw[very thick,blue!60!black] plot[smooth] coordinates {(0.00,2.16) (0.17,2.32) (0.34,2.35) (0.51,2.28) (0.68,2.16) (0.85,2.05) (1.02,2.00) (1.19,2.01) (1.36,2.08) (1.53,2.13) (1.70,2.11) (1.87,1.99) (2.04,1.77) (2.21,1.49) (2.38,1.21) (2.55,1.01) (2.72,0.93) (2.89,1.01) (3.06,1.19) (3.23,1.42) (3.40,1.64) (3.57,1.79) (3.74,1.84) (3.91,1.83) (4.08,1.80) (4.25,1.81) (4.42,1.89) (4.59,2.05) (4.76,2.25) (4.93,2.43) (5.10,2.52) (5.27,2.47) (5.44,2.29) (5.61,2.02) (5.78,1.71) (5.95,1.44)};
\fill (1.56,2.10) circle (1.6pt); \fill (2.94,1.05) circle (1.6pt); \fill (4.36,1.86) circle (1.6pt);
\fill (0.55,3.2) circle (1.2pt) node[right] {$p_+$}; \fill (5.35,0.45) circle (1.2pt) node[right] {$p_-$};
\node at (0.3,0.28) {$B$}; \node at (4.7,0.62) {$V$}; \node[blue!60!black] at (3.87,2.32) {$\Gamma$};
\node at (3.5,0.86) {$S$};
\end{scope}
\begin{scope}[shift={(9.2,1.8)}]
\draw[thick,fill=orange!12] (0,0) circle (1.75);
\draw[thick,fill=white] (-0.55,-0.55) rectangle (0.55,0.55);
\draw[very thick,blue!60!black] plot[smooth,tension=0.8] coordinates {(-0.12,0.55)(-0.2,0.38)(0.12,0.36)(0.3,0.42)(0.33,0.24)(0.05,0.2)(-0.22,0.22)(-0.38,0.1)(-0.2,-0.02)(0.08,0.06)(0.28,0.0)(0.2,-0.16)(-0.1,-0.14)(-0.32,-0.2)(-0.24,-0.36)(0.05,-0.3)(0.22,-0.4)(0.1,-0.55)};
\draw[thick,red!70!black] (0.55,0) .. controls (1.15,0.1) and (0.95,0.9) .. (0.6,1.644);
\draw[thick,red!70!black,dashed] (0.6,1.644) .. controls (0.4,2.1) and (0.9,2.2) .. (1.5,2.15);
\draw[thick,green!40!black] (-0.55,0) .. controls (-1.15,-0.1) and (-0.9,-0.8) .. (-0.7,-1.604);
\draw[thick,green!40!black,dashed] (-0.7,-1.604) .. controls (-0.6,-2.05) and (-1.2,-2.1) .. (-1.8,-2.0);
\fill (0.6,1.644) circle (1.4pt) node[above left] {$q_+$}; \fill (-0.7,-1.604) circle (1.4pt); \node at (-0.36,-1.98) {$q_-$};
\node[red!70!black] at (1.2,0.55) {$\sigma_+$}; \node[green!40!black] at (-1.22,-0.52) {$\sigma_-$};
\node[right] at (1.5,2.15) {to $p_+$}; \node[left] at (-1.8,-2.0) {to $p_-$};
\end{scope}
\end{tikzpicture}
\caption{The insertion, not to scale. Left: a contour, its part~$\Gamma$ inside~$V$, and the squares~$S$ of side~$L$ that meet~$\Gamma$. In $k=3$ of them the noise is replaced in a small disk (dots). Right: such a disk of radius~$2R$, with lengths divided by~$R$. The small square contains a contour that visits many squares of side~$a$. The two sides of this contour are joined, by the curves $\sigma_+$ and~$\sigma_-$, to the points $q_+$ and~$q_-$, from which paths in $\{\psi>b+w\}$ and $\{\psi<b-w\}$ lead to $p_+$ and~$p_-$.}\label{f.insertion}
\end{figure}

\emph{The scales.} Let $\omega\in(0,1)$. For triadic $a\leq1$ let $L$ be the largest triadic number with $L\leq a^{\nf\omega4}$, and let
\begin{equation}\label{e.scales}
\Theta_L=\bigl\{R\in3^\Z:\,L^{\nf65}\leq R\leq L^{\nf{11}{10}}\bigr\}\,,\qquad w=c_1a^\gamma\,,\qquad\tau=L^{\nf{21\gamma}{20}}\,.
\end{equation}
The stream is changed in disks of radius~$2R$, with $R\in\Theta_L$, which lie in the middle of a square of side~$20L$. We have $a\leq(3L)^4$, and so, as $a\to0$ and uniformly in $R\in\Theta_L$,
\begin{equation}\label{e.scales.order}
a\ll R\ll L\qquad\text{and}\qquad w\ll R^\gamma\ll\tau\ll L^\gamma\,.
\end{equation}
Here $\ll$ means that the ratio tends to zero.

\subsection{The contours that carry the function}\label{s.carrying}

In this subsection $\psi$ is a deterministic continuous function on a closed rectangle~$B$. We say that a compact set $E\subset B$ \emph{separates} two subsets of~$B$ if every connected subset of~$B$ that meets both of them also meets~$E$. We use two facts.
\begin{enumerate}[label=(\alph*)]
\item\label{i.sep.one} If a compact set $E\subset B$ separates two points of~$B\setminus E$, then one of the connected components of~$E$ separates them. This holds because a closed rectangle is unicoherent; see~\cite{Sto49} and \cite[Theorem~2.10]{Dyb26}.
\item\label{i.sep.two} Let $\Gamma,\Gamma'$ be connected subsets of two different connected components of a compact set $E\subset B$. Then there is a compact connected set $E'\subset B\setminus E$ that separates $\Gamma$ from~$\Gamma'$. Indeed, in a compact set a connected component is the intersection of the relatively open and closed sets that contain it. So $E$ is the union of two disjoint compact sets $E_1\supset\Gamma$ and $E_2\supset\Gamma'$. The set of all $x\in B$ with $\dist(x,E_1)=\dist(x,E_2)$ does not meet~$E$, and it separates $E_1$ from~$E_2$. By~\ref{i.sep.one}, one of its components separates a given point of~$\Gamma$ from a given point of~$\Gamma'$. Since it does not meet the connected sets $\Gamma$ and~$\Gamma'$, it separates $\Gamma$ from~$\Gamma'$.
\end{enumerate}

\begin{lemma}\label{l.carrying}
Let $\psi\in C(B)$. Suppose that for every $d>0$ there is $n_d<\infty$ such that, for every height~$b$, at most $n_d$ connected components of $\{x\in B:\psi(x)\neq b\}$ have a diameter of at least~$d$. Let $A,\eta>0$, and let $U:B\to\R$ satisfy $|U(x)-U(y)|\leq A\,d_\psi(x,y)^\eta$ for $x,y\in B$. Suppose that the maximum of~$U$ on the lower side of~$B$ is less than its minimum on the upper side. Then there are $p_+,p_-\in\Q^2$ in the interior of~$B$, a number $\rho>0$, a set $\mathcal V\subset\R$ of positive outer Lebesgue measure, and for every $v\in\mathcal V$ a height~$h(v)$ and a compact connected set $\Gamma_v\subset B$, with the following properties.
\begin{enumerate}[label=(\roman*)]
\item\label{i.carry.set} We have $\psi=h(v)$ and $U=v$ on~$\Gamma_v$. The set $\Gamma_v$ meets the left side and the right side of~$B$, and its distance from $p_+$, from~$p_-$, from the lower side and from the upper side of~$B$ is at least~$\rho$.
\item\label{i.carry.access} The set $\Gamma_v$ separates $p_+$ from~$p_-$. Every neighbourhood of every point of~$\Gamma_v$ contains a point that is joined to~$p_+$ in $B\cap\{\psi>h(v)\}$ and a point that is joined to~$p_-$ in $B\cap\{\psi<h(v)\}$.
\item\label{i.carry.monotone} The function~$h$ is strictly monotone on~$\mathcal V$, and $|v-v'|\leq A\,|h(v)-h(v')|^\eta$ for $v,v'\in\mathcal V$.
\end{enumerate}
\end{lemma}

The stream satisfies the hypothesis on the components, almost surely and simultaneously for all rectangles~$B$ with rational corners. To see this, fix $B$ and a rational~$d$. By Proposition~\ref{p.depth}, almost surely there is $\delta>0$ such that for all~$b$ every component of $\{x\in B:\psi(x)\neq b\}$ of diameter at least~$d$ contains a point with $|\psi-b|>\delta$. It then contains all points of~$B$ within the distance~$\rho$ of this point, where $\rho>0$ is such that $\psi$ varies by less than~$\delta$ over distances less than~$\rho$ in~$B$. So these components are disjoint sets whose areas are bounded from below, and their number is bounded, uniformly in~$b$.

The sets~$\Gamma_v$ are the shores of a flood, as in Section~\ref{s.flooding}, but now for the function~$U$ instead of the stream. We have to show that $\psi$ is constant on them, and that near~$\Gamma_v$ the stream is larger than~$h(v)$ on one side and smaller on the other side. Both are true with countably many exceptions. First, $U$ is constant on every component of a level set of~$\psi$, so that none of these components meets two of the sets~$\Gamma_v$, and this is not possible if $\psi$ oscillates by more than a given amount on too many of them. Second, if $\psi-h(v)$ had the same sign on both sides of~$\Gamma_v$, then $h(v)$ would be the height of a saddle between two rational points, and there are only countably many such heights, each of which occurs for finitely many~$v$.

\begin{proof}
Topological terms refer to the space~$B$. The function~$U$ is continuous, because $d_\psi(x,y)$ is at most the oscillation of~$\psi$ on the segment from $x$ to~$y$. Let $v_-$ be the maximum of~$U$ on the lower side and $v_+$ its minimum on the upper side, and let $d$ be the width of~$B$.

\emph{The sets~$\Gamma_v$.} For $v_-<v<v_+$ let $K_v$ be the connected component of $\{U\leq v\}$ that contains the lower side, let $G_v$ be the connected component of $B\setminus K_v$ that contains the upper side, and let $\Gamma_v=\partial G_v$. Since $G_v$ is a component of an open set, it is open and $\Gamma_v\subset K_v$. If $x\in\Gamma_v$ and $U(x)<v$, then a small disk around~$x$, intersected with~$B$, is contained in~$K_v$, which contradicts $x\in\partial G_v$. So $U=v$ on~$\Gamma_v$. The set~$\Gamma_v$ is connected, because $K_v$ is connected and $B$ is unicoherent; see \cite[Corollary~2.14]{Dyb26}. A connected set that meets $G_v$ and $B\setminus G_v$ meets~$\Gamma_v$. In particular every connected set that meets the lower and the upper side meets~$\Gamma_v$. So $\Gamma_v$ meets the left and the right side, and $\diam\Gamma_v\geq d$.

Let $v<v'$. Then $K_v\subset K_{v'}$ and $G_{v'}\subset G_v$. Hence $\overline{G_{v'}}\subset G_v\cup\Gamma_v$ and $\Gamma_v\subset K_{v'}\subset B\setminus G_{v'}$. The sets $\Gamma_v$ and~$\Gamma_{v'}$ are disjoint, because $U$ has different values on them. Therefore
\begin{equation}\label{e.gamma.order}
\Gamma_{v'}\subset G_v\,,\qquad\Gamma_v\subset B\setminus\overline{G_{v'}}\qquad\text{for }v<v'\,.
\end{equation}
In particular $\Gamma_{v'}$ separates $\Gamma_v$ from~$\Gamma_{v''}$ if $v<v'<v''$.

\emph{The stream is constant on~$\Gamma_v$, for all but countably many~$v$.} Let $\eps>0$, and let $v_1,\ldots,v_n$ be different values with $\osc_{\Gamma_{v_i}}\psi\geq\eps$. We show that $n$ is bounded in terms of $\eps$ and~$\psi$. Choose $x_i,y_i\in\Gamma_{v_i}$ with $\psi(x_i)-\psi(y_i)\geq\eps$, and cover~$B$ by $n_\eps'$ rectangles in~$B$ on which $\psi$ oscillates by less than~$\nf\eps2$. If $n>(n_\eps')^2$, then there are $i\neq j$ such that $x_i,x_j$ lie in the same rectangle, and so do $y_i,y_j$. Let $b=\frac12(\psi(x_i)+\psi(y_i))$. Then $\psi>b$ on the segment from $x_i$ to~$x_j$, and $\psi<b$ on the segment from $y_i$ to~$y_j$. By~\ref{i.sep.one} a connected component~$E$ of $\{\psi=b\}$ separates $x_i$ from~$y_i$. So $E$ meets~$\Gamma_{v_i}$. It also meets the union of~$\Gamma_{v_j}$ and the two segments, and since $\psi\neq b$ on the segments, it meets~$\Gamma_{v_j}$. But $U$ is constant on~$E$, because $d_\psi(x,y)=0$ for $x,y\in E$. This contradicts $v_i\neq v_j$.

Let $\mathcal V_0$ be the set of all $v\in(v_-,v_+)$ such that $\psi$ is constant on~$\Gamma_v$, and let $h(v)$ be this constant.

\emph{Every height occurs only finitely often.} We claim that for every~$b$ there are at most $n_d+1$ values $v\in\mathcal V_0$ with $h(v)=b$. Let $v_1<\cdots<v_n$ be such values. The sets $\Gamma_{v_i}$ and~$\Gamma_{v_{i+1}}$ lie in different components of~$\{\psi=b\}$, because $U$ is constant on each component. Let $E_i\subset\{\psi\neq b\}$ be the compact connected set of~\ref{i.sep.two} which separates them. Every vertical segment~$\sigma$ from the lower to the upper side of~$B$ meets both $\Gamma_{v_i}$ and~$\Gamma_{v_{i+1}}$, and hence~$E_i$. So $\diam E_i\geq d$, and the component~$O_i$ of $\{\psi\neq b\}$ that contains~$E_i$ also has a diameter of at least~$d$.

Choose $\sigma$, and in it an open segment~$\sigma'$ that has one end point in~$\Gamma_{v_i}$ and one in~$\Gamma_{v_{i+1}}$, and which does not meet these two sets. It meets~$E_i$. By~\eqref{e.gamma.order} its second end point lies in the open set~$G_{v_i}$, and its first end point lies in the open set $B\setminus\overline{G_{v_{i+1}}}$. Since $\sigma'$ does not meet the boundaries of $G_{v_i}$ and~$G_{v_{i+1}}$, it is contained in $G_{v_i}\setminus\overline{G_{v_{i+1}}}$. The component~$O_i$ does not meet these boundaries either, and it meets~$\sigma'$. So $O_i\subset G_{v_i}\setminus\overline{G_{v_{i+1}}}$. These sets are disjoint for $i=1,\ldots,n-1$, and therefore $n-1\leq n_d$.

\emph{Approximation from both sides.} We claim that for all but countably many $v\in(v_-,v_+)$ the following holds: if $\Delta$ is a neighbourhood of a point of~$\Gamma_v$, then $\Gamma_{v'}$ meets~$\Delta$ for all~$v'$ that are sufficiently close to~$v$. We may assume that $\Delta$ is the intersection of~$B$ with a disk of a countable base, and so $\Delta$ is connected. Let $x\in\Delta\cap\Gamma_v$.

First let $v'>v$. The set~$\Delta$ contains a point $x'\in G_v$, and there is a path in~$G_v$ from $x'$ to the upper side. The intersection of the decreasing compact connected sets~$K_{v'}$, $v'>v$, is a connected subset of $\{U\leq v\}$ which contains the lower side. So it is equal to~$K_v$. The path does not meet~$K_v$, and hence it does not meet~$K_{v'}$ if $v'$ is close to~$v$. Then $x'\in G_{v'}$, while $x\in K_v\subset K_{v'}$ is not in~$G_{v'}$. So $\Delta$ meets~$\Gamma_{v'}$.

Now let $v'<v$. Since $\Delta$ meets $G_v\subset G_{v'}$, the set~$\Gamma_{v'}$ meets~$\Delta$ unless $\Delta\subset G_{v'}$. If this happens for values~$v'<v$ arbitrarily close to~$v$, then $\Delta\subset G_{v'}$ for all $v'<v$, but $\Delta\not\subset G_v$. For a given~$\Delta$ there is at most one such~$v$, and there are countably many sets~$\Delta$.

\emph{The two sides of~$\Gamma_v$.} Let $v\in\mathcal V_0$ be not one of these exceptional values, and let $b=h(v)$. For $v'\in\mathcal V_0$ close to~$v$ and different from~$v$ we have $h(v')\neq b$, because the height~$b$ occurs only finitely often. Then $\Gamma_{v'}$ is contained in a connected component~$O(v')$ of $\{\psi\neq b\}$, which has a diameter of at least~$d$. There are at most $n_d$ such components. If $v<v_1<v_2<v_3$ and $O(v_1)=O(v_3)$, then this component meets~$\Gamma_{v_2}$, which separates $\Gamma_{v_1}$ from~$\Gamma_{v_3}$, and so it is equal to~$O(v_2)$. Hence $O(v')$ is the same component~$O^{\mathrm{up}}$ for all $v'\in\mathcal V_0$ in some interval $(v,v+\eps)$. In the same way $O(v')=O^{\mathrm{low}}$ for all $v'\in\mathcal V_0\cap(v-\eps,v)$, if $\eps$ is small enough. These two connected sets do not meet~$\Gamma_v$, and by~\eqref{e.gamma.order}
\begin{equation}\label{e.two.sides}
O^{\mathrm{up}}\subset G_v\,,\qquad O^{\mathrm{low}}\subset B\setminus\overline{G_v}\,,\qquad\Gamma_v\subset\overline{O^{\mathrm{up}}}\cap\overline{O^{\mathrm{low}}}\,.
\end{equation}
The last inclusion is the approximation from both sides, since $\mathcal V_0$ contains values~$v'$ arbitrarily close to~$v$ on both sides.

\emph{The signs.} We claim that, for all but countably many~$v$, the function $\psi-h(v)$ has different signs on $O^{\mathrm{up}}$ and~$O^{\mathrm{low}}$. Suppose that it is positive on both sets. Choose $p,p'\in\Q^2$ in the interior of~$B$ with $p\in O^{\mathrm{up}}$ and $p'\in O^{\mathrm{low}}$, and let $T(p,p')$ be the supremum of $\min_\sigma\psi$ over all paths~$\sigma$ in~$B$ from $p$ to~$p'$. Every such path meets~$\Gamma_v$ by~\eqref{e.two.sides}, and so $T(p,p')\leq h(v)$. On the other hand, let $\eps>0$. A small neighbourhood of the connected set~$\Gamma_v$ is connected, $\psi>h(v)-\eps$ holds on it, and it meets both $O^{\mathrm{up}}$ and~$O^{\mathrm{low}}$. So there is a path from $p$ to~$p'$ on which $\psi>h(v)-\eps$. We conclude that $h(v)=T(p,p')$. There are countably many pairs $(p,p')$, and every height occurs for finitely many~$v$. If the function is negative on both sets, we consider~$-\psi$.

\emph{The choice of~$\mathcal V$.} For all but countably many $v\in(v_-,v_+)$ we have shown that one of the sets $O^{\mathrm{up}}$, $O^{\mathrm{low}}$ is a component~$O_+^v$ of $\{\psi>h(v)\}$ and the other one is a component~$O_-^v$ of $\{\psi<h(v)\}$. We choose $p_+\in O_+^v$ and $p_-\in O_-^v$ in the interior of~$B$ and in~$\Q^2$, and $n\in\N$ such that $v\in[v_-+\frac1n,v_+-\frac1n]$ and $\dist(p_\pm,\Gamma_v)\geq\frac1n$. There are countably many possibilities for $p_+$, $p_-$, $n$ and for the answer to the question whether $O_+^v=O^{\mathrm{up}}$. Outer measure is countably subadditive. So one choice of these data occurs for all~$v$ in a set~$\mathcal V$ of positive outer measure, and we fix this choice. Property~\ref{i.carry.access} follows from~\eqref{e.two.sides}, because connected open sets are connected by paths. In~\ref{i.carry.set} the distance of~$\Gamma_v$ from the lower and the upper side is bounded from below because $U=v$ on~$\Gamma_v$ and $U$ is uniformly continuous.

\emph{Monotonicity.} Let $v<v'$ belong to~$\mathcal V$, and let $O_+^v=O^{\mathrm{up}}$ for all $v\in\mathcal V$; the other case follows if we replace $\psi$ by~$-\psi$. The connected set~$O_-^{v'}$ contains $p_-\in B\setminus\overline{G_v}$, and by~\eqref{e.two.sides} and~\eqref{e.gamma.order} it contains points close to $\Gamma_{v'}\subset G_v$. So it meets~$\Gamma_v$, and therefore $h(v)<h(v')$. In the same way $O_+^v$ contains $p_+\in O_+^{v'}\subset G_{v'}$ and points close to $\Gamma_v\subset B\setminus\overline{G_{v'}}$, and so it meets~$\Gamma_{v'}$.

Let $E=\{x\in B:h(v)\leq\psi(x)\leq h(v')\}$. We claim that $\Gamma_v$ and~$\Gamma_{v'}$ lie in the same connected component of~$E$. This component is then a compact connected set on which $\psi$ oscillates by at most $h(v')-h(v)$. It follows that $d_\psi(x,y)\leq h(v')-h(v)$ for $x\in\Gamma_v$ and $y\in\Gamma_{v'}$, and this proves~\ref{i.carry.monotone}.

Suppose that the claim is false, and let $E'\subset B\setminus E$ be the set of~\ref{i.sep.two} that separates $\Gamma_v$ from~$\Gamma_{v'}$. The set $O_-^{v'}\cup\Gamma_{v'}$ is connected and meets both. So $E'$ meets~$O_-^{v'}$, and $E'$ contains a point with $\psi<h(v')$. In the same way $E'$ meets~$O_+^v$, and it contains a point with $\psi>h(v)$. Since $E'\cap E=\emptyset$, we have $\psi<h(v)$ at the first point and $\psi>h(v')$ at the second point. This is not possible on a connected set that does not meet~$E$.
\end{proof}

\subsection{A change that is not noticed far away}\label{s.stable}

We may assume in Proposition~\ref{p.rare} that $M\in\N$, and we prove it for all these~$M$ simultaneously. Then the statement does not change if a random constant is added to~$\psi$. From here to the end of Section~\ref{s.sites} we write $\psi$ for the field~$\widetilde\psi$ of Section~\ref{s.field}, in which only the long shells are centred:
\begin{equation}\label{e.tilde.convention}
\psi=\sum_{l\leq1}\psi_l+\sum_{l>1}\bigl(\psi_l-\psi_l(0)\bigr)\,.
\end{equation}
A change of the short shells in a small disk then changes the stream only near this disk.

Such a change can still have an effect on the connections far away. Imagine two long parallel lanes, one in $\{\psi>b\}$ and one in $\{\psi<b\}$. Suppose that the first lane comes from~$p_+$ and is interrupted near a point~$x$, and that the second lane comes from~$p_-$, from the other end, and is interrupted near the same point~$x$. If a change near~$x$ closes both interruptions, then all squares between the two lanes become accessible, and we do not see where the change was made. In our case the change has the size~$R^\gamma$, and so this situation requires saddles of~$\psi$ near~$x$ at heights within a distance of order~$R^\gamma$ from~$b$. We show that a change has no effect far away if there are no such saddles, and that this is the usual case.

Let $S$ be a mesh square of side~$L$. We denote its centre by~$x_S$ and the square with the same centre and the side~$tL$ by~$tS$. Let $A_S=\{3L\leq|x-x_S|\leq5L\}\subset20S$. We choose a finite set $\Lambda_S\subset A_S$ with at most $C\,L^{-\nf\gamma{100}}$ points such that every point of~$A_S$ is joined to a point of~$\Lambda_S$ by a path in~$A_S$ of length at most~$L^{1+\nf\gamma{200}}$. The sets~$\Lambda_S$ are translates of each other. For $x,y\in\Lambda_S$ let
\begin{equation*}
T_S^+(x,y)=\sup_\sigma\min_\sigma\psi\,,\qquad T_S^-(x,y)=\inf_\sigma\max_\sigma\psi\,,
\end{equation*}
where $\sigma$ runs over the paths in~$20S$ from $x$ to~$y$. The first number is the largest height up to which $x$ and~$y$ are joined in $20S\cap\{\psi>b\}$. We say that $S$ is \emph{stable} at the height~$b$ if
\begin{enumerate}[label=(\roman*)]
\item\label{i.stable.net} for every $b'\in\R$, each connected component of $A_S\cap\{\psi>b'\}$ and of $A_S\cap\{\psi<b'\}$ that meets both boundary circles of~$A_S$ contains a point of~$\Lambda_S$, and
\item\label{i.stable.saddle} $|T_S^\pm(x,y)-b|>\tau$ for all $x,y\in\Lambda_S$ and both signs.
\end{enumerate}
This depends only on~$\psi$ in~$20S$.

\begin{lemma}[A change in a stable square]\label{l.outside}
Let $S$ with $20S\subset B$ be stable at the height~$b$. Let $y\in S$ and $2R\leq L$, and write $\overline B_{2R}=\overline B_{2R}(y)$. Let $\psi'\in C(B)$ be equal to~$\psi$ outside $\overline B_{2R}$, and suppose that $|\psi-b|\leq\nf\tau4$ and $|\psi'-b|\leq\nf\tau4$ on~$\overline B_{2R}$. Let $0\leq w\leq\nf\tau4$, let $p,p'\in B\setminus20S$, and let $\sigma$ be a path from $p$ to~$p'$ in $B\cap\{\psi>b+w\}$. Then there is a path from $p$ to~$p'$ in $B\cap\{\psi'>b+w\}$ that is contained in $\sigma\cup20S$. The same holds with $\psi$ and~$\psi'$ interchanged, and with the sets $\{\psi<b-w\}$ and $\{\psi'<b-w\}$.
\end{lemma}

\begin{proof}
Let $\sigma$ be a path from $p$ to~$p'$ in $\{\psi>b+w\}$ or in $\{\psi'>b+w\}$. If it does not meet~$\overline B_{2R}$, then it lies in both sets, and we are done. Otherwise we follow~$\sigma$ from~$p$. Let $x_1$ and~$x_2$ be the first and the last point of~$\sigma$ in~$\overline B_{2R}$. Let $y_1$ be the last point before~$x_1$, and $y_2$ the first point after~$x_2$, which lies on the circle $|x-x_S|=5L$. These points exist, because $\overline B_{2R}\subset B_{3L}(x_S)$ and $p,p'\notin20S$. After~$y_1$ the path stays in $\overline B_{5L}(x_S)$ until it reaches~$x_1$, and in particular it crosses the annulus~$A_S$. This crossing lies outside~$\overline B_{2R}$, where $\psi=\psi'$. So by~\ref{i.stable.net} the point~$y_1$ is joined to a point $x_1'\in\Lambda_S$ by a path~$\sigma_1$ in $A_S\cap\{\psi>b+w\}$. In the same way $y_2$ is joined to a point $x_2'\in\Lambda_S$ by a path~$\sigma_2$ in this set.

We go from $x_1'$ along~$\sigma_1$ to~$y_1$, along~$\sigma$ to~$x_1$, on a straight line to~$x_2$, along~$\sigma$ to~$y_2$, and along~$\sigma_2$ to~$x_2'$. This path lies in $\overline B_{5L}(x_S)\subset20S$. On the straight line, which is contained in~$\overline B_{2R}$, we have $\psi\geq b-\nf\tau4$, and on the other parts we have $\psi\geq b-\nf\tau4$ as well. So $T_S^+(x_1',x_2')\geq b-\nf\tau4$. By~\ref{i.stable.saddle} this number is larger than $b+\tau$. Hence there is a path~$\sigma_3$ in~$20S$ from $x_1'$ to~$x_2'$ on which $\psi>b+\tau$. It does not meet~$\overline B_{2R}$, because $\psi\leq b+\nf\tau4$ there. The path that consists of the part of~$\sigma$ before~$y_1$, of $\sigma_1$, $\sigma_3$, $\sigma_2$, and of the part of~$\sigma$ after~$y_2$ does not meet~$\overline B_{2R}$, and it lies in $\{\psi>b+w\}$. So it also lies in $\{\psi'>b+w\}$. This proves both statements for the sets above~$b$. For the sets below~$b$ we replace $\psi$, $\psi'$ and~$b$ by $-\psi$, $-\psi'$ and~$-b$.
\end{proof}

We call a family of mesh squares of the same side \emph{connected} if any two of its members can be joined by a chain of members in which consecutive squares touch each other. We call mesh squares $S_1,\ldots,S_j$ of side~$L$ \emph{separated} if the squares $40S_i$ are pairwise disjoint. For a given~$S$ there are at most $81^2$ mesh squares~$S'$ of the same side for which $40S'$ meets~$40S$. So among $j$ mesh squares there are always at least $81^{-2}j$ separated ones.

\begin{lemma}[Most squares are stable]\label{l.stable.squares}
Let $V\subset\R^2$ be bounded, and let $d_0,\omega\in(0,1)$ and $M<\infty$. Almost surely, for all sufficiently small triadic~$a$ and all $b\in w\Z\cap[-M,M]$, at least half of the members of every connected family of at least $\nf{d_0}{(2L)}$ mesh squares of side~$L$ that meet~$V$ are stable at the height~$b$. Here $L$, $w$ and~$\tau$ are as in~\eqref{e.scales}.
\end{lemma}

\begin{proof}
\emph{The first condition.} We show that almost surely, for all sufficiently small triadic~$L$, all mesh squares~$S$ of side~$L$ that meet~$V$ satisfy~\ref{i.stable.net}. Let $\eps>0$ and $\beta<\gamma$ be such that $(1+\nf\gamma{200})\beta>\gamma+\eps$. The field $L^{-\gamma}(\psi(x_S+L\,\cdot)-\psi(x_S))$ has the law of the stream function~\eqref{e.psi}. We apply Proposition~\ref{p.depth} to it in the annulus $\{3\leq|x|\leq5\}$, with $d=2$, $\delta=L^\eps$ and $N=\nf4\eps$. So with probability at least $1-CL^4$, for all~$b'$, each component of $A_S\cap\{\psi>b'\}$ and of $A_S\cap\{\psi<b'\}$ that meets both boundary circles contains a point~$x$ with $|\psi(x)-b'|>L^{\gamma+\eps}$. There are at most $CL^{-2}$ squares~$S$, and $CL^{2}$ is summable over the triadic $L\leq1$. By the Borel--Cantelli lemma this holds for all~$S$, if $L$ is small enough. The point~$x$ is joined to a point of~$\Lambda_S$ by a path in~$A_S$ of length at most~$L^{1+\nf\gamma{200}}$. Since $\psi$ is H\"older continuous with exponent~$\beta$ on bounded sets, it varies on this path by at most $C(\psi)\,L^{(1+\nf\gamma{200})\beta}$, which is smaller than~$L^{\gamma+\eps}$ if $L$ is small. So the path stays in the component, and the component contains a point of~$\Lambda_S$.

\emph{The second condition in separated squares.} Fix~$b$, and let $S_1,\ldots,S_j$ be separated. We claim that
\begin{equation}\label{e.unstable}
\P\bigl[\text{\ref{i.stable.saddle} fails for all of }S_1,\ldots,S_j\bigr]\leq\bigl(C\,L^{\nf{3\gamma}{100}}\bigr)^j\,.
\end{equation}
Let $\chi\in C_c^\infty((-20,20)^2)$ be equal to one on $[-10,10]^2$, and let $H_i=c\,L^\gamma\chi((\cdot-x_{S_i})/L)$. By scaling, and since $L\leq1$, these functions have a norm of at most one in $H^{1+\gamma}(\R^2)$, if $c$ is small. They have disjoint supports. By Lemma~\ref{l.shift}\ref{i.shift.split} the field~$\psi$ has the law of $\psi'+c\sum_it_iH_i$, where the $t_i$ are standard normal variables, and $\psi',t_1,\ldots,t_j$ are independent. On~$20S_i$ the sum is equal to the constant $c'L^\gamma t_i$, with $c'>0$. So each of the numbers $T_{S_i}^\pm(x,y)$ is the sum of $c'L^\gamma t_i$ and a function of~$\psi'$. Given~$\psi'$, the probability that it lies within~$\tau$ of~$b$ is at most $C\tau L^{-\gamma}=C\,L^{\nf\gamma{20}}$. There are at most $C\,L^{-\nf\gamma{50}}$ choices of $x$, $y$ and the sign. Given~$\psi'$, the events for different~$i$ are independent. This proves~\eqref{e.unstable}.

\emph{All connected families.} The squares of a connected family of $n$ squares can be visited by a walk of at most~$2n$ steps between touching squares. So at most $C\,L^{-2}64^n$ connected families of $n$ mesh squares of side~$L$ consist of squares that meet~$V$. Suppose that \ref{i.stable.saddle} fails for at least half of the squares of such a family. Then it fails for a separated subfamily of $j\geq\nf n{(2\cdot81^2)}$ squares. There are at most~$2^n$ subfamilies. By~\eqref{e.unstable} the probability that there is such a family with at least $\nf{d_0}{(2L)}$ members is at most
\begin{equation*}
C\,L^{-2}\sum_{n\geq d_0/(2L)}128^n\,\bigl(C\,L^{\nf{3\gamma}{100}}\bigr)^{n/(2\cdot81^2)}\leq C\,L^{-2}\,2^{-d_0/(2L)}
\end{equation*}
for small~$L$. There are at most $Cw^{-1}\leq C\,L^{-4\gamma/\omega}$ heights~$b$, because $a\geq L^{\nf4\omega}$. The sum of $L^{-2-4\gamma/\omega}2^{-d_0/(2L)}$ over all triadic~$a$ is finite. The Borel--Cantelli lemma completes the proof.
\end{proof}

\subsection{A typical radius near every point}\label{s.typical}

The insertion is made in a disk of radius~$2R$ around a point~$y$. We list the properties of the stream near~$y$ that we need, and we show that among the radii $R\in\Theta_L$ at least one has these properties, except with a probability of at most~$L^4$. This is small enough for all points of a fine lattice at once.

For $y\in\R^2$ and triadic $R\leq1$ let
\begin{equation}\label{e.fyR}
f(x)=f_{y,R}(x)=R^{-\gamma}\bigl(\psi(y+Rx)-\psi(y)\bigr)\,.
\end{equation}
This function has the law of the stream function~\eqref{e.psi}. Let $0<\rho_0\leq\nf14$, and let $\lambda\leq\nf1{27}$ be triadic with $A_0\lambda\leq\nf{\rho_0}8$, where the support of~$\phi$ is contained in~$B_{A_0}$. Let $Y=Y_{y,R}$ be the contribution to $R^{-\gamma}\psi(y+R\,\cdot)$ of the noises~$W_l$, $l\leq\lambda R$, at the physical points in $B_{(2-\nf{\rho_0}4)R}(y)$. This is the part of the noise that we shall replace. By Lemma~\ref{l.shells},
\begin{equation}\label{e.Y}
Y=0\ \text{ outside }B_{2-\nf{\rho_0}8}\,,\qquad\qquad Y=R^{-\gamma}\sum_{l\leq\lambda R}\psi_l(y+R\,\cdot)\ \text{ in }B_{2-\nf{\rho_0}2}\,.
\end{equation}
Let $0<\zeta<\nf1{10}$ and $M_0,M_1\geq1$. We say that $R$ is \emph{typical} at~$y$ if
\begin{enumerate}[label=(\roman*)]
\item\label{i.typ.entrance} for $e\in\{1,-1\}$ and $|t|\leq\zeta$, each connected component of $\{2\leq|x|\leq4:ef(x)>t\}$ that meets both boundary circles contains a point~$x$ with $|x|=2$ and $ef(x)>4\zeta$;
\item\label{i.typ.holder} $|f(x)-f(x')|\leq M_0\,|x-x'|^{\nf\gamma2}$ for $x,x'\in\overline B_2$;
\item\label{i.typ.Y} $|Y|\leq\nf\zeta4$ on~$\overline B_2$;
\item\label{i.typ.smooth} $|\nabla(f-Y)|+|\nabla^2(f-Y)|\leq M_1$ on~$\overline B_1$.
\end{enumerate}
In the proof of Proposition~\ref{p.rare} the contour passes close to~$y$ at a height close to~$\psi(y)$, and paths in $\{\psi>b+w\}$ and $\{\psi<b-w\}$ come close to~$y$. By~\ref{i.typ.entrance} we can let these paths enter the disk of radius~$2R$ at points where $\psi-b$ is not small in comparison with~$R^\gamma$.

\begin{lemma}[A typical radius]\label{l.typical}
The constants $\zeta$, $M_0$, $\rho_0$, $\lambda$, $M_1$ can be chosen, in this order, such that $M_0(2\rho_0)^{\nf\gamma2}\leq\zeta$ and $\E[\sup_{\overline B_2}|Y_{y,R}|]\leq\nf\zeta8$, and such that the following holds. For all sufficiently small triadic~$L$ and all $y\in\R^2$, with probability at least $1-L^4$ there is $R\in\Theta_L$ that is typical at~$y$.
\end{lemma}

\begin{proof}
Let $n$ be the number of elements of~$\Theta_L$. We have $n\geq c\log\frac1L$ for small~$L$. We show that each of the four properties fails for fewer than~$\nf n4$ of the radii, except with a probability of at most $\frac14L^4$. The laws of $f_{y,R}$ and~$Y_{y,R}$ do not depend on $y$ and~$R$.

\emph{The entrance at one radius.} We claim that for every $p>0$ there is $\zeta\in(0,\nf1{10})$ such that~\ref{i.typ.entrance} fails with a probability of at most~$p$. Let $A=\{2\leq|x|\leq4\}$. By Proposition~\ref{p.depth} with $d=2$, and by the continuity of~$f$, there are $\delta,\rho>0$ such that the following holds with probability at least $1-\nf p2$. For all~$t$, each component of $\{x\in A:ef(x)>t\}$ that meets both boundary circles contains a point~$x$ with $ef(x)>t+\delta$, and $f$ varies by less than~$\delta$ on every subset of~$A$ of diameter at most~$\rho$. Let $\Lambda\subset A$ be a finite set such that every point of~$A$ is joined to a point of~$\Lambda$ by a path in~$A$ of diameter at most~$\rho$. Then the component contains a point of~$\Lambda$. For $x\in\Lambda$ let
\begin{equation*}
T_e(x)=\sup_\sigma\min_\sigma ef\,,
\end{equation*}
where $\sigma$ runs over the paths in~$A$ from $x$ to the circle~$\partial B_2$. Let $H_1\in C_c^\infty(\R^2)$ be constant and positive on~$A$, equal to zero near the origin, and of norm at most one in $\dot H^{1+\gamma}(\R^2)$. By Lemma~\ref{l.shift}\ref{i.shift.split} the function~$f$ has the law of $\psi'+c\,t_1H_1$, where $t_1$ is a standard normal variable that is independent of~$\psi'$. So $T_e(x)$ is the sum of a function of~$\psi'$ and of $e\,c'\,t_1$ with $c'>0$, and it has a density of at most~$C$. We choose $\zeta$ so small that $|T_e(x)|>5\zeta$ for all $x\in\Lambda$ and both~$e$, with probability at least $1-\nf p2$. If this and the previous event occur, let $|t|\leq\zeta$, and consider a component of $\{x\in A:ef(x)>t\}$ that meets both circles. It contains a point $x\in\Lambda$, which is joined to~$\partial B_2$ in the component. So $T_e(x)>t\geq-\zeta$, and hence $T_e(x)>5\zeta$. Then there is a path in~$A$ from $x$ to~$\partial B_2$ on which $ef>4\zeta\geq t$. It stays in the component, and its end point has the property in~\ref{i.typ.entrance}.

\emph{The entrance at many radii.} For given~$y$ the event that~\ref{i.typ.entrance} fails at the radius~$R$ is measurable with respect to the increments $\psi(x)-\psi(y)$, $R\leq|x-y|\leq9R$. By Lemma~\ref{l.product}\ref{i.product.annuli} there is a number~$q$, which depends only on the law of~$\psi$, such that the probability that~\ref{i.typ.entrance} fails for all radii of a given set of $j$~radii is at most~$p^{\nf jq}$. There are at most~$2^n$ sets of radii. So \ref{i.typ.entrance} fails for at least~$\nf n4$ radii with a probability of at most $2^np^{n/(4q)}$. We choose $p$, and then~$\zeta$, such that this is at most $\frac14L^4$ for small~$L$.

\emph{Averages over the radii.} For the other properties we use Gaussian concentration. For $h\in\mathcal H$ we denote by~$h_l$ the part of~$h$ on the shell~$l$. Let $X_R\geq0$, $R\in\Theta_L$, be functions of the noises, let $\kappa>0$, and suppose that
\begin{equation}\label{e.XR}
\E[X_R]\leq A_1\,,\qquad|X_R(W+h)-X_R(W)|\leq A_1\sum_l\|h_l\|\min\Bigl(\frac lR,\frac Rl\Bigr)^\kappa
\end{equation}
for all $h\in\mathcal H$. We claim that, for all $t\geq8A_1$,
\begin{equation}\label{e.many.radii}
\P\Bigl[X_R>t\ \text{ for at least }\ \frac n4\ \text{ radii }\ R\in\Theta_L\Bigr]\leq2\exp\Bigl(-c_\kappa\,n\,\frac{t^2}{A_1^2}\Bigr)\,.
\end{equation}
Let $X=\sum_RX_R$. By~\eqref{e.XR}, $|X(W+h)-X(W)|\leq A_1\sum_l\|h_l\|s_l$ with $s_l=\sum_R\min(\frac lR,\frac Rl)^\kappa$. Since $s_l\leq C_\kappa$ and $\sum_ls_l\leq C_\kappa n$, the Cauchy--Schwarz inequality shows that the difference is at most $C_\kappa A_1n^{\nf12}\|h\|$. On the event in~\eqref{e.many.radii} we have $X>\nf{nt}4$, while $\E[X]\leq nA_1\leq\nf{nt}8$. So \eqref{e.many.radii} follows from Lemma~\ref{l.concentration}. If the ratio $\nf t{A_1}$ is a sufficiently large constant, then the right side of~\eqref{e.many.radii} is at most $\frac14L^4$ for small~$L$.

\emph{The H\"older norm.} Let $X_R$ be the smallest number~$M_0$ for which~\ref{i.typ.holder} holds. Its mean is bounded by Lemma~\ref{l.support}. Let $x,x'\in\overline B_2$ and $\theta=|x-x'|$. By Lemma~\ref{l.concentration}, applied in the disk of radius~$R\theta$ around the midpoint of $y+Rx$ and~$y+Rx'$, a shift by~$h_l$ changes $\theta^{-\nf\gamma2}|f(x)-f(x')|$ by at most
\begin{equation*}
C\,\|h_l\|\,\theta^{\nf\gamma2}\min\Bigl(\Bigl(\frac l{R\theta}\Bigr)^\gamma,\Bigl(\frac{R\theta}l\Bigr)^{1-\gamma}\Bigr)\leq C\,\|h_l\|\min\Bigl(\frac lR,\frac Rl\Bigr)^\kappa\,,\qquad\kappa=\min\bigl(\tfrac\gamma2,1-\gamma\bigr)\,.
\end{equation*}
To check the inequality, we use the second term of the minimum on the left if $l\geq R$. If $l<R$, the left side is increasing in~$\theta$ for $\theta\leq\nf lR$ and decreasing for $\theta\geq\nf lR$, and at $\theta=\nf lR$ it is equal to $C\|h_l\|(\nf lR)^{\nf\gamma2}$. So \eqref{e.XR} holds with a constant~$A_1$ that depends only on the law of~$\psi$. We choose $M_0=t$ large, and then~$\rho_0$ with $M_0(2\rho_0)^{\nf\gamma2}\leq\zeta$.

\emph{The part that is replaced.} Let $X_R=\sup_{\overline B_2}|Y_{y,R}|$. We claim that~\eqref{e.XR} holds with $A_1=C\lambda^{\nf\gamma2}$ and $\kappa=\nf\gamma2$. For the mean let $\Psi=\sum_{l\leq1}\psi_l$. By scaling, $Y_{y,R}$ has the law of the conditional expectation of the field $\lambda^\gamma\Psi(\nf\cdot\lambda)$ given a part of the noise. By Jensen's inequality, $\E[X_R]$ is at most $\lambda^\gamma\,\E[\sup_{B_{2/\lambda}}|\Psi|]$. We cover $B_{2/\lambda}$ by $C\lambda^{-2}$ unit disks. The field~$\Psi$ is stationary, and all moments of $\sup_{B_1}|\Psi|$ are finite: by~\eqref{e.tilde.convention}, $\Psi$ is the conditional expectation of~$\psi$ given the short shells, and we can use Lemma~\ref{l.tails} and Jensen's inequality again. So with $p=\nf4\gamma$,
\begin{equation*}
\E[X_R]\leq\lambda^\gamma\Bigl(C\lambda^{-2}\,\E\bigl[\sup_{B_1}|\Psi|^p\bigr]\Bigr)^{\nf1p}\leq C\,\lambda^{\gamma-\nf2p}=C\,\lambda^{\nf\gamma2}\,.
\end{equation*}
A shift by~$h_l$ has no effect on~$Y_{y,R}$ if $l>\lambda R$. If $l\leq\lambda R$, then by the Cauchy--Schwarz inequality for the integral that defines the shell it changes $Y_{y,R}$ by at most $C(\nf lR)^\gamma\|h_l\|\leq C\lambda^{\nf\gamma2}(\nf lR)^{\nf\gamma2}\|h_l\|$. This proves the claim. We take $t=\nf\zeta4$ and choose $\lambda$ so small that $A_1\leq\nf\zeta8$ and that the ratio $\nf t{A_1}$ is as large as required. This also gives the bound for the mean of $\sup_{\overline B_2}|Y_{y,R}|$ in the lemma.

\emph{The smooth part.} By~\eqref{e.Y}, on~$\overline B_1$ the function $f-Y$ is the sum of a constant and of the terms $R^{-\gamma}(\psi_l(y+R\,\cdot)-\psi_l(y))$ with $l>\lambda R$. Let $X_R$ be the supremum of $|\nabla(f-Y)|+|\nabla^2(f-Y)|$ on~$\overline B_1$. By scaling and~\eqref{e.long} its mean is at most~$C_\lambda$. A shift by~$h_l$ with $l>\lambda R$ changes $X_R$ by at most $C\|h_l\|(\nf lR)^\gamma(\nf Rl+(\nf Rl)^2)$, and this is bounded by $C_\lambda\|h_l\|\min(\nf lR,\nf Rl)^{1-\gamma}$. So \eqref{e.XR} holds with $A_1=C_\lambda$, and we choose $M_1=t$ large.
\end{proof}

From now on the constants of Lemma~\ref{l.typical} are fixed. They depend only on $\gamma$, $\phi$ and~$\mu$. We also fix a finite set $\mathcal Z\subset\partial B_2$ such that every point of~$\partial B_2$ is the end point of an arc of~$\partial B_2$ of length at most~$\rho_0$ which starts from a point of~$\mathcal Z$.

\subsection{The insertion in one disk}\label{s.one.disk}

We work in the coordinates of the disk, in which $R=1$. Let $e_1=(1,0)$ and $\iota=\nf1{27}$. For triadic~$r$ let $\mathcal P_r$ be the set of all $f\in C([-2,2]^2)$ with the property in Proposition~\ref{p.counts}\ref{i.lower}: there are at least $c_1r^{-D}$ mesh squares of side~$r$ which meet $[-\nf12,\nf12]^2$ and contain two points that are joined within $[-1,1]^2$ to $e_1$ and to~$-e_1$, by a path in $\{f>c_1r^\gamma\}$ and by a path in $\{f<-c_1r^\gamma\}$, respectively. Let $\mathsf Z$ be a standard normal variable that is independent of all noises. The proposition says that for the stream function~\eqref{e.psi} and all sufficiently small~$r$ we have $\psi-\mathsf Z\in\mathcal P_r$ with probability at least~$c_1$. For $\kappa\in(0,1)$ let $\mathcal P_r^\kappa$ be the set of all $f\in\mathcal P_r$ with $f>\kappa$ on $\{|x-e_1|\leq\kappa\}$ and $f<-\kappa$ on $\{|x+e_1|\leq\kappa\}$. In the next lemma we replace $\psi-\mathsf Z$ by the short shells and an arbitrary smooth function.

\begin{lemma}[The pattern]\label{l.pattern}
There is $\kappa>0$ such that for all triadic $\lambda_1\leq1$ and all $M_2<\infty$ there are $c>0$ and $r_0>0$ with
\begin{equation}\label{e.pattern}
\P\Bigl[\,\sum_{l\leq\lambda_1}\psi_l+g\in\mathcal P_r^\kappa\Bigr]\geq c
\end{equation}
for all triadic $r\leq r_0$ and all $g\in C^\infty([-3,3]^2)$ with $\|g\|_{C^2([-3,3]^2)}\leq M_2$.
\end{lemma}

\begin{proof}
In this proof let $\psi$ be the stream function~\eqref{e.psi}, and let $\Psi=\sum_{l\leq\lambda_1}\psi_l$.

\emph{The values at $\pm e_1$.} If $\psi-\mathsf Z\in\mathcal P_r$, then $\psi-\mathsf Z$ is positive at~$e_1$ and negative at~$-e_1$. Because of~$\mathsf Z$, the values at these points have densities of at most one. So $|(\psi-\mathsf Z)(\pm e_1)|>2\delta$ for both signs, except with a probability of at most~$8\delta$, and we fix $\delta>0$ with $8\delta\leq\nf{c_1}4$. Since $\psi$ is continuous, there is $\kappa\in(0,\delta)$ such that, except with a probability of at most~$\nf{c_1}4$, it varies by less than~$\delta$ on each of the disks $\{|x\mp e_1|\leq\kappa\}$. Hence $\P[\psi-\mathsf Z\in\mathcal P_r^\kappa]\geq\nf{c_1}2$ for all small~$r$, and $\kappa$ does not depend on~$r$.

\emph{One smooth function.} We have $\psi-\mathsf Z=\Psi+G-(\mathsf Z+\Psi(0))$, where $G=\sum_{l>\lambda_1}(\psi_l-\psi_l(0))$ is a smooth function that is independent of~$\Psi$. Choose $A\geq1$ such that $\|G\|_{C^2([-3,3]^2)}\leq A$ and $|\mathsf Z+\Psi(0)|\leq A$, except with a probability of at most~$\nf{c_1}4$. Given all noises, $\mathsf Z+\Psi(0)$ has a density of at most one. Hence
\begin{equation*}
\frac{c_1}4\leq\int_{-A}^A\P\Bigl[\Psi+G-s\in\mathcal P_r^\kappa\,,\ \|G\|_{C^2([-3,3]^2)}\leq A\Bigr]\,ds\,.
\end{equation*}
Since $G$ is independent of~$\Psi$, there are $s\in[-A,A]$ and a realization of~$G$ such that the smooth function $g_0=G-s$ satisfies $\|g_0\|_{C^2([-3,3]^2)}\leq2A$ and $\P[\Psi+g_0\in\mathcal P_r^\kappa]\geq\nf{c_1}{(8A)}$. The function~$g_0$ may depend on~$r$, but $A$ does not.

\emph{All smooth functions.} Let $g$ be as in the lemma, and let $\chi\in C_c^\infty((-3,3)^2)$ be equal to one on~$[-2,2]^2$. We apply Lemma~\ref{l.shift}\ref{i.shift.H} to $\chi(g_0-g)$, after a dilation by the factor~$\lambda_1$. So there is $h\in\mathcal H$ which vanishes on the shells $l>\lambda_1$, with $\|h\|\leq C$, such that the shift by~$h$ replaces $\Psi$ by $\Psi+\chi(g_0-g)$. Here $C$ depends on $\lambda_1$, $A$ and~$M_2$. If $\Psi+g_0\in\mathcal P_r^\kappa$, then after the shift $\Psi+g\in\mathcal P_r^\kappa$. By Lemma~\ref{l.relative}, in which we take for~$\mathcal E$ the whole space, the probability in~\eqref{e.pattern} is at least $e^{-C^2}(\nf{c_1}{(8A)})^2$.
\end{proof}

Now we show that a pattern can be placed into a disk and joined to two given points on its boundary. Let $Y'$ be an independent copy of the field~$Y_{y,R}$. Its law does not depend on $y$ and~$R$.

\begin{lemma}[Insertion]\label{l.one.disk}
There are $c_2,\kappa_2,r_1>0$ and $M_3<\infty$ with the following property. Let $q_+,q_-\in\mathcal Z$ be different points. Let $g\in C(\overline B_2)$ be smooth in a neighbourhood of~$\overline B_1$, with $|g|\leq2M_0+2$ on~$\overline B_2$, with $|\nabla g|+|\nabla^2g|\leq M_1$ on~$\overline B_1$, and with $\pm g>\frac34\zeta$ on $\overline B_2\cap B_{\rho_0}(q_\pm)$. For every triadic $r\leq r_1$, with probability at least~$c_2$, the function $\widehat g=g+Y'$ satisfies
\begin{enumerate}[label=(\roman*)]
\item\label{i.ins.bound} $|\widehat g|\leq M_3$ on~$\overline B_2$;
\item\label{i.ins.join} $\iota e_1$ is joined to~$q_+$ in $\overline B_2\cap\{\widehat g>\kappa_2\}$, and $-\iota e_1$ is joined to~$q_-$ in $\overline B_2\cap\{\widehat g<-\kappa_2\}$;
\item\label{i.ins.pattern} the function $x\mapsto\iota^{-\gamma}\,\widehat g(\iota x)$ on~$[-2,2]^2$ belongs to~$\mathcal P_r$.
\end{enumerate}
\end{lemma}

\begin{proof}
The plan is as follows. By Lemma~\ref{l.pattern} the short noise near the centre produces the pattern with a probability that is bounded from below. Then we add a function that is large and positive along a curve from $\iota e_1$ to~$q_+$, and large and negative along a curve from $-\iota e_1$ to~$q_-$. We realize it by a shift of the noise. Near the end points of the curves the signs are already correct.

\emph{The noise before the shift.} Let $\kappa$ be the constant of Lemma~\ref{l.pattern}. We consider three events for~$Y'$. The first one is that
\begin{equation}\label{e.inner.pattern}
x\mapsto\iota^{-\gamma}(g+Y')(\iota x)\quad\text{belongs to }\mathcal P_r^\kappa\,.
\end{equation}
By~\eqref{e.Y}, the function $\iota^{-\gamma}Y'(\iota\,\cdot)$ on~$[-2,2]^2$ has the law of $\sum_{l\leq27\lambda}\psi_l$. The function $\iota^{-\gamma}g(\iota\,\cdot)$ is bounded in $C^2([-3,3]^2)$ by a constant, because $[-3\iota,3\iota]^2\subset B_1$. So by Lemma~\ref{l.pattern} the first event has a probability of at least some $c_3>0$, for all small~$r$. It depends only on the noise at the points of~$B_{\nf12}$, since $A_0\lambda\leq\nf1{32}$. The second event is that $|Y'|\leq\nf\zeta4$ on $\{\nf32\leq|x|\leq2\}$. It depends only on the noise outside~$B_{\nf12}$, and so it is independent of the first event. By Lemma~\ref{l.typical} and Markov's inequality its probability is at least~$\nf12$. The third event is that $|Y'|\leq M_4$ on~$\overline B_2$. We choose $M_4$ such that it fails with a probability of at most~$\nf{c_3}4$. All three events occur with probability at least $\nf{c_3}2-\nf{c_3}4=\nf{c_3}4$.

\emph{The curves.} We choose disjoint simple curves $\sigma_+$ and~$\sigma_-$ in $\overline B_2$, from $\iota e_1$ to~$q_+$ and from $-\iota e_1$ to~$q_-$, which meet the square $[-\iota,\iota]^2$ only in their first points, and whose parts in $\{|x|\geq2-\nf{\rho_0}2\}$ are the radial segments that end in $q_+$ and~$q_-$. This is possible, because the region between the square and the circle is a closed annulus. The set
\begin{equation*}
\sigma_+\setminus\bigl(B_{\rho_0}(q_+)\cup B_{\iota\kappa}(\iota e_1)\bigr)
\end{equation*}
is compact, and it does not meet $\sigma_-$, the square $[-\iota,\iota]^2$ or $\{|x|\geq2-\nf{\rho_0}2\}$. So there is a function $\chi_+\in C_c^\infty(B_{2-\nf{\rho_0}2}\setminus[-\iota,\iota]^2)$ with $0\leq\chi_+\leq1$ which is equal to one on this set and to zero on~$\sigma_-$. We define $\chi_-$ in the same way. Since $\mathcal Z$ is finite, we need only finitely many functions $\chi_\pm$.

\emph{The shift.} Let $\eps_1=\frac18\min(\zeta,\iota^\gamma\kappa)$, and let $M_5=2M_0+M_4+4$. We apply Lemma~\ref{l.shift}\ref{i.shift.local} to the function $M_5(\chi_+-\chi_-)$. There are a small triadic $l\leq\lambda$ and $h\in\mathcal H$ which vanishes on all other shells and at all physical points outside~$B_{2-\nf{\rho_0}2}$, such that the shift by~$h$ replaces $Y'$ by $Y'+H'$ with
\begin{equation*}
|H'-M_5(\chi_+-\chi_-)|\leq\eps_1\,,\qquad H'=0\ \text{ on }[-\iota,\iota]^2\,,
\end{equation*}
and $\|h\|\leq C$. The noise at these shells and points contributes to~$Y'$, and so the shift by~$h$ is a shift of the noise of~$Y'$. The same $l$ and~$C$ can be used for all pairs $(q_+,q_-)$.

\emph{The field after the shift.} Suppose that the three events occur. We show that $\widehat g=g+Y'+H'$ satisfies~\ref{i.ins.bound}--\ref{i.ins.pattern}. The bound~\ref{i.ins.bound} holds with $M_3=2M_0+M_4+M_5+3$. The property~\ref{i.ins.pattern} follows from~\eqref{e.inner.pattern}, because $H'=0$ on~$[-\iota,\iota]^2$ and $\mathcal P_r$ depends only on the values in~$[-1,1]^2$. For~\ref{i.ins.join} we follow~$\sigma_+$. In $B_{\iota\kappa}(\iota e_1)$ we have $g+Y'>\iota^\gamma\kappa$ by~\eqref{e.inner.pattern}. In $B_{\rho_0}(q_+)$ we have $|x|\geq\nf32$ and $g+Y'>\frac34\zeta-\frac14\zeta=\frac12\zeta$. On all of~$\sigma_+$ we have $H'\geq-\eps_1$, because $\chi_-=0$ there. So $\widehat g\geq\frac12\min(\iota^\gamma\kappa,\frac12\zeta)$ on these two parts. On the rest of~$\sigma_+$ we have $\chi_+=1$ and $\chi_-=0$, and therefore $\widehat g\geq M_5-\eps_1-(2M_0+2)-M_4\geq1$. In the same way $\widehat g$ is negative on~$\sigma_-$, with the same bounds. This proves~\ref{i.ins.join} with $\kappa_2=\frac14\min(\iota^\gamma\kappa,\frac12\zeta)$.

By Lemma~\ref{l.relative}, again with the whole space for~$\mathcal E$, the properties~\ref{i.ins.bound}--\ref{i.ins.pattern} hold with a probability of at least $c_2=e^{-C^2}(\nf{c_3}4)^2$.
\end{proof}

\subsection{Counting the sites}\label{s.sites}

We return to the setting of Proposition~\ref{p.rare}, with fixed $B$, $p_+$, $p_-$, $V$ and~$\omega$. Let $L$, $\Theta_L$, $w$ and~$\tau$ be as in~\eqref{e.scales}, and let $L_1$ be the largest triadic number with $L_1\leq L^{\nf{13}{10}}$. We always assume that $a$ is so small that $a\leq L_1$, and that $20S\subset V^+$ for every mesh square~$S$ of side~$L$ that meets~$V$.

A \emph{site} is a triple $(S,y,R)$, where $S$ is a mesh square of side~$L$ that meets~$V$, $y\in S\cap L_1\Z^2$ and $R\in\Theta_L$. For given~$S$ there are at most $CL^{-\nf6{10}}\log\frac1L$ sites. So for small~$L$ there are at most
\begin{equation}\label{e.number.sites}
L^{-\nf7{10}}\ \text{ sites with a given }S\,,\ \text{ and at most }\ L^{-3}\ \text{ sites in total}\,.
\end{equation}
We say that a site is \emph{ready} at the height~$b$ if
\begin{enumerate}[label=(\roman*)]
\item\label{i.ready.stable} $S$ is stable at the height~$b$;
\item\label{i.ready.typical} $R$ is typical at~$y$, and $|\psi(y)-b|\leq\frac14\zeta R^\gamma$;
\item\label{i.ready.paths} there are $q_+,q_-\in\mathcal Z$ such that $\pm(\psi-b)>\zeta R^\gamma$ on $\overline B_{2R}(y)\cap B_{\rho_0R}(y+Rq_\pm)$, the point $y+Rq_+$ is joined to~$p_+$ in $\{\psi>b+w\}\cap B\setminus B_{2R}(y)$, and $y+Rq_-$ is joined to~$p_-$ in $\{\psi<b-w\}\cap B\setminus B_{2R}(y)$.
\end{enumerate}
Let $N(b)$ be the number of mesh squares of side~$a$ in~$V^+$ that are accessible at the height~$b$, and let
\begin{equation*}
m=c_1\,\Bigl(\frac{L^{\nf65}}{27a}\Bigr)^D\,.
\end{equation*}

\begin{lemma}[Few squares and many sites]\label{l.sites}
Let $c_4>0$ and $k\in\N$. There is $C<\infty$ such that, for all sufficiently small triadic~$a$ and all $b\in\R$, the following event has a probability of at most $C\,L^{\nf{3k}{10}}$. We have $N(b)<\nf m2$, and there are at least $\nf{c_4}L$ separated squares~$S$ for which there is a site $(S,y,R)$ that is ready at the height~$b$.
\end{lemma}

\begin{proof}
Let $i=(S_j,y_j,R_j)_{1\leq j\leq k}$ be a list of $k$ sites with separated squares~$S_j$. Let $\mathcal I_i$ be the event that $N(b)<\nf m2$ and all sites of~$i$ are ready. Let $\mathcal O_i$ be the event that each of the squares $2S_1,\ldots,2S_k$ contains at least $m$ mesh squares of side~$a$ that are accessible at the height~$b$, and that fewer than $\nf m2$ accessible mesh squares in~$V^+$ do not meet $20S_1\cup\cdots\cup20S_k$. The plan is to show that
\begin{equation}\label{e.in.out}
\P[\mathcal I_i]\leq c_2^{-k}\,\P[\mathcal O_i]\qquad\text{for every list }i\,,
\end{equation}
and that every stream belongs to few of the events~$\mathcal O_i$, while the streams in the lemma belong to many of the events~$\mathcal I_i$.

\emph{The new stream.} Fix the list~$i$. It does not depend on the stream. Let $W$ be the noise, and let $W'$ be an independent copy of it. Let $\Omega_j$ be the set of all $(l,u,x)\in3^\Z\times[\nf13,1]\times\R^2$ with $l\leq\lambda R_j$ whose physical point~$lux$ belongs to $B_{(2-\nf{\rho_0}4)R_j}(y_j)$. These sets are disjoint. We replace $W$ by~$W'$ on $\Omega_1\cup\cdots\cup\Omega_k$ and keep $W$ elsewhere. Since the sets~$\Omega_j$ are fixed, the new noise has the same law as~$W$. So the new stream~$\widehat\psi$ has the same law as~$\psi$, and
\begin{equation*}
\P[\mathcal O_i]=\P\bigl[\widehat\psi\text{ has the properties in }\mathcal O_i\bigr]\,.
\end{equation*}
We condition on~$W$, and we assume that $\mathcal I_i$ occurs for~$\psi$. For each~$j$ let $q_\pm=q_\pm^j$ be points as in~\ref{i.ready.paths}. They depend on~$W$, but not on~$W'$. The function
\begin{equation*}
g_j(x)=R_j^{-\gamma}\bigl(\psi(y_j+R_jx)-b\bigr)-Y_{y_j,R_j}(x)\,,\qquad|x|\leq2\,,
\end{equation*}
satisfies the hypotheses of Lemma~\ref{l.one.disk}. Indeed, $R_j^{-\gamma}|\psi(y_j)-b|\leq\nf\zeta4$, and we use the properties~\ref{i.typ.holder}, \ref{i.typ.Y} and~\ref{i.typ.smooth} of a typical radius and~\ref{i.ready.paths}. In $B_{2R_j}(y_j)$ the new stream is $\widehat\psi=b+R_j^\gamma\,\widehat g_j((\cdot-y_j)/R_j)$, where $\widehat g_j=g_j+Y'_j$ and $Y'_j$ is the field~$Y_{y_j,R_j}$ that belongs to~$W'$. Outside the disks $B_{2R_j}(y_j)$ we have $\widehat\psi=\psi$.

Let $r_j=\nf{27a}{R_j}$. This is a triadic number, and it tends to zero with~$a$, uniformly in $R_j\in\Theta_L$. The fields~$Y'_j$ are independent of each other and of~$W$. So by Lemma~\ref{l.one.disk}, given~$W$, with probability at least~$c_2^k$ all functions~$\widehat g_j$ have the properties~\ref{i.ins.bound}--\ref{i.ins.pattern} with $r=r_j$. We show that $\widehat\psi$ then has the properties in~$\mathcal O_i$. This proves~\eqref{e.in.out}.

\emph{The paths outside the disks.} On the disks we have $|\psi-b|\leq(2M_0+1)R_j^\gamma$ and $|\widehat\psi-b|\leq M_3R_j^\gamma$. For small~$a$ both bounds and~$w$ are less than~$\nf\tau4$ by~\eqref{e.scales.order}. So we can apply Lemma~\ref{l.outside} in the square~$S_1$, then in~$S_2$, and so on, and each time we change the stream in one more disk. The square~$S_j$ is stable also after the changes in the other squares, since the squares~$20S_j$ are disjoint. Fix~$j$. The point $y_j+R_jq_+$ is joined to~$p_+$ in $\{\psi>b+w\}\cap B\setminus B_{2R_j}(y_j)$. Both points lie outside the squares~$20S_{j'}$ with $j'\neq j$. We make the changes in these $k-1$ squares. By the lemma there is a new path in $\{\widehat\psi>b+w\}$, which is contained in the union of the old one and the squares~$20S_{j'}$, $j'\neq j$. In particular it does not enter the open disk~$B_{2R_j}(y_j)$, and so the change in this disk has no effect on it. Hence
\begin{equation}\label{e.new.paths}
y_j+R_jq_+\ \text{ is joined to }p_+\text{ in }B\cap\{\widehat\psi>b+w\}\,,
\end{equation}
and in the same way $y_j+R_jq_-$ is joined to~$p_-$ in $B\cap\{\widehat\psi<b-w\}$.

\emph{Many squares near the sites.} By~\ref{i.ins.join}, $y_j+\iota R_je_1$ is joined to $y_j+R_jq_+$ in $\{\widehat\psi>b+\kappa_2R_j^\gamma\}$, and $\kappa_2R_j^\gamma>w$ for small~$a$. By~\ref{i.ins.pattern}, there are at least $c_1r_j^{-D}\geq m$ mesh squares~$Q$ of side~$r_j$ in $[-1,1]^2$ which contain a point that is joined to~$e_1$ by a path on which $\iota^{-\gamma}\widehat g_j(\iota\,\cdot)>c_1r_j^\gamma$, and a point that is joined to~$-e_1$ in the corresponding way below zero. The map $x\mapsto y_j+\iota R_jx$ sends~$Q$ to a square of side $\iota R_jr_j=a$. This is a mesh square, because $y_j\in L_1\Z^2\subset a\Z^2$. On the image of the first path $\widehat\psi-b>R_j^\gamma\iota^\gamma c_1r_j^\gamma=c_1a^\gamma=w$. So by~\eqref{e.new.paths} the image of~$Q$ is accessible at the height~$b$ for the stream~$\widehat\psi$. It is contained in~$2S_j$. This is the first property in~$\mathcal O_i$.

\emph{Few squares elsewhere.} Let $Q\subset V^+$ be a mesh square of side~$a$ which does not meet $20S_1\cup\cdots\cup20S_k$ and is accessible for~$\widehat\psi$. The points $p_+$ and~$p_-$ do not belong to~$V^+$, and hence not to these squares. We undo the changes one after the other. By Lemma~\ref{l.outside}, with the roles of the two streams interchanged, the points of~$Q$ that are joined to $p_+$ and~$p_-$ remain joined to them. So $Q$ is accessible for~$\psi$. There are fewer than~$\nf m2$ such squares, because $N(b)<\nf m2$ on~$\mathcal I_i$. This is the second property in~$\mathcal O_i$.

\emph{How many lists fit to one stream?} Consider a stream for which some event~$\mathcal O_i$ occurs, and fix such a list~$i$. Let $(S',y',R')$ be a site of a list~$i'$ for which $\mathcal O_{i'}$ also occurs. Then $2S'$ contains at least~$m$ accessible squares, and by the second property in~$\mathcal O_i$ one of them meets one of the squares~$20S_j$. So $2S'$ meets~$20S_j$, and there are at most $23^2k$ possibilities for~$S'$. For each of them there are at most $L^{-\nf7{10}}$ sites, by~\eqref{e.number.sites}. We conclude that at most $(23^2k\,L^{-\nf7{10}})^k$ of the events~$\mathcal O_i$ occur. Taking the expectation and using~\eqref{e.in.out}, we get
\begin{equation*}
\sum_i\P[\mathcal I_i]\leq c_2^{-k}\sum_i\P[\mathcal O_i]\leq C\,L^{-\nf{7k}{10}}\,.
\end{equation*}

\emph{How many lists belong to one stream in the lemma?} On the event of the lemma we can form a list~$i$ for which $\mathcal I_i$ occurs from any $k$ different squares of the separated family, in any order. For small~$L$ there are at least $(\nf{c_4}{(2L)})^k$ such lists. So the probability of the event is at most
\begin{equation*}
\Bigl(\frac{2L}{c_4}\Bigr)^k\sum_i\P[\mathcal I_i]\leq C\,L^{k-\nf{7k}{10}}\,,
\end{equation*}
which is the claim.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.rare}]
We collect what holds almost surely for all sufficiently small~$a$. Let $c_4=\nf{d_0}{(4\cdot81^2)}$.
\begin{enumerate}[label=(\alph*)]
\item\label{i.as.stable} For all $b\in w\Z\cap[-2M,2M]$, at least half of the members of every connected family of at least $\nf{d_0}{(2L)}$ mesh squares of side~$L$ that meet~$V$ are stable at the height~$b$. This is Lemma~\ref{l.stable.squares}.
\item\label{i.as.typical} For every mesh square~$S$ of side~$L$ that meets~$V$ and every $y\in S\cap L_1\Z^2$ there is $R\in\Theta_L$ that is typical at~$y$. By Lemma~\ref{l.typical} and~\eqref{e.number.sites} this fails with a probability of at most $L^{-3}L^4=L$, and $L\leq a^{\nf\omega4}$ is summable over the triadic~$a$.
\item\label{i.as.sites} For all $b\in w\Z\cap[-2M,2M]$ the event of Lemma~\ref{l.sites} does not occur. There are at most $Cw^{-1}\leq CL^{-\nf{4\gamma}\omega}$ such heights. We choose $k$ with $\nf{3k}{10}\geq\nf{4\gamma}\omega+1$, and we apply the Borel--Cantelli lemma.
\end{enumerate}
We fix a stream with these properties, and a small~$a$.

\emph{The exceptional heights.} For every site $(S,y,R)$ let $T_+$ be the supremum of $\min_\sigma\psi$ over all paths~$\sigma$ in~$B$ from $p_+$ to $\overline B_R(y)$, and let $T_-$ be the infimum of $\max_\sigma\psi$ over all paths~$\sigma$ in~$B$ from $p_-$ to $\overline B_R(y)$. The exceptional heights are those within the distance~$4w$ of one of these numbers. By~\eqref{e.number.sites} they form a union of at most $2L^{-3}$ intervals of length~$8w$. This number is at most $54\,a^{-\nf{3\omega}4}\leq a^{-\omega}$.

\emph{A site in every stable square.} Let $h\in[-M,M]$ be a height that is not exceptional, and suppose that there is a set~$\Gamma$ as in the proposition. Let $b\in w\Z$ with $|b-h|\leq\nf w2$. Let $S$ be a mesh square of side~$L$ which meets~$\Gamma$ and is stable at the height~$b$. We show that there is a site $(S,y,R)$ that is ready at the height~$b$. Let $x\in\Gamma\cap S$, let $y$ be a point of $S\cap L_1\Z^2$ with $|x-y|\leq L_1$, and let $R\in\Theta_L$ be typical at~$y$. Let $\beta<\gamma$ with $\frac{13}{10}\beta>\frac65\gamma$. Since $\psi(x)=h$ and $\psi$ is H\"older continuous with exponent~$\beta$ on~$B$,
\begin{equation*}
|\psi(y)-b|\leq C(\psi)\,L^{\nf{13\beta}{10}}+\nf w2\leq\tfrac14\zeta L^{\nf{6\gamma}5}\leq\tfrac14\zeta R^\gamma\,,
\end{equation*}
if $a$ is small enough. This is~\ref{i.ready.typical}.

Now we use the access to~$x$. We have $|x-y|\leq L_1<\nf R2$, and so $\overline B_R(y)$ is a neighbourhood of~$x$. By hypothesis there is a path from $p_+$ to $\overline B_R(y)$ in $B\cap\{\psi>h\}$. Hence $T_+>h$. Since $h$ is not exceptional, $T_+>h+4w$, and there is a path~$\sigma$ from $p_+$ to $\overline B_R(y)$ in $B\cap\{\psi>b+w\}$.

We follow~$\sigma$ until it reaches the circle $|x'-y|=2R$ for the first time. Before that it has been on the circle $|x'-y|=4R$, because $p_+\notin V^+$; let $y'$ be the last point with this property. From $y'$ on the path crosses the annulus $\{2R\leq|x'-y|\leq4R\}$. In terms of the function $f=f_{y,R}$ in~\eqref{e.fyR} the crossing lies in $\{f>t\}$ with $t=R^{-\gamma}(b+w-\psi(y))$, and $|t|\leq\zeta$ for small~$a$. By property~\ref{i.typ.entrance} of a typical radius, $y'$ is joined within this annulus and within $\{\psi>b+w\}$ to a point $y+Rq$ with $|q|=2$ and $f(q)>4\zeta$.

We join~$q$ to a point $q_+\in\mathcal Z$ by an arc of~$\partial B_2$ of length at most~$\rho_0$. All points of this arc and of $\overline B_2\cap B_{\rho_0}(q_+)$ have distances of at most~$2\rho_0$ from~$q$. By~\ref{i.typ.holder} and the choice of~$\rho_0$, the function~$f$ is larger than~$3\zeta$ at these points, and so $\psi-b>3\zeta R^\gamma-\frac14\zeta R^\gamma>\zeta R^\gamma>w$ at the corresponding points. This gives the path from $p_+$ to $y+Rq_+$ in~\ref{i.ready.paths}. It does not enter the open disk~$B_{2R}(y)$. The argument for~$q_-$ is the same, with $-f$ in place of~$f$.

\emph{Conclusion.} The mesh squares of side~$L$ that meet~$\Gamma$ form a connected family, because $\Gamma$ is connected. Since $\diam\Gamma\geq d_0$, there are at least $\nf{d_0}{(2L)}$ of them. By~\ref{i.as.stable} at least $\nf{d_0}{(4L)}$ are stable at the height~$b$, and among these at least $\nf{c_4}L$ are separated. For each of them there is a site that is ready. By~\ref{i.as.sites} we have $N(b)\geq\nf m2$. Finally, $L\geq\frac13a^{\nf\omega4}$ and $D<2$, and therefore
\begin{equation*}
N(b)\geq\frac{c_1}2\Bigl(\frac{L^{\nf65}}{27a}\Bigr)^D\geq c\,a^{-D+\nf{3\omega D}{10}}\geq a^{-D+\omega}
\end{equation*}
if $a$ is small enough.
\end{proof}

\subsection{The conclusion for~\texorpdfstring{$U$}{U}}\label{s.insertion.end}

From here on $\psi$ is again the stream function~\eqref{e.psi}.

\begin{proof}[Proof of Proposition~\ref{p.insertion}]
We first reduce the problem to rectangles with rational corners. Then we fix one realization of~$\psi$, and we carry out the count~\eqref{e.strategy.count} with the squares of Proposition~\ref{p.rare}.

\emph{Rational rectangles.} Let $B$ and~$U$ be as in the proposition. Since $U$ is continuous and not constant, there is a horizontal or vertical segment in the interior of~$B$ at whose end points $U$ has different values. We thicken this segment and find a rectangle $B'\subset B$ with rational corners such that the maximum of~$U$ on one side of~$B'$ is less than its minimum on the opposite side. The distance~\eqref{e.dpsi} in~$B'$ is not smaller than the distance in~$B$. So the restriction of~$U$ to~$B'$ is a nonconstant function in~$H^s(B')$ that is carried by the contours in~$B'$.

\emph{One realization.} We assume that with positive probability there are $B$ and~$U$ as in the proposition. Almost surely, the conclusions of Proposition~\ref{p.rare} hold simultaneously for all rational rectangles~$B$, points $p_\pm\in\Q^2$ in~$B$, finite unions~$V$ of mesh squares, rational $d_0,\omega$ and $M\in\N$ that are allowed there, and the hypothesis of Lemma~\ref{l.carrying} on the components of $\{\psi\neq b\}$ holds for all rational rectangles. So there is a realization of~$\psi$ with all these properties for which there are such $B$ and~$U$. We fix this realization, and by the first step we may assume that $B$ has rational corners and that the maximum of~$U$ on one side of~$B$ is less than its minimum on the opposite side. If necessary, we interchange the coordinates and replace $U$ by~$-U$, so that the maximum of~$U$ on the lower side is less than its minimum on the upper side. Let $A,\eta>0$ be such that $|U(x)-U(y)|\leq A\,d_\psi(x,y)^\eta$ on~$B$. Let $p_+$, $p_-$, $\rho$, $\mathcal V$, $\Gamma_v$ and~$h(v)$ be as in Lemma~\ref{l.carrying}. In the rest of the proof, constants $C$ and~$c$ may depend on $\psi$, $B$ and~$U$, but not on~$a$.

\emph{Contours in the interior of~$B$.} Let $d$ be the width of~$B$, and let $B_{\mathrm{mid}}$ be the middle third of~$B$ in the horizontal direction. For $v\in\mathcal V$ let $\Gamma'_v$ be a connected component of $\Gamma_v\cap B_{\mathrm{mid}}$ that meets the vertical line in the middle of~$B$. Then $\Gamma'_v$ meets the left or the right side of~$B_{\mathrm{mid}}$. Otherwise there would be a subset of $\Gamma_v\cap B_{\mathrm{mid}}$ that contains~$\Gamma'_v$, does not meet these two sides, and is relatively open and closed in $\Gamma_v\cap B_{\mathrm{mid}}$. This subset would also be relatively open and closed in the connected set~$\Gamma_v$, which is not contained in~$B_{\mathrm{mid}}$. So $\diam\Gamma_v'\geq\nf d6$. By Lemma~\ref{l.carrying}\ref{i.carry.set} there is a finite union~$V$ of mesh squares, of a small side, which contains all sets~$\Gamma_v'$ and has a positive distance from $\partial B$ and from~$p_\pm$. We use Proposition~\ref{p.rare} with these data, with a rational $d_0\in(0,1)$ such that $d_0\leq\nf d6$, with an integer $M>\max_B|\psi|$, and with a rational $\omega\in(0,1)$ such that $\omega<\gamma\eta$. By Lemma~\ref{l.carrying}\ref{i.carry.access} it applies to every set~$\Gamma_v'$ with $v\in\mathcal V$ for which the height~$h(v)$ is not exceptional.

\emph{The bands.} Let $a$ be small and $w=c_1a^\gamma$. We divide $[-M,M)$ into bands~$I_j$, which are disjoint half-open intervals of length at most~$\nf w2$, and there are at most $Cw^{-1}$ of them. Let $\mathcal V_j=\{v\in\mathcal V:h(v)\in I_j\}$, and let $\mathcal J$ be the set of all~$j$ for which $\mathcal V_j$ contains a value~$v$ such that $h(v)$ is not exceptional. By Lemma~\ref{l.carrying}\ref{i.carry.monotone}, for each interval~$I$ the set of all $v\in\mathcal V$ with $h(v)\in I$ has a diameter of at most $A|I|^\eta$. So the outer measure of the set of all $v\in\mathcal V$ for which $h(v)$ is exceptional is at most
\begin{equation*}
a^{-\omega}\,A\,(8w)^\eta\leq C\,a^{\gamma\eta-\omega}\,,
\end{equation*}
and this tends to zero as $a\to0$. Let $m_j=\diam\mathcal V_j$, which is an upper bound for the outer measure of~$\mathcal V_j$. The sets $\mathcal V_j$ with $j\in\mathcal J$ cover all $v\in\mathcal V$ for which $h(v)$ is not exceptional. Since $\mathcal V$ has positive outer measure, subadditivity gives $\sum_{j\in\mathcal J}m_j\geq c$ for all small~$a$, and by the Cauchy--Schwarz inequality
\begin{equation}\label{e.sum.mj}
\sum_{j\in\mathcal J}m_j^2\geq c\,w\,.
\end{equation}

\emph{A curve around a square.} For $j\in\mathcal J$ let $b_j$ be the height that Proposition~\ref{p.rare} provides for a value $h(v)\in I_j$ that is not exceptional, and let $\mathcal Q_j$ be the set of mesh squares of side~$a$ in~$V^+$ that are accessible at the height~$b_j$. Then
\begin{equation}\label{e.many.Q}
|\mathcal Q_j|\geq a^{-D+\omega}\qquad\text{and}\qquad|h(v)-b_j|\leq w\quad\text{for all }v\in\mathcal V_j\,.
\end{equation}
Let $Q\subset V^+$ be a mesh square of side~$a$, and let $E_Q\subset B$ be a closed curve that surrounds~$Q$ but not the points $p_\pm$. We claim that
\begin{equation}\label{e.osc.EQ}
\Bigl(\osc_{E_Q}U\Bigr)^2\geq\sum_{j\in\mathcal J:\,Q\in\mathcal Q_j}m_j^2\,.
\end{equation}
Let $Q\in\mathcal Q_j$. There are paths in~$B$ that start in~$Q$ and end in $p_+$ and~$p_-$, the first one in $\{\psi>b_j+w\}$ and the second one in $\{\psi<b_j-w\}$. Both meet~$E_Q$, and so the union of~$E_Q$ and the two paths is connected. It contains $p_+$ and~$p_-$. Let $v\in\mathcal V_j$. The set~$\Gamma_v$ separates $p_+$ from~$p_-$, and so it meets this union. It does not meet the paths, because $|\psi-b_j|\leq w$ on~$\Gamma_v$. So it meets~$E_Q$, and $v$ is a value of~$U$ on~$E_Q$. Since $E_Q$ is connected, $U(E_Q)$ is an interval that contains the smallest interval containing~$\mathcal V_j$, whose length is~$m_j$. For different~$j$ these intervals have disjoint interiors, because $h$ is strictly monotone. We conclude that $\osc_{E_Q}U$ is at least the sum of~$m_j$ over all $j\in\mathcal J$ with $Q\in\mathcal Q_j$. This implies~\eqref{e.osc.EQ}.

\emph{The sum over the squares.} For $\theta\in[0,a)^2$ and a mesh square~$Q$ of side~$a$ let $E_Q=\partial(3Q+\theta)$. If $a$ is small and $Q\subset V^+$, then this is a curve as above. It consists of 12 segments of length~$a$ which are edges of the grid with the vertices $\theta+a\Z^2$. Each edge belongs to at most~$C$ of these curves. We claim that
\begin{equation}\label{e.slices}
\sum_{Q\subset V^+}\Bigl(\osc_{E_Q}U\Bigr)^2\leq C\,a^{2s-2}\,\|U\|_{H^s(B)}^2\qquad\text{for some }\theta\in[0,a)^2\,.
\end{equation}
Since $s>\nf12$, Lemma~\ref{l.lines}\ref{i.lines.osc} gives $\osc_EU\leq C\,a^{s-\nf12}\,[U]_{H^s(E)}$ for every edge $E\subset B$. The sum of $[U]_{H^s(E)}^2$ over the edges in a line is at most $[U]_{H^s(\sigma)}^2$, where $\sigma$ is the intersection of the line with~$B$. So the left side of~\eqref{e.slices} is at most $C\,a^{2s-1}$ times the sum of $[U]_{H^s(\sigma)}^2$ over all lines of the grid. By Lemma~\ref{l.lines}\ref{i.lines.slices}, which we use after an affine map from~$B$ to the unit square, the mean of this sum over~$\theta$ is at most $C\,a^{-1}\,\|U\|_{H^s(B)}^2$. This proves~\eqref{e.slices}.

\emph{Conclusion.} We sum~\eqref{e.osc.EQ} over~$Q$ and use \eqref{e.many.Q}, \eqref{e.sum.mj} and~\eqref{e.slices}:
\begin{equation*}
c\,a^{-D+\omega}\,a^\gamma\leq\sum_{j\in\mathcal J}|\mathcal Q_j|\,m_j^2\leq\sum_{Q\subset V^+}\Bigl(\osc_{E_Q}U\Bigr)^2\leq C\,a^{2s-2}\,\|U\|_{H^s(B)}^2\,.
\end{equation*}
This holds for all sufficiently small triadic~$a$. Therefore $D-\omega-\gamma\leq2-2s$. Since $\omega>0$ can be chosen arbitrarily small, we obtain $D-\gamma\leq2-2s$.
\end{proof}
\section{The borderline case}\label{s.equality}

In this section we prove Proposition~\ref{p.equality}. If $F=0$, then the expected cost of the barrier of Section~\ref{s.barrier} is at most a constant, however small $\nu$ is. This alone does not exclude that $c$ is bounded. But the barrier spends its cost only near contours of diameter at least~$\nf32$. We compare it with the solution~$u$ that has the same boundary values, and we show that, if $c$ is bounded, then only a small fraction of the energy of~$u$ lies near these contours. The comparison then forces the energy of~$u$ on the ring event to tend to zero in probability, and this contradicts the bound for~$c$.

The reason why this fraction is small was explained in Section~\ref{s.strategy.barrier}. The main step is to show that in most small squares a fixed part of the energy remains if we add a smooth function to the stream in a ring around the square, on average over the amplitude of this function. For this we use that the solution depends analytically on the amplitude, with bounds that do not depend on~$\nu$ (Lemma~\ref{l.equality.retained}).

\subsection{A solution with the boundary values of the barrier}\label{s.equality.reduction}

Let $\Lambda$ be the interior of~$3Q_0$ without the closed square~$Q_0$. For $\psi\in C(\overline\Lambda)$ and $\nu>0$ let $u=u[\psi]\in H^1(\Lambda)$ be the function with the boundary values $u=1$ on~$\partial Q_0$ and $u=0$ on~$\partial(3Q_0)$ and with
\begin{equation}\label{e.u.ring}
\int_\Lambda\bigl(\nu\nabla u-\psi J\nabla u\bigr)\cdot\nabla\varphi=0\qquad\text{for all }\varphi\in H^1_0(\Lambda)\,.
\end{equation}
Since $J\nabla\varphi\cdot\nabla\varphi=0$, it exists and is unique by the Lax--Milgram lemma. It is a solution for the stream~$-\psi$, and this choice of the sign is convenient in~\eqref{e.kappa.identity} below. For measurable sets~$E$ and functions~$w$ with a square integrable gradient on~$E$ we write
\begin{equation*}
\|w\|_E=\Bigl(\nu\int_E|\nabla w|^2\Bigr)^{\nf12}\,,\qquad\kappa[\psi]=\|u[\psi]\|_\Lambda^2\,,\qquad\mathfrak m[\psi](E)=\frac{\|u[\psi]\|_{E\cap\Lambda}^2}{\kappa[\psi]}\,.
\end{equation*}
The unit square $S=(\nf12,\nf32)\times(-\nf12,\nf12)$ is contained in~$\Lambda$. Since $u=1$ on its left side and $u=0$ on its right side, $\int_S\partial_1u=-1$. In particular $\kappa[\psi]>0$, and $\mathfrak m[\psi]$ is a probability measure on~$\Lambda$, the \emph{normalized energy measure}. If a constant is added to~$\psi$, then $u$, $\kappa$ and~$\mathfrak m$ do not change.

Let $W=\{0.74\leq|x|\leq1.26\}$, which is a compact subset of~$\Lambda$. We call $x\in W$ \emph{separated at depth~$j\geq5$} if, with $l=3^{-j}$, the sets $\psi(\partial B_{2l}(x))$ and $\psi(\partial B_{4l}(x))$ are disjoint. The disk $\overline B_{4l}(x)$ is contained in~$\Lambda$. For $n\geq5$ let $T_n=T_n[\psi]$ be the set of all $x\in W$ that are not separated at any depth~$j$ with $5\leq j<n$. These sets decrease in~$n$, and $T_5=W$.

\begin{proposition}[Little energy near long contours]\label{p.little.energy}
Suppose that $\sup_{0<\nu\leq1}c(\nu)<\infty$. Then
\begin{equation*}
\lim_{n\to\infty}\,\sup_{\nu>0}\,\E\bigl[\mathfrak m[\psi](T_n)\bigr]=0\,.
\end{equation*}
\end{proposition}

The exponent~$F$ plays no role in this proposition. We first deduce Proposition~\ref{p.equality} from it.

\begin{proof}[Proof of Proposition~\ref{p.equality}]
Let $F=0$, and suppose that $c$ is bounded on~$(0,1]$. Let $n\geq6$, $r=3^{-n}$ and $\nu=r^\gamma$. On the ring event~$\cR$ let $V$ and~$q$ be the functions of Proposition~\ref{p.barrier}\ref{i.barrier.cost}. We write $u=u[\psi]$, $\kappa=\kappa[\psi]$ and $\mathfrak m=\mathfrak m[\psi]$.

\emph{The cost lies in~$T_n$.} We claim that on~$\cR$
\begin{equation}\label{e.cost.in.T}
\{\nabla V\neq0\}\cup\{q\neq0\}\subset T_n\,.
\end{equation}
Let $x$ be a point of the left side. By the proposition the disk~$B_r(x)$ meets a connected set $\Gamma\subset\{\nf34\leq|y|\leq\nf54\}$ of diameter at least~$\nf32$ on which $\psi$ is constant. Since $r<\nf1{100}$, we have $x\in W$. Let $5\leq j<n$ and $l=3^{-j}$. Then $\Gamma$ contains a point of~$B_{2l}(x)$, because $r<2l$, and a point outside~$B_{4l}(x)$, because $\nf32>8l$. Since $\Gamma$ is connected, it meets both circles $\partial B_{2l}(x)$ and $\partial B_{4l}(x)$. So $x$ is not separated at depth~$j$. This proves~\eqref{e.cost.in.T}.

\emph{The identity.} The function~$V$ has the same boundary values as~$u$, and $\nabla\cdot q=0$ in~$\R^2$ and $q\cdot\nabla V=0$ by~\eqref{e.barrier.flux}. We use $\varphi=u-V$ in~\eqref{e.u.ring}. Since $J\nabla u\cdot\nabla u=0$ and $-J\nabla u\cdot\nabla V=\nabla u\cdot J\nabla V$, and since $\int_\Lambda q\cdot\nabla u=\int_\Lambda q\cdot\nabla V=0$,
\begin{equation}\label{e.kappa.identity}
\kappa=\int_\Lambda\bigl(\nu\nabla u-\psi J\nabla u\bigr)\cdot\nabla V=\int_\Lambda\nabla u\cdot\bigl(\nu\nabla V+\psi J\nabla V-q\bigr)\,.
\end{equation}
The vector $\nabla V$ is orthogonal to $J\nabla V$ and to~$q$, and so $|\nu\nabla V+\psi J\nabla V-q|^2=\nu\,\cE_\nu(V,q)$. By~\eqref{e.cost.in.T} the integrand is zero outside~$T_n$, and the Cauchy--Schwarz inequality gives
\begin{equation*}
\kappa\leq\|u\|_{T_n}\Bigl(\int_{\R^2}\cE_\nu(V,q)\Bigr)^{\nf12}=\kappa^{\nf12}\,\mathfrak m(T_n)^{\nf12}\Bigl(\int_{\R^2}\cE_\nu(V,q)\Bigr)^{\nf12}\qquad\text{on }\cR\,.
\end{equation*}
We divide by~$\kappa^{\nf12}$, take the expectation and use~\eqref{e.barrier.cost}, where now $r^F=1$:
\begin{equation}\label{e.root.kappa}
\E\bigl[\indc_\cR\,\kappa^{\nf12}\bigr]\leq\E\bigl[\mathfrak m(T_n)\bigr]^{\nf12}\,\E\Bigl[\indc_\cR\int_{\R^2}\cE_\nu(V,q)\Bigr]^{\nf12}\leq C\,\E\bigl[\mathfrak m(T_n)\bigr]^{\nf12}\,.
\end{equation}

\emph{The contradiction.} On the unit square~$S$ the function~$u$ is a solution for the stream~$-\psi$, which has the same matrix $\CC_\nu(S)$ as~$\psi$ by Lemma~\ref{l.unconstrained}. Since $\int_S\partial_1u=-1$, \eqref{e.response} gives $1\leq|\CC_\nu(S)|\,\|u\|_S^2\leq\tr\CC_\nu(S)\,\kappa$. Hence $\E[\kappa^{-1}]\leq2\,c(\nu)$. By H\"older's inequality with the exponents $\nf32$ and~$3$,
\begin{equation*}
\P[\cR]=\E\bigl[\indc_\cR\,\kappa^{\nf13}\kappa^{-\nf13}\bigr]\leq\E\bigl[\indc_\cR\,\kappa^{\nf12}\bigr]^{\nf23}\,\E\bigl[\kappa^{-1}\bigr]^{\nf13}\,.
\end{equation*}
With~\eqref{e.root.kappa} we conclude that $\P[\cR]^3\leq C\,c(\nu)\,\E[\mathfrak m(T_n)]$. The left side is positive and does not depend on~$n$, and $c(\nu)$ is bounded. By Proposition~\ref{p.little.energy} the right side tends to zero as $n\to\infty$. This is a contradiction.
\end{proof}

\subsection{Mean gradients on small squares}\label{s.equality.cells}

If the stream changes from $\psi$ to $\psi+tH$ with a smooth function~$H$, then the derivative $\dot u$ of the solution in~$t$ satisfies $\cL_\nu^*\dot u=\nabla\cdot(HJ\nabla u)$. The right side is a function in~$L^2$, but its norm is controlled only by $\nu^{-\nf12}$ times the square root of the dissipation. If we used Lemma~\ref{l.source}, then we would lose this power of~$\nu$. We work instead with a seminorm that uses only the means of the gradient on the triadic squares of a partition, since these are controlled by the coarse-grained inverse. We fix
\begin{equation*}
\sigma=\tfrac14(1+\gamma)\,,\qquad\text{so that}\qquad\tfrac12\gamma<\sigma<\tfrac12\,.
\end{equation*}
Let $B$ be a square of side~$s$. For $f\in L^2(B)$ and $i\geq0$ let $\Pi_if$ be the function that is equal to the mean $(f)_S$ on each of the $3^{2i}$ squares $S\in\mathcal D_i(B)$ of side~$3^{-i}s$. For $w\in H^1(B)$ let
\begin{equation}\label{e.cell.norm}
[w]_B=\sup_{i\geq0}\,3^{-i\sigma}\,\|\Pi_i\nabla w\|_{L^2(B)}\,.
\end{equation}
This is at most $\|\nabla w\|_{L^2(B)}$. The next lemma says that it controls $w$ itself, and that the source above is bounded in this norm. Here we use that $\sigma<\nf12$.

\begin{lemma}\label{l.cell.means}
Let $B$ be a square of side~$s$ and $w,v\in H^1(B)$.
\begin{enumerate}[label=(\roman*)]
\item\label{i.cell.poincare} $\|w-\Pi_iw\|_{L^2(B)}\leq C\,s\,3^{-i(1-\sigma)}\,[w]_B$ for all $i\geq0$.
\item\label{i.cell.skew} Let $H\in C^2(\overline B)$, and suppose that $H=0$ on~$\partial B$ or that $v\in H^1_0(B)$. Then
\begin{equation}\label{e.cell.skew}
\Bigl|\int_BH\,J\nabla w\cdot\nabla v\Bigr|\leq C\,\bigl(s\,\|\nabla H\|_{L^\infty(B)}+s^2\,\|\nabla^2H\|_{L^\infty(B)}\bigr)\,[w]_B\,[v]_B\,.
\end{equation}
\end{enumerate}
The constants depend only on~$\gamma$.
\end{lemma}

\begin{proof}
For $f,g\in L^2(B)$ we have $\Pi_if\to f$ in~$L^2(B)$, and $\Pi_i-\Pi_{i-1}$ is an orthogonal projection whose range consists of functions that are constant on the squares of~$\mathcal D_i(B)$. Hence
\begin{equation}\label{e.equality.telescope}
\int_Bfg=\int_B\Pi_0f\,\Pi_0g+\sum_{i\geq1}\int_B(\Pi_if-\Pi_{i-1}f)\,\Pi_ig\,.
\end{equation}

\ref{i.cell.poincare} We use~\eqref{e.multiscale.L2} for~$w$ on all squares $S\in\mathcal D_i(B)$, whose side is $3^{-i}s$, and add the squares of the two sides. By Minkowski's inequality for the sum over~$S$,
\begin{equation*}
\|w-\Pi_iw\|_{L^2(B)}\leq C\,3^{-i}s\sum_{k\geq0}3^{-k}\,\|\Pi_{i+k}\nabla w\|_{L^2(B)}\leq C\,3^{-i}s\sum_{k\geq0}3^{-k}\,3^{(i+k)\sigma}\,[w]_B\,,
\end{equation*}
and the series converges since $\sigma<1$.

\ref{i.cell.skew} Let $f=w-(w)_B$. We have $J\nabla w\cdot\nabla v=-\nabla f\cdot J\nabla v$, and $\int_B\nabla(Hf)\cdot J\nabla v=0$, because $J\nabla v$ is divergence free and $Hf$ or~$v$ belongs to~$H^1_0(B)$. Therefore
\begin{equation*}
\int_BH\,J\nabla w\cdot\nabla v=\int_Bf\,\nabla H\cdot J\nabla v\,.
\end{equation*}
No derivative acts on~$w$ any more. We apply~\eqref{e.equality.telescope} to the components of $f\,\nabla H$ and of $J\nabla v$. By~\ref{i.cell.poincare}, $\|f\|_{L^2(B)}\leq C\,s\,[w]_B$. The function $\Pi_{i-1}(f\,\nabla H)$ is the best approximation of $f\,\nabla H$ in~$L^2(B)$ by functions that are constant on the squares of~$\mathcal D_{i-1}(B)$. We compare it with the product of the means and obtain, for $i\geq1$,
\begin{align*}
\bigl\|(\Pi_i-\Pi_{i-1})(f\,\nabla H)\bigr\|_{L^2(B)}
&\leq\bigl\|f\,\nabla H-(\Pi_{i-1}f)(\Pi_{i-1}\nabla H)\bigr\|_{L^2(B)}\\
&\leq\|f-\Pi_{i-1}f\|_{L^2(B)}\,\|\nabla H\|_{L^\infty(B)}+C\,3^{-i}s\,\|f\|_{L^2(B)}\,\|\nabla^2H\|_{L^\infty(B)}\\
&\leq C\,3^{-i(1-\sigma)}\bigl(s\,\|\nabla H\|_{L^\infty(B)}+s^2\,\|\nabla^2H\|_{L^\infty(B)}\bigr)\,[w]_B\,.
\end{align*}
The other factor satisfies $\|\Pi_i\nabla v\|_{L^2(B)}\leq3^{i\sigma}\,[v]_B$. Since $1-\sigma>\sigma$, the sum over~$i$ converges. The term with~$\Pi_0$ is at most $\|f\|_{L^2(B)}\|\nabla H\|_{L^\infty(B)}\,[v]_B$. This proves~\eqref{e.cell.skew}.
\end{proof}

The next lemma bounds $[v]_B$ for solutions with a source. It contains the reason for the choice of the seminorm~\eqref{e.cell.norm}: we replace~$v$ on each small square by a solution of the homogeneous equation. This does not change the mean gradients, and the replacement satisfies~\eqref{e.response}.

\begin{lemma}\label{l.rough.source}
Let $B$ be a square, $\nu>0$, $\psi\in C(\overline B)$ and $a,b\geq0$. Suppose that $|\CC_\nu(S)|\leq a^2\,3^{2i\sigma}$ for all $S\in\mathcal D_i(B)$ and $i\geq0$, and let $v\in H^1(B)$ satisfy
\begin{equation}\label{e.rough.hypothesis}
\Bigl|\int_B\bigl(\nu\nabla v-\psi J\nabla v\bigr)\cdot\nabla\varphi\Bigr|\leq b\,[\varphi]_B\qquad\text{for all }\varphi\in H^1_0(B)\,.
\end{equation}
Then $[v]_B\leq a\,\|v\|_B+2a^2b$.
\end{lemma}

\begin{proof}
For $i\geq0$ let $h_i$ be the function which on every $S\in\mathcal D_i(B)$ is the solution of $\nabla\cdot((\nu I+\psi J)\nabla h_i)=0$ with $h_i=v$ on~$\partial S$. Note the opposite sign of~$\psi$. The function $\varphi_i=h_i-v$ belongs to $H^1_0(S)$ for each of these squares, and to~$H^1_0(B)$. The equation for~$h_i$, tested with~$\varphi_i$, gives
\begin{equation*}
\|h_i\|_B^2=\int_B\bigl(\nu\nabla h_i+\psi J\nabla h_i\bigr)\cdot\nabla v=\int_B\bigl(\nu\nabla v-\psi J\nabla v\bigr)\cdot\nabla h_i\,.
\end{equation*}
We subtract $\|v\|_B^2=\int_B(\nu\nabla v-\psi J\nabla v)\cdot\nabla v$ and use~\eqref{e.rough.hypothesis}:
\begin{equation}\label{e.replacement.energy}
\|h_i\|_B^2\leq\|v\|_B^2+b\,[\varphi_i]_B\,.
\end{equation}
Let $Z=\sup_i\|h_i\|_B$. It is finite, since the preceding identity gives $\|h_i\|_B\leq(1+\nu^{-1}\max_{\overline B}|\psi|)\,\|v\|_B$.

Let $k\geq i$. On every $S'\in\mathcal D_k(B)$ the function~$h_i$ is a solution, and by~\eqref{e.response} the square of its mean gradient, times~$|S'|$, is at most $a^2\,3^{2k\sigma}\,\nu\int_{S'}|\nabla h_i|^2$. We sum over~$S'$ and obtain $\|\Pi_k\nabla h_i\|_{L^2(B)}\leq a\,3^{k\sigma}Z$. The means of $\nabla v$ and $\nabla h_i$ agree on the squares of~$\mathcal D_i(B)$. With $k=i$ we get $\|\Pi_i\nabla v\|_{L^2(B)}\leq a\,3^{i\sigma}Z$ for every~$i$, that is,
\begin{equation*}
[v]_B\leq a\,Z\,.
\end{equation*}
Moreover, $\Pi_k\nabla\varphi_i=0$ for $k\leq i$, and $\|\Pi_k\nabla\varphi_i\|_{L^2(B)}\leq2a\,3^{k\sigma}Z$ for $k>i$. So $[\varphi_i]_B\leq2a\,Z$. We insert this into~\eqref{e.replacement.energy} and take the supremum over~$i$. The result $Z^2\leq\|v\|_B^2+2ab\,Z$ implies that $Z\leq\|v\|_B+2ab$.
\end{proof}

\subsection{Changing the stream in a ring}\label{s.equality.insertion}

\emph{Cells.} For $j\geq5$ let a \emph{cell of depth~$j$} be a mesh square of side $3^{-j-3}$ that meets~$W$. Let $Q$ be such a cell, let $z_Q$ be its centre, and let $l=3^{-j}$. If $x\in Q$, then $|x-z_Q|\leq\nf l{30}$. The distance of $W$ from $\partial\Lambda$ is larger than~$0.03$, and so $B_{5l}(z_Q)\subset\Lambda$.

\emph{The added function.} Fix a radial function $\chi\in C_c^\infty(\R^2)$ with $0\leq\chi\leq1$ such that $\chi(y)=1$ if $\bigl||y|-2\bigr|\leq\nf14$ and $\chi(y)=0$ unless $\nf32\leq|y|\leq\nf52$. For $K\geq1$ let
\begin{equation*}
H_Q(x)=K\,l^\gamma\,\chi\Bigl(\frac{x-z_Q}l\Bigr)\,.
\end{equation*}
We fix finitely many squares $B_1,\ldots,B_N$ of side~$\nf13$ which are contained in $\{1\leq|y|\leq3\}$ and whose interiors cover the support of~$\chi$. Let $B_{Q,k}=z_Q+lB_k$, and let $V_Q$ be the union of these squares (Figure~\ref{f.equality.ring}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.50]
\fill[orange!22,even odd rule] (0,0) circle (2.5) (0,0) circle (1.5);
\draw[thick] (0,0) circle (2);
\draw[thick] (0,0) circle (4);
\draw[densely dashed] (0,0) circle (6);
\fill[black!75] (-0.13,-0.13) rectangle (0.13,0.13);
\node at (0.52,0.02) {\small $Q$};
\foreach \a in {200,207.5,215}{\draw[thin] ({2*cos(\a)-0.1667},{2*sin(\a)-0.1667}) rectangle ({2*cos(\a)+0.1667},{2*sin(\a)+0.1667});}
\draw[->,thin] (-6.9,-1.9) node[left] {\small $B_{Q,k}$} -- (-2.15,-0.75);
\draw[very thick,blue!60!black] plot[smooth,tension=0.7] coordinates {(7.6,-3.6)(6.2,-2.2)(4.6,-1.7)(3.2,-1.5)(2.75,-0.5)(3.3,0.3)(2.9,1.3)(3.4,2.2)(4.4,2.9)(5.0,4.3)(6.6,4.6)(7.7,5.4)};
\node[blue!60!black] at (7.3,-2.35) {\small $\Gamma$};
\node at (0,2.88) {\small $\partial B_{2l}$};
\node at (0,4.45) {\small $\partial B_{4l}$};
\node at (0,6.5) {\small $\partial B_{6l}$};
\end{tikzpicture}
\caption{One depth, in a neighbourhood of a cell~$Q$. The function~$H_Q$ is supported in the shaded ring and is constant near the circle of radius~$2l$. If its amplitude is large compared with the oscillation of~$\psi$ in the large disk outside~$B_l$, then the ranges of $\psi+H_Q$ on the circles of radii $2l$ and~$4l$ are disjoint, and a contour~$\Gamma$ may enter the large disk but not meet the smaller circle. The squares~$B_{Q,k}$ cover the ring, and only there we need bounds for the coarse-grained inverse. The smallest circles that belong to the previous depths have the radius~$6l$ (dashed), and the change does not affect them.}\label{f.equality.ring}
\end{figure}

\emph{The local bounds.} For $M\geq1$ we consider the following condition on a stream~$\psi$, a cell~$Q$ and $\nu>0$:
\begin{equation}\label{e.equality.bounds}
|\CC_\nu(S)|\leq M^2\,l^{-\gamma}\,3^{2i\sigma}\qquad\text{for all }S\in\mathcal D_i(B_{Q,k})\,,\ i\geq0\,,\ k=1,\ldots,N\,.
\end{equation}
It concerns only the stream in~$V_Q$. The stream near the cell itself is arbitrary.

\begin{lemma}[Energy after a change]\label{l.equality.retained}
There is a constant $C_1$ such that the following holds for all $K,M\geq1$. Let $\delta$ be the largest number with $\nf1\delta\in\N$ and $\delta\leq(2C_1KM^2)^{-1}$. For every $\tau\in(0,1]$ there is $c_\tau>0$, which depends only on $K$, $M$ and~$\tau$, such that, if $Q$ is a cell, $\nu>0$, $\psi\in C(\overline\Lambda)$, and \eqref{e.equality.bounds} holds for each of the streams $\psi+tH_Q$ with $t\in\delta\Z\cap[-2,2]$, then
\begin{equation}\label{e.equality.retained}
\int_1^2\mathfrak m[\psi+tH_Q](E)\,dt\geq c_\tau\,\mathfrak m[\psi](E)\qquad\text{and}\qquad\int_1^2\mathfrak m[\psi-tH_Q](E)\,dt\geq c_\tau\,\mathfrak m[\psi](E)
\end{equation}
for every measurable set $E\subset\Lambda$ with $\mathfrak m[\psi](E)\geq\tau\,\mathfrak m[\psi](V_Q)$.
\end{lemma}

\begin{proof}
We write $u_t=u[\psi+tH_Q]$ and $B_k$ instead of~$B_{Q,k}$. In this proof $C$ depends only on $\gamma$ and on the fixed functions and squares, and not on $K$, $M$, $\nu$, $l$ or~$Q$. The plan is to expand $u_t$ in powers of~$t$ around each point $t_0\in\delta\Z\cap[-2,2]$. The radius of convergence is bounded from below in terms of $K$ and~$M$, although $\nu$ may be small. We then use that an analytic function that is equal to one at $t=0$, and is bounded in a fixed neighbourhood of~$[-2,2]$, is not small on the whole interval~$[1,2]$.

\emph{The expansion.} Fix $t_0\in\delta\Z\cap[-2,2]$, and let $\psi_0=\psi+t_0H_Q$. Let $w_0=u_{t_0}$, and for $m\geq1$ let $w_m\in H^1_0(\Lambda)$ be the solution of
\begin{equation}\label{e.wm}
\int_\Lambda\bigl(\nu\nabla w_m-\psi_0J\nabla w_m\bigr)\cdot\nabla\varphi=\int_\Lambda H_Q\,J\nabla w_{m-1}\cdot\nabla\varphi\qquad\text{for all }\varphi\in H^1_0(\Lambda)\,.
\end{equation}
Let $[w]_*=(\sum_k[w]_{B_k}^2)^{\nf12}$. We claim that
\begin{equation}\label{e.wm.bounds}
\|w_m\|_\Lambda\leq C\,K\,M\,l^{\nf\gamma2}\,[w_{m-1}]_*\,,\qquad [w_m]_*\leq C\,K\,M^2\,[w_{m-1}]_*\qquad(m\geq1)\,.
\end{equation}
With a partition of unity on the support of~$\chi$ we write $H_Q=\sum_kH_{Q,k}$ with $H_{Q,k}\in C_c^\infty$ supported in the interior of~$B_k$. The side of~$B_k$ is~$\nf l3$, and the norms $l\|\nabla H\|_\infty+l^2\|\nabla^2H\|_\infty$ of $H_Q$ and of all~$H_{Q,k}$ are at most~$C\,K\,l^\gamma$. By Lemma~\ref{l.cell.means}\ref{i.cell.skew} the right side of~\eqref{e.wm} is at most $C\,K\,l^\gamma [w_{m-1}]_*[\varphi]_*$. If $\varphi\in H^1_0(B_k)$, it is at most $C\,K\,l^\gamma[w_{m-1}]_{B_k}[\varphi]_{B_k}$, by the same lemma for~$H_Q$ and the single square~$B_k$. So $w_m$ satisfies the hypothesis of Lemma~\ref{l.rough.source} on~$B_k$ with $a=M\,l^{-\nf\gamma2}$ and $b=C\,K\,l^\gamma[w_{m-1}]_{B_k}$. We conclude that
\begin{equation}\label{e.Nwm}
[w_m]_*\leq C\,M\,l^{-\nf\gamma2}\,\|w_m\|_\Lambda+C\,K\,M^2\,[w_{m-1}]_*\,.
\end{equation}
On the other hand, \eqref{e.wm} with $\varphi=w_m$ gives $\|w_m\|_\Lambda^2\leq C\,K\,l^\gamma [w_{m-1}]_*[w_m]_*$. We insert~\eqref{e.Nwm} and write $a_m=M\,l^{\nf\gamma2}[w_{m-1}]_*$. The result is
\begin{equation*}
\|w_m\|_\Lambda^2\leq C\,K\,a_m\,\|w_m\|_\Lambda+C\,K^2\,a_m^2\,,
\end{equation*}
and so $\|w_m\|_\Lambda\leq C\,K\,a_m$. This is the first bound in~\eqref{e.wm.bounds}, and the second one follows from~\eqref{e.Nwm}.

\emph{The radius.} The function~$w_0$ satisfies~\eqref{e.rough.hypothesis} on~$B_k$ with $b=0$. By Lemma~\ref{l.rough.source}, $[w_0]_*\leq C\,M\,l^{-\nf\gamma2}\,\|u_{t_0}\|_{V_Q}$. We iterate~\eqref{e.wm.bounds}. The powers of~$l$ cancel, and there is a constant~$C_1$ such that
\begin{equation*}
\|w_m\|_\Lambda\leq(C_1KM^2)^m\,\|u_{t_0}\|_{V_Q}\qquad(m\geq1)\,.
\end{equation*}
We choose this~$C_1$ in the definition of~$\delta$. For complex~$\zeta$ with $|\zeta|\leq\delta$ the series $\sum_{m\geq0}\zeta^mw_m$ converges in~$H^1(\Lambda)$, and $\sum_{m\geq1}|\zeta|^m\|w_m\|_\Lambda\leq\|u_{t_0}\|_{V_Q}$. If $\zeta$ is real, we multiply~\eqref{e.wm} by~$\zeta^m$ and sum over $m\geq1$. We see that the sum of the series satisfies~\eqref{e.u.ring} with the stream $\psi_0+\zeta H_Q$. It has the boundary values of~$u$, and by uniqueness it is~$u_{t_0+\zeta}$.

\emph{Continuation along the interval.} Let $\Omega$ be the union of the open disks of radius~$\delta$ around the points of $\delta\Z\cap[-2,2]$. It is connected and contains~$[-2,2]$. If two of the disks intersect, then the intersection is convex and contains a real interval, on which both series are equal to~$u_t$. So the series define a holomorphic function $\zeta\mapsto u_\zeta$ on~$\Omega$ with values in the complex space~$H^1(\Lambda)$. We have seen that
\begin{equation*}
\|u_\zeta-u_{t_0}\|_\Lambda\leq\|u_{t_0}\|_{V_Q}\qquad\text{for }|\zeta-t_0|\leq\delta\,.
\end{equation*}
In particular $\|u_{t_0\pm\delta}\|_{V_Q}\leq2\,\|u_{t_0}\|_{V_Q}$. We start at $t_0=0$ and go to the other points one by one, in at most $\nf2\delta$ steps in each direction. With $C_\delta=2^{1+\nf2\delta}$ this gives
\begin{equation}\label{e.all.zeta}
\|u_\zeta-u_0\|_\Lambda\leq C_\delta\,\|u_0\|_{V_Q}\qquad(\zeta\in\Omega)\,.
\end{equation}

\emph{The energy in~$E$.} We may assume that $\|u_0\|_E>0$. Since $\|u_0\|_{V_Q}\leq\tau^{-\nf12}\|u_0\|_E$, the holomorphic function
\begin{equation*}
f(\zeta)=\|u_0\|_E^{-2}\ \nu\int_E\nabla u_\zeta\cdot\nabla u_0\qquad(\zeta\in\Omega)
\end{equation*}
satisfies $f(0)=1$ and $|f|\leq1+C_\delta\tau^{-\nf12}$, by~\eqref{e.all.zeta} and the Cauchy--Schwarz inequality. We claim that $\int_1^2|f(t)|^2\,dt\geq c$ where $c>0$ depends only on~$\Omega$ and on this bound, that is, on $K$, $M$ and~$\tau$. Otherwise there is a sequence of such functions for which this integral tends to zero. By Montel's theorem a subsequence converges locally uniformly in~$\Omega$ to a holomorphic function. This function vanishes on~$[1,2]$, hence in~$\Omega$, and it equals one at the origin, which is impossible. The same holds for the interval~$[-2,-1]$. For real~$t$ we have $|f(t)|\leq\|u_t\|_E/\|u_0\|_E$, and therefore
\begin{equation*}
\int_1^2\|u_{\pm t}\|_E^2\,dt\geq c\,\|u_0\|_E^2\,.
\end{equation*}
Finally, $\|u_t\|_\Lambda\leq(1+C_\delta)\,\|u_0\|_\Lambda$ for $|t|\leq2$ by~\eqref{e.all.zeta}. We divide by the total energies and obtain~\eqref{e.equality.retained}.
\end{proof}

\subsection{Most rings have bounded constants}\label{s.equality.good}

We return to the random stream. We first compare the laws of $\psi$ and $\psi+tH_Q$. Let $Y$ be a standard normal variable. By scaling, $\|H_Q\|_{\dot H^{1+\gamma}}=K\,\|\chi\|_{\dot H^{1+\gamma}}$. By Lemma~\ref{l.shift}\ref{i.shift.split}, used for the single function $H_Q/\|H_Q\|_{\dot H^{1+\gamma}}$, there are $\theta>0$, which depends only on~$K$, and a continuous Gaussian field~$\psi'$ that is independent of~$Y$ such that
\begin{equation}\label{e.split.Y}
\psi\quad\text{has the law of}\quad\psi'+\theta\,Y\,\bigl(H_Q-H_Q(0)\bigr)\,.
\end{equation}

\begin{lemma}[Change of the law]\label{l.equality.law}
Let $\Phi\geq0$ be a measurable function on~$C(\R^2)$ that does not change if a constant is added to its argument. There is $C_K<\infty$, which depends only on~$K$, such that for all cells~$Q$
\begin{align}
\E\bigl[\Phi(\psi+tH_Q)\bigr]&\leq C_K\,\E\bigl[\Phi(\psi)^2\bigr]^{\nf12}&&(|t|\leq2)\,,\label{e.equality.law.two}\\
\E\bigl[\indc_{\{\pm Y\leq0\}}\,\Phi\bigl(\psi'+(\theta\,Y\pm t)H_Q\bigr)\bigr]&\leq C_K\,\E\bigl[\Phi(\psi)\bigr]&&(0\leq t\leq2)\,.\label{e.equality.law.one}
\end{align}
\end{lemma}

\begin{proof}
We write $\Phi(\psi+tH_Q)$ as a function of $\psi'$ and $Y+\nf t\theta$. The density of $Y+\nf t\theta$ with respect to the law of~$Y$ has the second moment $e^{\nf{t^2}{\theta^2}}\leq e^{\nf4{\theta^2}}$. The Cauchy--Schwarz inequality gives~\eqref{e.equality.law.two}. For~\eqref{e.equality.law.one} let $y'=y\pm\nf t\theta$. If $\pm y\leq0$, then
\begin{equation*}
\frac{y'^2-y^2}2=\pm\frac{y\,t}\theta+\frac{t^2}{2\theta^2}\leq\frac2{\theta^2}\,,
\end{equation*}
and so $e^{-\nf{y^2}2}\leq e^{\nf2{\theta^2}}\,e^{-\nf{y'^2}2}$. We integrate over~$y$ and over the law of~$\psi'$.
\end{proof}

In~\eqref{e.equality.law.one} the sign of the change is opposite to the sign of the variable~$Y$. For this reason the density is bounded, and we lose only a factor. This is needed below, since the quantities to which we apply it may be small.

Let $K,M\geq1$, and let $\delta=\delta(K,M)$ be as in Lemma~\ref{l.equality.retained}. We call a cell~$Q$ of depth~$j$ \emph{good} if, with $l=3^{-j}$,
\begin{equation}\label{e.good.osc}
\osc_{\{l\leq|x-z_Q|\leq5l\}}\psi<K\,l^\gamma\,,
\end{equation}
and if \eqref{e.equality.bounds} holds for each of the streams $\psi+tH_Q$ with $t\in\delta\Z\cap[-2,2]$. This event depends only on the increments of~$\psi$ in the ring $\{l\leq|x-z_Q|\leq5l\}$.

\begin{lemma}[Good cells]\label{l.good.cells}
Suppose that $\sup_{0<\nu\leq1}c(\nu)<\infty$. There are $K$, $M$ and~$C$ such that for all $\nu>0$ and $n\geq6$ the following holds with probability at least $1-C\,2^{-n}$. For every $x\in W$ there are at least $\nf{(n-5)}2$ depths $j\in\{5,\ldots,n-1\}$ such that $x$ belongs to a good cell of depth~$j$.
\end{lemma}

\begin{proof}
Let $M_0\geq1$ be an upper bound for $c$ on~$(0,1]$. By Lemma~\ref{l.CC}, $c(\nu)\leq\nu^{-1}\leq1$ for $\nu\geq1$, and so $c\leq M_0$ on~$(0,\infty)$.

\emph{One cell.} We show that for every $\eta>0$ there are $K$ and~$M$ such that every cell is good with probability at least $1-\eta$, for all $\nu>0$. By stationarity, scaling and Lemma~\ref{l.support} the mean of the left side of~\eqref{e.good.osc} is at most~$C\,l^\gamma$. We choose~$K$ so large that \eqref{e.good.osc} fails with probability at most~$\nf\eta2$. Now $K$ is fixed. For a stream~$\psi$ let $A[\psi]$ be the supremum of $l^\gamma\,3^{-2i\sigma}|\CC_\nu(S)|$ over all $S\in\mathcal D_i(B_{Q,k})$, $i\geq0$ and $k\leq N$. We claim that
\begin{equation}\label{e.equality.moments}
\E\bigl[A[\psi]^p\bigr]\leq C_p\qquad(0<p<\infty)\,,
\end{equation}
uniformly in $Q$ and $\nu>0$. Let $B$ be one of the squares~$B_{Q,k}$, with side $s=\nf l3$ and centre~$x_B$. The field $s^{-\gamma}(\psi(x_B+s\,\cdot)-\psi(x_B))$ has the law of~$\psi$, and its matrix with the molecular diffusivity $\nu s^{-\gamma}$ on a square~$S'$ is $s^\gamma\,\CC_\nu(x_B+sS')$. So Lemma~\ref{l.one.constant} with $\eps=2\sigma-\gamma>0$ gives $|\CC_\nu(S)|\leq A'\,s^{-\gamma}\,3^{2i\sigma}M_0$ for all $S\in\mathcal D_i(B)$ and $i\geq0$, with a random variable~$A'$ whose moments are bounded uniformly. This proves~\eqref{e.equality.moments}. By~\eqref{e.equality.law.two} the same is true for the streams $\psi+tH_Q$, $|t|\leq2$, with constants that depend also on~$K$. The condition~\eqref{e.equality.bounds} for $\psi+tH_Q$ is $A[\psi+tH_Q]\leq M^2$. The number of points $t\in\delta\Z\cap[-2,2]$ is at most~$\nf5\delta\leq C_KM^2$. By Markov's inequality for the second moments, the condition fails for one of these points with probability at most $C_KM^2\cdot C_KM^{-4}$. This is less than~$\nf\eta2$ if $M$ is large.

\emph{All cells around one point.} Let $Q'$ be a cell of depth~$n-1$ with centre~$y$. For $5\leq j\leq n-1$ let $Q_j$ be the cell of depth~$j$ that contains~$Q'$, and let $l=3^{-j}$. Since $|y-z_{Q_j}|\leq\nf l{30}$, the ring in~\eqref{e.good.osc} for~$Q_j$ is contained in $\{\nf l3\leq|x-y|\leq9l\}$. So the event that $Q_j$ is not good is measurable with respect to $\mathcal G_y(\{3^{-j-1}\leq|x-y|\leq3^{-j+2}\})$. Let $p=q(3)$ be the exponent of Lemma~\ref{l.product}\ref{i.product.annuli} for $a=3$. For every set of $k$ depths the probability that all these $Q_j$ are not good is at most~$\eta^{\nf kp}$. If more than half of the $n-5$ cells~$Q_j$ are not good, then there is such a set whose number~$k$ of elements is the smallest integer with $k\geq\nf{(n-5)}2$. There are at most $2^{n-5}$ sets of depths. Hence this happens with probability at most $2^{n-5}\,\eta^{\nf{(n-5)}{(2p)}}$.

\emph{All points.} There are at most $C\,9^n$ cells~$Q'$ of depth $n-1$. We choose $\eta$ so small that $2\,\eta^{\nf1{(2p)}}\leq\nf1{18}$, and then $K$ and~$M$ as above. The probability that for some~$Q'$ more than half of the cells~$Q_j$ are not good is at most $C\,9^n\,18^{-(n-5)}\leq C\,2^{-n}$. Outside this event let $x\in W$, and let $Q'$ be a cell of depth $n-1$ that contains~$x$. Then $x\in Q_j$ for all~$j$.
\end{proof}

\subsection{The loss at each depth}\label{s.equality.loss}

\begin{proof}[Proof of Proposition~\ref{p.little.energy}]
Let $K$ and~$M$ be as in Lemma~\ref{l.good.cells}. They are fixed from now on. Let $\tau\in(0,1]$ and $\nu>0$, and write $\mathfrak m=\mathfrak m[\psi]$ and $T_j=T_j[\psi]$. We denote by $C_\tau$ constants that may depend on $K$, $M$ and~$\tau$, while $C_0$ is an absolute constant. The main step is the bound
\begin{equation}\label{e.equality.depth}
\sum_Q\E\bigl[\indc_{\{Q\text{ good}\}}\,\mathfrak m(Q\cap T_j)\bigr]\leq C_0\,\tau+C_\tau\,\E\bigl[\mathfrak m(T_j\setminus T_{j+1})\bigr]\qquad(j\geq5)\,,
\end{equation}
where the sum is over all cells of depth~$j$. In words: the expected energy that lies in good cells and is not separated at the previous depths is bounded by a multiple of the expected energy that becomes separated at depth~$j$, up to a small error.

\emph{Cells with little energy.} The set $V_Q$ is contained in~$\overline B_{3l}(z_Q)$. A point belongs to at most~$C_0$ of these disks, since the cells of depth~$j$ have side~$\nf l{27}$. Since $\mathfrak m(\Lambda)=1$, we have $\sum_Q\mathfrak m(V_Q)\leq C_0$. So the cells with $\mathfrak m(Q\cap T_j)<\tau\,\mathfrak m(V_Q)$ contribute at most $C_0\,\tau$ to the left side of~\eqref{e.equality.depth}.

\emph{The effect of the change.} Fix a cell~$Q$ of depth~$j$, and let $1\leq t\leq2$ and $x\in Q\cap W$. We compare $\psi$ with the streams $\psi\pm tH_Q$. The support of~$H_Q$ is contained in $\overline B_{\nf{5l}2}(z_Q)\subset B_{3l}(x)$. At a depth~$i$ with $5\leq i<j$ the circles in the definition of a separated point have at least the radius $2\cdot3^{-i}\geq6l$. So $x$ is separated at depth~$i$ either for all these streams or for none of them, and therefore
\begin{equation}\label{e.equality.unchanged}
Q\cap T_j[\psi\pm tH_Q]=Q\cap T_j[\psi]\,.
\end{equation}
Now let $Q$ be good. Since $|x-z_Q|\leq\nf l{30}$, the function $H_Q$ is equal to~$Kl^\gamma$ on~$\partial B_{2l}(x)$ and to zero on~$\partial B_{4l}(x)$. Both circles lie in the ring of~\eqref{e.good.osc}, and so two values of~$\psi$ on them differ by less than~$Kl^\gamma$. Therefore every value of $\psi+tH_Q$ on the first circle is larger than every value on the second circle, and every value of $\psi-tH_Q$ on the first circle is smaller. Hence $x$ is separated at depth~$j$ for the stream $\psi\pm tH_Q$. With~\eqref{e.equality.unchanged} we obtain
\begin{equation}\label{e.now.separated}
Q\cap(T_j\setminus T_{j+1})[\psi\pm tH_Q]=Q\cap T_j[\psi]\qquad(1\leq t\leq2)\,.
\end{equation}

\emph{One cell.} Let $\Phi(\psi)=\mathfrak m[\psi](Q\cap(T_j\setminus T_{j+1})[\psi])$, and let
\begin{equation*}
f(\psi)=\mathfrak m[\psi](Q\cap T_j[\psi])
\end{equation*}
if $Q$ is good and $\mathfrak m[\psi](Q\cap T_j[\psi])\geq\tau\,\mathfrak m[\psi](V_Q)$, and $f(\psi)=0$ otherwise. By Lemma~\ref{l.equality.retained} with $E=Q\cap T_j[\psi]$ and by~\eqref{e.now.separated},
\begin{equation*}
f(\psi)\leq C_\tau\int_1^2\Phi(\psi+tH_Q)\,dt\qquad\text{and}\qquad f(\psi)\leq C_\tau\int_1^2\Phi(\psi-tH_Q)\,dt\,.
\end{equation*}
We represent~$\psi$ by~\eqref{e.split.Y}. We use the first bound if $Y\leq0$ and the second one if $Y>0$. Neither $f$ nor $\Phi$ changes if a constant is added to the stream. By~\eqref{e.equality.law.one},
\begin{equation*}
\E\bigl[f(\psi)\bigr]\leq C_\tau\sum_{\pm}\int_1^2\E\bigl[\indc_{\{\pm Y\leq0\}}\,\Phi\bigl(\psi'+(\theta\,Y\pm t)H_Q\bigr)\bigr]\,dt\leq C_\tau\,\E\bigl[\Phi(\psi)\bigr]\,.
\end{equation*}
We sum over the cells of depth~$j$. They overlap only in null sets, and the sum of the right sides is at most $C_\tau\,\E[\mathfrak m(T_j\setminus T_{j+1})]$. This proves~\eqref{e.equality.depth}.

\emph{The sum over the depths.} Let $n\geq6$. The sets $T_j\setminus T_{j+1}$ are disjoint, and $\mathfrak m$ is a probability measure. So the sum of~\eqref{e.equality.depth} over $5\leq j<n$ is at most $C_0\,\tau\,(n-5)+C_\tau$. On the event of Lemma~\ref{l.good.cells} every point of~$T_n$ belongs to~$T_j$ and to a good cell of depth~$j$ for at least $\nf{(n-5)}2$ of these~$j$. On this event, therefore,
\begin{equation*}
\frac{n-5}2\,\mathfrak m(T_n)\leq\sum_{j=5}^{n-1}\sum_Q\indc_{\{Q\text{ good}\}}\,\mathfrak m(Q\cap T_j)\,.
\end{equation*}
Outside this event we use that $\mathfrak m(T_n)\leq1$. We take the expectation and divide:
\begin{equation*}
\E\bigl[\mathfrak m(T_n)\bigr]\leq2\,C_0\,\tau+\frac{2\,C_\tau}{n-5}+C\,2^{-n}\,.
\end{equation*}
The constants do not depend on~$\nu$. We let first $n\to\infty$ and then $\tau\to0$.
\end{proof}
\section{The density of the particle}\label{s.density}

In this section we construct the particle, we show that it does not leave a large square early, and we prove that it spreads at the rate $t^{\nf1{(2-\gamma)}}$ if $c$ is bounded. This is Proposition~\ref{p.motion}\ref{i.sharp}, and by Theorem~\ref{t.diffusivity} it gives Theorem~\ref{t.sharp}. The first subsection concerns a fixed stream, and most of its estimates depend on~$\nu$. The estimates of the later subsections are uniform in~$\nu$.

The plan is that of Section~\ref{s.strategy.particle}. For the exit from a square of side~$R$, in units in which the time is one, and if $c$ is bounded, the energy estimate for the Laplace transform of the exit time gains a factor of order~$\nf1R$ from one square to a slightly smaller one. After many steps the energy is smaller than any power of~$\nf1R$. A direct estimate of the density at a given time is difficult, since the flow is strong and we have no bound for the time derivative of the density. For this reason we first bound it at a random time, and we return to a given time with the help of the estimate for the exit.

\subsection{The diffusion for a fixed stream}\label{s.diffusion}

Let $\mathcal S_{M,\beta}$ be the set of all $\psi\in C(\R^2)$ with $|\psi(x)|\leq M(1+|x|)^\beta$ for all~$x$, and let $\mathcal S$ be the union of these sets over $M<\infty$ and $0\leq\beta<1$. By Lemma~\ref{l.tails} with $\eps<1-\gamma$, almost every stream belongs to~$\mathcal S$. In this subsection $\psi\in\mathcal S$ is not random, and $\nu>0$ is arbitrary. The spaces $C(\R^2)$ and~$\mathcal S_{M,\beta}$ carry the topology of locally uniform convergence. Note that $\cL_\nu$ does not change if we add a constant to~$\psi$.

\paragraph{The equation in a square.} Let $\Lambda$ be an open square. We consider the form
\begin{equation*}
a_\Lambda(u,v)=\int_\Lambda\nabla v\cdot(\nu I+\psi J)\nabla u\qquad(u,v\in H^1_0(\Lambda))\,.
\end{equation*}
It is bounded, because $\psi$ is bounded in~$\Lambda$, and $a_\Lambda(u,u)=\nu\int_\Lambda|\nabla u|^2$, because $J\nabla u\cdot\nabla u=0$. So it defines a semigroup of contractions $(\mathsf T^\Lambda_t)_{t\geq0}$ on~$L^2(\Lambda)$; see \cite[Theorem~VI.2.1 and Section~IX.1]{Kato}. For $f\in L^2(\Lambda)$ the function $u(t)=\mathsf T_t^\Lambda f$ belongs to $C([0,\infty);L^2(\Lambda))\cap L^2_{\mathrm{loc}}([0,\infty);H^1_0(\Lambda))$, solves $\partial_tu=\cL_\nu u$ with $u(0)=f$, and satisfies
\begin{equation}\label{e.energy.heat}
\|u(t)\|_{L^2(\Lambda)}^2+2\nu\int_0^t\|\nabla u(s)\|_{L^2(\Lambda)}^2\,ds=\|f\|_{L^2(\Lambda)}^2\,.
\end{equation}
If $0\leq f\leq1$, then $0\leq u\leq1$, which we see by testing with $\min(u,0)$ and $\max(u-1,0)$. Since $J^T=-J$, the adjoint of $\mathsf T_t^\Lambda$ is the semigroup of the stream~$-\psi$.

We use the interior H\"older estimate for parabolic equations with bounded measurable coefficients, which need not be symmetric~\cite{AS67}. If $|u|\leq1$, $\partial_tu=\cL_\nu u$ in $(t-\delta^2,t)\times B_\delta(x)$ and $|\psi|\leq m$ in $B_\delta(x)$, then
\begin{equation}\label{e.holder}
|u(s,y)-u(s',y')|\leq C\,\bigl(|y-y'|+|s-s'|^{\nf12}\bigr)^a\qquad\text{in }(t-\tfrac14\delta^2,t)\times B_{\nf\delta2}(x)\,,
\end{equation}
where $C$ and $a>0$ depend only on $\nu$, $m$ and~$\delta$. So $\mathsf T_t^\Lambda f(x)$ has a version which is continuous in $(t,x)\in(0,\infty)\times\Lambda$ if $f$ is bounded, and we always use this version.

The semigroup depends continuously on the stream. Let $\psi_n\to\psi$ uniformly on~$\Lambda$, and let $\mathsf T^{n,\Lambda}_t$ be the semigroups of~$\psi_n$. We test the equation for the difference $v=\mathsf T^{n,\Lambda}_tf-\mathsf T^\Lambda_tf$ with~$v$, and obtain
\begin{equation*}
\tfrac12\|v(t)\|^2+\nu\int_0^t\|\nabla v\|^2=-\int_0^t\!\!\int_\Lambda(\psi_n-\psi)J\nabla u\cdot\nabla v\leq\nu\int_0^t\|\nabla v\|^2+\frac{\sup_\Lambda|\psi_n-\psi|^2}{4\nu}\int_0^t\|\nabla u\|^2\,.
\end{equation*}
With~\eqref{e.energy.heat} this gives
\begin{equation}\label{e.stability}
\|\mathsf T^{n,\Lambda}_tf-\mathsf T^\Lambda_tf\|_{L^2(\Lambda)}\leq(2\nu)^{-1}\sup_\Lambda|\psi_n-\psi|\;\|f\|_{L^2(\Lambda)}\,.
\end{equation}
By~\eqref{e.holder} the convergence is also locally uniform in $(0,\infty)\times\Lambda$ if $f$ is bounded.

\paragraph{The meaning of the generator.} A process that may explode is a process with continuous paths in $\R^2\cup\{\infty\}$ which stays at~$\infty$ after the first time at which it is there. Let $\tau_\Lambda=\inf\{t\geq0:X_t\notin\Lambda\}$.

\begin{definition}\label{d.generator}
A family of laws $\bP^x$, $x\in\R^2$, of such processes has the \emph{generator}~$\cL_\nu$ if for every open square~$\Lambda$, every bounded Borel function~$f$ on~$\Lambda$ and all $t>0$ and $x\in\Lambda$
\begin{equation}\label{e.part}
\bE^x\bigl[f(X_t)\,\indc_{\{t<\tau_\Lambda\}}\bigr]=\mathsf T_t^\Lambda f(x)\,.
\end{equation}
\end{definition}

So we require that the law of the particle before its exit from a square is given by the solution of the equation in this square with zero boundary values. There are two immediate consequences. First, there is at most one strong Markov family with the generator~$\cL_\nu$. Indeed, let $f\geq0$, $f(\infty)=0$ and $\Lambda_m=(-m,m)^2$. Then
\begin{equation}\label{e.exhaustion}
\bE^x[f(X_t)]=\lim_{m\to\infty}\mathsf T_t^{\Lambda_m}f(x)
\end{equation}
by monotone convergence. So the transition probabilities are determined by $\psi$ and~$\nu$, and by the Markov property they determine the laws. Second, for $\lambda>0$ the function
\begin{equation}\label{e.laplace}
w(x)=\bE^x[e^{-\lambda\tau_\Lambda}]=1-\lambda\int_0^\infty e^{-\lambda t}\,\bP^x[t<\tau_\Lambda]\,dt=1-\lambda\int_0^\infty e^{-\lambda t}\,\mathsf T_t^\Lambda1(x)\,dt
\end{equation}
is the solution of $\cL_\nu w=\lambda w$ in~$\Lambda$ with $w-1\in H^1_0(\Lambda)$. Indeed, the last term is $v=\lambda(\lambda-\cL_\nu)^{-1}1$ with zero boundary values, and so $\lambda w-\cL_\nu w=\lambda-(\lambda v-\cL_\nu v)=0$. The function $\mathsf T_t^\Lambda1$ is continuous in~$\Lambda$ and takes values in~$[0,1]$, and so $w$ is continuous in~$\Lambda$ and $0\leq w\leq1$. By Markov's inequality
\begin{equation}\label{e.chebyshev}
\bP^x[\tau_\Lambda\leq t]\leq e\,\bE^x\bigl[e^{-\nf{\tau_\Lambda}t}\bigr]\qquad(t>0)\,.
\end{equation}

\paragraph{Smooth streams.} Let $\psi\in C_c^\infty(\R^2)$. Then the solution of~\eqref{e.SDE} is a strong Markov process, and it has a smooth transition density~$p_t(x,y)$, which satisfies Gaussian bounds together with its derivatives; see~\cite{Friedman}. The formal adjoint of~$\cL_\nu$ is the operator of the stream~$-\psi$, and neither operator has a term of order zero. Therefore
\begin{equation}\label{e.duality}
p_t^\psi(x,y)=p_t^{-\psi}(y,x)\,,\qquad\int_{\R^2}p_t(x,y)\,dy=\int_{\R^2}p_t(x,y)\,dx=1\,.
\end{equation}
The process has the generator~$\cL_\nu$ in the sense of Definition~\ref{d.generator}. For $f\in C_c^\infty(\Lambda)$ the function $\mathsf T_t^\Lambda f$ is a classical solution. It is continuous up to the boundary, because a convex domain has a barrier at each boundary point, and \eqref{e.part} is It\^o's formula. For bounded Borel functions~$f$ we use an approximation $f_n\to f$ almost everywhere with $f_n\in C_c^\infty(\Lambda)$ and $\sup_n\sup|f_n|<\infty$. The left side of~\eqref{e.part} converges because $X_t$ has a density, and the right side because of \eqref{e.energy.heat} and~\eqref{e.holder}.

The bound of Nash~\cite{Nas58} does not depend on the stream. Let $y(t)=\int p_t(x,v)^2\,dv$. Since $J\nabla p\cdot\nabla p=0$, and by Nash's inequality $\|u\|_{L^2}^4\leq C\|u\|_{L^1}^2\|\nabla u\|_{L^2}^2$ in the plane,
\begin{equation*}
y'(t)=-2\nu\int|\nabla_vp_t(x,v)|^2\,dv\leq-c\,\nu\,y(t)^2\,,\qquad\text{and so}\qquad y(t)\leq C\,(\nu t)^{-1}\,.
\end{equation*}
By~\eqref{e.duality} the same bound holds for $\int p_t(v,y)^2\,dv$. With the Cauchy--Schwarz inequality in $p_{2t}(x,y)=\int p_t(x,v)\,p_t(v,y)\,dv$ we obtain, with an absolute constant~$C$,
\begin{equation}\label{e.nash}
p_t(x,y)\leq C\,(\nu t)^{-1}\,.
\end{equation}

\paragraph{A bound for subsolutions.} To pass from means to values at a point we use Moser's iteration.

\begin{lemma}[Local maximum]\label{l.moser}
There is an absolute constant $C$ such that every nonnegative $w\in H^1(B_1(x))\cap C(B_1(x))$ with $\cL_\nu w\geq0$ in $B_1(x)$ satisfies $w(x)\leq C\bigl(1+\nu^{-1}\osc_{B_1(x)}\psi\bigr)^C\|w\|_{L^2(B_1(x))}$.
\end{lemma}

\begin{proof}
We may assume that $\omega=\osc_{B_1(x)}\psi$ is finite, and after the subtraction of a constant that $|\psi|\leq\omega$ in~$B_1(x)$. Let $k=1+\nf\omega\nu$, let $p\geq2$, and let $\eta$ be a Lipschitz function with compact support in~$B_1(x)$ and $0\leq\eta\leq1$. Since $w$ is bounded on the support of~$\eta$, we may test with $\eta^2w^{p-1}$. This gives
\begin{equation*}
(p-1)\,\nu\int\eta^2w^{p-2}|\nabla w|^2\leq2(\nu+\omega)\int\eta|\nabla\eta|\,w^{p-1}|\nabla w|\,.
\end{equation*}
By the Cauchy--Schwarz inequality, $\int\eta^2w^{p-2}|\nabla w|^2\leq4k^2(p-1)^{-2}\int|\nabla\eta|^2w^p$. For $v=w^{\nf p2}$ it follows, since $p\leq2(p-1)$, that $\int\eta^2|\nabla v|^2\leq4k^2\int|\nabla\eta|^2v^2$, and hence $\int|\nabla(\eta v)|^2\leq10\,k^2\int|\nabla\eta|^2v^2$. We use the inequality $\|g\|_{L^4}^2\leq C\|g\|_{L^2}\|\nabla g\|_{L^2}$ for $g=\eta v\in H^1_0(B_1(x))$. If $\nf12\leq\rho'<\rho<1$ and $\eta=1$ on $B_{\rho'}(x)$, $\eta=0$ outside $B_\rho(x)$, then we obtain
\begin{equation*}
\|w\|_{L^{2p}(B_{\rho'}(x))}\leq\Bigl(\frac{C\,k}{\rho-\rho'}\Bigr)^{\nf1p}\|w\|_{L^p(B_\rho(x))}\,.
\end{equation*}
We apply this with $p=2^{i+1}$ and with the radii $\rho=\nf12+2^{-i-2}$ and $\rho'=\nf12+2^{-i-3}$, for $i=0,1,\ldots$ Since $\sum_i2^{-i-1}=1$ and $\sum_ii\,2^{-i-1}<\infty$, the product of the constants is at most~$Ck$. So $\sup_{B_{\nf12}(x)}w\leq C\,k\,\|w\|_{L^2(B_1(x))}$.
\end{proof}

\paragraph{Exit times for a fixed diffusivity.} The stream grows more slowly than linearly. This is the reason why the particle does not explode.

\begin{lemma}\label{l.fixed.exit}
Let $\nu>0$, $M<\infty$ and $0\leq\beta<1$. For all $T,\rho<\infty$ and $\delta,\eta>0$ there are $R<\infty$ and $h>0$ such that for every $\psi\in\mathcal S_{M,\beta}\cap C_c^\infty(\R^2)$ and $|x|\leq\rho$
\begin{equation}\label{e.fixed.exit}
\bP^{\psi,x}\Bigl[\,\sup_{s\leq T}|X_s|\geq R\Bigr]\leq\eta\qquad\text{and}\qquad\bP^{\psi,x}\Bigl[\,\sup_{s\leq h}|X_s-x|\geq\delta\Bigr]\leq\eta\,.
\end{equation}
\end{lemma}

\begin{proof}
\emph{The energy estimate.} Let $\Lambda=y+(-L,L)^2$, let $\omega=\osc_\Lambda\psi$, and let $w$ be the function~\eqref{e.laplace}. After the subtraction of a constant $|\psi|\leq\omega$ in~$\Lambda$. We test $\cL_\nu w=\lambda w$ with $\chi^2w$, where $\chi$ is a Lipschitz function that vanishes on~$\partial\Lambda$. Since $J\nabla w\cdot\nabla w=0$,
\begin{equation*}
\int\chi^2\bigl(\lambda w^2+\nu|\nabla w|^2\bigr)=-2\int\chi w\,\nabla\chi\cdot(\nu I+\psi J)\nabla w\leq\nu\int\chi^2|\nabla w|^2+\frac{(\nu+\omega)^2}\nu\int|\nabla\chi|^2w^2\,.
\end{equation*}
Let $k\in\N$. We use this for $k$ cut-off functions, which decrease from one to zero between the concentric squares of half side $L(1-\nf{(j+1)}{2k})$ and $L(1-\nf j{2k})$, $j=0,\ldots,k-1$. Since $w\leq1$, we obtain
\begin{equation}\label{e.fixed.decay}
\int_{y+(-\nf L2,\nf L2)^2}w^2\leq4L^2\,\Bigl(\frac{C\,k^2(\nu+\omega)^2}{\nu\,\lambda\,L^2}\Bigr)^k\,.
\end{equation}

\emph{Large squares.} Let $y=0$, $\lambda=\nf1T$ and $L\geq1$. Then $\omega\leq2M(1+2L)^\beta$, and the quantity in the large brackets in~\eqref{e.fixed.decay} is at most $C\,L^{-2(1-\beta)}$, where $C$ depends on $k,\nu,M,T$ and~$\beta$. If $|x|\leq\rho\leq\nf L2-1$, then Lemma~\ref{l.moser} bounds~$w(x)$ by a constant times $L^{C\beta+1-k(1-\beta)}$. We choose first $k$ such that this exponent is negative, and then $L$ so large that $e\,w(x)\leq\eta$. By~\eqref{e.chebyshev} the first bound in~\eqref{e.fixed.exit} holds with $R=2L$.

\emph{Small squares.} Let $y=x$, $L=\nf\delta2$, $\lambda=\nf1h$ and $k=1$. Then $\omega\leq2M(1+\rho+\delta)^\beta$, and the right side of~\eqref{e.fixed.decay} tends to zero as $h\to0$. We apply Lemma~\ref{l.moser} to $w(x+\nf L2\,\cdot)$, which is a subsolution for the stream $\psi(x+\nf L2\,\cdot)$. So $w(x)\to0$ as $h\to0$, uniformly in $x$ and~$\psi$. Since $\Lambda\subset B_\delta(x)$, the second bound follows from~\eqref{e.chebyshev}.
\end{proof}

\begin{proposition}[The diffusion]\label{p.diffusion}
For almost every~$\psi$ the following holds for every $\nu>0$. There is a unique family of laws $\bP^{\psi,x}$, $x\in\R^2$, of continuous strong Markov processes with generator~$\cL_\nu$, and these processes do not explode. The laws and the densities below depend measurably on the stream and on the starting point.
\begin{enumerate}[label=(\roman*)]
\item\label{i.kernel} For $t>0$ the law of~$X_t$ under $\bP^{\psi,x}$ has a density $p_t(x,\cdot)$, which is continuous in both variables, and $\int p_t(x,y)\,dy=\int p_t(x,y)\,dx=1$, $p_t^\psi(x,y)=p_t^{-\psi}(y,x)$, and $p_t(x,y)\leq C\,(\nu t)^{-1}$ with an absolute constant~$C$.
\item\label{i.killed} Let $\Lambda$ be an open square and $\tau_\Lambda$ the exit time from~$\Lambda$. For $x\in\Lambda$ let $u(t)=p_t^\Lambda(x,\cdot)\leq p_t(x,\cdot)$ be the density of~$X_t$ on $\{t<\tau_\Lambda\}$. Then $u\in C((0,\infty);L^2(\Lambda))\cap L^2_{\mathrm{loc}}((0,\infty);H^1_0(\Lambda))$ and $\partial_tu=\nabla\cdot((\nu I-\psi J)\nabla u)$. For $\lambda>0$ the function $x\mapsto\bE^{\psi,x}[e^{-\lambda\tau_\Lambda}]$ is continuous in~$\Lambda$, and it is the solution of $\cL_\nu w=\lambda w$ in~$\Lambda$ with $w=1$ on~$\partial\Lambda$.
\item\label{i.environment} For every $t\geq0$ and every nonnegative measurable function~$G$ of the stream, $\E\,\bE^{\psi,0}[G(\psi_{X_t})]=\E[G(\psi)]$, where $\psi_x=\psi(x+\cdot)-\psi(x)$.
\item\label{i.scaling} For all $R>0$ and $x\in\R^2$, under $\bP^{\psi,Rx}$, the process $R^{-1}X_{R^{2-\gamma}t}$ is the particle in the stream $R^{-\gamma}\psi(R\,\cdot)$ with the molecular diffusivity $\nu R^{-\gamma}$ and the starting point~$x$. Under $\bP^{\psi,x}$ the process $X-x$ is the particle in the stream~$\psi_x$ that starts from the origin.
\end{enumerate}
\end{proposition}

We prove this for every $\psi\in\mathcal S$ and every $\nu>0$; only~\ref{i.environment} is a statement about the random stream. The term generator is that of Definition~\ref{d.generator}, and uniqueness was proved in~\eqref{e.exhaustion}.

\begin{proof}
\emph{Approximation.} Let $\psi\in\mathcal S_{M,\beta}$. By convolution and multiplication with cut-off functions we find $\psi_n\in\mathcal S_{2M,\beta}\cap C_c^\infty(\R^2)$ with $\psi_n\to\psi$ locally uniformly. Let $\bP^{n,x}$ and~$p^n$ belong to~$\psi_n$. For fixed~$y$ the function $p^n_t(x,y)$ of $(t,x)$ solves the equation of the stream~$\psi_n$, and for fixed~$x$ the function $p^n_t(x,y)$ of $(t,y)$ solves the equation of~$-\psi_n$, by~\eqref{e.duality}. Both are bounded by~\eqref{e.nash}. By~\eqref{e.holder} the functions~$p^n$ are equicontinuous on compact subsets of $(0,\infty)\times\R^2\times\R^2$. After passing to a subsequence they converge locally uniformly to a continuous function~$p$.

The laws $\bP^{n,x}$ are tight on $C([0,\infty);\R^2)$. This follows from Lemma~\ref{l.fixed.exit}, the strong Markov property and the criterion of Aldous~\cite[Theorem~16.10]{Billingsley}. The criterion concerns paths with jumps, but limits of continuous paths in the Skorokhod topology are continuous, and then the convergence is locally uniform. In particular $\int p_t(x,y)\,dy=1$. For $f_1,\ldots,f_k\in C_c(\R^2)$ and $0<t_1<\cdots<t_k$ the expectations $\bE^{n,x}[\prod_if_i(X_{t_i})]$ are multiple integrals with the kernels $p^n_{t_i-t_{i-1}}$, and they converge to the corresponding integrals with~$p$. So for every~$x$ the laws $\bP^{n,x}$ converge weakly along the subsequence to a law~$\bP^x$ on $C([0,\infty);\R^2)$. Under~$\bP^x$ the process is a Markov process with the transition densities~$p_t$, and it does not explode. For bounded Borel functions~$f$ the function $x\mapsto\int p_t(x,y)f(y)\,dy$ is continuous, because $p_t(x,\cdot)$ is continuous in~$x$ in~$L^1(\R^2)$ by Scheff\'e's lemma. Since the paths are continuous, the strong Markov property follows from the approximation of a stopping time from above by stopping times with countably many values.

\emph{The limit has the generator~$\cL_\nu$.} Let $\Lambda$ be an open square with centre~$y$, let $f\in C_c(\Lambda)$ with $f\geq0$, and let $x\in\Lambda$. The event $\{t<\tau_\Lambda\}$, that $X_s\in\Lambda$ for all $s\leq t$, is open in the space of paths. By weak convergence, \eqref{e.part} for~$\psi_n$ and~\eqref{e.stability},
\begin{equation*}
\bE^x\bigl[f(X_t)\indc_{\{t<\tau_\Lambda\}}\bigr]\leq\liminf_{n\to\infty}\bE^{n,x}\bigl[f(X_t)\indc_{\{t<\tau_\Lambda\}}\bigr]=\lim_{n\to\infty}\mathsf T^{n,\Lambda}_tf(x)=\mathsf T^\Lambda_tf(x)\,.
\end{equation*}
For $s\in(0,1)$ let $\Lambda^s=y+s(\Lambda-y)$. The event that the path stays in the closure of~$\Lambda^s$ up to the time~$t$ is closed. It contains the event $\{t<\tau_{\Lambda^s}\}$, and it is contained in $\{t<\tau_\Lambda\}$. Hence, if $s$ is so close to one that $x\in\Lambda^s$ and $f$ vanishes outside~$\Lambda^s$,
\begin{equation*}
\bE^x\bigl[f(X_t)\indc_{\{t<\tau_\Lambda\}}\bigr]\geq\limsup_{n\to\infty}\bE^{n,x}\bigl[f(X_t)\indc_{\{t<\tau_{\Lambda^s}\}}\bigr]=\mathsf T^{\Lambda^s}_tf(x)\,.
\end{equation*}
We let $s\to1$. The map $v\mapsto y+s(v-y)$ transforms $\mathsf T_t^{\Lambda^s}f$ into the solution in~$\Lambda$ for the stream $\psi(y+s(\cdot-y))$ with the initial values $f(y+s(\cdot-y))$, at the time~$s^{-2}t$. The streams and the initial values converge uniformly as $s\to1$. By \eqref{e.stability} and~\eqref{e.holder} we have $\mathsf T_t^{\Lambda^s}f(x)\to\mathsf T_t^\Lambda f(x)$. This proves~\eqref{e.part} for $f\in C_c(\Lambda)$ with $f\geq0$. It extends to bounded Borel functions as in the case of smooth streams, because $X_t$ has a density.

\emph{Dependence on the stream.} By uniqueness the limits $\bP^x$ and~$p$ do not depend on the subsequence, and so the whole sequences converge. We write $\bP^{\psi,x}$ and~$p^\psi$. The same argument shows that $\bP^{\psi_n,x_n}\to\bP^{\psi,x}$ if $x_n\to x$. If the streams $\psi_n\in\mathcal S_{M,\beta}$ converge to~$\psi$ and are not smooth, then we replace each~$\psi_n$ by a function $\widetilde\psi_n\in\mathcal S_{2M,\beta}\cap C_c^\infty(\R^2)$ such that $|\widetilde\psi_n-\psi_n|\leq\nf1n$ on~$B_n$ and the laws and densities for $\widetilde\psi_n$ and~$\psi_n$ have a distance of at most~$\nf1n$ in metrics for the weak and the locally uniform convergence. We conclude that $\bP^{\psi,x}$ and $p_t^\psi(x,y)$ are continuous functions of $(\psi,x)$ and of $(\psi,t,x,y)$ on each closed set $\mathcal S_{M,\beta}$. So they are Borel functions of these variables, for $\psi\in\mathcal S$.

\emph{Proof of~\ref{i.kernel} and~\ref{i.killed}.} The identity $p_t^\psi(x,y)=p_t^{-\psi}(y,x)$ and the bound of Nash pass to the limit. Since $-\psi\in\mathcal S$, the identity gives $\int p_t(x,y)\,dx=1$. The law of~$X_t$ on $\{t<\tau_\Lambda\}$ is bounded by the law of~$X_t$. So it has a density $p_t^\Lambda(x,\cdot)\leq p_t(x,\cdot)$, which belongs to~$L^2(\Lambda)$. For $0<s<t$ and bounded~$f$ the Markov property and~\eqref{e.part} give
\begin{equation*}
\int_\Lambda p_t^\Lambda(x,v)f(v)\,dv=\int_\Lambda p_s^\Lambda(x,v)\,\mathsf T_{t-s}^\Lambda f(v)\,dv\,.
\end{equation*}
So $p_t^\Lambda(x,\cdot)$ is obtained from $p_s^\Lambda(x,\cdot)$ by the adjoint of $\mathsf T^\Lambda_{t-s}$, which is the semigroup of the stream~$-\psi$. Since $s>0$ is arbitrary, this proves the statements on~$u$. The last statement is~\eqref{e.laplace}.

\emph{Proof of~\ref{i.scaling}, and translations.} If we insert $u(R^{2-\gamma}t,Rx)$ into the equation, we see that the laws of the processes $R^{-1}X_{R^{2-\gamma}t}$ under $\bP^{\psi,Rx}$, $x\in\R^2$, form a family that satisfies~\eqref{e.part} for the stream $R^{-\gamma}\psi(R\,\cdot)$ and the molecular diffusivity~$\nu R^{-\gamma}$. By uniqueness this proves~\ref{i.scaling}, for all starting points at once. In the same way, under~$\bP^{\psi,x}$ the process $X-x$ is the particle in the stream~$\psi_x$ that starts from the origin,
\begin{equation}\label{e.translation}
\bP^{\psi,x}[X-x\in\,\cdot\,]=\bP^{\psi_x,0}[X\in\,\cdot\,]\qquad(x\in\R^2)\,.
\end{equation}

\emph{Proof of~\ref{i.environment}.} The case $t=0$ is trivial. Let $t>0$. By~\eqref{e.translation}, applied to the stream~$\psi_y$ at the point~$-y$, we have $p_t^\psi(0,y)=p_t^{\psi_y}(-y,0)$. The stream~$\psi_y$ has the same law as~$\psi$. By Fubini's theorem and~\ref{i.kernel},
\begin{equation*}
\E\,\bE^{\psi,0}\bigl[G(\psi_{X_t})\bigr]=\int\E\bigl[p_t^{\psi_y}(-y,0)\,G(\psi_y)\bigr]\,dy=\E\Bigl[G(\psi)\int p_t^\psi(-y,0)\,dy\Bigr]=\E[G(\psi)]\,.\qedhere
\end{equation*}
\end{proof}

By Fubini's theorem \ref{i.environment} also holds if $t$ is replaced by a random time which is independent of $\psi$ and~$X$.

\subsection{Exit from large squares}\label{s.large.squares}

From now on the stream is random, and the estimates have to be uniform in~$\nu$. Throughout this subsection let $0<\sigma\leq\gamma$, let $C_q<\infty$ for $0<q<\infty$, let $0<\nu\leq1$ and $H\geq1$, and suppose that
\begin{equation}\label{e.exit.hyp}
\E\bigl[|\CC_\nu(S)|^q\bigr]^{\nf1q}\leq C_q\,H\,l^{-\sigma}
\end{equation}
for all $0<q<\infty$ and every triadic square~$S$ of side $l\leq1$. The constants~$C$ may depend on $\sigma$ and on the numbers~$C_q$.

We first collect the random constants. For triadic~$l\leq1$ let $\psi_{\leq l}=\sum_{l'\leq l}\psi_{l'}$ be the sum of the shells up to~$l$ (Section~\ref{s.field}). The difference $\psi-\psi_{\leq l}$ is smooth, and its gradient is $\sum_{l'>l}\nabla\psi_{l'}$.

\begin{lemma}[Local constants]\label{l.local.constants}
Let $\zeta=\nf18\min(\gamma,1-\gamma)$. For a square~$P$ of side one let $A_P\geq1$ and $M_P\geq1$ be the smallest numbers such that, for all $l=3^{-j}$, $j\geq0$,
\begin{align}
\mathsf K_\nu(S)&\leq A_P\,H^{\nf12}\,l^{-\nf\sigma2-\zeta}\qquad\text{for all }S\in\mathcal D_j(P)\,,\label{e.AP}\\
\sup_P|\psi_{\leq l}|&\leq M_P\,l^{\gamma-\zeta}\,,\qquad\sup_P|\nabla(\psi-\psi_{\leq l})|\leq M_P\,l^{\gamma-1-\zeta}\,.\label{e.MP}
\end{align}
Then $\E[A_P^q+M_P^q]\leq C$ for every $0<q<\infty$, where $C$ does not depend on $P$, $\nu$ and~$H$.
\end{lemma}

\begin{proof}
Let $p>\nf2\zeta$, and let $\|\cdot\|_p$ be the norm of~$L^p(\P)$. We use that the maximum of $n$ random variables whose norms are at most~$a$ has a norm of at most $n^{\nf1p}a$. By~\eqref{e.exit.hyp} we have $\||\CC_\nu(S')|^{\nf12}\|_p\leq C\,H^{\nf12}(3^{-i}l)^{-\nf\sigma2}$ for the $3^{2i}$ squares $S'\in\mathcal D_i(S)$ of a triadic square~$S$ of side $l\leq1$. In the definition~\eqref{e.BK} of~$\mathsf B_\nu(S)$ we therefore have a geometric series with the ratio $3^{-(1-\nf2p-\nf\sigma2)}$. Here $\nf2p<\zeta\leq\nf1{16}$ and $\sigma<1$, so that the ratio is less than $3^{-\nf14}$, and $\|\mathsf B_\nu(S)\|_p\leq C\,H^{\nf12}\,l^{-\nf\sigma2}$. In the same way $\|\mathsf K_\nu(S)\|_p\leq C\,H^{\nf12}\,l^{-\nf\sigma2}$. We sum over all $j\geq0$ and all $S\in\mathcal D_j(P)$, with $l=3^{-j}$, and obtain
\begin{equation*}
\E\Bigl[\sup_{j,\,S}\bigl(H^{-\nf12}\,l^{\nf\sigma2+\zeta}\,\mathsf K_\nu(S)\bigr)^p\Bigr]\leq C\sum_{j\geq0}3^{2j}\,3^{-j\zeta p}<\infty\,.
\end{equation*}

For the stream we use Lemma~\ref{l.shells}. The field~$\psi_1$ is smooth, stationary and Gaussian, and so the supremum of $|\psi_1|+|\nabla\psi_1|$ over a square of side one has moments of all orders. If $l\leq1$, we cover~$P$ by at most $4l^{-2}$ squares of side~$l$ and obtain by scaling
\begin{equation*}
\bigl\|\sup_P|\psi_l|\bigr\|_p\leq C\,l^{\gamma-\nf2p}\,,\qquad\bigl\|\sup_P|\nabla\psi_l|\bigr\|_p\leq C\,l^{\gamma-1-\nf2p}\,.
\end{equation*}
If $l>1$, then $\|\sup_P|\nabla\psi_l|\|_p\leq C\,l^{\gamma-1}$. For $l'\leq l$ we have $l^{-\gamma+\zeta}\leq l'^{\,-\gamma+\zeta}$, and for $l\leq l'\leq1$ we have $l^{1-\gamma+\zeta}\leq l'^{\,1-\gamma+\zeta}$. So $M_P$ is at most
\begin{equation*}
1+\sum_{l'\leq1}l'^{\,-\gamma+\zeta}\sup_P|\psi_{l'}|+\sum_{l'\leq1}l'^{\,1-\gamma+\zeta}\sup_P|\nabla\psi_{l'}|+\sum_{l'>1}\sup_P|\nabla\psi_{l'}|\,,
\end{equation*}
and the norm of this sum is finite, because $\zeta>\nf2p$ and $\gamma<1$.
\end{proof}

\begin{proposition}[Exit from large squares]\label{p.exit}
Assume~\eqref{e.exit.hyp}, and let $0<N<\infty$ and $\eps>0$. There is $C<\infty$, which does not depend on $\nu$ and~$H$, such that
\begin{equation}\label{e.exit.crude}
\E\,\bP^{\psi,0}\Bigl[\sup_{s\leq H}|X_s|\geq R\Bigr]\leq C\,\Bigl(\frac{H^{1+\eps}}R\Bigr)^N\qquad(R\geq1)\,.
\end{equation}
\end{proposition}

Let $\lambda=\nf1H$ and $\Lambda_\rho=(-\rho,\rho)^2$, let $m$ be the integer part of~$\nf R2$, and let $w(x)=\bE^{\psi,x}[e^{-\lambda\tau_{\Lambda_m}}]$. By Proposition~\ref{p.diffusion}\ref{i.killed} we have $\cL_\nu w=\lambda w$ in~$\Lambda_m$. We show that $w$ is small in~$\Lambda_{\nf m4}$. For $0<\rho\leq m$ let
\begin{equation*}
E(\rho)=\int_{\Lambda_\rho}\bigl(\lambda w^2+\nu|\nabla w|^2\bigr)\,.
\end{equation*}
The plan is to bound~$E(\rho)$ by a small multiple of~$E(\rho')$ for $\rho'>\rho$, plus $\lambda\int_{\Lambda_{\rho'}}w^2$ with a coefficient of order~$\nf H{(\rho'-\rho)}$. The first term is needed because we have no bound for the energy in the large square that is uniform in~$\nu$. It disappears when we iterate infinitely often. The coefficient of the second term is of order $\nf HR$, and finitely many further steps give any power of it. All squares in the proof are contained in~$\Lambda_m$. We therefore use a single random constant
\begin{equation*}
A=\max\bigl\{\max(A_P,M_P):\ P=k+[0,1]^2\subset\overline\Lambda_m,\ k\in\Z^2\bigr\}\,.
\end{equation*}

\begin{lemma}[Absorption]\label{l.absorb}
Let $m\geq1$. For every $\delta\in(0,1)$ there is $C_\delta<\infty$, which depends only on $\delta$, $\gamma$ and~$\sigma$, such that for all $0<\rho<\rho'\leq m$, with $\Delta=\rho'-\rho$,
\begin{equation}\label{e.absorb}
E(\rho)\leq\delta\,E(\rho')+C_\delta\,A^{11}\,\frac H\Delta\Bigl(1+\frac H\Delta\Bigr)^2\,\lambda\int_{\Lambda_{\rho'}}w^2\,.
\end{equation}
\end{lemma}

\begin{proof}
We split the stream at a length~$s$: for the long shells we integrate by parts, and the short shells, which we control by the means of $w$ and~$\nabla w$ on small squares, contribute a small multiple of~$E(\rho')$ if $s$ is small. The short shells cost the factor~$A^5$, so that $s^{-1}$ has to be of order $A^{10}(1+\nf H\Delta)^2$, and the long shells cost~$A\,s^{-1}$.

Let $\chi$ be a smooth cut-off function with $\chi=1$ on~$\Lambda_\rho$, $\chi=0$ outside $\Lambda_{\rho+\nf\Delta2}$ and $|\nabla^i\chi|\leq C\Delta^{-i}$ for $i=1,2$. Let $q$ be the largest triadic number with $q\leq\min(1,\nf\Delta8)$, and let $U$ be the union of the mesh squares of side~$q$ that meet the support of~$\chi$. Then $U\subset\Lambda_{\rho'}$. We write $\|\cdot\|$ for the norm of~$L^2(U)$ and $E=E(\rho')$. Note that $\|w\|^2\leq H\,E$, since $\lambda H=1$.

\emph{Three terms.} We test $\cL_\nu w=\lambda w$ with $\chi^2w$. Let $s\leq q$ be a triadic number, which we choose at the end. We split $\psi=\psi_{\leq s}+(\psi-\psi_{\leq s})$ and obtain
\begin{equation}\label{e.three.terms}
\begin{aligned}
E(\rho)&\leq-2\int\chi w\,\nabla\chi\cdot(\nu I+\psi J)\nabla w\\
&=-2\nu\int\chi w\,\nabla\chi\cdot\nabla w-\frac12\int(\psi-\psi_{\leq s})\,\nabla(\chi^2)\cdot J\nabla(w^2)-2\int G\cdot\nabla w\,,
\end{aligned}
\end{equation}
where $G=-\psi_{\leq s}\,\chi w\,J\nabla\chi$. The first term is at most $C\Delta^{-1}\nu^{\nf12}\|w\|E^{\nf12}$. In the second term we integrate by parts. Since $\nabla\cdot J\nabla=0$, it is equal to $-\nf12\int w^2\,\nabla(\psi-\psi_{\leq s})\cdot J\nabla(\chi^2)$, and by~\eqref{e.MP} it is at most $C\Delta^{-1}A\,s^{\gamma-1-\zeta}\|w\|^2$.

\emph{Means of~$w$ and~$\nabla w$.} For triadic $l\leq s$ let $\Pi_l$ be the operator that replaces a function on~$U$ by its mean on each mesh square of side~$l$. Let $S\subset U$ be such a square. We apply Lemma~\ref{l.source} with $f=-\lambda w$. By~\eqref{e.AP} the numbers $|\CC_\nu(S)|^{\nf12}\leq\mathsf B_\nu(S)\leq\mathsf K_\nu(S)$ are at most $AH^{\nf12}l^{-\nf\sigma2-\zeta}$. Hence
\begin{equation*}
l\,\mathsf K_\nu(S)\,\|f\|_{L^2(S)}\leq A\,l^{1-\nf\sigma2-\zeta}\,(\lambda H)^{\nf12}\,\lambda^{\nf12}\|w\|_{L^2(S)}\leq A\,\bigl(\lambda\textstyle\int_Sw^2\bigr)^{\nf12}\,.
\end{equation*}
We insert this in \eqref{e.source.grad} and~\eqref{e.source.osc}, and sum the squares over~$S$. This gives
\begin{equation}\label{e.cell.means}
\|\Pi_l\nabla w\|\leq C\,A^2H^{\nf12}\,l^{-\nf\sigma2-\zeta}E^{\nf12}\,,\qquad\|w-\Pi_lw\|\leq C\,A^2H^{\nf12}\,l^{1-\nf\sigma2-\zeta}E^{\nf12}\,.
\end{equation}

\emph{The oscillation of~$G$.} For $l\leq s$ and a mesh square~$S$ of side~$l$, \eqref{e.MP} at the lengths $l$ and~$s$ gives
\begin{equation*}
\osc_S\psi_{\leq s}\leq2\sup_S|\psi_{\leq l}|+2l\sup_S|\nabla(\psi_{\leq s}-\psi_{\leq l})|\leq6A\,l^{\gamma-\zeta}\,.
\end{equation*}
The function $g=-\psi_{\leq s}\,\chi J\nabla\chi$ is bounded by $C\Delta^{-1}A\,s^{\gamma-\zeta}$. Its oscillation on~$S$ is at most $C\Delta^{-1}A(l^{\gamma-\zeta}+l\Delta^{-1}s^{\gamma-\zeta})\leq C\Delta^{-1}A\,l^{\gamma-\zeta}$, because $l\leq s\leq\Delta$. Since $G=gw$, we may compare~$G$ on~$S$ with the product of a value of~$g$ and the mean of~$w$. With~\eqref{e.cell.means} we obtain
\begin{equation*}
\|G-\Pi_lG\|\leq C\Delta^{-1}A\bigl(l^{\gamma-\zeta}\|w\|+s^{\gamma-\zeta}\|w-\Pi_lw\|\bigr)\leq C\Delta^{-1}A^3\bigl(l^{\gamma-\zeta}\|w\|+s^{\gamma-\zeta}H^{\nf12}\,l^{1-\nf\sigma2-\zeta}E^{\nf12}\bigr)\,.
\end{equation*}

\emph{The short shells.} Since $\Pi_lG\to G$ and $\Pi_l\nabla w\to\nabla w$ in~$L^2(U)$ as $l\to0$, we have
\begin{equation*}
\int G\cdot\nabla w=\int_U\Pi_sG\cdot\Pi_s\nabla w+\sum_{l\leq s}\int_U(\Pi_{\nf l3}G-\Pi_lG)\cdot\Pi_{\nf l3}\nabla w\,.
\end{equation*}
Here $\|\Pi_sG\|\leq\|G\|\leq C\Delta^{-1}A\,s^{\gamma-\zeta}\|w\|$ and $\|\Pi_{\nf l3}G-\Pi_lG\|\leq\|G-\Pi_lG\|$. With~\eqref{e.cell.means} the right side is at most
\begin{equation*}
C\Delta^{-1}A^5\Bigl(H^{\nf12}\|w\|E^{\nf12}\sum_{l\leq s}l^{\gamma-\nf\sigma2-2\zeta}+H\,E\,s^{\gamma-\zeta}\sum_{l\leq s}l^{1-\sigma-2\zeta}\Bigr)\,.
\end{equation*}
Since $\sigma\leq\gamma$ and $\zeta\leq\nf18\min(\gamma,1-\gamma)$, both exponents of~$l$ are positive, and $\gamma-\zeta+1-\sigma-2\zeta\geq1-3\zeta\geq\nf12$. We conclude that
\begin{equation}\label{e.short.shells}
\Bigl|2\int G\cdot\nabla w\Bigr|\leq C\Delta^{-1}A^5\bigl(H^{\nf12}\|w\|E^{\nf12}+s^{\nf12}H\,E\bigr)\,.
\end{equation}

\emph{The choice of~$s$.} Let $s$ be the largest triadic number with $s\leq q$ and $CA^5\,\nf H\Delta\,s^{\nf12}\leq\nf\delta2$, where $C$ is the constant of~\eqref{e.short.shells}. Then the second term in~\eqref{e.short.shells} is at most $\nf\delta2E$. Since $H\geq1$, we have $q^{-1}\leq C(1+\nf H\Delta)$, and therefore
\begin{equation*}
s^{\gamma-1-\zeta}\leq s^{-1}\leq C_\delta\,A^{10}\Bigl(1+\frac H\Delta\Bigr)^2\,.
\end{equation*}
So the second term in~\eqref{e.three.terms} is at most $C_\delta A^{11}\Delta^{-1}(1+\nf H\Delta)^2\|w\|^2$. The remaining two terms are bounded by $C\Delta^{-1}A^5H^{\nf12}\|w\|E^{\nf12}$, which is at most $\nf\delta2E+C_\delta A^{10}\Delta^{-2}H\|w\|^2$. We insert $\|w\|^2\leq H\,\lambda\int_{\Lambda_{\rho'}}w^2$, and \eqref{e.absorb} follows.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.exit}]
\emph{Reductions.} We may assume that $R\geq H^{1+\eps}$ and $R\geq4$, since otherwise the right side of~\eqref{e.exit.crude} is at least one if $C\geq4^N$. Then $m\geq\nf R4$. If $x\in\Lambda_{\nf m4}$, then $|y-x|<\nf54\sqrt2\,m<R$ for all $y\in\Lambda_m$. So a particle that starts from~$x$ has left~$\Lambda_m$ when its distance from~$x$ is~$R$. By~\eqref{e.chebyshev} and~\eqref{e.translation},
\begin{equation*}
\bP^{\psi_x,0}\Bigl[\sup_{s\leq H}|X_s|\geq R\Bigr]\leq\bP^{\psi,x}[\tau_{\Lambda_m}\leq H]\leq e\,w(x)\,.
\end{equation*}
The streams~$\psi_x$ have the same law. We take the mean over $x\in\Lambda_{\nf m4}$ and then the expectation, and obtain
\begin{equation}\label{e.mean.start}
\E\,\bP^{\psi,0}\Bigl[\sup_{s\leq H}|X_s|\geq R\Bigr]\leq e\,\E\Bigl[\Bigl(\avint_{\Lambda_{\nf m4}}w^2\Bigr)^{\nf12}\Bigr]\,.
\end{equation}

\emph{Infinitely many steps.} Let $0<\rho<\rho'\leq m$. We apply Lemma~\ref{l.absorb} with $\delta=\nf1{16}$ to the consecutive pairs of the sequence $\rho_i=\rho'-2^{-i}(\rho'-\rho)$, $i\geq0$, whose differences are $2^{-i-1}(\rho'-\rho)$. Since $E(\rho_i)\leq E(m)<\infty$, the term $16^{-i}E(\rho_i)$ tends to zero as $i\to\infty$. The sum of $16^{-i}\cdot2^{i+1}\cdot4^{i+1}$ is finite, and so
\begin{equation*}
\lambda\int_{\Lambda_\rho}w^2\leq E(\rho)\leq C\,A^{11}\,\frac H{\rho'-\rho}\Bigl(1+\frac H{\rho'-\rho}\Bigr)^2\,\lambda\int_{\Lambda_{\rho'}}w^2\,.
\end{equation*}
This does not contain~$\nu$.

\emph{Finitely many steps.} Let $n\in\N$. We apply the last inequality $n$ times, for squares whose half sides increase from~$\nf m4$ to~$m$ in steps of $\nf{3m}{4n}$. Since $H\leq R\leq4m$ and $w\leq1$,
\begin{equation*}
\avint_{\Lambda_{\nf m4}}w^2\leq C_n\,\Bigl(A^{11}\,\frac HR\Bigr)^n\,.
\end{equation*}
The constant~$A$ is a maximum over at most~$R^2$ squares. By Lemma~\ref{l.local.constants}, applied with a sufficiently high moment, $\E[A^{\nf{11n}2}]\leq C\,R^{\nf{\eps'n}2}$ with $\eps'=\nf\eps{(1+\eps)}$. By~\eqref{e.mean.start} the left side of~\eqref{e.exit.crude} is at most
\begin{equation*}
C\,\Bigl(\frac{H\,R^{\eps'}}R\Bigr)^{\nf n2}=C\,\Bigl(\frac{H^{1+\eps}}R\Bigr)^{\nf n{(2+2\eps)}}\,,
\end{equation*}
because $1-\eps'=\nf1{(1+\eps)}$. We choose $n\geq2(1+\eps)N$.
\end{proof}

\subsection{The density at a random time}\label{s.random.time}

In the rest of the section we assume that $\sup_{0<\nu\leq1}c(\nu)<\infty$. Then \eqref{e.exit.hyp} holds with $H=1$ and $\sigma=\gamma$, with constants~$C_q$ that do not depend on $\nu\in(0,1]$. Indeed, for a triadic square~$S$ of side~$l\leq1$ this is~\eqref{e.moments.l} if $\nu\leq l^\gamma$, and if $\nu>l^\gamma$ we have $|\CC_\nu(S)|\leq\nu^{-1}\leq l^{-\gamma}$ by Lemma~\ref{l.CC}. In particular, for every $N<\infty$,
\begin{equation}\label{e.exit.one}
\E\,\bP^{\psi,0}\Bigl[\sup_{s\leq1}|X_s|\geq R\Bigr]\leq C\,R^{-N}\qquad(R\geq1\,,\ 0<\nu\leq1)\,.
\end{equation}

For $0<\nu\leq1$ let $n\geq0$ be the smallest integer with $4^{-n}\leq\nu$, and let
\begin{equation*}
\vartheta=\sum_{k=0}^n4^{-k}e_k\,,
\end{equation*}
where $e_0,\ldots,e_n$ are independent exponential variables with mean one, which are independent of $\psi$ and~$X$. We write $\bP^{\psi,x}$ also for the joint law of $X$ and these variables. Let $g^\psi(x,\cdot)$ be the density of~$X_\vartheta$ under~$\bP^{\psi,x}$, that is, the mean of $p_\vartheta(x,\cdot)$ over~$\vartheta$.

\begin{lemma}[The density at a random time]\label{l.random.time}
For every $0<q<\infty$ there is $C<\infty$ such that
\begin{equation*}
\E\Bigl[\Bigl(\int_{\R^2}g^\psi(x,y)^2\,dy\Bigr)^q\Bigr]\leq C\qquad\text{for all }x\in\R^2\text{ and }0<\nu\leq1\,.
\end{equation*}
\end{lemma}

By stationarity we may take $x=0$. We let the times $4^{-k}e_k$ pass in the order $k=n,n-1,\ldots,0$, so that the shortest one comes first. The density after each of these times is controlled by the preceding density, which is multiplied by a small constant, and by the masses in small squares. The bound of Nash is used only at the beginning, and the $n$ small constants compensate for its dependence on~$\nu$.

\begin{proof}
\emph{The equations.} Let $\vartheta_k=\sum_{j=k}^n4^{-j}e_j$ and $\lambda_k=4^k$. Let $u_k$ be the density of~$X_{\vartheta_k}$ under~$\bP^{\psi,0}$. For an open square~$\Lambda$ that contains the origin let $u_k^\Lambda\leq u_k$ be the density of $X_{\vartheta_k}$ on the event $\{\vartheta_k<\tau_\Lambda\}$, which is zero outside~$\Lambda$. The point mass at the origin does not belong to~$L^2$, and we begin with~$u_n$. By Proposition~\ref{p.diffusion}\ref{i.kernel}, $\int p_t(0,y)^2\,dy\leq C(\nu t)^{-1}$, and hence
\begin{equation}\label{e.first.density}
\|u_n\|_{L^2}\leq\int_0^\infty\lambda_ne^{-\lambda_nt}\,\|p_t(0,\cdot)\|_{L^2}\,dt\leq C\int_0^\infty\lambda_ne^{-\lambda_nt}\,(\nu t)^{-\nf12}\,dt\leq C\,\Bigl(\frac{\lambda_n}\nu\Bigr)^{\nf12}\leq C\,4^n\,.
\end{equation}
Let $0\leq k<n$, $\lambda=\lambda_k$, $u=u_k^\Lambda$ and $f=u_{k+1}^\Lambda\in L^2(\Lambda)$. Since $\vartheta_k-\vartheta_{k+1}$ is exponential with the rate~$\lambda$ and independent of~$\vartheta_{k+1}$, Proposition~\ref{p.diffusion}\ref{i.killed} and the Markov property show that $u$ is the resolvent of the semigroup of~$-\psi$, applied to~$\lambda f$. So $u\in H^1_0(\Lambda)$ and
\begin{equation}\label{e.resolvent}
-\nabla\cdot\bigl((\nu I-\psi J)\nabla u\bigr)=\lambda(f-u)\qquad\text{in }\Lambda\,.
\end{equation}
We test with~$u$ and write $\|\cdot\|$ for the norm of~$L^2(\Lambda)$. Then $\nu\|\nabla u\|^2=\lambda\int(f-u)u$, and in particular $\|u\|^2\leq\int fu$. It follows that
\begin{equation}\label{e.resolvent.energy}
\nu\|\nabla u\|^2\leq\lambda\|f\|\|u\|-\lambda\|u\|^2\leq\tfrac14\lambda\|f\|^2\,,\qquad\|f-u\|^2=\|f\|^2-2\int fu+\|u\|^2\leq\|f\|^2\,.
\end{equation}

\emph{Small squares.} Let $a\in[0,1]^2$, let $m\geq2$ be an integer, and let $\Lambda=a+(-m,m)^2$. Up to a null set, $\Lambda$ is the union of squares~$P$ of the grid $a+\Z^2$ of side one. Let $A_P$ be the constants of Lemma~\ref{l.local.constants}, with $H=1$ and $\sigma=\gamma$, and let $\theta=2-\gamma-2\zeta$, so that $\theta\geq\nf34$. Let $0<\kappa\leq1$. We divide each~$P$ into squares $S\in\mathcal D_j(P)$ of side $l_P=3^{-j}$, where $l_P\leq1$ is the largest triadic number with $A_P^2\,l_P^\theta\,\lambda\leq\kappa$. Then
\begin{equation}\label{e.cell.choice}
l_P^2\,\mathsf K_\nu(S)^2\leq A_P^2\,l_P^{2-\gamma-2\zeta}\leq\frac\kappa\lambda\,,\qquad l_P^{-2}\leq9\,\Bigl(\frac{A_P^2\lambda}\kappa\Bigr)^{\nf2\theta}\,.
\end{equation}
On each~$S$ we apply Lemma~\ref{l.source} to the equation~\eqref{e.resolvent}, that is, with the stream~$-\psi$. By~\eqref{e.source.osc} and~\eqref{e.cell.choice},
\begin{equation*}
\int_S|u-(u)_S|^2\leq C\,\frac\kappa\lambda\,\nu\int_S|\nabla u|^2+C\,\Bigl(\frac\kappa\lambda\Bigr)^2\lambda^2\int_S|f-u|^2\,.
\end{equation*}
We sum over all~$S$ in~$\Lambda$ and use~\eqref{e.resolvent.energy}. With $\int_Su^2=\int_S|u-(u)_S|^2+|S|^{-1}(\int_Su)^2$ this gives, for an absolute constant~$C_1$,
\begin{equation*}
\|u_k^\Lambda\|^2\leq C_1\kappa\,\|u_{k+1}^\Lambda\|^2+\sum_{P\subset\overline\Lambda}l_P^{-2}\Bigl(\int_Pu_k^\Lambda\Bigr)^2\,.
\end{equation*}
Here we used that $u\geq0$, so that the sum of $(\int_Su)^2$ over the squares $S\subset P$ is at most $(\int_Pu)^2$. The last integral is at most one, and we may omit the square. We insert~\eqref{e.cell.choice} and let $m\to\infty$. Then $u_k^\Lambda$ increases to~$u_k$, and we obtain
\begin{equation}\label{e.recursion.a}
\|u_k\|_{L^2}^2\leq C_1\kappa\,\|u_{k+1}\|_{L^2}^2+C_\kappa\,4^{\nf{2k}\theta}\sum_{P}A_P^{\nf4\theta}\int_Pu_k\,,
\end{equation}
where the sum is over all squares of the grid $a+\Z^2$, and $C_\kappa$ depends on $\kappa$ and~$\gamma$.

\emph{The masses.} The constants~$A_P$ are not bounded uniformly in~$P$. We take the mean of~\eqref{e.recursion.a} over $a\in[0,1]^2$. The squares of side one that contain a given point~$y$ are $y+P$ with $P=b+[0,1]^2$, $b\in[-1,0]^2$, and by~\eqref{e.CC} the matrices~$\CC_\nu(S)$ depend only on the increments of the stream. Hence
\begin{equation*}
\|u_k\|_{L^2}^2\leq C_1\kappa\,\|u_{k+1}\|_{L^2}^2+C_\kappa\,4^{\nf{2k}\theta}Y_k\,,\qquad Y_k=\int_{\R^2}\Phi(\psi_y)\,u_k(y)\,dy=\bE^{\psi,0}\bigl[\Phi(\psi_{X_{\vartheta_k}})\bigr]\,,
\end{equation*}
where $\Phi(\psi)$ is the mean of $A_P^{\nf4\theta}$ over all squares~$P$ of side one that contain the origin. By Lemma~\ref{l.local.constants} all moments of~$\Phi$ are bounded uniformly in~$\nu$. Since $\vartheta_k$ is independent of $\psi$ and~$X$, Proposition~\ref{p.diffusion}\ref{i.environment} and Jensen's inequality give, for $q\geq1$,
\begin{equation}\label{e.mass.moments}
\E[Y_k^q]\leq\E\,\bE^{\psi,0}\bigl[\Phi(\psi_{X_{\vartheta_k}})^q\bigr]=\E[\Phi^q]\leq C\,.
\end{equation}

\emph{The sum.} We choose~$\kappa$ such that $C_1\kappa\,4^{\nf2\theta}\leq\nf14$ and $C_1\kappa\leq\nf1{16}$. By iteration and~\eqref{e.first.density},
\begin{equation*}
\|u_0\|_{L^2}^2\leq(C_1\kappa)^n\,\|u_n\|_{L^2}^2+C_\kappa\sum_{k=0}^{n-1}(C_1\kappa)^k\,4^{\nf{2k}\theta}\,Y_k\leq C+C\sum_{k=0}^{n-1}4^{-k}\,Y_k\,.
\end{equation*}
By~\eqref{e.mass.moments} and the triangle inequality in~$L^q(\P)$ all moments of the right side are bounded, uniformly in~$\nu$. Since $u_0=g^\psi(0,\cdot)$, this proves the lemma.
\end{proof}

To obtain a bound at a point, and not only in~$L^2$, we use two such times. Let $\vartheta'$ be an independent copy of~$\vartheta$, and let $h^\psi(x,\cdot)$ be the density of $X_{\vartheta+\vartheta'}$ under~$\bP^{\psi,x}$.

\begin{lemma}\label{l.two.times}
For every $0<q<\infty$ there is $C<\infty$ such that for all $0<\nu\leq1$
\begin{equation}\label{e.h.moments}
\E\bigl[h^\psi(x,y)^q\bigr]\leq C\qquad(x,y\in\R^2)\,,
\end{equation}
and, for every~$\psi\in\mathcal S$ and every Borel set $B\subset\R^2$,
\begin{equation}\label{e.h.occupation}
\int_{\nf19}^4\bP^{\psi,0}[X_s\in B]\,ds\leq C\int_Bh^\psi(0,v)\,dv\,.
\end{equation}
\end{lemma}

\begin{proof}
By the Markov property and Proposition~\ref{p.diffusion}\ref{i.kernel}, $h^\psi(x,y)=\int g^\psi(x,v)\,g^\psi(v,y)\,dv$ and $g^\psi(v,y)=g^{-\psi}(y,v)$. Therefore
\begin{equation*}
h^\psi(x,y)^2\leq\int g^\psi(x,v)^2\,dv\int g^{-\psi}(y,v)^2\,dv\,.
\end{equation*}
Since $-\psi$ has the same law as~$\psi$, \eqref{e.h.moments} follows from Lemma~\ref{l.random.time} and the Cauchy--Schwarz inequality.

We write $\vartheta+\vartheta'=e_0+Z$, where $Z\geq0$ is independent of~$e_0$. The density of $\vartheta+\vartheta'$ at $s\geq\nf19$ is $\bE[e^{-(s-Z)}\indc_{\{Z\leq s\}}]\geq e^{-s}\,\bP[Z\leq\nf19]$. The variable~$Z$ is at most $e_0'+\sum_{k\geq1}4^{-k}(e_k+e_k')$ with independent exponential variables $e_k,e_k'$. This series is less than~$\nf19$ with a positive probability, which does not depend on~$\nu$. So the density is bounded from below on $[\nf19,4]$, and \eqref{e.h.occupation} follows, since the right side is $C$ times the integral of $\bP^{\psi,0}[X_s\in B]$ against this density.
\end{proof}

\subsection{The density at a given time}\label{s.given.time}

\begin{proposition}[Occupation and small balls when $c$ is bounded]\label{p.small.balls}
Suppose that $\sup_{0<\nu\leq1}c(\nu)<\infty$. For every $0<q<\infty$ there is $C<\infty$ such that the following holds for all $\nu>0$ and $t\geq\nu^{\nf{(2-\gamma)}\gamma}$, with $R=t^{\nf1{(2-\gamma)}}$.
\begin{enumerate}[label=(\roman*)]
\item\label{i.occupation} $\E\int_t^{4t}\bP^{\psi,0}[|X_s|\leq\rho]\,ds\leq C\,t\,(\nf\rho R)^2$ for all $\rho>0$.
\item\label{i.small.balls} There are $\kappa>0$, which depends only on~$\gamma$, and a random variable~$A$ with $\E[A^q]\leq C$ such that $\bP^{\psi,0}[|X_t-y|\leq bR]\leq A\,b^\kappa$ for all $y\in\R^2$ and $0<b\leq1$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Reduction to $\nu\leq1$ and $\nf19\leq t\leq1$.} For a general measure~$\mu$ only powers of three are scaling factors for the law of~$\psi$. Let $L$ be the smallest power of three with $L\geq R$. By Proposition~\ref{p.diffusion}\ref{i.scaling} the process $L^{-1}X_{L^{2-\gamma}s}$ is the particle in the stream $L^{-\gamma}\psi(L\,\cdot)$, which has the law of~$\psi$, with the molecular diffusivity $\nu'=\nu L^{-\gamma}$. We have $\nu'\leq\nu R^{-\gamma}\leq1$ by the condition on~$t$. The time~$t$ becomes $t'=tL^{-(2-\gamma)}\in[\nf19,1]$, because $R\leq L<3R$. The left side of~\ref{i.occupation} is multiplied by $L^{2-\gamma}\leq9t$ when we return to the original units. Since $\nf{bR}L\leq b$ and $\nf\rho L\leq\nf\rho R$, it is enough to prove, for $0<\nu\leq1$ and $\nf19\leq t\leq1$, that
\begin{equation}\label{e.unit.claims}
\E\int_t^{4t}\bP^{\psi,0}[|X_s|\leq\rho]\,ds\leq C\,\rho^2\qquad\text{and}\qquad\bP^{\psi,0}[|X_t-y|\leq b]\leq A\,b^\kappa\,.
\end{equation}
The first bound follows from~\eqref{e.h.occupation} with $B=\overline B_\rho$ and from~\eqref{e.h.moments} with $q=1$.

\emph{The plan for the second bound.} We take $\kappa=\nf\gamma2$. If $b\leq\nu^{\nf1\gamma}$, then the bound of Nash gives $\bP^{\psi,0}[|X_t-y|\leq b]\leq C\,b^2\,\nu^{-1}\leq C\,b^{2-\gamma}\leq C\,b^\kappa$. So let $\nu^{\nf1\gamma}<b\leq1$. We may assume that $b$ is triadic, since the smallest triadic number that is not less than~$b$ is at most $\min(1,3b)$. For these~$b$ we say that the stream is \emph{fast} at the scale~$b$, and write $\psi\in\mathcal F_b$, if
\begin{equation}\label{e.fast}
\bP^{\psi,0}\Bigl[\sup_{s\leq b^{2-\gamma}}|X_s|\geq b^{1-\delta}\Bigr]>\frac12\,,\qquad\delta=\frac\gamma8\,.
\end{equation}
This is rare, and it is rare also for the stream~$\psi_{X_t}$ which the particle sees at the time~$t$. If the stream~$\psi_{X_t}$ is not fast, then the particle stays near~$X_t$ for the time~$b^{2-\gamma}$ with probability at least~$\nf12$, and we use Lemma~\ref{l.two.times}.

\emph{Fast streams.} Let $\nu^{\nf1\gamma}<b\leq1$ be triadic. By Proposition~\ref{p.diffusion}\ref{i.scaling} with $R=b$, the expectation of the probability in~\eqref{e.fast} is the left side of~\eqref{e.exit.one} for the molecular diffusivity $\nu b^{-\gamma}<1$ and the distance~$b^{-\delta}$. So it is at most $C\,b^{\delta N}$ for every~$N$. By Markov's inequality and Proposition~\ref{p.diffusion}\ref{i.environment}, for every $N<\infty$,
\begin{equation}\label{e.fast.rare}
\E\,\bP^{\psi,0}\bigl[\psi_{X_t}\in\mathcal F_b\bigr]=\P[\psi\in\mathcal F_b]\leq C\,b^N\,.
\end{equation}

\emph{Streams that are not fast.} Let $y\in\R^2$, and suppose that $|X_t-y|\leq b$ and $\psi_{X_t}\notin\mathcal F_b$. By the Markov property at the time~$t$ and~\eqref{e.translation}, with probability at least~$\nf12$ given the path up to time~$t$, we have $|X_s-X_t|<b^{1-\delta}$ and hence $|X_s-y|\leq2b^{1-\delta}$ for all $s\in[t,t+b^{2-\gamma}]$. We integrate over~$s$. Since $[t,t+b^{2-\gamma}]\subset[\nf19,2]$, \eqref{e.h.occupation} gives
\begin{equation}\label{e.stay}
\tfrac12\,b^{2-\gamma}\,\bP^{\psi,0}\bigl[|X_t-y|\leq b\,,\ \psi_{X_t}\notin\mathcal F_b\bigr]\leq C\int_{B_{3b^{1-\delta}}(y)}h^\psi(0,v)\,dv\,.
\end{equation}

\emph{All centres at once.} First let $|y|\leq b^{-1}$. Then the disk in~\eqref{e.stay} is contained in $B_{4b^{-1}}$. Let $k=\nf{32}\gamma$ and
\begin{equation*}
G_b=\Bigl(\avint_{B_{4b^{-1}}}h^\psi(0,v)^k\,dv\Bigr)^{\nf1k}\,.
\end{equation*}
By H\"older's inequality the right side of~\eqref{e.stay} is at most $C\,b^{2(1-\delta)(1-\nf1k)}\,b^{-\nf2k}\,G_b$. We divide by $b^{2-\gamma}$. The exponent of~$b$ is then at least $\gamma-2\delta-\nf4k=\nf{5\gamma}8$, and so
\begin{equation*}
\bP^{\psi,0}\bigl[|X_t-y|\leq b\,,\ \psi_{X_t}\notin\mathcal F_b\bigr]\leq C\,b^{\nf{5\gamma}8}\,G_b\qquad(|y|\leq b^{-1})\,.
\end{equation*}
If $|y|>b^{-1}$ and $b\leq\nf13$, then $|X_t-y|\leq b$ implies $|X_t|\geq\nf1{(2b)}$. Let
\begin{equation*}
Z_b=\bP^{\psi,0}\bigl[\psi_{X_t}\in\mathcal F_b\bigr]+\bP^{\psi,0}\bigl[|X_t|\geq\nf1{(2b)}\bigr]\,.
\end{equation*}
We have shown that $\bP^{\psi,0}[|X_t-y|\leq b]\leq C\,b^{\nf{5\gamma}8}G_b+Z_b$ for all $y\in\R^2$ and all triadic $b\in(\nu^{\nf1\gamma},\nf13]$.

\emph{The random constant.} Let
\begin{equation*}
A=C+C\sum_b\bigl(b^{\nf\gamma8}\,G_b+b^{-\nf\gamma2}\,Z_b\bigr)\,,
\end{equation*}
where the sum is over the triadic $b\in(\nu^{\nf1\gamma},\nf13]$. If $C$ is large enough, the second bound in~\eqref{e.unit.claims} holds with $\kappa=\nf\gamma2$ for all $0<b\leq1$. We estimate the moments of~$A$, for $q\geq k$. By Jensen's inequality and~\eqref{e.h.moments}, $\E[G_b^q]\leq\avint_{B_{4b^{-1}}}\E[h^\psi(0,v)^q]\,dv\leq C$. By~\eqref{e.fast.rare} and~\eqref{e.exit.one}, and since $0\leq Z_b\leq2$, we have $\E[Z_b^q]\leq2^q\,\E[Z_b]\leq C\,b^{\gamma q}$. So the norms of the summands in~$L^q(\P)$ are at most $C\,b^{\nf\gamma8}$, and their sum is bounded uniformly in $\nu$ and~$t$.
\end{proof}

We can now prove the lower and the upper bound of Theorem~\ref{t.sharp}. The random factors depend on $\nu$ and~$t$, but the bounds for their moments do not.

\begin{proof}[Proof of Proposition~\ref{p.motion}\ref{i.sharp}]
Let $p>0$ and $q<\infty$. Let $\nu>0$, $t\geq\nu^{\nf{(2-\gamma)}\gamma}$ and $R=t^{\nf1{(2-\gamma)}}$.

\emph{The lower bound.} Let $\kappa$ and~$A$ be as in Proposition~\ref{p.small.balls}\ref{i.small.balls}, with $\nf q\kappa$ in place of~$q$; we may assume that $A\geq1$. With $b=(2A)^{-\nf1\kappa}\leq1$ we have $\bP^{\psi,0}[|X_t-y|>bR]\geq\nf12$ for every $y\in\R^2$. Hence
\begin{equation*}
\inf_{y\in\R^2}\bE^{\psi,0}\bigl[|X_t-y|^p\bigr]^{\nf1p}\geq2^{-\nf1p}\,b\,R=A_1^{-1}R\,,\qquad A_1=2^{\nf1p}\,(2A)^{\nf1\kappa}\,,
\end{equation*}
and $\E[A_1^q]\leq C$.

\emph{The upper bound.} The infimum in~\eqref{e.sharp} is at most the value for $y=0$, which is at most $\bE^{\psi,0}[\sup_{s\leq t}|X_s|^p]^{\nf1p}$. Let $L$ be the smallest power of three with $L\geq R$, as in the proof of Proposition~\ref{p.small.balls}. Then $\sup_{s\leq t}|X_s|\leq L\sup_{s\leq1}|\widehat X_s|$, where $\widehat X_s=L^{-1}X_{L^{2-\gamma}s}$ is the particle in the stream $L^{-\gamma}\psi(L\,\cdot)$ with a molecular diffusivity of at most one. Let $A_2=1+3\,\bE[\sup_{s\leq1}|\widehat X_s|^p]^{\nf1p}$, where the expectation is for a fixed stream. Since $L\leq3R$, the upper bound in~\eqref{e.sharp} holds with~$A_2$. We may assume that $q\geq p$. By Jensen's inequality and~\eqref{e.exit.one} with $N=q+1$,
\begin{equation*}
\E\,\Bigl(\bE\Bigl[\sup_{s\leq1}|\widehat X_s|^p\Bigr]\Bigr)^{\nf qp}\leq\E\,\bE\Bigl[\sup_{s\leq1}|\widehat X_s|^q\Bigr]\leq1+\int_1^\infty q\,a^{q-1}\,C\,a^{-q-1}\,da\leq C\,.
\end{equation*}
So $\E[A_2^q]\leq C$, and \eqref{e.sharp} holds with the random variable $\max(A_1,A_2)$.

\emph{The second moment.} Let $p=q=2$, and let $A$ now be the random variable in~\eqref{e.sharp}. Then $\E\,\bE^{\psi,0}[|X_t|^2]\leq\E[A^2]\,R^2\leq C\,R^2$. In the other direction, \eqref{e.sharp} and Jensen's inequality give $\E\,\bE^{\psi,0}[|X_t|^2]\geq\E[A^{-2}]\,R^2\geq\E[A^2]^{-1}R^2\geq C^{-1}R^2$. This is the conclusion of Theorem~\ref{t.sharp}.
\end{proof}
\section{Exits when $F>0$, and spreading}\label{s.exit}

In this section we complete the proof of Proposition~\ref{p.motion}. We prove that in the time~$t$ the particle does not travel much farther than~$t^{\nf1z}$, that it is not concentrated on a smaller disk, and that it does not come back.

\emph{The exit.} If $F\leq0$, then Proposition~\ref{p.exit} loses only a small power of~$t$. If $F>0$, then it loses a fixed power, and we use the barrier~$V$ of Proposition~\ref{p.barrier}, as explained in Section~\ref{s.strategy.particle}. We test the equation for the Laplace transform of the exit time with an exponential function of~$V$, and the main step is to bound the error, which contains the cost density of~$V$. A given ring carries a barrier only with a certain probability. Between the radii $R$ and~$R^{1+\theta}$ there are about $\theta\log R$ triadic rings, and almost surely, if $R$ is large, at least one of them carries a barrier.

\emph{The spreading.} If $F<0$, then we have the bounds of Section~\ref{s.density} at each fixed time, and we only have to pass to all times. If $F\geq0$, then we bound the norm in~$L^2$ of the density of a particle that is killed when it leaves a large square. The bound holds outside an event that does not depend on the time.

\subsection{Units and first estimates}\label{s.exit.units}

Let $\sigma=\gamma-F_+$, so that $z=2-\sigma$. Since $\alpha<1-\gamma$, we have $F<2\gamma-1<\gamma$, and therefore $0<\sigma\leq\gamma$ and $1<z<2$.

\paragraph{Normalized units.} Many statements below concern a small triadic length~$r$ and a molecular diffusivity~$\nu$ in the range
\begin{equation}\label{e.band}
r^\gamma\leq\nu<(3r)^\gamma\,.
\end{equation}
For such a pair let
\begin{equation}\label{e.H.T}
H=r^{-F_+}\,,\qquad T_l=l^2\min\bigl(r^{-\gamma},\,H\,l^{-\sigma}\bigr)\qquad(0<l\leq1)\,.
\end{equation}
The two terms in the minimum agree for $l=r$, because $F_++\sigma=\gamma$. So $T_l=H\,l^z$ for $r\leq l\leq1$, and $T_l=r^{-\gamma}l^2$ for $l\leq r$. The number~$T_l$ is the time scale that appears in our bounds for the fluctuations of a solution on a square of side~$l$ (Lemma~\ref{l.relax}). The words ``for all small~$r$'' mean: for all triadic $r\leq r_1$, where $r_1>0$ depends only on the parameters of the statement and not on~$\nu$. Note that $T_l$ is increasing in~$l$, and
\begin{equation}\label{e.T.properties}
T_1=H\,,\qquad T_{3l}\leq9\,T_l\ \ (l\leq\tfrac13)\,,\qquad T_l\leq H\,l^z\,.
\end{equation}
Theorem~\ref{t.diffusivity} enters through the following bound. For all $\zeta>0$ and $q<\infty$ there is $C<\infty$ such that, under~\eqref{e.band}, for every triadic square~$S$ of side~$l\leq1$,
\begin{equation}\label{e.CC.H}
\E\bigl[|\CC_\nu(S)|^q\bigr]^{\nf1q}\leq C\,r^{-\zeta}\,H\,l^{-\sigma}\,.
\end{equation}
Indeed, if $l<r$, then $|\CC_\nu(S)|\leq\nu^{-1}\leq r^{-\gamma}=H\,r^{-\sigma}\leq H\,l^{-\sigma}$ by Lemma~\ref{l.CC}. Let $l\geq r$. By~\eqref{e.exponent} and the bound $c(\hat\nu)\leq\hat\nu^{-1}$ of the same lemma, we have $c(\hat\nu)\leq C\,\hat\nu^{-\nf{(F_++\zeta)}\gamma}$ for $0<\hat\nu\leq1$, and $c(\hat\nu)\leq1$ for $\hat\nu\geq1$. We use this with $\hat\nu=\nu l^{-\gamma}\geq(\nf rl)^\gamma$, and obtain $c(\nu l^{-\gamma})\leq C\,(\nf rl)^{-F_+-\zeta}\leq C\,r^{-\zeta}\,H\,l^{F_+}$ in both cases. Now~\eqref{e.CC.H} follows from~\eqref{e.moments.l}.

\paragraph{Physical units.} Let $\nu>0$ be fixed, and let $r_*$ be the triadic length with $r_*^\gamma\leq\nu<(3r_*)^\gamma$. For $n\geq0$ let
\begin{equation*}
\psi^{(n)}=3^{-\gamma n}\,\psi(3^n\,\cdot)\,,\qquad\nu_n=3^{-\gamma n}\,\nu\,,\qquad r_n=3^{-n}\,r_*\,,\qquad H_n=r_n^{-F_+}\,.
\end{equation*}
Then $\psi^{(n)}$ has the law of~$\psi$, the pair $(r_n,\nu_n)$ satisfies~\eqref{e.band}, and by Proposition~\ref{p.diffusion}\ref{i.scaling} the process $3^{-n}X_{3^{(2-\gamma)n}t}$ is the particle in the stream~$\psi^{(n)}$ with the molecular diffusivity~$\nu_n$. For almost every stream this holds for all $n\geq0$ and for all starting points at once. We call this the units of scale~$n$. Since $z-(2-\gamma)=F_+$, the time~$3^{nz}$ becomes
\begin{equation}\label{e.time.units}
3^{nz-(2-\gamma)n}=3^{nF_+}=r_*^{F_+}\,H_n\,.
\end{equation}
By the same proposition, under $\bP^{\psi,y}$ the process $X-y$ is the particle in the stream $\psi_y=\psi(y+\cdot)-\psi(y)$ that starts from the origin, and $\psi_y$ has the law of~$\psi$.

\begin{lemma}[Exit with a loss]\label{l.crude}
Let $\nu,\zeta>0$ and $0<N<\infty$. There is $C<\infty$ such that for all $T\geq1$, $\rho>0$ and $y\in\R^2$,
\begin{equation}\label{e.crude}
\E\,\bP^{\psi,y}\Bigl[\,\sup_{s\leq T}|X_s-y|\geq\rho\Bigr]\leq C\,\Bigl(\frac{T^{\nf{(1+F_+)}z+\zeta}}\rho\Bigr)^N\,.
\end{equation}
\end{lemma}

If $F\leq0$, then this is the correct order of the displacement, up to the factor~$T^\zeta$. If $F>0$, then it is too large by a fixed power of~$T$. In this case we use~\eqref{e.crude} only to neglect rare events.

\begin{proof}
By translation we may assume that $y=0$. The left side of~\eqref{e.crude} is nondecreasing in~$T$, and the right side changes at most by a constant factor if $T$ stays in a bounded interval. So it suffices to prove~\eqref{e.crude} for all large~$T$. Let $n$ be the smallest integer with $3^{nz}\geq T$. For large~$T$ we have $r_n\leq\nf13$ and $\nu_n\leq1$. If $\rho\leq3^n\leq3\,T^{\nf1z}$, then the right side is at least one for a suitable~$C$. Let $\rho\geq3^n$. In the units of scale~$n$ the time~$T$ is at most $r_*^{F_+}H_n$, by~\eqref{e.time.units}. Let $\zeta'\in(0,1)$. By~\eqref{e.CC.H} the hypothesis~\eqref{e.exit.hyp} of Proposition~\ref{p.exit} holds with $\max(1,r_*^{F_+})\,r_n^{-\zeta'}H_n$ in place of~$H$. The proposition, with $\eps=\zeta'$ and the radius $3^{-n}\rho\geq1$, bounds the left side of~\eqref{e.crude} by
\begin{equation*}
C\,\Bigl(\frac{3^n\,(r_n^{-\zeta'}H_n)^{1+\zeta'}}\rho\Bigr)^N\leq C\,\Bigl(\frac{3^{n(1+(F_++\zeta')(1+\zeta'))}}\rho\Bigr)^N\,.
\end{equation*}
Since $3^n\leq3\,T^{\nf1z}$, this proves~\eqref{e.crude} if $\zeta'$ is small in terms of~$\zeta$.
\end{proof}

\paragraph{Fluctuations.} For a square~$S$ let $(w)_S$ be the mean of~$w$ over~$S$. Recall that for triadic $l\leq1$ the mesh squares of side~$l$ are the squares $l(k+[0,1]^2)$, $k\in\Z^2$.

\begin{lemma}[Fluctuations on small squares]\label{l.relax}
Let $0<\xi\leq1$ and $N<\infty$. For all small~$r$ and all~$\nu$ with~\eqref{e.band} the following holds outside an event of probability at most~$r^N$. For every mesh square $S\subset[-r^{-2},r^{-2}]^2$ of side~$l\leq1$ and every $w\in H^1(S)$ with $\cL_\nu w=f\in L^2(S)$ in~$S$,
\begin{equation}\label{e.relax}
\int_S|w-(w)_S|^2\leq r^{-\xi}\Bigl(T_l\ \nu\int_S|\nabla w|^2+T_l^2\int_Sf^2\Bigr)\,,
\end{equation}
and the same is true with $-\psi$ in place of~$\psi$.
\end{lemma}

\begin{proof}
There are at most $C\,r^{-6}$ mesh squares of side $l\in[r,1]$ in the large square. By~\eqref{e.CC.H} with $\zeta=\nf\xi6$, Chebyshev's inequality with a large moment, and a sum over these squares, we have
\begin{equation}\label{e.CC.good}
|\CC_\nu(S)|\leq r^{-\nf\xi3}\,l^{-2}\,T_l
\end{equation}
for all of them, outside an event of probability at most~$r^N$. For $l<r$ this holds always, since $|\CC_\nu(S)|\leq\nu^{-1}\leq r^{-\gamma}$. By~\eqref{e.H.T} the function $l^{-2}T_l$ increases at most by the factor~$3^{i\sigma}$ if $l$ is replaced by~$3^{-i}l$. Since $\sigma<1$, the geometric sums in~\eqref{e.BK} give first $\mathsf B_\nu(S)\leq3\,(r^{-\nf\xi3}l^{-2}T_l)^{\nf12}$ and then $\mathsf K_\nu(S)\leq9\,(r^{-\nf\xi3}l^{-2}T_l)^{\nf12}$ for all mesh squares. We insert this into~\eqref{e.source.osc}, with $-f$ in place of~$f$, take squares, and absorb the constant into a power of~$r$. The bound~\eqref{e.CC.good} is the same for $\psi$ and~$-\psi$ by Lemma~\ref{l.unconstrained}.
\end{proof}

\paragraph{Pointwise bounds.} Let $w\in H^1(B_\rho(x))$ be nonnegative and continuous with $\cL_\nu w\geq0$ in~$B_\rho(x)$. The function $w(x+\rho\,\cdot)$ has the same properties in~$B_1$, for the stream~$\psi(x+\rho\,\cdot)$ and the same~$\nu$. So Lemma~\ref{l.moser} gives
\begin{equation}\label{e.moser.scaled}
w(x)\leq C\,\bigl(1+\nu^{-1}\osc_{B_\rho(x)}\psi\bigr)^C\,\rho^{-1}\,\|w\|_{L^2(B_\rho(x))}\,.
\end{equation}
We use this for the functions $w(x)=\bE^{\psi,x}[e^{-\lambda\tau_\Lambda}]$ of Proposition~\ref{p.diffusion}\ref{i.killed}. They are continuous in~$\Lambda$, they satisfy $0\leq w\leq1$ and $\cL_\nu w=\lambda w\geq0$, and
\begin{equation}\label{e.exit.laplace}
\bP^{\psi,x}\bigl[\tau_\Lambda\leq\lambda^{-1}\bigr]\leq e\,w(x)\,.
\end{equation}

\subsection{The cost density against squares of functions}\label{s.exit.trace}

The next lemma is deterministic. It bounds the integral of~$w^2$ against a density~$\cE$, although we know nothing about the places where $\cE$ is large. The assumptions compare the two quantities on every square. For $\lambda>0$ and a set~$A$ let
\begin{equation}\label{e.W}
\mathcal W(A)=\int_A\bigl(\lambda w^2+\nu|\nabla w|^2\bigr)\,.
\end{equation}

\begin{lemma}\label{l.trace}
Let $0<\sigma<\beta<\gamma$ and $z=2-\sigma$. Let $r\leq l_0\leq1$ be triadic, let $\nu\geq r^\gamma$, $H\geq1$, $K\geq1$, and let $\lambda>0$ satisfy $\nf19\leq\lambda Hl_0^z\leq1$. Let $S_0$ be a mesh square of side~$l_0$, $w\in H^1(S_0)$, and let $\cE\geq0$ be a bounded function on~$S_0$ such that $\cE\leq K\,r^{3\gamma-2}$ and
\begin{equation}\label{e.trace.hyp}
\int_S\cE\leq K\,H^{-1}\,l^\beta\,,\qquad\int_S|w-(w)_S|^2\leq K\,H\,l^z\,\mathcal W(S)
\end{equation}
for all mesh squares $S\subset S_0$ of side~$l\in[r,l_0]$. Then
\begin{equation}\label{e.trace}
\int_{S_0}\cE\,w^2\leq C\,K^2\,l_0^{\beta-\sigma}\ \mathcal W(S_0)\,,
\end{equation}
where $C$ depends only on $\beta$, $\sigma$ and~$\gamma$.
\end{lemma}

The condition on~$\lambda$ means that $l_0$ is comparable to the distance which the particle should travel in the time~$\nf1\lambda$.

\begin{proof}
For triadic $l\in[r,l_0]$ let $\Pi_lw$ be the function that is equal to~$(w)_S$ on every mesh square $S\subset S_0$ of side~$l$. We estimate the terms of the decomposition
\begin{equation*}
w=\Pi_{l_0}w+\sum_{r<l\leq l_0}\bigl(\Pi_{\nf l3}w-\Pi_lw\bigr)+\bigl(w-\Pi_rw\bigr)
\end{equation*}
in the norm of $L^2(S_0,\cE\,dx)$.

\emph{The mean.} By the Cauchy--Schwarz inequality and the first bound in~\eqref{e.trace.hyp},
\begin{equation*}
\int_{S_0}\cE\,|\Pi_{l_0}w|^2\leq K\,H^{-1}\,l_0^\beta\cdot l_0^{-2}\int_{S_0}w^2\leq K\,(\lambda H)^{-1}\,l_0^{\beta-2}\,\mathcal W(S_0)\leq9\,K\,l_0^{\beta-\sigma}\,\mathcal W(S_0)\,.
\end{equation*}
In the last step we used that $(\lambda H)^{-1}\leq9\,l_0^z$ and $z-2=-\sigma$.

\emph{The differences.} Let $S\subset S_0$ have side $l\in(r,l_0]$, and let $S'\subset S$ have side~$\nf l3$. Then $|(w)_{S'}-(w)_S|^2\leq9\,l^{-2}\int_{S'}|w-(w)_S|^2$. We multiply by $\int_{S'}\cE\leq K\,H^{-1}\,l^\beta$ and sum over the nine squares~$S'$. By the second bound in~\eqref{e.trace.hyp},
\begin{equation*}
\int_S\cE\,\bigl|\Pi_{\nf l3}w-\Pi_lw\bigr|^2\leq9\,K\,H^{-1}\,l^{\beta-2}\int_S|w-(w)_S|^2\leq9\,K^2\,l^{\beta-\sigma}\,\mathcal W(S)\,.
\end{equation*}
The two factors~$H$ have cancelled. We sum over~$S$, take the square root, and sum over~$l$. Since $\beta>\sigma$, the sum of $l^{\nf{(\beta-\sigma)}2}$ over $l\leq l_0$ is a convergent geometric series, which is at most $C\,l_0^{\nf{(\beta-\sigma)}2}$.

\emph{The remainder.} On a square of side~$r$ we use the supremum of~$\cE$ and the Poincar\'e inequality. Since $\nu\geq r^\gamma$,
\begin{equation*}
\int_{S_0}\cE\,|w-\Pi_rw|^2\leq C\,K\,r^{3\gamma-2}\cdot r^2\int_{S_0}|\nabla w|^2\leq C\,K\,r^{2\gamma}\,\mathcal W(S_0)\,,
\end{equation*}
and $r^{2\gamma}\leq l_0^{\beta-\sigma}$, because $r\leq l_0\leq1$ and $\beta-\sigma<2\gamma$. The triangle inequality in $L^2(S_0,\cE\,dx)$ gives~\eqref{e.trace}.
\end{proof}

\subsection{One ring}\label{s.exit.ring}

Let $F>0$, so that $\sigma<\gamma$. The next lemma says that a barrier keeps the particle inside the ring up to the time~$r^\delta H$, where $\delta>0$ is as small as we want. It concerns a fixed stream, and all starting points that are well inside the ring.

\begin{lemma}\label{l.ring}
Let $F>0$, $0<\delta\leq1$ and $N<\infty$. There are $\beta\in(0,\gamma)$ and $\xi\in(0,1]$ with the following property. Let $r$ be small, and let $\nu$ satisfy~\eqref{e.band}. Suppose that the event~$\cR'$ of Proposition~\ref{p.barrier}\ref{i.barrier.local} for $\beta$ and~$\xi$ occurs, that the conclusion of Lemma~\ref{l.relax} holds with this~$\xi$, and that $\osc_{[-2,2]^2}\psi\leq r^{-1}$. Then
\begin{equation}\label{e.ring.exit}
\bP^{\psi,y}\Bigl[\,\sup_{s\leq r^\delta H}|X_s|\geq3\Bigr]\leq r^N\qquad\text{for all }|y|\leq\tfrac14\,.
\end{equation}
\end{lemma}

\begin{proof}
Let $\Lambda=(-2,2)^2$, $\lambda=r^{-\delta}H^{-1}$ and $w(x)=\bE^{\psi,x}[e^{-\lambda\tau_\Lambda}]$. A particle that starts from~$y$ leaves~$\Lambda$ before it reaches the circle of radius three, and by~\eqref{e.exit.laplace} it suffices to bound~$w(y)$. Let $\mathcal W$ be the energy~\eqref{e.W} of~$w$. The plan is to show that on~$Q_0$, where $V=1$, the energy is smaller by an exponential factor than in a neighbourhood of~$3Q_0$, and to use a crude bound for the latter.

\emph{The parameters.} Let $\beta=\frac12(\gamma+\sigma)$ and $\xi=\nf{\delta(\beta-\sigma)}{(8z)}$. Let $l_0$ be the largest triadic number with $l_0^z\leq r^\delta$. Since $\delta<z$ and $3^z<9$, for small~$r$ we have $r\leq l_0\leq\nf13$ and $\nf19\leq\lambda Hl_0^z\leq1$, and
\begin{equation}\label{e.l0}
l_0^{\beta-\sigma}\leq r^{\nf{\delta(\beta-\sigma)}z}=r^{8\xi}\,.
\end{equation}
Let $V$ and~$q$ be the pair of Proposition~\ref{p.barrier}, let $\cE=\cE_\nu(V,q)$, and let $k=r^{-\xi}$.

\emph{The local estimate.} Let $U$ be the union of all mesh squares of side~$l_0$ that meet~$3Q_0$. Then $U\subset[-\nf{11}6,\nf{11}6]^2$. Let $S_0$ be one of these squares. By~\eqref{e.barrier.local} the density~$\cE$ satisfies the assumptions of Lemma~\ref{l.trace} with $K=C\,r^{-\xi}$. For $w$ we use~\eqref{e.relax} with $f=\lambda w$. If $S\subset S_0$ has side $l\in[r,l_0]$, then $T_l=H\,l^z$ and $\lambda T_l\leq1$, and hence $T_l^2\lambda^2w^2\leq T_l\lambda w^2$. So the second bound in~\eqref{e.trace.hyp} also holds. By Lemma~\ref{l.trace} and~\eqref{e.l0},
\begin{equation}\label{e.local.used}
\int_{S_0}\cE\,w^2\leq C\,r^{6\xi}\,\mathcal W(S_0)\,.
\end{equation}

\emph{The test.} Let $g(v)=e^{kv}-1$ for $v\in[0,1]$. The function $g(V)^2w$ belongs to~$H^1_0(\Lambda)$, because $V$ has compact support in~$\Lambda$. We test the equation $\cL_\nu w=\lambda w$ with it. Since $J\nabla w\cdot\nabla w=0$ and $J\nabla w\cdot\nabla V=-J\nabla V\cdot\nabla w$,
\begin{align*}
\int_\Lambda g(V)^2\bigl(\lambda w^2+\nu|\nabla w|^2\bigr)&=-2\int_\Lambda g(V)\,g'(V)\,w\,\bigl(\nu\nabla V-\psi J\nabla V\bigr)\cdot\nabla w\\
&=-2\int_\Lambda g(V)\,g'(V)\,w\,\bigl(\nu\nabla V+q-\psi J\nabla V\bigr)\cdot\nabla w\,.
\end{align*}
The second equality holds because $w$ is bounded, $2w\nabla w=\nabla(w^2)$, and the compactly supported field $g(V)g'(V)q$ is divergence-free by~\eqref{e.barrier.flux}. By the definition~\eqref{e.cost} of the cost, $|\nu\nabla V+q-\psi J\nabla V|^2\leq2\nu\,\cE$. We use the inequality $2ab\leq\frac12a^2+2b^2$ with $a=\nu^{\nf12}g(V)|\nabla w|$ and absorb half of the gradient term. This gives
\begin{equation}\label{e.weighted}
\int_\Lambda g(V)^2\bigl(\lambda w^2+\nu|\nabla w|^2\bigr)\leq8\int_\Lambda g'(V)^2\,\cE\,w^2=8\,k^2\int_Ue^{2kV}\cE\,w^2\,.
\end{equation}
In the last step we used that $\cE=0$ outside~$3Q_0\subset U$.

\emph{The weight on small squares.} By Proposition~\ref{p.barrier}\ref{i.barrier.local} and~\eqref{e.l0}, the oscillation of~$kV$ on a square~$S_0$ of side~$l_0$ is at most $C\,r^{-\xi}\,l_0^\beta\leq C\,r^{7\xi}\leq1$. So we may multiply~\eqref{e.local.used} by the maximum of~$e^{2kV}$ on~$S_0$, and put the weight inside the integral on the right at the cost of the factor~$e^2$. Let $\mathcal W_k=\int_Ue^{2kV}(\lambda w^2+\nu|\nabla w|^2)$. We sum over the squares $S_0\subset U$ and obtain
\begin{equation*}
\int_Ue^{2kV}\cE\,w^2\leq C\,r^{6\xi}\,\mathcal W_k\,.
\end{equation*}
Since $e^{2kV}\leq4\,g(V)^2+4$, the bound~\eqref{e.weighted} implies
\begin{equation*}
\mathcal W_k\leq C\,k^2\,r^{6\xi}\,\mathcal W_k+4\,\mathcal W(U)=C\,r^{4\xi}\,\mathcal W_k+4\,\mathcal W(U)\,.
\end{equation*}
For small~$r$ the factor $C\,r^{4\xi}$ is less than~$\nf12$, and $\mathcal W_k$ is finite. Hence $\mathcal W_k\leq8\,\mathcal W(U)$. On $Q_0\subset U$ the weight is~$e^{2k}$, and so
\begin{equation}\label{e.agmon}
\lambda\int_{Q_0}w^2\leq8\,e^{-2k}\,\mathcal W(U)\,.
\end{equation}

\emph{Conclusion.} We test the equation with $\chi^2w$, where $\chi\in C_c^\infty(\Lambda)$ is fixed and equal to one on~$[-\nf{11}6,\nf{11}6]^2$, after replacing $\psi$ by $\psi-\psi(0)$, which does not change the equation. Since $0\leq w\leq1$ and $\nu\geq r^\gamma$,
\begin{equation*}
\mathcal W(U)\leq C\,\nu^{-1}\bigl(\nu+\osc_\Lambda\psi\bigr)^2\int_\Lambda w^2\leq C\,r^{-3}\,.
\end{equation*}
Moreover $\lambda^{-1}\leq H\leq r^{-1}$. If $|y|\leq\nf14$, then $B_{\nf14}(y)\subset Q_0$. By~\eqref{e.moser.scaled} and~\eqref{e.agmon},
\begin{equation*}
w(y)\leq C\,\bigl(1+r^{-\gamma-1}\bigr)^C\Bigl(\int_{Q_0}w^2\Bigr)^{\nf12}\leq r^{-C}\,e^{-k}\,,\qquad k=r^{-\xi}\,.
\end{equation*}
This is less than $e^{-1}r^N$ if $r$ is small.
\end{proof}

The use of an exponential weight is the method of Agmon~\cite{Agmon}. The proof would fail for $F=0$. Then $\sigma=\gamma$, and there is no exponent~$\beta$ between $\sigma$ and~$\gamma$.

\subsection{Many nested rings}\label{s.exit.nested}

We now prove the bound for the exit from large disks, in physical units and with a loss of a small power of the radius.

\begin{lemma}\label{l.enclosure}
Let $\nu>0$, $0<\theta\leq1$ and $N<\infty$. For almost every stream and all sufficiently large~$n$,
\begin{equation}\label{e.enclosure}
\sup_{|y|\leq3^n}\bP^{\psi,y}\Bigl[\,\sup_{s\leq3^{nz}}|X_s|\geq3^{n(1+\theta)}\Bigr]\leq3^{-nN}\,.
\end{equation}
\end{lemma}

\begin{proof}[Proof for $F>0$]
We apply Lemma~\ref{l.ring} in the units of scale~$j$, for some~$j$ between $(1+\nf\theta2)n$ and $(1+\theta)n$. Let $\delta=\nf\theta4$, and let $\beta$ and~$\xi$ be the numbers of Lemma~\ref{l.ring} for this~$\delta$ and with $N+1$ in place of~$N$.

\emph{The conditions which hold at all large scales.} The conclusion of Lemma~\ref{l.relax} with this~$\xi$, for the triple $(\psi^{(j)},\nu_j,r_j)$, fails with a probability of at most~$r_j^2$ if $j$ is large. By Lemma~\ref{l.support} and Chebyshev's inequality, the probability that the oscillation of~$\psi^{(j)}$ on $[-2,2]^2$ is larger than~$r_j^{-1}$ is at most~$C\,r_j^2$. These probabilities are summable. By the Borel--Cantelli lemma, almost surely both conditions hold for all large~$j$.

\emph{One barrier among many rings.} Let $\mathcal A_j$ be the event that $\cR'$ occurs for the stream~$\psi^{(j)}$. The probability $p=\P[\mathcal A_j]\geq\frac12\P[\cR]$ is positive and does not depend on~$j$. The event~$\mathcal A_j$ depends only on the increments of~$\psi$ in $\{\frac12\,3^j\leq|x|\leq\frac32\,3^j\}$, which is contained in $\{3^{j-1}\leq|x|\leq3^{j+1}\}$. Let $J_n$ be the set of integers~$j$ with
\begin{equation*}
\bigl(1+\tfrac\theta2\bigr)\,n\leq j\leq(1+\theta)\,n-1\,.
\end{equation*}
It has at least $\frac12\theta n-2$ elements. By Lemma~\ref{l.product}\ref{i.product.annuli} with $a=2$ there is $q<\infty$, which does not depend on~$n$, such that
\begin{equation}\label{e.all.fail}
\P\Bigl[\,\bigcap_{j\in J_n}\mathcal A_j^c\Bigr]\leq(1-p)^{\nf{|J_n|}q}\leq C\,e^{-cn}\,.
\end{equation}
This is summable over~$n$. So almost surely, for every large~$n$, at least one of the events $\mathcal A_j$ with $j\in J_n$ occurs.

\emph{The scales.} Fix such a stream, a large~$n$, and such a $j\in J_n$. We apply Lemma~\ref{l.ring} to $\psi^{(j)}$, $\nu_j$ and~$r_j$. The starting points $|y|\leq3^n$ satisfy $|y|\leq\frac14\,3^j$. The time $r_j^\delta H_j$ in the units of scale~$j$ is the physical time
\begin{equation*}
3^{(2-\gamma)j}\,r_j^{\delta-F}=r_*^{\delta-F}\,3^{(z-\delta)j}\geq3^{nz}\,,
\end{equation*}
if $n$ is large, because $(1+\nf\theta2)(z-\nf\theta4)\geq z+\nf\theta8$ for $z\geq1$ and $\theta\leq1$. Finally, $3\cdot3^j\leq3^{(1+\theta)n}$. Therefore the left side of~\eqref{e.enclosure} is at most the bound in~\eqref{e.ring.exit}, which is $r_j^{N+1}\leq r_*^{N+1}\,3^{-n(N+1)}\leq3^{-nN}$.
\end{proof}

The rings have to surround all starting points, and so there is only one of them at each scale. Our bound for the probability in~\eqref{e.all.fail} is therefore only a small negative power of the radius~$3^n$. This suffices for almost every stream, but it does not give a good bound for the average over the streams.

\begin{proof}[Proof for $F\leq0$]
Now $F_+=0$, and Lemma~\ref{l.crude} loses only a small power. It concerns one starting point and the average over the streams. We obtain all starting points from the pointwise bound~\eqref{e.moser.scaled}.

Let $R=3^n$, let $\Lambda$ be the open square with centre zero and side~$R^{1+\theta}$, and let $w(y)=\bE^{\psi,y}[e^{-\lambda\tau_\Lambda}]$ with $\lambda=R^{-z}$. Since $|X_s|\geq R^{1+\theta}$ implies $\tau_\Lambda\leq s$, the probability in~\eqref{e.enclosure} is at most~$e\,w(y)$. Let $T=R^{z(1+\nf\theta4)}$. Then
\begin{equation*}
w(y)\leq\bP^{\psi,y}[\tau_\Lambda\leq T]+\exp\bigl(-R^{\nf{z\theta}4}\bigr)\,.
\end{equation*}
If $|y|\leq2R$ and $R$ is large, then a particle that starts from~$y$ and leaves~$\Lambda$ has travelled at least the distance~$\frac14R^{1+\theta}$. We use Lemma~\ref{l.crude} with~$\zeta$ so small that $T^{\nf1z+\zeta}\leq R^{1+\nf\theta2}$. It shows that $\E[w(y)]\leq R^{-N'}$ for every~$N'$, if $R$ is large in terms of~$N'$, uniformly for $|y|\leq2R$. So the same holds for the expectation of $\int_{B_{2R}}w$. By Markov's inequality and the Borel--Cantelli lemma, for almost every stream $\int_{B_{2R}}w\leq R^{-N'}$ for all large $R=3^n$, for every~$N'$. By Lemma~\ref{l.tails} we also have $\osc_{B_{2R}}\psi\leq R$ for all large~$R$. We apply~\eqref{e.moser.scaled} in the disks~$B_R(y)$ with $|y|\leq R$ and use that $w^2\leq w$:
\begin{equation*}
\sup_{|y|\leq R}w(y)\leq C\,\bigl(1+\nu^{-1}R\bigr)^C\,R^{-1}\,\Bigl(\int_{B_{2R}}w\Bigr)^{\nf12}\leq R^{C-\nf{N'}2}\,.
\end{equation*}
We choose $N'$ large in terms of~$N$ and of the absolute constant in the exponent.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.motion}\ref{i.exit}]
Let $\eps>0$, and fix a stream for which~\eqref{e.enclosure} holds for some rational $\theta\in(0,1]$ with $\theta<\frac12z\eps$, for every integer~$N$ and all $n\geq n_0(N)$. For large~$t$ let $n$ be the smallest integer with $3^n\geq t^{\nf1z}$. Then
\begin{equation*}
3^{nz}\geq t\qquad\text{and}\qquad3^{n(1+\theta)}\leq\bigl(3\,t^{\nf1z}\bigr)^{1+\theta}\leq\tfrac12\,t^{\nf1z+\nf\eps2}\,.
\end{equation*}
If $|y|\leq t^{\nf1z}$ and $|X_s-y|\geq t^{\nf1z+\nf\eps2}$, then $|X_s|\geq\frac12\,t^{\nf1z+\nf\eps2}$. So by~\eqref{e.enclosure}, for every~$N$ and all $t\geq t_0(N)$,
\begin{equation}\label{e.exit.N}
\sup_{|y|\leq t^{\nf1z}}\bP^{\psi,y}\Bigl[\,\sup_{s\leq t}|X_s-y|\geq t^{\nf1z+\nf\eps2}\Bigr]\leq3^{-nN}\leq t^{-\nf N2}\,.
\end{equation}
With $N=2$ this is the first bound in~\eqref{e.exit}.

\emph{Moments.} It suffices to consider integers~$p$. Let $M_t=\sup_{s\leq t}|X_s|$, for the particle that starts from the origin. We integrate the tail in Lemma~\ref{l.crude}, with $\zeta=1$ and $N=2p+1$. Since $\nf{(1+F_+)}z+1\leq3$, this gives $\E\,\bE^{\psi,0}[M_T^{2p}]\leq C\,T^{6p}$ for $T\geq1$. By Markov's inequality and the Borel--Cantelli lemma along the times $T=3^{nz}$, for almost every stream $\bE^{\psi,0}[M_T^{2p}]\leq T^{6p+1}$ for all large~$T$ of this form. The smallest such $T\geq t$ is at most~$9t$. By the Cauchy--Schwarz inequality and~\eqref{e.exit.N} with $N=4(6p+1)$,
\begin{equation*}
\bE^{\psi,0}\bigl[M_t^p\bigr]\leq t^{(\nf1z+\nf\eps2)p}+\bigl((9t)^{6p+1}\bigr)^{\nf12}\,t^{-(6p+1)}\leq t^{(\nf1z+\eps)p}
\end{equation*}
for all large~$t$. This is the second bound in~\eqref{e.exit}.
\end{proof}

\subsection{The density at every time for $F\geq0$}\label{s.exit.density}

We bound the density of the particle in~$L^2$ at every time which is at most a multiple of~$H$, in normalized units. For the averages of the density over time intervals of length~$h$, the equation has a source of size~$\nf1h$. So Lemma~\ref{l.relax} controls their fluctuations on squares with $T_l\ll h$. To return to the density itself we have to compare averages over intervals of the lengths $h$ and~$2h$ for all small~$h$. The fluctuations of the difference are again controlled by Lemma~\ref{l.relax}, but its means are not. We control the means by testing the heat equation with a barrier inside each square. By the next lemma, there is such a barrier in every square, at a cost that is comparable with $\nf{l^2}{T_l}$ up to a small loss.

\begin{lemma}[A barrier in every square]\label{l.tests}
Let $F\geq0$, $0<\xi\leq1$ and $N<\infty$. For all small~$r$ and all~$\nu$ with~\eqref{e.band} the following holds outside an event of probability at most~$r^N$. For every mesh square $S\subset[-r^{-2},r^{-2}]^2$ of side $l\leq1$ there are a smooth function~$V$ and a bounded vector field~$q$ with $\nabla\cdot q=0$, both with compact support in the interior of~$S$, such that $0\leq V\leq1$ and
\begin{equation}\label{e.tests}
\int_SV\geq r^\xi\,l^2\,,\qquad\int_S\cE_\nu(V,q)\leq r^{-\xi}\,\frac{l^2}{T_l}\,.
\end{equation}
\end{lemma}

\begin{proof}
Let $0<\zeta<\min(\nf\xi{10},\nf\gamma2)$. By~\eqref{e.H.T}, $\nf{l^2}{T_l}$ is the larger one of $r^\gamma$ and $r^F\,l^\sigma$. If $l$ is not much larger than~$r$, we use the first bound and an arbitrary smooth function. Otherwise we use the second one, and we find a barrier among many small squares inside~$S$.

\emph{Squares of side $l<r^{1-2\zeta}$.} By Lemma~\ref{l.support} and Chebyshev's inequality with a large moment, outside an event of probability at most $\frac12r^N$, on every mesh square of side one in the large square the stream has a H\"older seminorm with exponent~$\gamma-\zeta$ of at most~$r^{-\zeta}$. Fix $V_1\in C_c^\infty((0,1)^2)$ with $0\leq V_1\leq1$ and $\int V_1\geq\nf14$. For $S=x_0+[0,l]^2$ let $V=V_1(\nf{(\cdot-x_0)}l)$ and $q=\psi(x_0)J\nabla V$. Then
\begin{equation*}
\int_S\cE_\nu(V,q)\leq C\,\bigl(\nu+\nu^{-1}(\osc_S\psi)^2\bigr)\leq C\,\bigl(r^\gamma+r^{-\gamma}\,r^{-2\zeta}\,r^{2(1-2\zeta)(\gamma-\zeta)}\bigr)\leq C\,r^{\gamma-8\zeta}\,,
\end{equation*}
which is less than $r^{-\xi}\,r^\gamma\leq r^{-\xi}\,\nf{l^2}{T_l}$ for small~$r$. This is one event for all these squares, although their sides are arbitrarily small.

\emph{Larger squares: the places.} Let $l\geq r^{1-2\zeta}$. Let $\xi_0=\frac12\min(\gamma,1-\gamma)$ be the exponent of Lemma~\ref{l.decay}, let $m$ be the integer part of~$r^{-\zeta\xi_0}$, and let $s$ be the largest triadic number with $s\leq r^\zeta\,l$. On the horizontal segment of length~$\nf l2$ in the middle of~$S$ we choose points $c_1,\ldots,c_m$ with mutual distances of at least~$\nf l{(2m)}$. For small~$r$ the squares $c_i+[-\frac32s,\frac32s]^2$ lie in the interior of~$S$. In the units $x=c_i+s\,x'$ the stream is $\psi_i=s^{-\gamma}(\psi(c_i+s\,\cdot)-\psi(c_i))$, which has the law of~$\psi$, the molecular diffusivity is $s^{-\gamma}\nu$, and the pair $(\nf rs,s^{-\gamma}\nu)$ satisfies~\eqref{e.band}. Since $s\geq\frac13\,r^{1-\zeta}$, the length $\nf rs\leq3\,r^\zeta$ is small. Let $\mathcal A_i$ be the event~$\cR'$ of Proposition~\ref{p.barrier}\ref{i.barrier.local} for~$\psi_i$, with $\beta=\nf\gamma2$ and with~$\nf\xi2$ in place of~$\xi$. Its probability~$p>0$ does not depend on $i$, $r$ and~$S$.

\emph{Larger squares: the probability.} We apply Lemma~\ref{l.product}\ref{i.product.squares} to the $m$ squares of side~$3s$. The mutual distances of their centres are at least $3ks$ with
\begin{equation*}
k=\frac l{6ms}\geq\frac{r^{-\zeta}}{6m}\geq\frac{r^{-\zeta(1-\xi_0)}}6\geq20\,,\qquad m^{1-\xi_0}\,k^{-2\xi_0}\leq C\,m^{1+\xi_0}\,r^{2\zeta\xi_0}\leq C\,r^{\zeta\xi_0(1-\xi_0)}\leq C\,.
\end{equation*}
So the inequality applies with an exponent~$q_0$ that is bounded uniformly in~$r$, and the probability that none of the events~$\mathcal A_i$ occurs is at most $(1-p)^{\nf m{q_0}}\leq\exp(-c\,r^{-\zeta\xi_0})$. This is smaller than every power of~$r$, and there are at most $C\,r^{-6}$ squares~$S$.

\emph{Larger squares: the cost.} If $\mathcal A_i$ occurs, let $(V_i,q_i)$ be the pair of Proposition~\ref{p.barrier} for~$\psi_i$, and let
\begin{equation*}
V(x)=V_i\Bigl(\frac{x-c_i}s\Bigr)\,,\qquad q(x)=s^{\gamma-1}\,q_i\Bigl(\frac{x-c_i}s\Bigr)+\psi(c_i)\,J\nabla V(x)\,.
\end{equation*}
Then $q$ is divergence-free, and $V=1$ on a square of side~$s$, so that $\int_SV\geq s^2\geq\frac19\,r^{2\zeta}\,l^2\geq r^\xi\,l^2$. At corresponding points, $q-\psi J\nabla V$ is equal to $s^{\gamma-1}(q_i-\psi_iJ\nabla V_i)$. Hence the cost density is $s^{\gamma-2}$ times the one of~$(V_i,q_i)$, and by~\eqref{e.barrier.local}, applied to nine squares of side one which cover~$3Q_0$,
\begin{equation*}
\int_S\cE_\nu(V,q)\leq C\,s^\gamma\,\Bigl(\frac rs\Bigr)^{F-\nf\xi2}=C\,r^F\,s^\sigma\,\Bigl(\frac sr\Bigr)^{\nf\xi2}\leq C\,r^{-\nf\xi2}\,r^F\,l^\sigma\leq r^{-\xi}\,\frac{l^2}{T_l}\,.
\end{equation*}
Here we used that $\sigma=\gamma-F$, since $F\geq0$, and that $r^F\,l^\sigma\leq\nf{l^2}{T_l}$.
\end{proof}

If $F<0$ and $l$ is much larger than~$r$, then this proof gives a bound for the cost which is larger than $\nf{l^2}{T_l}=l^\gamma$ by a power of~$\nf lr$. This is why we assume that $F\geq0$.

\begin{proposition}[The density at every time]\label{p.density}
Let $F\geq0$, $C_0\geq1$ and $0<\delta\leq\frac1{10}$. There is $C<\infty$ such that for all small~$r$ and all~$\nu$ with~\eqref{e.band} the following holds outside an event of probability at most~$r^2$. With $\Lambda=(-r^{-2},r^{-2})^2$, for all $x\in\Lambda$ and all $t\in(0,C_0H]$,
\begin{equation}\label{e.density.L2}
\|p_t^\Lambda(x,\cdot)\|_{L^2(\Lambda)}\leq C\,r^{-5\delta}\,\Bigl(\frac Ht\Bigr)^{\nf1z}\,.
\end{equation}
\end{proposition}

For $t=H$ the right side is almost bounded. Suppose that, with probability at least~$\nf12$, the particle is in a given set at a time of order~$H$ and has not left~$\Lambda$ before. Then the area of this set is at least of order one, up to a small power of~$r$. The exceptional event does not depend on~$x$ and~$t$. For this reason there will be no union over times.

\begin{proof}
Let $\xi=\nf\delta9$. We exclude the events of Lemmas~\ref{l.relax} and~\ref{l.tests} for this~$\xi$ and $N=3$. The rest of the proof is deterministic. In it $C$ does not depend on $x$, $t$, $r$ and~$\nu$, and $r$ is small in terms of $\delta$ and~$C_0$. Fix $x$ and~$t$, let $\|\cdot\|$ be the norm of~$L^2(\Lambda)$, let $u(s)=p_s^\Lambda(x,\cdot)$, and let $\cL_\nu^*=\nabla\cdot((\nu I-\psi J)\nabla\,\cdot\,)$. By Proposition~\ref{p.diffusion}\ref{i.killed}, $\partial_su=\cL_\nu^*u$ and $u(s)\in H^1_0(\Lambda)$ for almost every~$s$. Since $\psi$ is bounded on~$\Lambda$ and $J\nabla u\cdot\nabla u=0$,
\begin{equation}\label{e.energy.u}
\|u(b)\|^2+2\nu\int_{b'}^b\|\nabla u(s)\|^2\,ds=\|u(b')\|^2\qquad(0<b'<b)\,.
\end{equation}
Let $Y(s)=\|u(s)\|^2$, which is nonincreasing, and let
\begin{equation*}
Y_*=Y(\nf t2)\,,\qquad I=\bigl[\tfrac t2,\tfrac{3t}4\bigr]\,,\qquad\langle g\rangle=\Bigl(\avint_I\|g(s)\|^2\,ds\Bigr)^{\nf12}\,.
\end{equation*}
We will bound $Y(t)$ by a small multiple of~$Y_*$ plus the square of the right side of~\eqref{e.density.L2}, and then iterate. For $0<h\leq\nf t4$ let $A_hu(s)=\frac1h\int_s^{s+h}u$ be the average over a time interval of length~$h$. Then $A_hu(s)\in H^1_0(\Lambda)$ and $\cL_\nu^*A_hu(s)=\frac1h(u(s+h)-u(s))$. As before, $\Pi_lw$ is the function that is equal to~$(w)_S$ on every mesh square~$S$ of side~$l$. Up to a null set, $\Lambda$ is the union of the mesh squares of side~$l$ that are contained in~$\overline\Lambda$, for every triadic $l\leq1$, and below $S$ is always one of these squares.

\emph{Averages over $h$ and over~$2h$.} We claim that for $0<h\leq r^\delta t$, if $r^\delta\leq\nf18$,
\begin{equation}\label{e.halving}
\langle A_hu-A_{2h}u\rangle\leq C\,r^{-\nf{3\xi}2}\,\Bigl(\frac ht\Bigr)^{\nf13}\,Y_*^{\nf12}\,.
\end{equation}
Let $w=A_hu-A_{2h}u$. Since $A_{2h}u(s)$ is the mean of $A_hu(s)$ and~$A_hu(s+h)$, we have the two formulas
\begin{equation}\label{e.w.two}
w(s)=\tfrac12\bigl(A_hu(s)-A_hu(s+h)\bigr)=-\frac1{2h}\int_s^{s+h}\bigl(u(\tau+h)-u(\tau)\bigr)\,d\tau\,.
\end{equation}
For $s\in I$ all times that occur lie in $[\frac t2,t]$. By the first formula, $\|\nabla w(s)\|^2\leq\frac1{2h}\int_s^{s+2h}\|\nabla u\|^2$. We integrate over~$I$ and use~\eqref{e.energy.u}. This gives
\begin{equation}\label{e.w.data}
\avint_I\nu\|\nabla w\|^2\,ds\leq\frac4t\,\nu\int_{\nf t2}^t\|\nabla u\|^2\,ds\leq\frac{2Y_*}t\,,\qquad\|\cL_\nu^*w(s)\|\leq\frac{2\,Y_*^{\nf12}}h\,,
\end{equation}
where the second bound holds because $2h\,\cL_\nu^*w(s)=2u(s+h)-u(s)-u(s+2h)$.

\emph{Fluctuations.} Let $l\leq1$ be triadic. We apply~\eqref{e.relax}, for the stream~$-\psi$, to~$w(s)$ on every mesh square of side~$l$ in~$\overline\Lambda$, sum over the squares, and take the mean over~$I$. By~\eqref{e.w.data},
\begin{equation}\label{e.w.fluct}
\langle w-\Pi_lw\rangle^2\leq C\,r^{-\xi}\,\Bigl(\frac{T_l}t+\frac{T_l^2}{h^2}\Bigr)\,Y_*\,.
\end{equation}

\emph{Means.} Let $S$ be a mesh square of side~$l$ in~$\overline\Lambda$, and let $(V,q)$ be the pair of Lemma~\ref{l.tests}. We test the equation for~$u$ with~$V$, which does not depend on time. Since $q$ is divergence-free and has compact support in the interior of~$S$, $\int_Sq\cdot\nabla u=0$, and
\begin{equation*}
\frac d{d\tau}\int_SVu=-\int_S\nabla V\cdot(\nu I-\psi J)\nabla u=-\int_S\bigl(\nu\nabla V+\psi J\nabla V-q\bigr)\cdot\nabla u\,.
\end{equation*}
By the Cauchy--Schwarz inequality and~\eqref{e.tests},
\begin{equation}\label{e.flux.u}
\Bigl|\frac d{d\tau}\int_SVu\Bigr|^2\leq2\int_S\cE_\nu(V,q)\cdot\nu\int_S|\nabla u|^2\leq2\,r^{-\xi}\,\frac{l^2}{T_l}\ \nu\int_S|\nabla u(\tau)|^2\,.
\end{equation}
By the second formula in~\eqref{e.w.two}, $|\int_SVw(s)|$ is at most one half of the integral of $|\frac d{d\tau}\int_SVu|$ over $[s,s+2h]$. By~\eqref{e.flux.u} and the Cauchy--Schwarz inequality,
\begin{equation}\label{e.Vw}
\Bigl|\int_SVw(s)\Bigr|^2\leq r^{-\xi}\,\frac{l^2}{T_l}\ h\int_s^{s+2h}\nu\int_S|\nabla u|^2\,d\tau\,.
\end{equation}
On the other hand, $(w)_S\int_SV=\int_SVw-\int_SV(w-(w)_S)$. Since $\int_SV\geq r^\xi\,l^2$ and $0\leq V\leq1$,
\begin{equation*}
l^2\,|(w)_S|^2\leq2\,r^{-2\xi}\Bigl(l^{-2}\Bigl|\int_SVw\Bigr|^2+\int_S|w-(w)_S|^2\Bigr)\,.
\end{equation*}
We insert~\eqref{e.Vw}, sum over~$S$, take the mean over~$I$, and use~\eqref{e.energy.u} once more:
\begin{equation}\label{e.w.means}
\langle\Pi_lw\rangle^2\leq C\,r^{-3\xi}\,\frac{h^2}{T_l\,t}\,Y_*+2\,r^{-2\xi}\,\langle w-\Pi_lw\rangle^2\,.
\end{equation}

\emph{The choice of~$l$.} Since $\langle w\rangle^2=\langle\Pi_lw\rangle^2+\langle w-\Pi_lw\rangle^2$, the bounds \eqref{e.w.fluct} and~\eqref{e.w.means} give, for every triadic $l\leq1$,
\begin{equation*}
\langle w\rangle^2\leq C\,r^{-3\xi}\,\Bigl(\frac{T_l}t+\frac{T_l^2}{h^2}+\frac{h^2}{T_l\,t}\Bigr)\,Y_*\,.
\end{equation*}
The first two terms come from the dissipation and the source in the bound for the fluctuations, and they are small if $l$ is small; the third one comes from the means, and it is small if $l$ is large. We choose~$l$ such that the second and the third term are of the same order.

Let $l$ be the largest triadic number in $(0,1]$ with $T_l\leq h\,(\nf ht)^{\nf13}$. The right side of this condition is at most $r^{\nf{4\delta}3}\,C_0H$, which is less than $H=T_1$ for small~$r$. So $l<1$, and by~\eqref{e.T.properties} we have $T_l\geq\frac19\,h\,(\nf ht)^{\nf13}$. The three terms in the bracket are then at most $(\nf ht)^{\nf43}$, $(\nf ht)^{\nf23}$ and $9\,(\nf ht)^{\nf23}$, and \eqref{e.halving} follows. There is no lower bound for~$h$ here. If $h$ is very small, then the chosen~$l$ is less than~$r$, and Lemmas~\ref{l.relax} and~\ref{l.tests} apply to these squares too.

\emph{From averages to the density.} Let $h_0=r^\delta t$. Since $u$ is continuous in time with values in~$L^2(\Lambda)$, $A_hu\to u$ uniformly on~$I$ as $h\to0$. We sum~\eqref{e.halving} over $h=2^{-j}h_0$, $j\geq1$, and obtain
\begin{equation}\label{e.u.average}
\langle u-A_{h_0}u\rangle\leq C\,r^{\nf\delta3-\nf{3\xi}2}\,Y_*^{\nf12}\,.
\end{equation}

\emph{The long average.} Let $\bar u=\frac1t\int_{\nf t2}^tu$. Since $u\geq0$, we have $0\leq A_{h_0}u(s)\leq r^{-\delta}\,\bar u$ for $s\in I$. Moreover $\int_\Lambda\bar u\leq\frac12$, and by~\eqref{e.energy.u}
\begin{equation*}
\nu\,\|\nabla\bar u\|^2\leq\frac{Y_*}t\,,\qquad\|\cL_\nu^*\bar u\|=\frac1t\,\bigl\|u(t)-u(\nf t2)\bigr\|\leq\frac{2\,Y_*^{\nf12}}t\,.
\end{equation*}
Now let $l$ be the largest triadic number in~$(0,1]$ with $T_l\leq r^{4\delta}\,t$. As before $l<1$ and $T_l\geq\frac19\,r^{4\delta}\,t$ for small~$r$. By~\eqref{e.relax}, $\|\bar u-\Pi_l\bar u\|^2\leq C\,r^{4\delta-\xi}\,Y_*$. For the means we use that $\bar u\geq0$ and that its integral is at most one. By~\eqref{e.T.properties} and since $z\geq1$,
\begin{equation*}
\|\Pi_l\bar u\|^2=\sum_Sl^{-2}\Bigl(\int_S\bar u\Bigr)^2\leq l^{-2}\leq\Bigl(\frac H{T_l}\Bigr)^{\nf2z}\leq C\,r^{-8\delta}\,\Bigl(\frac Ht\Bigr)^{\nf2z}\,.
\end{equation*}
Therefore, for all $s\in I$,
\begin{equation}\label{e.long.average}
\|A_{h_0}u(s)\|\leq r^{-\delta}\,\|\bar u\|\leq C\,r^{\delta-\nf\xi2}\,Y_*^{\nf12}+C\,r^{-5\delta}\,\Bigl(\frac Ht\Bigr)^{\nf1z}\,.
\end{equation}

\emph{Iteration.} Since $Y$ is nonincreasing, $Y(t)^{\nf12}\leq\langle u\rangle$. With $\xi=\nf\delta9$ the powers of~$r$ in front of $Y_*^{\nf12}$ in \eqref{e.u.average} and~\eqref{e.long.average} are at most~$r^{\nf\delta6}$. So for all $t\in(0,C_0H]$
\begin{equation*}
Y(t)^{\nf12}\leq C\,r^{\nf\delta6}\,Y(\nf t2)^{\nf12}+C\,r^{-5\delta}\,\Bigl(\frac Ht\Bigr)^{\nf1z}\,.
\end{equation*}
Let $r$ be so small that $C\,r^{\nf\delta6}\leq\nf18$. We use this inequality successively at the times $t$, $\nf t2$, $\nf t4$, and so on. Since $2^{\nf1z}\leq2$, after $n$ steps we have
\begin{equation*}
Y(t)^{\nf12}\leq C\,r^{-5\delta}\,\Bigl(\frac Ht\Bigr)^{\nf1z}\,\sum_{i\geq0}\Bigl(\frac28\Bigr)^i+8^{-n}\,Y(2^{-n}t)^{\nf12}\,.
\end{equation*}
By Proposition~\ref{p.diffusion}\ref{i.kernel}, we have $Y(s)\leq\sup_yp_s(x,y)\leq C\,(\nu s)^{-1}$. So the last term is at most a multiple of $8^{-n}\,2^{\nf n2}\,(\nu t)^{-\nf12}$. For fixed $\nu$ and~$t$ it tends to zero as $n\to\infty$.
\end{proof}

\subsection{Spreading and occupation}\label{s.exit.spreading}

We return to physical units and complete the proof of Proposition~\ref{p.motion}. First let $F\geq0$, and let $\Lambda_n=(-r_n^{-2},r_n^{-2})^2$. We need that the particle does not leave~$\Lambda_n$ in the time that we consider. In the units of scale~$n$, the time~$C_0H_n$ is a multiple of~$3^{nz}$ in physical units, by~\eqref{e.time.units}, and $\Lambda_n$ contains the disk of the physical radius $c\,3^{3n}$. We use Lemma~\ref{l.crude} with $\zeta=\nf14$. Since $F<1$ and $z<2$, the exponent $1+F+z\zeta-3$ is less than~$-\nf12$. So for every $N<\infty$
\begin{equation}\label{e.far}
\E\,\bP^{\psi^{(n)},0}\bigl[\tau_{\Lambda_n}\leq C_0H_n\bigr]\leq C\,3^{-\nf{nN}2}\,.
\end{equation}
Here and below, $\bP^{\psi^{(n)},0}$ is the law of the particle with the molecular diffusivity~$\nu_n$.

\begin{proof}[Proof of Proposition~\ref{p.motion}\ref{i.spread} for $F\geq0$]
The left side of~\eqref{e.spread} is nonincreasing in~$\eps$, and so we may assume that $\eps\leq1$. Let $C_0=\max(1,r_*^F)$ and $\delta=\nf{z\eps}{20}$. By Proposition~\ref{p.density}, \eqref{e.far} and the Borel--Cantelli lemma, for almost every stream and all large~$n$ the bound~\eqref{e.density.L2} holds for $(\psi^{(n)},\nu_n,r_n)$, and the probability in~\eqref{e.far} is at most~$3^{-2n}$. Fix such a stream. For large~$t$ let $n$ be the smallest integer with $3^n\geq t^{\nf1z}$, and let $s=3^{-(2-\gamma)n}\,t$ be the time~$t$ in the units of scale~$n$. By~\eqref{e.time.units},
\begin{equation}\label{e.s.H}
3^{-z}\,r_*^F\,H_n\leq s\leq r_*^F\,H_n\leq C_0\,H_n\,.
\end{equation}
Let $y\in\R^2$ and $b=3^{-n}\,t^{\nf1z-\eps}\leq t^{-\eps}$. By the Cauchy--Schwarz inequality, \eqref{e.density.L2} and~\eqref{e.s.H},
\begin{align*}
\bP^{\psi,0}\bigl[|X_t-y|\leq t^{\nf1z-\eps}\bigr]&\leq\bP^{\psi^{(n)},0}\bigl[\tau_{\Lambda_n}\leq s\bigr]+\sqrt\pi\,b\,\|p_s^{\Lambda_n}(0,\cdot)\|_{L^2(\Lambda_n)}\\
&\leq3^{-2n}+C\,r_n^{-5\delta}\,t^{-\eps}\,.
\end{align*}
Since $r_n^{-1}=\nf{3^n}{r_*}\leq C\,t^{\nf1z}$ and $\nf{5\delta}z=\nf\eps4$, the last expression is at most $t^{-1}+C\,t^{-\nf{3\eps}4}$. So~\eqref{e.spread} holds with $\kappa=\nf\eps2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.motion}\ref{i.return} for $F\geq0$]
Let $C_0=4\max(1,r_*^F)$ and $\delta=\min(\frac1{10},\nf{z\eps}{10})$. We bound the mean of the density at one point by the mean of the square of its norm. For $s>0$ and a disk~$B$ we have, by the Markov property at the time~$\nf s2$ and Proposition~\ref{p.diffusion}\ref{i.kernel},
\begin{equation*}
\bP^{\psi,0}[X_s\in B]=\int_B\int_{\R^2}p^\psi_{\nf s2}(0,v)\,p^{-\psi}_{\nf s2}(y,v)\,dv\,dy\leq\int_B\|p^\psi_{\nf s2}(0,\cdot)\|_{L^2(\R^2)}\,\|p^{-\psi}_{\nf s2}(y,\cdot)\|_{L^2(\R^2)}\,dy\,.
\end{equation*}
The streams $-\psi$ and~$\psi_y$ have the law of~$\psi$. So $\|p^{-\psi}_{\nf s2}(y,\cdot)\|_{L^2(\R^2)}$ has the same law for every~$y$ and both signs, and by the Cauchy--Schwarz inequality
\begin{equation}\label{e.mean.density}
\E\,\bP^{\psi,0}[X_s\in B]\leq|B|\ \E\bigl[\|p_{\nf s2}(0,\cdot)\|_{L^2(\R^2)}^2\bigr]\,.
\end{equation}

\emph{The norm on the whole plane.} We work in the units of scale~$n$ and omit the index~$n$ of $\psi$, $\nu$, $r$, $H$ and~$\Lambda$. Let $r$ be small, let $c_0>0$, and let $c_0H\leq s\leq C_0H$. The difference $p_s(0,\cdot)-p_s^\Lambda(0,\cdot)$ is nonnegative. By Proposition~\ref{p.diffusion}\ref{i.kernel} it is at most $C\,(\nu s)^{-1}\leq C\,r^{-1}$, and its integral is $\bP^{\psi,0}[\tau_\Lambda\leq s]$. Outside the exceptional event of Proposition~\ref{p.density} we therefore have
\begin{equation*}
\|p_s(0,\cdot)\|_{L^2(\R^2)}^2\leq C\,r^{-10\delta}+C\,r^{-1}\,\bP^{\psi,0}\bigl[\tau_\Lambda\leq C_0H\bigr]\,.
\end{equation*}
On the exceptional event, whose probability is at most~$r^2$, we use that $\|p_s(0,\cdot)\|_{L^2(\R^2)}^2\leq C\,(\nu s)^{-1}\leq C\,r^{-1}$. By~\eqref{e.far} with $N=2$ we obtain
\begin{equation}\label{e.mean.norm}
\E\bigl[\|p_s(0,\cdot)\|_{L^2(\R^2)}^2\bigr]\leq C\,r^{-10\delta}\qquad(c_0H\leq s\leq C_0H)\,.
\end{equation}

\emph{Conclusion.} Let $T\geq1$ and $T\leq s\leq4T$, and let $n$ be the smallest integer with $3^n\geq T^{\nf1z}$. In the units of scale~$n$ the time~$\nf s2$ lies between $\frac12\,3^{-z}r_*^FH_n$ and $C_0H_n$, as in~\eqref{e.s.H}. If $T$ is large, then $r_n$ is small, and~\eqref{e.mean.density} and~\eqref{e.mean.norm}, for the disk of radius~$3^{-n}\rho$, give
\begin{equation*}
\E\,\bP^{\psi,0}\bigl[|X_s|\leq\rho\bigr]\leq C\,\bigl(3^{-n}\rho\bigr)^2\,r_n^{-10\delta}\leq C\,\rho^2\,T^{-\nf2z+\nf{10\delta}z}\leq C\,\rho^2\,T^{-\nf2z+\eps}\,.
\end{equation*}
We integrate over $s\in[T,4T]$. If $T$ is bounded, then~\eqref{e.occupation} holds because its left side is at most~$3T$ and $\rho\geq1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.motion}\ref{i.spread} and~\ref{i.return} for $F<0$]
Now $z=2-\gamma$, and $c$ is bounded on $(0,1]$ by Theorem~\ref{t.diffusivity}. For $T\geq\nu^{\nf{(2-\gamma)}\gamma}$ the bound~\eqref{e.occupation} is contained in Proposition~\ref{p.small.balls}\ref{i.occupation}, even without the loss~$T^\eps$. For smaller $T\geq1$ it holds because $T$ is bounded and $\rho\geq1$.

To prove~\eqref{e.spread} we may again assume that $\eps$ is small, here $\eps<\nf14$. Let $\eta=2z\eps<1$, let $t_0=1$ and $t_{k+1}=t_k+t_k^{1-\eta}$. There are at most $2^{i\eta}+1$ of the times~$t_k$ in the interval $[2^i,2^{i+1})$. So $\sum_kt_k^{-3}<\infty$.

\emph{The times~$t_k$.} For large~$k$ let $A_k$ be the random variable of Proposition~\ref{p.small.balls}\ref{i.small.balls} for the time~$t_k$, and let $\kappa_0$ be the exponent there. We choose $q$ with $q\,\kappa_0\eps\geq6$. By Markov's inequality $\P[A_k>t_k^{\nf{\kappa_0\eps}2}]\leq C\,t_k^{-3}$. So for almost every stream $A_k\leq t_k^{\nf{\kappa_0\eps}2}$ for all large~$k$, and then
\begin{equation}\label{e.tk}
\sup_{y\in\R^2}\bP^{\psi,0}\bigl[|X_{t_k}-y|\leq3\,t_k^{\nf1z-\eps}\bigr]\leq A_k\,\bigl(3\,t_k^{-\eps}\bigr)^{\kappa_0}\leq C\,t_k^{-\nf{\kappa_0\eps}2}\,.
\end{equation}

\emph{Between two of these times.} Let $B_k=\bP^{\psi,0}[\,\sup_{s\leq t_k^{1-\eta}}|X_{t_k+s}-X_{t_k}|\geq t_k^{\nf1z-\eps}]$. By the Markov property, the invariance of the environment in Proposition~\ref{p.diffusion}\ref{i.environment}, and Lemma~\ref{l.crude} with $\zeta=\nf\eps2$ and $F_+=0$,
\begin{equation*}
\E[B_k]=\E\,\bP^{\psi,0}\Bigl[\,\sup_{s\leq t_k^{1-\eta}}|X_s|\geq t_k^{\nf1z-\eps}\Bigr]\leq C\,\Bigl(\frac{t_k^{(1-\eta)(\nf1z+\nf\eps2)}}{t_k^{\nf1z-\eps}}\Bigr)^N\leq C\,t_k^{-\nf{N\eps}2}\,,
\end{equation*}
because $\nf\eta z=2\eps$. With $N\eps\geq8$ this is at most $C\,t_k^{-4}$. By Markov's inequality and the Borel--Cantelli lemma, for almost every stream $B_k\leq t_k^{-1}$ for all large~$k$.

\emph{All times.} Let $t_k\leq t\leq t_{k+1}\leq2t_k$ and $y\in\R^2$. If $|X_t-y|\leq t^{\nf1z-\eps}\leq2\,t_k^{\nf1z-\eps}$, then $|X_{t_k}-y|\leq3\,t_k^{\nf1z-\eps}$ or $|X_t-X_{t_k}|\geq t_k^{\nf1z-\eps}$. So by~\eqref{e.tk} the probability of this event is at most $C\,t_k^{-\nf{\kappa_0\eps}2}+t_k^{-1}$, uniformly in~$y$. This proves~\eqref{e.spread} for every $\kappa<\min(1,\nf{\kappa_0\eps}2)$.
\end{proof}

\end{document}